\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\IfFileExists{stix.sty}{}{\RequirePackage{fix-cm}}
\documentclass[a4paper,fleqn]{cas-sc}
\IfFileExists{stix.sty}{%
  \ifdefined\pdfmapfile\pdfmapfile{=stix.map}\fi
}{\usepackage{mathptmx}}
\IfFileExists{t1lmss.fd}{}{}
\IfFileExists{t1lmtt.fd}{\renewcommand{\ttdefault}{lmtt}}{\renewcommand{\ttdefault}{pcr}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools,amsthm}
\usepackage{microtype,needspace}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered,bookmarksdepth=3,pdfdisplaydoctitle,pdflinkmargin=0pt,
    pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type I: Bulk genera, character vectors and deformations over local rings},pdfauthor={Yang Shen},
    pdfsubject={Vertex operator algebras},pdfkeywords={Vertex operator algebra, Bulk genus, Deformation rigidity, Effective central charge, Character vector, C2-cofiniteness, Chiral homology}}
\ExplSyntaxOn
\keys_set:nn { stm / mktitle } { nologo = true }
\cs_set:Npn \__first_footerline: { \mbox{} }
\cs_set_eq:NN \JournalPrintOrcid \printorcid
\RenewDocumentCommand \printorcid { }
  { \seq_if_empty:NF \g_stm_orcid_seq { \JournalPrintOrcid } }
\RenewDocumentEnvironment { Abstract } { o }
  {
    \par\noindent
    \box_use:N \g_stm_key_box
    \hfill
    \begin{minipage}[t]{.65\textwidth}
    \noindent\IfNoValueTF{#1}{\abstractname}{#1}\par
    \vskip -4pt
    \noindent\rule{\linewidth}{.2pt}\par
    \footnotesize
    \setlength{\mathindent}{0pt}
    \setlength{\abovedisplayskip}{4pt}
    \setlength{\belowdisplayskip}{4pt}
    \setlength{\abovedisplayshortskip}{3pt}
    \setlength{\belowdisplayshortskip}{3pt}
    \setlength{\parindent}{1.5em}
    \ignorespaces
  }
  { \par\end{minipage}\par }
\ExplSyntaxOff
\AtBeginDocument{%
 \setlength{\bibsep}{3pt plus 1pt minus 1pt}}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\sh}{\mathsf S}
\newcommand{\tht}{\mathsf T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cX}{\mathcal X}
\newcommand{\cF}{\mathcal F}

\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\bigo}{\mathcal O}
\newcommand{\proj}{\operatorname{pr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\e}{\varepsilon}
\newcommand{\duals}{\C[\e]/(\e^2)}

\newcommand{\technicalappendix}{%
  \appendix
  \renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}%
  \renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}%
}

\begin{document}

\shorttitle{I: Bulk genera, character vectors and deformations over local rings}
\shortauthors{Y. Shen}
\title[mode=title]{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\title[mode=sub,size=\Large,color=black]{I: Bulk genera, character vectors and deformations over local rings}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road},city={Shanghai},postcode={200092},country={China}}
\cortext[cor1]{Corresponding author}

\begin{abstract}
We prove that only finitely many strongly rational vertex operator algebras occur up to isomorphism when the central charge and the number of inequivalent irreducible modules are bounded above. In particular, every bulk genus is finite, as conjectured by M\"oller and Rayhaun. For a regular vertex operator algebra $V$ of CFT type, write $r(V)$ for the number of simple modules up to isomorphism and $c_{\rm eff}(V)=c(V)-24\min_M h_M$, where $h_M$ is the lowest conformal weight of a simple module $M$. For any nonempty family $\mathcal F$ of such algebras we prove
\[
  \#(\mathcal F/{\cong})<\infty
  \quad\Longleftrightarrow\quad
  \sup_{V\in\mathcal F}\max\{c_{\rm eff}(V),r(V)\}<\infty
  \quad\Longleftrightarrow\quad
  \sup_{V\in\mathcal F}\dim\bigl(V/C_2(V)\bigr)<\infty .
\]
A four-point estimate bounds the character vectors. Torus two-point functions let us recover the higher products near each realization of a finite table. Every graded first-order deformation of $V$ with fixed vacuum is trivial, even when translation varies. Over a commutative local $\C$-algebra with residue field $\C$, all flat lifts of $V$ as a vertex algebra are trivial if and only if every sequence in the maximal ideal has a vanishing initial product.
\end{abstract}

\maketitle
\hypersetup{pdfauthor={Yang Shen},pdfsubject={Vertex operator algebras},
  pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type I: Bulk genera, character vectors and deformations over local rings},pdfkeywords={Vertex operator algebra, Bulk genus, Deformation rigidity, Effective central charge, Character vector, C2-cofiniteness, Chiral homology}}

\bookmark[dest=Doc-Start,level=0]{Selected results}
\newcommand{\resultbookmark}[2]{%
  \bookmark[dest=\getrefbykeydefault{#1}{anchor}{Doc-Start},level=1]%
    {\getrefnumber{#1}\space #2}}
\resultbookmark{thm:rankintro}{Finiteness of bulk genera}
\resultbookmark{thm:characters}{Character vectors at bounded charge and rank}
\resultbookmark{thm:rigidityintro}{Deformation rigidity}
\resultbookmark{prop:modulespan}{Spanning from torus two-point functions}
\resultbookmark{thm:rankc2}{Uniform bounds for module quotients}
\resultbookmark{lem:traceweight}{Prescribing simultaneous matrix blocks}
\resultbookmark{lem:spread}{Detecting C2-cofiniteness}
\resultbookmark{thm:regular}{Finiteness in the regular case}
\resultbookmark{prop:finitepresentation}{Finite presentations}
\resultbookmark{thm:split}{Splitting a first-order deformation}
\resultbookmark{thm:reglift}{Lifting homomorphisms and inner derivations}
\resultbookmark{thm:perfect}{The local rings over which all flat lifts are trivial}
\resultbookmark{prop:nodevanish}{Vanishing at the node and on smooth curves}
\resultbookmark{thm:smoothspec}{A spectral obstruction with up to four values}
\bookmarksetup{startatroot}

\section{Introduction}\label{sec:intro}

How many vertex operator algebras can have the same central charge and the same category of modules? H\"ohn conjectured that there are only finitely many up to isomorphism \cite[Definition 3.C and Conjecture 3.5]{Hoh}. His formulation assumes unitarity and the modularity and tensor category hypotheses in \cite[Assumption 3.2]{Hoh}. For strongly rational vertex operator algebras, M\"oller and Rayhaun \cite[Definition 3.1 and Conjecture 3.15]{MR} call the class specified by the central charge and the ribbon equivalence class of the module category a \emph{bulk genus} and conjecture that every bulk genus is finite. We prove this conjecture. In fact, it suffices to bound the central charge from above and to bound the number of simple modules.

We work over $\C$. A vertex operator algebra (VOA) is \emph{strongly rational} if it is simple, self-contragredient, rational, $C_2$-cofinite and of CFT type. Rationality means complete reducibility of admissible modules. A VOA of CFT type has $V=\bigoplus_{n\ge0}V_n$ with $V_0=\C\vac$. We write $c(V)$ for the central charge and $r(V)$ for the \emph{rank} of $\operatorname{Rep}(V)$, also called the rank of $V$. Thus $r(V)$ is the number of isomorphism classes of irreducible ordinary modules. We use \emph{simple} and \emph{irreducible} interchangeably. Unless specified otherwise, modules are ordinary. The notation $\rank V_1$ refers to the Lie algebra rank.

\begin{theorem}\label{thm:rankintro}
For each real number $C$ and each positive integer $r$, there are only finitely many isomorphism classes of strongly rational VOAs of central charge at most $C$ and rank at most $r$. In particular, every bulk genus is finite.
\end{theorem}

We prescribe no lower bound on the central charge. Simple modules may have negative lowest conformal weights, and their categorical dimensions may have either sign.

\subsection{The effective central charge}

A VOA is \emph{regular} if every weak module is a direct sum of irreducible ordinary modules. For VOAs of CFT type, regularity is equivalent to rationality and $C_2$-cofiniteness and implies simplicity \cite{ABD,SY}. For a regular VOA of CFT type put
\[
       c_{\rm eff}(V)=c(V)-24\min_M h_M ,
\]
where $h_M$ denotes the lowest conformal weight of a simple module $M$. The minimum includes the vacuum module. In particular, $c\le c_{\rm eff}$. The conclusion of \cref{thm:rankintro} holds for regular VOAs of CFT type with $c_{\rm eff}$ in place of $c$. In fact, \cref{thm:regular} gives a criterion in both directions, also in terms of the dimensions of the quotients $R_V$.

Write $Y(a,z)=\sum_{m\in\Z}a_m z^{-m-1}$ and $L(n)=\omega_{n+1}$ for the modes of the conformal vector $\omega$. We write $T=L(-1)$ for translation, reserving the same letter for a modular matrix when acting on traces. Put
\[
 C_2(V)=\operatorname{span}\{a_{-2}b\mid a,b\in V\},
 \qquad R_V=V/C_2(V).
\]
The notation $V_{\le b}$ means the sum of the weight spaces through $b$. A VOA is holomorphic if its only simple ordinary module is the adjoint module, up to isomorphism.

To prove the criterion we use the change of conformal vector of Sun and Yang \cite[Theorem 3.9 and Corollary 3.10]{SY}. For a suitable $a\in V_1$, the fixed-point subalgebra $U=V^\sigma$ of $\sigma=e^{2\pi i a_0}$ is strongly rational with conformal vector $\omega+Ta$. We show in \cref{prop:regreduction} that
\[
 c_{\rm eff}(U)=c_{\rm eff}(V),\qquad
 r(U)=(\ord\sigma)^2 r(V),
\]
where $\sigma$ has order at most two. As $c(U)\le c_{\rm eff}(U)$, \cref{thm:rankintro} leaves only finitely many possibilities for $U$. There is still a choice of the original conformal vector. The shift defines a simple $U$-module whose lowest space is a line. The zero modes of the weight-one states on this line determine the shift.

\subsection{Character vectors}

For $\tau$ in the upper half-plane $\HH$, put $q=e^{2\pi i\tau}$. The character vector has entries
\[
                    \chi_M(\tau)=\tr_M q^{L(0)-c/24},
\]
one for each isomorphism class of simple modules $M$, with $V$ first. We retain separate entries for inequivalent modules with equal characters. We denote the vector by $\boldsymbol{\chi}_V$ or simply $\chi$, reserving $\chi_V$ for the vacuum character. The matrices $S,T$ represent $\tau\mapsto-1/\tau$ and $\tau\mapsto\tau+1$ on the complete one-point functions, with one label per simple module. Reordering the nonvacuum labels permutes both rows and columns. We call $V$ \emph{positive} if every simple module other than $V$ has strictly positive lowest conformal weight.

Tener and Wang \cite[Conjecture 2.3]{TW} asked for finiteness of the character vectors in a fixed genus. Under the positivity convention of \cite[Section 2.1]{TW}, they proved it for extremal VOAs of ranks two and three with a unitary modular tensor category \cite[Theorem 3.1]{TW}. We obtain the following result without extremality, positivity or unitarity.

\begin{theorem}\label{thm:characters}
For each real number $C$ and each positive integer $r$, the character vectors of strongly rational VOAs of central charge at most $C$ and rank at most $r$ form a finite set. In particular, only finitely many central charges occur. For rational $C$ one can compute a cutoff exponent and a finite list containing the truncations of all such vectors through that exponent. Distinct character vectors have distinct truncations. The list may also contain unrealized candidates. One can include the fusion rules and the modular matrices on the complete one-point functions in this list.
\end{theorem}

At $c=24$ the functions $j(\tau)-744+N$ for integers $N\ge0$ show why modularity and nonnegative integral coefficients alone cannot give the result. We need a constraint on the multiplicities coming from multiplication. The simplest example is the injectivity of a finite set of modes on $V_n\otimes V_n$. It gives
\[
            (\dim V_n)^2\le \sum_{j=2n+1}^{4n}\dim V_j\qquad(n\ge1)
\]
by a polynomial identity for the commutator (\cref{prop:inject}, cf.\ \cite[Section 3]{Shen}).

In general we use the analogous injection on a pair of simple modules, taking all intertwining operators together. A Wronskian of four-point functions bounds how many coefficients we need. It also bounds the lowest weight $h_{\min}$ from below by $-(m_4-1)/2$, where $m_4$ is the largest number of four-point channels counted with multiplicities (\cref{lem:wr4,prop:ioinj}). Rank finiteness for modular categories \cite[Theorem 3.1]{BNRW} bounds $m_4$ in terms of the rank. For computable bounds we use the explicit dimension estimates of B.~Li \cite[Theorems 1.1 and 1.2]{LiDim}.

The vacuum row of the modular matrix $S$ can have both signs. We use the sum of squares of the entire character vector. Let $X$ be its Euclidean norm at $\mathrm i/2$. The two vectors $\chi(\mathrm i/2)$ and $\chi(2\mathrm i)$ are real and $S$ exchanges them. By symmetry of $S$,
\[
   \chi(2\mathrm i)^\top\chi(2\mathrm i)=\chi(\mathrm i/2)^\top S\chi(2\mathrm i)=X^2 .
\]
Use each simple module in turn for both inputs of the four-point estimate. Summing the resulting inequalities gives $X^2\le KX$, with $K$ bounded in terms of $C,r$ (\cref{sec:twovalues}). Thus each character at $\mathrm i/2$ is bounded. For two character vectors transforming with the same matrices, \eqref{eq:charnorm} gives modular invariance of the norm of their difference, using symmetry of $S$ and reality of the Fourier coefficients. If the terms of nonpositive exponent agree, the norm tends to zero at the cusp. The maximum principle then gives equality everywhere. The leading vacuum exponent determines $c$.

\subsection{From characters to isomorphism classes}

With the character vector and the labeled ribbon category fixed, choose bases of the spaces of intertwining operators. Retain their coefficients for which the two input weights and the output weight are all at most a common cutoff. We reconstruct the remaining products near one realization at a time. The neighborhood may shrink as the weights increase.

Torus two-point functions at the three half-periods supply a spanning list in each higher weight (\cref{prop:modulespan}). The four-point estimate then computes all pairings of these vectors with the list in the dual label. The character of the target module gives the dimension of its weight space, hence the rank of this pairing matrix. Select bases from the lists at the given point and invert the resulting square matrix. This proves the local reconstruction we need in \cref{sec:localfamily}.

The last step is to compare two realizations on one irreducible component $D$. Each local calculation makes sense over the function field $\C(D)$. By first-order rigidity, the family at each realization is constant to every finite order. This identifies each realization with its own generic fiber over $\overline{\C(D)}$. Indeed, failure of the isomorphism equations would force a nonzero element of the local ring to vanish to every order. To compare the two generic fibers, observe that for each cutoff the two constructions agree up to change of basis on a dense set of realized tables. Any obstruction would involve just finitely many weights. Finally, solvability of the countable system of isomorphism equations over $\overline{\C(D)}$ implies solvability over $\C$ (\cref{lem:commonfiber,sec:localfamily}).

When the initial tables are fixed in size but higher multiplicities may vary, we also give a global construction (\cref{sec:polyfamily}). Applying the half-period estimate to combinations of traces from different VOAs gives one polynomial formula for the inverse tensor. Thus the weight spaces extend as images of idempotents over the entire closure of the set of tables.

\subsection{Deformation rigidity}

The finite table argument needs only the strongly rational case of the following first assertion. To specify the further conclusions, we regard a lift as a vertex algebra over the indicated base ring with an identification of its special fiber with $V$.

\begin{theorem}[Deformation rigidity]\label{thm:rigidityintro}
Let $V$ be a regular VOA of CFT type.
\begin{enumerate}
\item Every graded first-order deformation on the free module $V\otimes_\C\duals$ with fixed vacuum is trivial by a graded isomorphism reducing to the identity. The translation operator may vary and no conformal vector is required on the deformation. If a conformal vector lifting $\omega$ induces the given grading, the isomorphism takes it to $\omega$.
\item Let $(A,\mathfrak m)$ be a commutative local $\C$-algebra with residue field $\C$. Suppose that for each sequence $a_1,a_2,\ldots$ in $\mathfrak m$ some initial product $a_1\cdots a_j$ vanishes. Every vertex algebra $B$ over $A$ with prescribed special fiber $V$ then admits an $A$-linear vertex algebra isomorphism
\[
                B\simeq V\otimes_\C(A/\operatorname{Ann}_A B)
\]
inducing that identification. For a sequence of such rings with surjections $A_{j+1}\twoheadrightarrow A_j$ and compatible identifications $B_{j+1}\otimes_{A_{j+1}}A_j\simeq B_j$, the isomorphisms can be chosen to commute with reduction.
\item For any commutative local $\C$-algebra $(A,\mathfrak m)$ with residue field $\C$, the condition on sequences in part~\textup{(2)} is equivalent to triviality of all flat lifts of $V$ over $A$. It is also equivalent to triviality of all faithful lifts over $A$. Here triviality means an isomorphism to $V\otimes_\C A$ inducing the prescribed identification, with no grading requirement.
\end{enumerate}
\end{theorem}

Huang \cite[Section 4]{Huang} discusses the deformation problem in connection with moduli of conformal field theories. Linshaw and Qi \cite[Section 2 and Theorems 4.1 and 5.1]{LQ} prove rigidity with fixed translation for simple affine VOAs at positive integral levels and for $L_{-4/3}(\mathfrak{sl}_2)$. The first family is covered here. The admissible example lies outside the strongly rational case. Butson and Nair \cite[Proposition 9.15 and Theorem 9.17]{BN} obtain rigidity for the $(2,2m+1)$ Virasoro minimal models using chiral cohomology.

For part~\textup{(1)} we first reduce the problem to finding a splitting for the singular products. The off-diagonal entry of the fields of a first-order deformation gives the extension trace of van Ekeren and Heluani \cite{VEH1,VEH2}. In the residue presentation, the chains with moving state $\e\vac$ generate the kernel of reduction. The field of this state is scalar multiplication by $\e$. This lets us read the desired normalization directly from a constant Laurent coefficient. More precisely, we extract the coefficient of the Eisenstein series $E_2$ as in \cite[Section 3]{Han}. The difficulty is that specializing at the node may impose extra relations on this kernel.

We use the two singular cubics for different purposes. The cuspidal cubic gives the finite generation needed to clear a single denominator. If this denominator has order $n$ in $q$, we need the residue relations only modulo $q^{n+1}$. At the nodal cubic we obtain exactly this precision from functions vanishing to order $n+1$ on both branches. The two commuting module actions at the branches now let us project to the vacuum lines. Translation at one branch gives the desired map on singular products. This works also when nonvacuum modules have negative integral lowest weights.

\subsection{Two routes through the proofs}

For \cref{thm:rankintro}, begin with the norm identity \eqref{eq:charnorm} and read \cref{sec:fusion} through \cref{sec:twovalues}. This fixes the dimensions of all weight spaces up to finitely many choices.

In \cref{sec:torusmodules} use the common bound $C_0$ and stop at \hyperlink{proof-pointspan}{spanning in one realization}. Read \cref{sec:newtriples,sec:localfamily} in order. To compare two points, return to \cref{lem:commonfiber}. It explains why the local calculations suffice even if no single neighborhood works in all weights. The only rigidity input is \cref{thm:split}, proved independently in Sections~\ref{sec:residues}--\ref{sec:finish}.

For the regular case continue to \cref{sec:regular}. The reduction to a strongly rational subalgebra uses rationality of weights. The criterion in terms of $\dim R_V$ also uses \cref{cor:logD}.
For the uniform bound on the module quotients in \cref{thm:rankc2}, a second proof uses the family on the closure and avoids deformation rigidity. The shorter numerical cutoff is proved in Appendix~\ref{app:sharpsteps}.

For rigidity alone, one can begin at \cref{thm:split}, using the opposite fields of \cref{sec:vacext}. The argument for a general module in the square-zero ideal and the passage to local rings are in Appendix~\ref{sec:coeff}. The homology calculation in Appendix~\ref{sec:nodevanishing} is separate from the proof of finiteness.

\emph{Relation to the preprint.}
This is the first of six articles drawn from the author's preprint \cite{Parent}. It contains the proofs of Theorems~1.1--1.3 of that version, Sections~2--6 and 10--16, the module extension argument in Section~7.5, the finite presentation argument of Proposition~25.2, and the relevant parts of Appendices~C--E. The argument here requires no companion article. The restriction on homology in \cref{thm:smoothspec} now allows up to four distinct candidate eigenvalues, extending the two-value test of the preprint.

\section{Finite sets of modes and character bounds}\label{sec:chars}

For a strongly rational holomorphic VOA the dimensions through weight $\lfloor c/24\rfloor$ determine the character. Thus the character is unique at $c=8,16$ and depends only on $\dim V_1$ at $c=24,32,40$ \cite[Lemma 2.1]{DMSmall}, \cite[Lemma 5]{AMM}. Reductivity and the rank bound for $V_1$ \cite[Theorems 1 and 2]{DMRank} already give character finiteness in these cases. At $c=48$ one must also control $\dim V_2$. For genus-two constraints on low weights see Keller, Mathys and Zadeh \cite[Section 5]{KMZ}.

\subsection{An injective truncation}

For a simple VOA $V$ and an irreducible module $M$, injectivity of the full field map
$V\otimes M\to M((z))$ is a basic tool in quantum Galois theory
\cite[Lemma 3.1]{DMG}, \cite[Proposition 2.6 and Theorem 2.14]{LiND}.
On finite-dimensional subspaces one can retain a finite interval of coefficients, as in \cite[p.~3]{HMT} and \cite[(2.8) and Lemma 2.2]{DMC}.
We need a choice uniform in the algebra, the module and the dimensions of the subspaces.
We use the polynomial dependence of a commutator on the mode index, as in \cite[(3.1) and Section 3]{Shen}. Here the top coefficient gives a contraction with an arbitrary functional on a whole weight space.

Write $(\ ,\ )$ for a nondegenerate invariant bilinear form on a VOA of CFT type, normalized by $(\vac,\vac)=1$. It is symmetric and pairs different weights orthogonally. We use
\begin{equation}\label{eq:adjoint}
 (Y(a,z)b,u)=
 (b,Y(e^{zL(1)}(-z^{-2})^{L(0)}a,z^{-1})u).
\end{equation}
In particular $L(k)^*=L(-k)$. For $a,u\in V_r$, put $b=\vac$ in \eqref{eq:adjoint} and take the constant coefficient of $z$. Since all the terms on the right then pair the vacuum with a vector of weight zero,
\begin{equation}\label{eq:contract}
 (a,u)\vac=(-1)^r\sum_{i=0}^{r}\frac1{i!}(L(1)^ia)_{2r-i-1}u .
\end{equation}

\begin{proposition}\label[proposition]{prop:inject}
Let $V$ be a VOA of CFT type with a nondegenerate invariant bilinear form.
Let $M=\bigoplus_{s\ge0}M(s)$ be a $\Z_{\ge0}$-graded weak $V$-module, with $u_m$ of degree $\wt u-m-1$.
For $r\ge1$, $s\ge0$ and any set $D$ of $2r$ distinct integers greater than $s-r$, the map
\[
 V_r\otimes M(s)\longrightarrow\bigoplus_{d\in D} M(r+s+d),
 \qquad u\otimes v\longmapsto (u_{-d-1}v)_{d\in D}
\]
is injective. In particular, when the graded pieces are finite-dimensional,
\begin{equation}\label{eq:quadratic}
 \dim V_r\dim M(s)\le\sum_{j=2s+1}^{2s+2r}\dim M(j).
\end{equation}
\end{proposition}

\begin{proof}
Let $\sum_\ell u^\ell\otimes v^\ell$ be in the kernel. Fix $a\in V_r$, $0\le i\le r$ and set $b=L(1)^ia$, $p=2r-i$. For each $d\in D$ take $m=p-1+d$. Then $m\ge r-i+s$, so $b_mM(s)=0$. Moreover $b_kV_r=0$ for $k\ge p$. Hence
\[
 0=\sum_\ell [b_m,u^\ell_{-d-1}]v^\ell
   =\sum_{k=0}^{p-1}\binom{m}{k}
       \sum_\ell(b_ku^\ell)_{p-2-k}v^\ell .
\]
The final mode index is independent of $d$. The right side is a polynomial in $m$ of degree at most $p-1<2r$ with values in $M(s)$. Its $2r$ distinct zeros force its coefficient of $m^{p-1}$ to vanish, including when $p=1$. Thus
\[
 \sum_\ell (b_{p-1}u^\ell)_{-1} v^\ell=0 .
\]
Sum over $i$ with coefficients $(-1)^r/i!$ and apply \eqref{eq:contract}. We obtain
$\sum_\ell(a,u^\ell)v^\ell=0$ for all $a\in V_r$. Nondegeneracy on $V_r$ proves injectivity. Taking $D=\{s-r+1,\ldots,s+r\}$ gives \eqref{eq:quadratic}.
\end{proof}

\begin{remark}\label[remark]{rem:endpoint}
For $M=V$ and $s=r$ the upper endpoint $4r$ of this consecutive truncation cannot be decreased in general. In the holomorphic lattice VOA for $E_8^{\oplus r}$ take $\alpha$ with one root in each summand. Then $e^\alpha$ has weight $r$ and the lattice vertex operator formula \cite[(3.26)]{Dong} gives
\[
 Y(e^\alpha,z)e^\alpha=\varepsilon(\alpha,\alpha)z^{2r}
             \big(e^{2\alpha}+O(z)\big),\qquad \varepsilon(\alpha,\alpha)\ne0 .
\]
The tensor $e^\alpha\otimes e^\alpha$ is missed by all coefficients with $1\le d<2r$. This concerns injectivity of the truncation. It leaves open possible improvements of the numerical bound.
\end{remark}

\subsection{An estimate valid at every temperature}

For a module graded as in \cref{prop:inject} write $F_M(t)=\sum_{s\ge0}\dim M(s)e^{-ts}$. If the conformal weights of an ordinary module lie in $h+\Z_{\ge0}$ with $h$ its lowest weight, we use $M(s)=M_{h+s}$. In particular this applies to a simple ordinary module. The comparison in the proof of \cite[Theorem 7.3]{Shen} uses permutation twists to compare $F_A(t)^k$ and $F_A(t/k)$ up to constants as $t\downarrow0$, where $A$ is the faithful quotient associated to a $C_2$-cofinite irreducible twisted module. For $k=2$ the following one-sided inequality has constant one and holds on the whole positive axis.

\begin{proposition}\label[proposition]{prop:thermal}
Under the hypotheses of \cref{prop:inject}, suppose $F_V(t)$ and $F_M(t)$ are finite for every $t>0$. Then
\begin{equation}\label{eq:modulethermal}
 F_V(t)F_M(t)\le F_M(t/2)\qquad(t>0).
\end{equation}
In particular $F_V(t)^2\le F_V(t/2)$.
\end{proposition}

\begin{proof}
Fix $t>0$. On $V^{\otimes N},M^{\otimes N}$ use the total grading and the product form on the VOA. This form is invariant and nondegenerate. For each pair of total levels $r,s$ we have
\[
 e^{-t(r+s)}\dim(V^{\otimes N})_r\,\dim(M^{\otimes N})(s)
                                      \le F_M(t/2)^N .
\]
Indeed the output levels in \eqref{eq:quadratic} are at most $2(r+s)$, so each of those output states has weight factor at least $e^{-t(r+s)}$. For $r=0$ use just the output level $s$.

Now retain levels $0,\ldots,L$ in each input factor and denote the corresponding partial sums by $F_{V,\le L}$ and $F_{M,\le L}$. Each total level lies between $0$ and $NL$. Grouping the terms by the two totals and applying the bound above gives
\begin{equation}\label{eq:finitepowers}
  \big(F_{V,\le L}(t)F_{M,\le L}(t)\big)^N
         \le (NL+1)^2 F_M(t/2)^N .
\end{equation}
For fixed $L$ the factor $(NL+1)^{2/N}$ tends to one. Take $N$th roots, let $N\to\infty$ and then let $L\to\infty$.
\end{proof}

We next relate two positivity assumptions. Categorical dimensions always refer to the ribbon structure of the module category given by the VOA.

\begin{lemma}\label[lemma]{lem:positive}
Let $V$ be strongly rational, with simple modules $M^0=V,M^1,\ldots,M^{d-1}$. If $V$ is positive, all simple objects have positive categorical dimension. If all these dimensions are positive, then the vacuum row of $S$ is strictly positive and all simple modules have nonnegative lowest conformal weight.
\end{lemma}

\begin{proof}
Let $h$ be the minimum of the lowest weights $h_j$ of the $M^j$, and put $p_j=\dim M^j_h$. We use the modular representation on trace functions, with matrices $S,T$ for inversion and translation \cite{Zhu,DLM,DLN}. The weights and central charge are rational. The traces converge on $\HH$, and
\begin{equation}\label{eq:sasym}
 \lim_{s\downarrow0}e^{-\pi^2(c-24h)/(6s)}\chi_{M^j}(is/(2\pi))
   =\lim_{s\downarrow0}\sum_a S_{ja} e^{-4\pi^2 (h_a-h)/s} F_{M^a}(4\pi^2/s)
   =(Sp)_j .
\end{equation}
Thus $Sp$ is nonzero and entrywise nonnegative. By \cite[Theorems 3.4, 3.9 and 3.10]{DLN}, $S$ is symmetric, the vacuum column is proportional to the categorical dimensions, which are all nonzero, and $S^2$ is charge conjugation.

For positive $V$, $p$ is the first basis vector. Hence $S_{j0}>0$ for all $j$ and $S_{j0}/S_{00}>0$, proving the first assertion. Conversely, if the categorical dimensions are positive, the proportionality scalar is positive by the vacuum component of $S\chi(i)=\chi(i)$, as in \cite[Proposition 3.5]{MR}. It follows that $p_0=(S^2p)_0>0$, so $h=0$. This last argument allows nonvacuum simple modules of lowest weight zero.
\end{proof}

\begin{corollary}\label[corollary]{cor:thermal}
Let $V$ be a strongly rational VOA of central charge $c$ and let $c_{\rm eff}=c-24h_{\min}$, where $h_{\min}$ is the smallest lowest weight of a simple module. Then $c_{\rm eff}\ge0$ and
\begin{equation}\label{eq:thermal}
 F_V(t)\le e^{\pi^2c_{\rm eff}/(6t)} \quad(t>0),\qquad
 \dim V_{\le n}\le e^{2\pi\sqrt{c_{\rm eff}n/6}}\quad(n\in\Z_{\ge0}).
\end{equation}
If $c_{\rm eff}=0$, then $V=\C\vac$. If the simple modules all have positive categorical dimension, $c_{\rm eff}=c$.
\end{corollary}

\begin{proof}
By \eqref{eq:sasym} and $\chi_V(is/(2\pi))=e^{cs/24}F_V(s)$,
\[
 0\le\limsup_{s\downarrow0}s\log F_V(s)\le \pi^2c_{\rm eff}/6 .
\]
For this bound it suffices that the limit in \eqref{eq:sasym} is finite. By \cref{prop:thermal}, $t\log F_V(t)\le (t/2)\log F_V(t/2)$. Iterating and using the upper limit at zero proves the first estimate. For $c_{\rm eff}=0$ it forces $F_V=1$. For $n,c_{\rm eff}>0$ take $t=\pi\sqrt{c_{\rm eff}/(6n)}$ in $\dim V_{\le n}\le e^{nt}F_V(t)$. The case $n=0$ follows from CFT type, and the last assertion from \cref{lem:positive}.
\end{proof}

\subsection{A common norm and the positive case}\label{sec:positivechars}

\emph{An observation for both proofs.}
Let $f$ be a character vector or the difference of two character vectors with the same matrices $S,T$. Its Fourier coefficients are real, so $\overline{f(\tau)}=f(-\bar\tau)$. By symmetry of $S$ \cite[Theorem 3.4(i)]{DLN},
\begin{equation}\label{eq:charnorm}
 \|f(-1/\tau)\|^2
   =f(\tau)^\top S f(1/\bar\tau)
   =f(\tau)^\top f(-\bar\tau)=\|f(\tau)\|^2 .
\end{equation}
Translation preserves the norm since $T$ is diagonal with entries of absolute value one. If $f$ tends to zero at infinity, the invariant function $\|f\|^2$ attains its maximum in $\HH$ by restriction to a fundamental domain. It is subharmonic, being a sum of squared absolute values of holomorphic functions. The maximum principle gives $f=0$.

We will use this twice in \cref{sec:twovalues}, first for $f=\chi$ and then for a difference. For the holomorphic case it already suffices to combine the uniqueness argument with the vacuum row estimate below.

\begin{proposition}\label[proposition]{prop:poschars}
Fix a central charge $c$ and a positive integer $r$. Among strongly rational VOAs of central charge $c$ and rank at most $r$ whose simple modules all have positive categorical dimension, there are only finitely many character vectors. This applies in particular to positive strongly rational VOAs and to strongly rational holomorphic VOAs.
\end{proposition}

\begin{proof}
By rank finiteness \cite[Theorem 3.1]{BNRW}, only finitely many modular categories occur, up to equivalence. Once a category and a labeling of its simple objects are chosen, $S$ is determined up to sign and $T$ is the twist matrix times $e^{-2\pi i c/24}$ \cite[Theorem 3.10]{DLN}. There are therefore only finitely many representations to consider. We use the matrices on the full list of irreducible modules throughout, allowing linear relations between their characters.

Fix such a representation. By \cref{lem:positive,cor:thermal},
\[
 0<S_{0j}\chi_{M^j}(i)\le\sum_a S_{0a}\chi_{M^a}(i)
      =\chi_V(i)=e^{\pi c/12}F_V(2\pi)\le e^{\pi c/6}.
\]
An exponent $\lambda\le0$ in the $j$th component belongs to $[-c/24,0]$ and satisfies $e^{2\pi i\lambda}=T_{jj}$. Its coefficient is a nonnegative integer at most $e^{2\pi\lambda+\pi c/6}/S_{0j}$. There are finitely many choices for all these coefficients together.

Agreement at these exponents makes the difference tend to zero at infinity, so \eqref{eq:charnorm} and the maximum principle give equality.
\end{proof}

\begin{remark}\label[remark]{rem:tw}
If one starts with a rational, $C_2$-cofinite VOA of CFT type as in \cite[Section 2.1]{TW}, simplicity follows by decomposing the adjoint module into irreducible modules. Its one-dimensional degree-zero subspace lies in a single summand and generates the VOA. Its contragredient is then irreducible with lowest weight zero, so positivity implies self-contragredience.
\end{remark}

For a strongly rational holomorphic VOA the scalar multiplier $\rho_c$ satisfies
\begin{equation}\label{eq:mult}
 \rho_c(S)=1,\qquad \rho_c(T)=e^{-2\pi i c/24},\qquad \rho_c^3=1.
\end{equation}
Indeed the first equality follows by evaluating at $i$ and the third from $(ST)^3=S^2$ in $\SL$. In particular $c\in8\Z_{\ge0}$, as in \cite[Lemma 2.4 and Corollary 2.5]{FM}. Writing $\cX_c$ for the set of characters in this case, \eqref{eq:thermal} gives
\[
 |\cX_c|\le
 \prod_{j=1}^{\lfloor c/24\rfloor}
 \left(1+\left\lfloor e^{2\pi\sqrt{cj/6}}\right\rfloor\right).
\]
Indeed the exponents through zero correspond to $0\le j\le\lfloor c/24\rfloor$, and the vacuum coefficient is fixed.

\section{Character finiteness from four-point functions}\label{sec:fusion}

We now prove \cref{thm:characters} without the sign condition of \cref{prop:poschars}. In general the vacuum character need not transform under inversion into a positive linear combination of the simple characters. We will use the intertwining operators between all the simple modules. A four-point estimate bounds the lowest weights and compares a product of two weight multiplicities with a sum of multiplicities. We sum this inequality at one point of the imaginary axis, chosen so that modular inversion identifies the two squared norms. The estimate will also serve as a reconstruction lemma in \cref{sec:othergenera}.

\subsection{Channels for a four-point function}

Let $M^i$ be the simple modules of a strongly rational VOA, with $M^0=V$, and write $i^\vee$ for the label of the contragredient. We use $M^i_t$ for the space of \emph{conformal weight} $t$, so $M^i_{h_i+s}=M^i(s)$ is the space at level $s$ above the lowest weight $h_i$. Put
\[
 \mathcal I_{ij}^p=I\binom{M^p}{M^i\ M^j},\qquad
 N_{ij}^p=\dim\mathcal I_{ij}^p,\qquad
 m_4=\max_{i,j,l,s}\sum_p N_{ij}^p N_{pl}^s,\qquad
 h_{\min}=\min_i h_i .
\]
Here $I$ is the space of intertwining operators. For $\mathcal Y\in\mathcal I_{ij}^p$ and homogeneous $a,b$ of weights $A,B$, write
\begin{equation}\label{eq:weightout}
 \mathcal Y(a,z)b=\sum_t z^{t-A-B}\mathcal Y_t(a,b),
                 \qquad \mathcal Y_t(a,b)\in M^p_t .
\end{equation}
The index in $\mathcal Y_t(a,b)$ specifies the output weight.

We describe the analytic input and the choices of bases. The module category is modular by \cite[Theorem 4.6]{HRig}. We choose bases of the $\mathcal I_{ij}^p$, using the given module operators for $\mathcal I_{0j}^j$ and their opposite operators for $\mathcal I_{j0}^j$. For VOAs with equivalent ribbon categories and the same labeling, we can make these choices with the same fusing and braiding matrices. Indeed, identify $\mathcal I_{ij}^p$ with $\operatorname{Hom}(M^i\boxtimes M^j,M^p)$ at $1$, and transport bases of these morphism spaces by a tensor equivalence respecting the labeling. By the characterizations of the associativity and commutativity isomorphisms in \cite[Sections 1 and 2]{HRig}, transport along the positive real axis gives the fusing matrices, and the prescribed half-turn gives the exchange maps. In particular the skew-symmetry maps
\begin{equation}\label{eq:skewio}
 \Omega(\mathcal Y)(b,z)a=e^{zL(-1)}\mathcal Y(a,e^{\pi i}z)b
\end{equation}
are fixed in these bases. The opposite half-turn differs by the scalar from \eqref{eq:weightout}, fixed by the twists. We take real logarithms on the positive real axis and continue all powers along the indicated paths.

Let $\vac^*$ denote the linear functional taking the coefficient of the vacuum. For each $i$ the chosen basis vector $\mathcal B_i\in\mathcal I_{i\,i^\vee}^{0}$ defines a nondegenerate contragredient pairing $(\ ,\ )_i$ between $M^i$ and $M^{i^\vee}$ by
\begin{equation}\label{eq:pairingio}
 \vac^*\mathcal B_i(a,z)b=
 \big(e^{z^{-1}L(-1)}e^{zL(1)}e^{\pi i L(0)} z^{-2L(0)}a,b\big)_i .
\end{equation}
Indeed this is the standard intertwining operator to $V'\simeq V$, up to a nonzero scalar absorbed in the pairing \cite[(4.53)--(4.55)]{LiReg}. We use the two ordered pairings separately. No symmetry assumption on a self-contragredient simple module is needed. In weight $A$, for $a,b$ of that same weight, we have the inverse formula
\begin{equation}\label{eq:pairinverse}
 (a,b)_i=e^{-\pi i A}\sum_{j\ge0}\frac1{j!}
                    \vac^*\mathcal B_i(L(1)^j a,1)b .
\end{equation}
In fact $e^{\pi i L(0)}e^{L(1)}a=e^{\pi i A}e^{-L(1)}a$, and only the degree-zero term of $e^{L(-1)}a$ relative to $A$ pairs with $b$.

We will rotate three inputs while keeping the numerical channel changes fixed. In particular a transpose will not require additional choices of bases.

\begin{lemma}\label[lemma]{lem:fixedtranspose}
Use the above choices and put $D=e^{L(1)}e^{\pi i L(0)}$. For $\mathcal Y\in\mathcal I_{ij}^p$ there is an operator $\mathcal Y^\sharp\in\mathcal I_{i\,p^\vee}^{j^\vee}$ with
\begin{equation}\label{eq:fixedtranspose}
       (v,\mathcal Y(a,1)b)_{p^\vee}
             =(\mathcal Y^\sharp(Da,1)v,b)_{j^\vee}.
\end{equation}
The matrix of $\sharp$ is the same for all realizations. So is the scalar comparing $(\ ,\ )_i$ with the transpose of $(\ ,\ )_{i^\vee}$.
\end{lemma}

\begin{proof}
The scalar exists by Schur's lemma. Compare the vacuum coefficients of $\Omega(\mathcal B_i)$ and $\mathcal B_{i^\vee}$ on lowest vectors using \eqref{eq:pairingio}. The exchange factor $e^{-2\pi i h_i}$ is fixed by the twist.

Move the insertion paired with the output to infinity. For $x>0$ write
\[
  E=L(1),\qquad D_x=e^{xE}e^{\pi i L(0)}x^{-2L(0)},\qquad D_1=D .
\]
Fuse the insertions at $x$ and $1$ for $1<x<2$. This defines $\mathcal H\in\mathcal I_{p^\vee\,i}^{j^\vee}$ by the fixed fusing matrix,
\[
 \vac^*\mathcal B_{p^\vee}(u,x)\mathcal Y(a,1)b
    =\vac^*\mathcal B_{j^\vee}(\mathcal H(u,x-1)a,1)b .
\]
To apply \eqref{eq:pairingio} on the right we need just the coordinate change
\begin{equation}\label{eq:mobrotate}
 D\mathcal H(u,x-1)=
    \mathcal H\big(D_xu,e^{\pi i}(1-1/x)\big)D .
\end{equation}
Indeed conjugation by $e^{-tE}$ sends the point $z$ to $z/(1+tz)$ and the state $u$ to $e^{-t(1+tz)E}(1+tz)^{-2L(0)}u$, as follows by differentiating and using the $E$-commutator. Set $t=1$, $z=x-1$ and act by $e^{\pi i L(0)}$.

Now choose $u=D_x^{-1}v$. By \eqref{eq:pairingio} the fusing identity becomes
\[
 \big(e^{L(-1)/x}v,\mathcal Y(a,1)b\big)_{p^\vee}
   =\big(\mathcal H(v,e^{\pi i}(1-1/x))Da,e^E b\big)_{j^\vee}.
\]
The left side is a convergent power series in $1/x$ for $|x|>1$ by product convergence. The right side is a finite sum of powers of $1-1/x$ with the indicated branch. Continue along $x>1$ and let $x\to\infty$. Transposing $e^E$ and using \eqref{eq:skewio} gives \eqref{eq:fixedtranspose} with $\mathcal Y^\sharp=\Omega(\mathcal H)$.
\end{proof}

\emph{Rotating all three slots.}
We record the cyclic version, which will serve both for reconstruction and for transposing a truncated action. Put $E=L(1)$. For $I\in\mathcal I_{ij}^p$ let $J$ be the exchange with the negative half-turn,
\[
        J(u,z)b=e^{zL(-1)}I(b,e^{-\pi i}z)u ,
       \qquad \mathcal R I=J^\sharp\in\mathcal I_{j\,p^\vee}^{i^\vee}.
\]
For homogeneous $\lambda\in M^{p^\vee}$, $b\in M^i$, $u\in M^j$ we have
\begin{equation}\label{eq:rotatetest}
   (\lambda,I(b,1)u)_{p^\vee}
       = e^{\pi i(\wt\lambda-\wt b)}
           \big((\mathcal R I)(e^E u,1)e^{-E}\lambda,b\big)_{i^\vee}.
\end{equation}
Indeed $I(b,1)u=e^{L(-1)}J(u,e^{\pi i})b$. Move the exponential to $\lambda$ and use \eqref{eq:weightout}. The term $E^j\lambda$ acquires the extra sign $(-1)^j$, giving
\[
    e^{\pi i(\wt\lambda-\wt b-\wt u)}(e^{-E}\lambda,J(u,1)b)_{p^\vee}.
\]
Apply \eqref{eq:fixedtranspose} and use $Du=e^{\pi i\wt u}e^E u$. The changes on the three vectors are separately invertible on every weight truncation, since the phase splits between two slots and $E$ lowers weight. The channel change $\mathcal R$ is fixed and invertible, by nondegeneracy of the pairings and equality of the fusion multiplicities by rigidity.

Consider four homogeneous inputs $a,b,u,v$ of weights $A,B,C,D$ in simple modules with $v$ in the dual of the output module. For fixed labels take the vector of functions
\begin{equation}\label{eq:modulefour}
 F(z)=\Big(\big(v,\mathcal Y(a,1)\mathcal Z(b,z)u\big)\Big)_{\mathcal Y,\mathcal Z}
\end{equation}
over all basis choices compatible with the three input labels and the output. The pairing in this notation has its first argument in the dual label, with the corresponding subscript suppressed. Each choice of intermediate module and basis elements is called a channel. There are at most $m_4$ channels. The convergence, continuation and associativity theorems for intertwining operators \cite[Theorems 3.5 and 3.7 and Remark 3.8]{HDiff}, \cite[Section 1, in particular (1.13)--(1.15)]{HVer} give the following expansions.
\begin{itemize}
 \item At $0$ use \eqref{eq:modulefour} as written, fusing $b,u$. An intermediate weight $t$ gives power $z^{t-B-C}$.
 \item Near $1$ use the iterate in which $a,b$ fuse. The term of weight $t$ has the factor $(1-z)^{t-A-B}z^{D-t-C}$.
 \item At $\infty$ exchange the order, placing $b$ at $z$ on the outside. Scale both coordinates by $z^{-1}$, so the result has a common factor $z^{D-A-B-C}$ and $a$ is at $z^{-1}$. Thus $a,u$ fuse, with power $(1/z)^{t+B-D}$ including the common factor.
\end{itemize}
At each of these three points all channels in the corresponding basis are used. The matrices changing the bases are constant. The loops around $0,1$ act by the diagonal power multipliers in the respective bases, and generate monodromy. Thus for fixed labels, weights and the above choices of fusing and braiding matrices, these same continuation rules hold on the complex linear span of the vectors \eqref{eq:modulefour}, even from different VOAs. We will need this last uniformity in reconstructing families.

\subsection{Orders on the sphere and at the cusps}\label{sec:orderlemma}

Two order estimates enter the proof of \cref{thm:rankintro}, first at three punctures of the sphere and then at the cusps of $\Gamma_0(2)$. Both follow from the same Wronskian argument, cf.\ \cite[Sections 2 and 3]{MM}. The bases at different points can be chosen independently. Thus to bound one function we can include it in the basis just at the point of interest. The final, unitary case of the lemma is used to improve the numerical cutoffs.

\begin{lemma}\label[lemma]{lem:orders}
Let $\mathcal L$ be an $m$-dimensional space of holomorphic functions, $m>0$.
\begin{enumerate}
\item On the sphere with $b$ punctures including $\infty$, allow multivalued functions and assume $\mathcal L$ is stable under continuation. Assume also that at each puncture $P$ the functions are meromorphic in a finite root of a local parameter. For any basis at $P$ let $\nu_{P,j}$ be its orders in the local parameter itself. Then
\begin{equation}\label{eq:sphereorders}
               \sum_{P,j}\nu_{P,j}\le (b-2)\binom m2 .
\end{equation}
\item On $\HH$, suppose $\mathcal L$ is stable under the slash action of rational weight $k$ for a finite-index subgroup $\Gamma\subseteq\SL$. For each $\gamma\in\Gamma\backslash\SL$ choose a basis of $\mathcal L|_k\gamma$. Assume the expansions at infinity are Laurent series in a finite root of $q$ with polynomial coefficients in $\tau$ of bounded degree. Let $\nu_{\gamma,j}$ be the resulting orders in $q$. Then
\begin{equation}\label{eq:cusporders}
             \sum_{\gamma,j}\nu_{\gamma,j}
                   \le [\SL:\Gamma]\,\frac{m(k+m-1)}{12}.
\end{equation}
\end{enumerate}

If the continuation or slash matrices on $\mathcal L$ are bounded, let $\alpha_P$ or $\alpha_\gamma$ be lower bounds for all the orders at the indicated place. Then
\begin{equation}\label{eq:unitorder}
          \sum_P\alpha_P\le0,\qquad
          \sum_\gamma\alpha_\gamma\le [\SL:\Gamma]\, k/12 ,
\end{equation}
respectively. On the sphere if all $\alpha_P=0$, the functions are constant.
\end{lemma}

\begin{proof}
The Wronskian of a basis is nonzero by analytic linear independence. A change of basis multiplies it by a constant.

On the sphere the determinant multipliers of the local loops are roots of unity. The loops generate the fundamental group, so a power of the Wronskian is meromorphic on the sphere. Its only possible poles are at the punctures. In the Wronskian itself the derivatives in $z$ cost at most $\binom m2$ in order at each finite point and gain at least $\binom m2$ at infinity. Summing gives \eqref{eq:sphereorders}.

On $\HH$ the Wronskian has weight $\kappa=m(k+m-1)$. Indeed in differentiating slash transforms the lower derivatives only add earlier rows, and the diagonal factors have weights $k,k+2,\ldots,k+2m-2$. Multiply the Wronskians of the transformed bases over the cosets. The product transforms on $\SL$ with weight $[\SL:\Gamma]\kappa$ up to constants. Take a power making the weight even integral, then a further power killing the character since $\SL$ has finite abelianization. The result is meromorphic at infinity, since periodicity excludes nonconstant polynomials in the expansion. Derivatives in $\tau$ do not decrease the $q$-order. The valence formula gives \eqref{eq:cusporders}.

For \eqref{eq:unitorder} write $F$ for a column of basis functions. Use a Hermitian norm invariant under the matrices, obtained by averaging over their compact closure, including phases for the choices of powers. On the sphere take the norm of
\[
                    F(z)\prod_{P\ne\infty}(z-P)^{-\alpha_P}.
\]
It is single-valued, subharmonic and bounded near the finite punctures. If the sum of the bounds were positive it would tend to zero at infinity, contradicting the maximum principle. If all bounds are zero the norm is constant, hence the components are constant by taking the Laplacian of the squared norm.

In the modular case put $d=[\SL:\Gamma]$. The function
\[
          |\Delta(\tau)|^{-dk/12}\prod_{\gamma\in\Gamma\backslash\SL}
                                  \|(F|_k\gamma)(\tau)\|
\]
is invariant under $\SL$. It is subharmonic, since it is the norm of $\Delta^{-dk/12}\bigotimes_\gamma (F|_k\gamma)$ with any local choice of the power. A strict failure of the second inequality makes it tend to zero at the cusp, even with the allowed polynomial factors. The maximum principle again gives a contradiction.
\end{proof}

When the coefficients in an expansion are constant and the powers lie in one translate of $\delta\Z$ with $\delta>0$, elimination gives a basis with distinct leading powers. A lower bound $\alpha$ on all orders then gives a lower bound $m\alpha+\delta\binom m2$ on their sum. We will also use this within a group of channels of the same exponent modulo $\Z$.

For each nonempty system of channels let $d$ count the channels, including multiplicities, before evaluating on states. Let $e_P$ be the order on this channel space of the local monodromy at $P=0,1,\infty$ modulo scalars. By the three expansions, $e_P$ is the least common multiple of the denominators of the differences of the intermediate weights at $P$. Write $N_\theta$ for the least common multiple of the orders of the simple twists and set
\begin{equation}\label{eq:channelcost}
  \eta=\frac{d-1}{2}\max\left(0,1-\sum_P 1/e_P\right),\qquad
  \eta_4=\max\eta\le\frac{m_4-1}{2}\max(0,1-3/N_\theta),
\end{equation}
where the maximum is over all four external labels. In taking it one may use $\eta=0$ on every unitarizable system, that is, one with monodromy preserving a positive definite Hermitian form.

\begin{lemma}\label[lemma]{lem:wr4}
For fixed labels and weights as above let $F$ be any vector in the linear span of the columns \eqref{eq:modulefour}. Suppose in the three expansions in their respective channel bases the terms of intermediate weights $t<b_0,t<b_1,t<b_\infty$ vanish, respectively. If $F\ne0$, then
\begin{equation}\label{eq:riemann}
 b_0+b_1+b_\infty\le A+B+C+D+\eta .
\end{equation}
Consequently if the reverse strict inequality holds, the terms below the three cutoffs determine $F$ linearly throughout the span.
\end{lemma}

\begin{proof}
The orders of the components at the three points are bounded below by
\[
    \alpha_0=b_0-B-C,\qquad
    \alpha_1=b_1-A-B,\qquad
    \alpha_\infty=b_\infty+B-D .
\]
In the unitary case the component span has bounded monodromy, so \eqref{eq:unitorder} gives $\sum_P\alpha_P\le0$.

In general let $m\le d$ be the dimension of the scalar span of the components. At $P$ all powers lie in one translate of $e_P^{-1}\Z$. Thus \eqref{eq:sphereorders} with three punctures gives
\[
               \sum_P\left(m\alpha_P+\frac1{e_P}\binom m2\right)
                       \le \binom m2 .
\]

This proves \eqref{eq:riemann}. The final assertion follows by injectivity of the linear map taking the indicated coefficients. For a fixed VOA this is a finite list since the weights belong to finitely many translates of $\Z_{\ge0}$.
\end{proof}

\subsection{An injective truncation for two simple modules}

Use the unshifted trace
\[
                      Q_i(t)=\tr_{M^i}e^{-tL(0)} \qquad(t>0).
\]
For two simple labels $i,j$ use the four-point channels of \eqref{eq:modulefour} with labels $i^\vee,i,j,j^\vee$. Put
\[
 \begin{aligned}
    m_{ij}&=\sum_p(N_{ij}^p)^2,\\
    a_{ij}&=\min\{h_p\mid N_{i^\vee i}^p N_{jj^\vee}^p>0\},&
    b_{ij}&=\min\{h_p\mid N_{i^\vee j}^p>0\}.
 \end{aligned}
\]
In particular $m_4=\max_i m_{ii}$. Indeed Cauchy--Schwarz after using duality gives $m_4=\max_{i,j} m_{ij}$, and changing the pairing gives $m_{ij}=\sum_p N_{i^\vee i}^p N_{jj^\vee}^p\le\sqrt{m_{ii}m_{jj}}$. Also $a_{ij},b_{ij}$ are the least intermediate weights at one and infinity respectively. Use $\eta_{ij}$ for their constant in \eqref{eq:channelcost}.

\begin{proposition}\label[proposition]{prop:ioinj}
Let $M^i,M^j$ be simple modules of a strongly rational VOA. Put $E_{ij}=\eta_{ij}-a_{ij}-b_{ij}$. For any weights $u,v$, the map
\begin{equation}\label{eq:singleio}
 M^i_u\otimes M^j_v\longrightarrow
       \bigoplus_{p,\mathcal Y} M^p_{\le 2u+2v+E_{ij}}
\end{equation}
given by the indicated components of $b\otimes w\mapsto\mathcal Y(b,1)w$ for a basis of each $\mathcal I_{ij}^p$ is injective. In particular, if $h_i=h_{\min}$ then
\begin{equation}\label{eq:minweight}
                h_{\min}\ge-\eta_{ii}\ge-\eta_4\ge-(m_4-1)/2 .
\end{equation}
\end{proposition}

\begin{proof}
For a kernel element $\sum_\lambda b_\lambda\otimes u_\lambda$, sum the columns \eqref{eq:modulefour} over $\lambda$ with these inner inputs. Take $a\in M^{i^\vee}_A$ with $A\le u$ and $w\in M^{j^\vee}_v$ as the outside vectors. The three intermediate weights are bounded below by
\[
      2u+2v+E_{ij},\qquad a_{ij},\qquad b_{ij}
\]
with strict inequality at zero. Since the bounds sum to $2u+2v+\eta_{ij}$, the column vanishes by \cref{lem:wr4}. At one take the vacuum channel and its coefficient of intermediate weight zero. This gives
\[
          \sum_\lambda \vac^*\mathcal B_{i^\vee}(a,1)b_\lambda\,
                    (w,u_\lambda)=0 .
\]
For $a_0\in M^{i^\vee}_u$ substitute $a=L(1)^\ell a_0$ for every $\ell\ge0$. By \eqref{eq:pairinverse} we get $\sum_\lambda(a_0,b_\lambda)(w,u_\lambda)=0$ for all $a_0,w$, proving injectivity.

Choose $i$ with $h_i=h_{\min}$ and take $j=i$, $u=v=h_{\min}$. The source is nonzero. The cutoff is at most $2h_{\min}+\eta_{ii}$, since $a_{ii},b_{ii}\ge h_{\min}$. It must be at least $h_{\min}$, giving \eqref{eq:minweight}. In the Yang--Lee model the nonvacuum label has weight $-1/5$, two channels and all three $e_P=5$, giving equality in the first inequality.
\end{proof}

For later comparisons, fix the labeled ribbon category. The twists fix the fractional parts of the intermediate weights, and \eqref{eq:minweight} bounds them from below uniformly in the realization. Thus for any three fixed cutoffs the coefficient map in \cref{lem:wr4} uses a common finite list of weights. A missing weight contributes zero.

\subsection{Two values of the character vector}\label{sec:twovalues}

Write $\chi_i=\chi_{M^i}$ and $X=\|\chi(\mathrm i/2)\|$. By \eqref{eq:charnorm},
\begin{equation}\label{eq:twovalues}
                 \sum_i\chi_i(2\mathrm i)^2=X^2 .
\end{equation}
We will bound this same sum by a constant times $X$. Only the case of two copies of a single weight space in \eqref{eq:singleio} is needed.

\emph{One label at a time.}
Use $M^i_u$ for both inputs and put $\alpha=u-c/24$. The source has dimension $(\dim M^i_u)^2$. Every output exponent is at most
\[
                  4u+E_{ii}-c/24=4\alpha+E_{ii}+c/8 .
\]
In $M^p$ the total multiplicity through exponent $b$ is at most $e^{\pi b}\chi_p(\mathrm i/2)$. Hence injectivity gives
\[
      \left(e^{-2\pi\alpha}\dim M^i_u\right)^2
           \le e^{\pi(E_{ii}+c/8)}\sum_p N_{ii}^p\chi_p(\mathrm i/2).
\]
The right side is independent of $u$. Take square roots, multiply by $e^{-2\pi\alpha}$ and sum over $\alpha\in h_i-c/24+\Z_{\ge0}$. On the left we get $\chi_i(2\mathrm i)$, on the right just a geometric sum times a constant. Squaring gives
\begin{equation}\label{eq:normfusion}
 \chi_i(2\mathrm i)^2
      \le \frac{e^{\pi(E_{ii}-4h_i+7c/24)}}{(1-e^{-2\pi})^2}
                      \sum_p N_{ii}^p\chi_p(\mathrm i/2).
\end{equation}
Here $E_{ii}-4h_i\le\eta_4-6h_{\min}\le7\eta_4$ by \eqref{eq:minweight}. The sum on the right is at most $\sqrt{m_{ii}}\,X$ by Cauchy--Schwarz.

\emph{Summing over the labels.}
Put $f_i=\operatorname{FPdim}M^i$ and $F=\sum_i f_i^2$. Rigidity gives $N_{ij}^p f_i\le f_j f_p$. Multiply by $N_{ij}^p$ and use $\sum_p N_{ij}^p f_p=f_i f_j$ to obtain
\begin{equation}\label{eq:fpchannels}
          m_{ij}\le \min(f_i^2,f_j^2),\qquad
          m_4\le F,\qquad \sum_j m_{ij}\le F .
\end{equation}
Indeed $m_4=\max_i m_{ii}$ as shown before \cref{prop:ioinj}, and the last bound follows by summing $m_{ij}\le f_j^2$.

Now $\sum_i\sqrt{m_{ii}}\le\sum_i f_i\le F$. Summing \eqref{eq:normfusion} and using \eqref{eq:twovalues} gives
\[
           X^2\le KX,\qquad
           K=\frac{F\,e^{7\pi(\eta_4+c/24)}}{(1-e^{-2\pi})^2}.
\]
Since $X>0$, this bounds $X$ itself. In particular each individual coefficient satisfies
\begin{equation}\label{eq:twovaluebound}
    \dim M^p_s\,e^{-\pi(s-c/24)}
                   \le\chi_p(\mathrm i/2)\le X\le K .
\end{equation}
To obtain a uniform bound $K(C,r)$ for $c\le C$ and rank at most $r$, use the formula for $K$ with $c,F,\eta_4$ replaced by $C,D(r),(D(r)-1)/2$, respectively, by \cref{prop:effchars} below.
\begin{proof}[\hypertarget{proof-characters}{Proof} of the finiteness assertion in \cref{thm:characters}]
By rank finiteness \cite[Theorem 3.1]{BNRW} we may fix the labeled modular category. In particular $F$ and $m_4$ are fixed. There are only finitely many choices for $S,T$ even though $c$ may vary. Indeed $S$ is fixed up to sign and $T$ is the twist matrix times a scalar \cite[Theorem 3.10]{DLN}. The relation $(ST)^3=S^2$ fixes the cube of that scalar once $S$ is chosen.

Fix $S,T$. The constant $K$ is bounded above in terms of $F,m_4,C$ by \eqref{eq:channelcost}. If a term $a q^\lambda$ with $\lambda\le0$ occurs in component $p$, then
\[
          1\le a\le a e^{-\pi\lambda}\le K,\qquad
          e^{2\pi i\lambda}=T_{pp}.
\]
Thus the same bound controls both the positive integer $a$ and $-\lambda$. The phase restricts $\lambda$ to a single coset of $\Z$, leaving only finitely many possibilities.

If two vectors agree on all these terms, their difference tends to zero at infinity. Apply \eqref{eq:charnorm} to this difference. By the maximum principle the vectors agree identically. Finally the leading vacuum exponent gives $-c/24$.
\end{proof}

For the proof of \cref{thm:rankintro} one can now go directly to \cref{sec:othergenera}. The rest of this section gives computable bounds without having to list the modular categories.

\subsection{The number of distinct twists}\label{sec:twists}

A bound on the number of distinct conformal weights modulo integers gives a uniform congruence subgroup. We give the numerical bounds explicitly. The argument applies even without a bound on the rank. For the role of dimension bounds in enumeration at bounded rank see \cite[Algorithm 4.1 and Remark 4.2]{BNRW} and \cite[Theorem 1.1]{LiDim}.

\begin{lemma}\label[lemma]{lem:twistlevel}
For a strongly rational VOA of rank $r$, let the positive integer $b$ bound the number of distinct eigenvalues of the genus-one matrix $T$. Let $s(n)$ count squares in $(\Z/n\Z)^\times$. Put
\[
    L=L(b)=\operatorname{lcm}\{p^a\le8b\mid p\text{ prime},\ a\ge1,\ s(p^a)\le b\}.
\]
Then $\ord(T)$ divides $L$, the genus-one representation is defined over $\Q(e^{2\pi i/L})$ in the simple basis and its kernel contains $\Gamma(L)$. Each exponent in the characters has reduced denominator at most $30b^2$.

Put $h_{\max}=\max_i h_i$, $A=c_{\rm eff}/24$ and $d=\min(r,b^3)$. The translates of any one simple character span a space of dimension at most $d$. We have
\begin{equation}\label{eq:twistspread}
    h_{\max}-h_{\min}\le A+J(d,A),\qquad -24J(d,A)\le c\le c_{\rm eff},
\end{equation}
where $J(m,A)=(m-1)(A+m/12)$. For two such VOAs we may use common upper bounds on $A,d$. Any simple characters of the two VOAs agreeing through exponent $J(2d,A)$ agree identically.
\end{lemma}

\begin{proof}
Use the Galois symmetry and congruence theorem \cite[Theorems II and 3.10]{DLN}. For each eigenvalue of order $m$, its powers by squares of units modulo $m$ all occur, since units lift along reduction to a divisor. Thus $s(m)\le b$. For each prime power $p^a$ exactly dividing $\ord(T)$ some $m$ is divisible by $p^a$, giving $s(p^a)\le b$. On odd prime powers $s(p^a)=p^{a-1}(p-1)/2$, and $s(2^a)=\max(1,2^{a-3})$. Thus $p^a\le8b$. The multiplicative function $m/s(m)^2$ is at most one on prime powers except possibly at $2,3,5$, where the respective upper bounds are $8,3,5/4$. This also gives $m\le30b^2$.

Write $U(x),L_-(y)$ for the upper and lower unipotent matrices with off-diagonal entries $x,y$. Every element of $\mathrm{SL}_2(\Z/L\Z)$ is a product
\begin{equation}\label{eq:fourunip}
                    U(t)L_-(z)U(y)L_-(x).
\end{equation}
Indeed left multiplication by $U(-t)$ can make the upper right entry $y$ a unit. Choose $t$ prime by prime using primitivity of the second column. In $L_-(z)U(y)L_-(x)$ the diagonal entries are $1+yx,1+zy$. These determine $x,z$ since $y$ is a unit, and the determinant fixes the remaining entry.

Each unipotent subgroup spans a space of operators of dimension at most $b$, by diagonalizability of $T$ and conjugacy. The first factor in \eqref{eq:fourunip} acts on the row selecting a character by a scalar. This proves the bound $b^3$, and the bound $r$ is immediate.

More generally, for $A\ge0$ let $g$ be a nonzero modular function for a congruence subgroup, holomorphic on $\HH$, whose translates span a space of dimension at most $m$ and have order in $q$ at least $-A$. Then
\begin{equation}\label{eq:levelval}
                              \ord_\infty g\le J(m,A).
\end{equation}
Indeed choose a basis of this span starting with $g$, of size $l\le m$. Apply \eqref{eq:cusporders} to that space for the full group in weight zero. The other $l-1$ orders are at least $-A$, giving $\ord_\infty g\le J(l,A)\le J(m,A)$.

Apply \eqref{eq:levelval} to each character and use $h_{\min}\le0=h_0$ to get \eqref{eq:twistspread}. A difference of characters has translates of dimension at most $2d$. This gives the last assertion.
\end{proof}

\subsection{Effective bounds in terms of rank}

To estimate the change from $c$ to $c_{\rm eff}$ we need a particular row of $S$.
Write $o$ for the unique label with all $S_{io}/S_{0o}>0$. It exists and is unique since the columns of ratios give the characters of the fusion algebra by the Verlinde formula \cite[Theorem 3.4]{DLN}, and the Frobenius--Perron dimension is the unique positive character \cite[Proposition 3.3.6(3)]{EGNO}. This is the minimal primary of Gannon \cite[Definition 3 and Fact 2]{Gannon}.

By symmetry $S_{op}=S_{0o}f_p$. In particular $S_{0o}>0$, since
\[
          \chi_{M^o}(2i)=S_{0o}\sum_p f_p\chi_{M^p}(i/2)
\]
and all the character values here are strictly positive. Also $o^\vee=o$ by uniqueness of the positive dimension character and $S_{i,o^\vee}=S_{i^\vee,o}$. Thus $1=(S^2)_{oo}=S_{0o}^2 F$. In particular $S_{0o}=1/\sqrt F$.

\begin{lemma}\label[lemma]{lem:minprimary}
For a strongly rational VOA let $p_j$ be the dimension of the space of minimum weight $h_{\min}$ in the simple module $M^j$. Then $Sp$ is strictly positive in every entry, $S_{0o}>0$ and $p_o>0$.
\end{lemma}

\begin{proof}
By \cite[Corollary 7.4]{Shen} with the identity automorphism, the simple characters have the same leading exponential at high temperature and strictly positive leading coefficients. Since at least one component of \eqref{eq:sasym} is nonzero, it follows that $(Sp)_i>0$ for all $i$. For $p_o>0$ it suffices that $Sp$ is nonzero and entrywise nonnegative, as in \cite[Lemma 3.4]{GJ}. Indeed $S_{0o}>0$ as just seen and
\[
 p_o=p_{o^\vee}=(S^2p)_o=S_{0o}\sum_i \frac{S_{io}}{S_{0o}}(Sp)_i .
\]
The sum is positive.
\end{proof}

Write $F=\operatorname{FPdim}\operatorname{Rep}(V)=\sum_i f_i^2$. To pass from qualitative to effective bounds we use Bowen Li's dimension theorem \cite[Theorems 1.1(i) and 1.2(i)]{LiDim}. For $r\ge2$ put
\[
           D(r)=\exp(90\cdot 2^r r^7),\qquad D_0(r)=\exp(90r^8),
\]
and set $D(1)=D_0(1)=1$. The smaller bound applies to the centralizer of the largest weakly integral fusion subcategory. We only need that centralizer to control the change from central charge to effective central charge.

\begin{proposition}\label[proposition]{prop:effchars}
Let $V$ be strongly rational of rank $r$. Then
\begin{equation}\label{eq:licost}
     m_4\le F\le D(r),\qquad
     0\le c_{\rm eff}-c\le 12(D_0(r)-1).
\end{equation}
Given rational upper bounds on $c$ and $r$, one can compute a finite list of truncations containing and distinguishing all the possible character vectors. The list may include the modular matrices $S,T$ on the full traces and the fusion rules. These are enclosing lists, with no assertion that every entry is realized.
\end{proposition}

\begin{proof}
By \eqref{eq:fpchannels} and Li's theorem, $m_4\le F\le D(r)$. By \cref{lem:minprimary} the label $o$ attains the minimum weight, even if there are ties.

Let $\mathcal E$ be the largest weakly integral fusion subcategory. By \cite[Propositions 3.5 and 3.6]{LiDim}, tensoring the simples of $\mathcal E$ with $M^o$ gives pairwise inequivalent simples. Dualizing the input of a dimension character leaves this positive character unchanged, so Li's label $z$ agrees with $o$ in either convention. Add the squares of the resulting dimensions and use the centralizer formula \cite[Theorem 3.14]{DGNO} to get
\[
             f_o^2\le F/\operatorname{FPdim}\mathcal E
                   =\operatorname{FPdim}(\mathcal E')\le D_0(r).
\]
For $r=1$ both dimension bounds are immediate. Apply \eqref{eq:minweight} with $i=o$ and use $\eta_{oo}\le(m_{oo}-1)/2$. This proves \eqref{eq:licost}.

Take integral upper bounds, still writing $r$ for that on the rank. Choose a nonnegative rational upper bound $24A$ on $c_{\rm eff}$ by \eqref{eq:licost}. For the coefficient at exponent $\alpha$ use $K e^{\pi\alpha}$ from \eqref{eq:twovaluebound}, with $F\le D(r)$, $\eta_4\le(D(r)-1)/2$ and $c/24\le A$. This gives computable integer majorants throughout any prescribed finite interval.

By \cref{lem:twistlevel} it suffices to keep the powers from $-A$ through $J(2r,A)$ with reduced denominator at most $30r^2$. The same estimates and \eqref{eq:twistspread} bound the dimension at any specified level relative to a module's lowest weight.

Enumerate the integral fusion tables allowed by \eqref{eq:fpchannels}, keeping only commutative based rings with the prescribed unit. Their distinct complex dimension characters are obtained by simultaneous diagonalization. Indeed the multiplication matrices of dual labels are transposes, so the matrices are commuting and normal. Assign the characters to columns in all possible orders to get the ratios $S_{ij}/S_{0j}$. By symmetry the first column of these ratios gives $S_{0j}/S_{00}$ for all $j$. The relation $S^2=$ charge conjugation fixes the remaining common factor up to sign. The possible $T$ are read from the leading exponents. Discard a trial if a required denominator vanishes or the matrix relations have no solution. These operations use only algebraic numbers and retain every realized table and pair of matrices.
\end{proof}

This proves the effective assertion of \cref{thm:characters}.

\section{Finiteness for strongly rational VOAs}\label{sec:othergenera}

By \cref{thm:characters} and rank finiteness \cite[Theorem 3.1]{BNRW}, we may fix the labeled ribbon category and all the characters. This fixes the sizes of the multiplication tables in any finite range of weights.

For \cref{thm:rankintro} it suffices to prove spanning and choose bases in one realization at a time. We complete this argument in \cref{sec:localfamily}. In \cref{sec:polyfamily} we go on to recover all products on the closure of the set of tables, even without fixing the higher multiplicities. Both arguments use exactly the same calculation of three-point coefficients in \cref{sec:newtriples}.

\subsection{Comparing two fibers on the same component}

Passing to the function field lets us compare all weights at once. We first explain the argument for a family on a variety. In \cref{sec:localfamily} the families are constructed one local ring at a time, so we also explain how to compare two such constructions.

\begin{lemma}\label[lemma]{lem:commonfiber}
Let $Z$ be a complex variety with a family of VOAs whose homogeneous pieces are finite rank vector bundles. Let $X$ be a set of complex points. For $x\in X$ put $R=\bigo_{Z,x}$ and let $\mathfrak m$ be its maximal ideal. Suppose the family over each $R/\mathfrak m^j$, $j\ge1$, is isomorphic to the constant family with fiber $V(x)$. Then points of $X$ on the same irreducible component give isomorphic VOAs. In particular there are only finitely many isomorphism classes on $X$.

The hypothesis at $x$ holds whenever $V(x)$ is strongly rational.

The same conclusion holds for the special fibers of any collection of local families on a reduced irreducible component $D$, allowing several families at one point. Each family is defined over some $R_x=\bigo_{D,x}$ with $x\in X\cap D$ and is free of finite rank in each weight. Write $V(x)$ for its special fiber. We require two conditions.
\begin{enumerate}
\item The family becomes isomorphic to the constant family with fiber $V(x)$ over each of a collection of $R_x$-algebras $A_\nu$ with $\bigcap_\nu\ker(R_x\to A_\nu)=0$.
\item For any two of these local families and each finite weight cutoff, the two truncated tables are defined and isomorphic at every point of some Zariski dense set of complex points of $D$. The dense set may depend on the cutoff.
\end{enumerate}
Here the tables use bases over the local rings and include the vacuum, conformal vector and all products with inputs and output through the cutoff.
\end{lemma}

\begin{proof}
\emph{Verify the hypothesis by first-order rigidity.}
Let $V=V(x)$ be strongly rational. We use \cref{thm:split}, proved independently in \cref{sec:finish}. Suppose we have trivialized the family modulo $\mathfrak m^j$. Lift the graded bases giving this trivialization modulo $\mathfrak m^{j+1}$, keeping the vacuum fixed. All differences from the constant products and conformal vector now have coefficients in
\[
                          J=\mathfrak m^j/\mathfrak m^{j+1}.
\]
Since $J^2=0$, each coordinate in a basis of $J$ gives a graded first-order deformation of $V$ with a conformal vector inducing the grading. Trivialize each by a change of basis equal to the identity to order zero. Adding the corrections with their coefficients in $J$ trivializes the family modulo $\mathfrak m^{j+1}$, again because all cross terms vanish. This proves the assertion by induction from the special fiber.

\emph{A finite obstruction to isomorphism.}
In homogeneous bases take one matrix and its inverse in each weight. The two inverse identities and preservation of the vacuum, the conformal vector and each mode product are polynomial equations in countably many entries. Each equation uses only finitely many entries.

For an uncountable field $F$, any countable system of polynomial equations over $F$ with proper ideal has a solution in $\overline F$. Take the countable subfield $k\subseteq F$ generated by the coefficients over the prime field. The equations still generate a proper ideal over $k$. A maximal ideal containing it gives a solution in a countable extension $k'/k$.

Here and below, every countable extension of $k$ embeds over $k$ into any uncountable algebraically closed field containing $k$. Indeed, send a transcendence basis to an algebraically independent set, choosing the images successively outside the algebraic closure of a countable subfield. Extend the embedding over the algebraic part. Applying this with $\overline F$ proves the assertion.

\emph{Compare with the generic fiber.}
Fix $D$ and put $K=\C(D)$. For $x\in X\cap D$ write $P_i=0$ for the equations over $R_x$ identifying the local family with $V(x)$. If there were no isomorphism over $\overline K$, we could express $1$ as a finite combination of the $P_i$ over $K$. Clearing denominators would give
\[
               0\ne f=\sum_{i\in I} Q_i P_i\in R_x ,
\]
where $I$ is finite and the $Q_i$ are polynomials over $R_x$. By \textup{(1)} a solution over each $A_\nu$ makes $f$ zero there, which is impossible.

\emph{Compare the two generic fibers.}
Take two local families based at $x,y\in X\cap D$. If they were not isomorphic over $\overline K$, an identity expressing $1$ in their isomorphism ideal would involve only finitely many weights. Choose a cutoff containing them and specialize the identity at a point of the dense set in \textup{(2)}, avoiding the finitely many denominators. An isomorphism of the specialized tables gives $1=0$.

Thus the two special fibers become isomorphic over $\overline K$. Their isomorphism equations over $\C$ generate a proper ideal, so the same argument with $F=\C$ gives an isomorphism over $\C$.

For a global family restrict to $D$. The assumed trivializations pass to the quotients of $R_x$ by the powers of its maximal ideal. These quotients satisfy \textup{(1)} by the Krull intersection theorem \cite[Tag 00IP]{Stacks}. Condition \textup{(2)} holds since each finite list of local bases extends over a common nonempty open set. There are only finitely many components.
\end{proof}

\subsection{Spanning the simple modules in high weights}\label{sec:torusmodules}

Place the two states of the target weight at a half-period of a torus. In the horizontal direction the leading vacuum coefficient contains their pairing. In the two other directions each Fourier exponent measures the sum of two intermediate weights. The cusp bound in \cref{lem:orders} will therefore recover the pairing from products of low weights.

For \cref{thm:rankintro} use the single bound
\[
                C_0=c/8-h_{\min}+(m_{1,2}-1)/4
\]
in place of $C(l)$ and $C_*$ in \eqref{eq:m12}. Only the values of one ordered list of two-point traces at the three nonzero half-periods are needed. One may skip \cref{lem:unitaction,lem:tracecompact} and stop after the \hyperlink{proof-pointspan}{spanning argument}. To obtain the smaller cutoffs and the formula for the inverse tensor we will also follow a single row under arbitrary modular transformations.

\begin{lemma}\label[lemma]{lem:unitaction}
Let $\mathcal D\subset\operatorname{Rep}(V)$ be a unitarizable fusion subcategory, meaning tensor equivalent to a unitary fusion category. One may choose inner products on the fusion spaces for its left action on $\operatorname{Rep}(V)$ so that the changes of channel for two successive insertions from $\mathcal D$, including their exchange, are unitary. In particular in \eqref{eq:channelcost} one may take $\eta=0$ if any two external labels belong to $\mathcal D$.
\end{lemma}

\begin{proof}
Use a unitary realization of $\mathcal D$. Its braiding is unitary by \cite[Theorem 3.2]{GalUni}. Regard $\operatorname{Rep}(V)$ as a semisimple left module category for $\mathcal D$. By Carpi, Gaudio, Giorgetti and Hillier \cite[Corollary 3.8]{CGGH} it has a unitary module realization, applying their result on each indecomposable summand. The left action case follows also from that of right actions by reversing the tensor product.

For a simple output take the inner product of $f,g$ to be the scalar $fg^*$. Products of orthonormal basis morphisms through all intermediate labels then form an orthonormal basis for either bracketing. The module associator and the braiding on the two insertions act unitarily. For the last assertion place the two labels at $1,z$ by a permutation. The two generators of monodromy are diagonal phases in bases related by this unitary change of bracketing. Permuting the marked points conjugates the action and may multiply it by phases from the coordinate powers. Equivalently use the skew and contragredient isomorphisms and the three local loops of \eqref{eq:modulefour}.
\end{proof}

Write $\mathcal D_i$ for the fusion subcategory generated by $M^i$. The lemma applies if $\mathcal D_i$ is weakly group-theoretical, in particular for simple currents. Indeed every weakly group-theoretical fusion category over $\C$ is unitarizable by Galindo, Rowell and Ruan \cite[Corollary 8.9]{FLoc}.

For an insertion from $M^i$ set $m(i)=\sum_{j,p}N_{ij}^p N_{i^\vee p}^j$ and let $e(i)$ be the least positive integer for which the numbers $e(i)(h_j+h_p)$ are congruent modulo $\Z$ for all pairs with $N_{ij}^p>0$. Thus $e(i)$ divides the twist order $N_\theta$. Put
\begin{equation}\label{eq:m12}
 \begin{aligned}
 m_{1,2}&=\max_i m(i),\qquad C_*=\max_i C(i),\\
 C(i)&=\frac c8-h_{\min}+
 \begin{cases}
     0 &\text{if $\mathcal D_i$ is unitarizable},\\
     \dfrac{m(i)-1}4\max(0,1-2/N_\theta-2/e(i))&\text{otherwise}.
 \end{cases}
 \end{aligned}
\end{equation}

\begin{proposition}\label[proposition]{prop:modulespan}
Let $V$ be strongly rational and let the $C(l)$ be given by \eqref{eq:m12}. For every simple module $M^l$ and every weight $k$, the space $M^l_k$ is spanned by
\begin{enumerate}
 \item $L(-p)u$ for $p\ge1$ and $u\in M^l_{k-p}$,
 \item the vectors
 \[
 \mathcal Y_k(a,b),\qquad
 a\in M^i_s,\quad b\in M^j_t,\quad s+t\le k/2+C(l) ,
 \]
 for all labels $i,j$ and a basis of each $\mathcal I_{ij}^l$.
\end{enumerate}
In particular, both inputs in \textup{(2)} have weight $<k$ if $k>2(C(l)-h_{\min})$.

Fix the labeled ribbon category, transported bases, $c$ and $h_{\min}$. Denote by $\Omega_{l,k}\in M^l_k\otimes M^{l^\vee}_k$ the inverse tensor for the pairing, in the convention
\[
  \Omega_{l,k}=\sum_\alpha u_\alpha\otimes v_\alpha
      \quad\Longrightarrow\quad
  (w,v)_l=\sum_\alpha(w,v_\alpha)_l(u_\alpha,v)_l .
\]
If $k>2(C(l)-h_{\min})$, this tensor is a fixed linear combination of the following tensors, common to all realizations.
\begin{enumerate}
\item Apply products of negative Virasoro modes to both legs of an inverse tensor at a strictly lower weight, raising each to $k$.
\item Take two inverse tensors at weights $s,t$ with $s+t\le k/2+C(l)$. Use one leg of each as inputs of an intertwining product and the two remaining legs for another product. In each output use a homogeneous component and possibly negative Virasoro modes to reach weight $k$.
\end{enumerate}
In the second construction both outputs before application of Virasoro modes have weights at most $k$.
\end{proposition}

For the comparison with earlier half-period estimates, Liu \cite[Lemmas 7.3--7.5]{Liu} uses the three half-periods, derivatives there and a modular Wronskian for two insertions from a tensor power of the VOA. The vanishing hypothesis in \cite[Lemma 7.4]{Liu} concerns levels with sum below half the total insertion weight minus a constant. Here the two insertions can belong to a simple module and its contragredient. We detect their pairing in one channel and use the half-period values alone. For equal weights $k$ the resulting threshold on the sum of the intermediate conformal weights is $k/2+C(l)$ for the target label $l$.

\subsubsection{Two-point traces of intertwining operators}

Fix $v\in M^i_k$, $w\in M^{i^\vee}_k$. Use the change of coordinates of Huang \cite[(1.3)--(1.4)]{HTor},
\[
 \mathcal U(y)=y^{L(0)}(2\pi i)^{L(0)}
          \exp\left(-\sum_{j\ge1}A_j L(j)\right),\qquad
 \exp\left(\sum_{j\ge1}A_j x^{j+1}\partial_x\right)x
                   =\frac{\log(1+2\pi i x)}{2\pi i}.
\]
For $y=e^{2\pi iz}$ and $|q|<|y|<1$ let $\mathcal F(v,w)$ be the span of the traces
\begin{equation}\label{eq:torusio}
 \tr_{M^j}\!\left(
    \mathcal Y(\mathcal U(1)w,1)
    \mathcal Z(\mathcal U(y)v,y) q^{L(0)-c/24}\right),
 \qquad
 \mathcal Z\in\mathcal I_{ij}^p,\quad
 \mathcal Y\in\mathcal I_{i^\vee p}^j ,
\end{equation}
using all labels $p,j$. These functions have preferred branches given by the ordered expansions with $\log y=2\pi iz$. We recall precisely the continuation properties we use.

\begin{lemma}\label[lemma]{lem:toruschannels}
With the above notation the dimension of $\mathcal F(v,w)$ is at most $m(i)\le m_{1,2}$. The traces continue to multivalued holomorphic functions for $\tau\in\HH$ and $z\notin\Z+\Z\tau$. The span is stable under continuation around loops and under translation of $z$ by $1$ or $\tau$. For $\gamma=\left(\begin{smallmatrix}a&b\\ l&d\end{smallmatrix}\right)\in\SL$ it is stable under
\[
       F(z,\tau)\longmapsto (l\tau+d)^{-2k}
              F\big(z/(l\tau+d),\gamma\tau\big)
\]
with any continued branch. At the three nonzero half-periods even the spans of the \emph{ordered} traces suffice. In the order $1/2,\tau/2,(\tau+1)/2$, the weight-$2k$ actions of $\sh,\tht$ permute these spans by $(1\ 2)$ and $(2\ 3)$, respectively. At $1/2$ take the boundary value from the ordered strip.
\end{lemma}

\begin{proof}
We keep track of the matrices on the list of traces, even if some entries are dependent for particular inputs. More generally, allow $v,w$ of weights $A,B$ in this calculation, replacing $2k$ by $A+B$.

\emph{The ordered list.}
There are $m(i)$ entries after taking bases. Use convergence and continuation from \cite[Theorems 4.1 and 7.2]{HTor}. Start with multiplicative coordinates $x,xy$, $1>|x|>|xy|>|q|$. Through weights $s,t$ in $M^j,M^p$ the factor from the coordinates and trace is
\begin{equation}\label{eq:qst}
 x^{s-t}(xy)^{t-s}q^{s-c/24}
          =y^{t-s}q^{s-c/24}.
\end{equation}
This permits setting $x=1$. At fixed $\tau$ a shift $z\mapsto z+1$ acts by a phase in each channel. The same holds at fixed $z$ for $\tau\mapsto\tau+1$ since $s$ has fixed residue modulo $\Z$. This proves the assertion for $\tht$.

\emph{Changing the modulus.}
Near $z=0$ fuse the two inputs first. To fix the branch, start with $x,y$ real and $0<|q|<xy<x<1$, with $y$ close to one. Here $z$ is positive imaginary and we take $\arg(-z)=-\pi/2$. In the iterate at $xy$ the coordinate change is
\[
 \mathcal I\big(\mathcal U(x)w,x(1-y)\big)\mathcal U(xy)v
                =\mathcal U(xy)\mathcal I(w,-z)v .
\]
Indeed, applying $(xy)^{-L(0)}$ and using $L(0)$-conjugation reduces the identity to
\[
  \mathcal I\big(\mathcal U(1/y)w,1/y-1\big)\mathcal U(1)v
       =\mathcal U(1)\mathcal I(w,-z)v ,
\]
which is \cite[(1.4)--(1.5), (1.16)]{HTor} with $e^{-2\pi iz}=1/y$ and $2\pi i(-z)>0$. Thus the change from the fused list to the ordered list uses the ordinary fusing matrix $\mathsf F$ with the positive real choices in \cref{sec:fusion}. By genus-one associativity \cite[Theorem 4.3]{HTor} we obtain one-point traces on the coefficients of $\mathcal I(w,-z)v$, with all intermediate labels $X$ and bases of inner and outer intertwining operators. The position of the resulting one-point trace is immaterial.

Write $\xi=l\tau+d$ and take compatible logarithms near the collision. For a coefficient of weight $h$ in $X$ we have
\[
       \xi^{-A-B}(-z/\xi)^{h-A-B}
                    =\xi^{-h}(-z)^{h-A-B}.
\]
The factor on the right is exactly the one needed for the one-point transformation after \cite[(2.4)]{HVer}. Denote its matrix for $X$ by $\rho_X(\gamma)$. For the column $\mathbf Z$ of ordered traces we therefore have
\begin{equation}\label{eq:fusetorus}
 \xi^{-A-B}\mathbf Z(z/\xi,\gamma\tau)=
       \mathsf F
       \left(\bigoplus_X \id\otimes\rho_X(\gamma)\right)
       \mathsf F^{-1}\mathbf Z(z,\tau),
\end{equation}
with the identity on the inner channels. This proves the modular rule locally, with matrices independent of the two input states. It also identifies which part we need to compare different realizations.

\emph{Inversion at the three half-periods.}
Put $\tau'=-1/\tau$. In the open parallelogram
\[
            z=\alpha+\beta\tau,\qquad -1<\alpha<0,\quad 0<\beta<1 ,
\]
both $z$ and $z/\tau=\beta-\alpha\tau'$ lie in their ordered strips. For $\gamma=\sh$ we may therefore continue \eqref{eq:fusetorus} throughout this parallelogram without a change of order. Near zero the arguments of $-z$ and $-z/\tau$ are both in $(-\pi,0)$. Take the following values, using limits from inside at the first two.
\[
 \begin{array}{c|ccc}
   z & -1/2 & \tau/2 & (\tau-1)/2\\[1pt]
   z/\tau & \tau'/2 & 1/2 & (\tau'+1)/2
 \end{array}
\]
There is no collision at the boundary points. Shifting a representative by $1$ preserves the ordered span. Since the matrix in \eqref{eq:fusetorus} is invertible, this proves the assertion for $\sh$. For \cref{thm:rankintro} one can now go to the \hyperlink{proof-orderpair}{order test}.

\emph{Continuing to other branches.}
Write $z=\alpha+\beta\tau$ with real $\alpha,\beta$. To pass from $0<\beta<1$ to $-1<\beta<0$, first cross just to the right of zero. In the fused expansion this is a half-turn followed by skew symmetry. Fusing back gives the exchanged products, as in \cite[Theorem 4.2]{HTor}. Cycle the trace between each pair of finite weight spaces. The factor is now
\[
          y^{t-s}q^{t-c/24}=(qy)^{t-s}q^{s-c/24},
\]
so we have the ordered list at $z+\tau$. The crossing matrix is invertible, and the same rule works over the whole interval $0<\alpha<1$ by homotopy. Other intervals follow by integer translation.

Each strip $n<\beta<n+1$ over $\HH$ is simply connected. A path avoiding the lattice can be perturbed to cross finitely many strip boundaries transversally. Applying the crossing rule or its inverse gives continuation along any such path, also for loops and for changes by periods. This extends the local modular rule to all branches.
\end{proof}

\begin{lemma}\label[lemma]{lem:tracecompact}
Suppose $\mathcal D_i$ is unitarizable. The group of continuations on $\mathcal F(v,w)$ along the punctured torus, including translations by periods, has compact closure.
\end{lemma}

\begin{proof}
In \eqref{eq:torusio} take the bases of \cref{lem:unitaction} for the two operators, using the same basis at every occurrence of a triple. The trace labels $j,p$ may lie outside $\mathcal D_i$. The exchange at a strip boundary in \cref{lem:toruschannels} is unitary at fixed $j$ by \cref{lem:unitaction}. The cyclic permutation of the trace simply reindexes the two basis morphisms, interchanging the roles of the two intermediate labels. Horizontal translation is diagonal with entries of modulus one by \eqref{eq:qst}.

Thus all continuation matrices on the formal list are unitary in these bases, and uniformly bounded in any fixed bases. The span of functions is a quotient by the invariant space of relations. Use the quotient metric.
\end{proof}

\subsubsection{Orders at the two cusps}

\begin{proof}[Proof of \cref{prop:modulespan}]
\emph{\hypertarget{proof-orderpair}{The order test.}}
Put $i=l^\vee$. Let $\mathcal T$ be the ordered list \eqref{eq:torusio} for a single pair $v,w$. Write $F$ for the entry at $z=1/2$ with trace label zero. There is just one such channel, since the tensor product with the unit has multiplicity one. We will recover the coefficient of $q^{-c/24}$ in $F$ from the other two positions.

For a matrix $\gamma\in\SL$ with bottom row $(r,d)$, \cref{lem:toruschannels} gives a constant row $b_\gamma$ such that
\begin{equation}\label{eq:vacuumorbit}
 (F|_{2k}\gamma)(\tau)=b_\gamma\mathcal T(z_\gamma,\tau),\qquad
 z_\gamma=\begin{cases}
  1/2 & r\text{ even},\\
  \tau/2 & r\text{ odd},\ d\text{ even},\\
  (\tau+1)/2 & r,d\text{ odd}.
 \end{cases}
\end{equation}

Indeed the two permutations in that lemma are the actions on the three nonzero rows modulo two, starting with $(0,1)$. Thus
\[
         \mathcal L=\operatorname{span}\{F|_{2k}\gamma:
                                      \gamma\in\Gamma_0(2)\}
\]
has dimension at most $m(i)$, the length of the list.

Use a threshold $B$, first $C_0$ and later $C(l)$. In each channel consider the summands in \eqref{eq:qst} through weights $s,t$, retaining the matrix coefficients and dropping the monomial $y^{t-s}q^{s-c/24}$. Suppose these coefficients vanish whenever
\begin{equation}\label{eq:torusvan}
                         s+t\le k/2+B .
\end{equation}
We claim that $F=0$. Suppose otherwise.

At each vertical half-period $z=\tau/2,(\tau+1)/2$, the power in \eqref{eq:qst} is $q^{(s+t)/2-c/24}$ up to a constant. Thus every entry at either vertical half-period has order strictly greater than
\begin{equation}\label{eq:vertical}
                   k/4+B/2-c/24 .
\end{equation}
The expansion converges by the ordered trace theorem, with only finitely many pairs at each order. We assign order $+\infty$ to zero.

At $z=1/2$ every function has order at least $h_{\min}-c/24$. To justify this at the boundary of the ordered domain, continue $y$ along the segment from $-1/2$ to $-1$ in a simply connected neighborhood avoiding $0,1$. For all sufficiently small $|q|$ it avoids every $q^n$. On a fixed finite root cover of the punctured $q$-disk clearing the exponents in \eqref{eq:qst}, each trace has a single-valued continuation over this product neighborhood. Indeed, the ordered expansion gives trivial monodromy in $q$ on the cover for $y$ in an open disk about $-1/2$. This proves triviality on germs for a generator of the fundamental group of the product. The Laurent coefficients in the root variable are holomorphic in $y$ by Cauchy's formula. The coefficients below the asserted order vanish on the part with $|y|<1$, hence throughout. This suffices for the ordered list. For other branches use the crossing rule of \cref{lem:toruschannels}.

Since $F\ne0$ we have $1\le m=\dim\mathcal L\le m(i)$. By \eqref{eq:vacuumorbit} the spaces $\mathcal L$, $\mathcal L|_{2k}\sh$ and $\mathcal L|_{2k}\sh\tht$ satisfy the horizontal and the two vertical bounds, respectively. These account for the three cosets of $\Gamma_0(2)$. Their minimum orders have sum strictly greater than
\[
                      k/2+h_{\min}+B-c/8 .
\]
For $B=C_0$, take a basis in each of the three spaces. The sum of all $3m$ orders is then strictly greater than
\[
                 m(2k+m_{1,2}-1)/4\ge \kappa/4,\qquad
                        \kappa=m(2k+m-1).
\]
This contradicts \eqref{eq:cusporders}. In particular the horizontal vacuum coefficient vanishes.

\emph{\hypertarget{proof-pointspan}{Spanning in one realization.}}
For one pair of inputs the vacuum coefficient before setting $y=-1$ is
\[
                 \vac^*\mathcal B_l(\mathcal U(1)w,1-y)\mathcal U(y)v .
\]
This follows by creation and translation. Use \eqref{eq:pairingio} and transfer the translation exponential to the second input. The result is
\[
     (2\pi i)^{2k}e^{\pi i k} y^k(1-y)^{-2k}(w,v)_l
           +\sum_\nu b_\nu(y)(D_\nu w,E_\nu v)_l ,
\]
where each $D_\nu,E_\nu$ is a product of positive Virasoro modes and both inputs have the same strictly lower weight. The first coefficient at $-1$ is nonzero.

Use $C_0$ in the second list of the proposition. If the two lists fail to span $M^l_k$, take a nonzero $v\in M^{l^\vee}_k$ annihilating them. Then $L(p)v=0$ for $p>0$, so the remaining pairings vanish. Take $w$ with $(w,v)_l\ne0$. But every matrix entry of the insertion of $v$ through weights $s,t$ in \eqref{eq:torusvan} is zero. Indeed $\mathcal U(y)$ acts on $v$ by a scalar, and \eqref{eq:rotatetest} pairs $v$ with products of inputs whose weights sum to at most $s+t$. The order estimate therefore makes the vacuum coefficient zero, a contradiction. This proves spanning with $C_0$ in every weight. For \cref{thm:rankintro} continue at \cref{sec:newtriples}.

\emph{One row common to all realizations.}
Keep $k$, the labeled category, the transported bases, $c$ and $h_{\min}$ fixed. We may replace $\mathcal T$ by any finite linear combination of lists, even from different realizations. Use the same coefficients in each channel and zeros for missing weights. The order test applies once we check that $b_\gamma$ in \eqref{eq:vacuumorbit} can be taken independent of the realization.

The crossing matrices are common to all realizations. They use only exchanges, cyclic permutations and the phases in \eqref{eq:qst} fixed by the twists. For the modular transformation of this row we need only the block $X=V$ of \eqref{eq:fusetorus}. Indeed in the trace on $V$ the outer intertwining operator in the fused list has type $\binom{V}{X\,V}$, forcing $X=V$. Both the ordered and the fused channel with trace label zero are unique. On this block the one-point matrix is the ordinary modular matrix $\rho(\gamma)$, common to all realizations. The category fixes $S$ up to scalar by \cite[Theorem 3.10]{DLN}, the twists and $c$ fix the modular matrix $T$, and $(ST)^3=S^2$ fixes the scalar. Thus we may transform this row on any linear combination of lists without identifying the other one-point matrices.

For $\gamma$ as in \eqref{eq:vacuumorbit} put $\xi=r\tau+d$ and follow the segment $z=s\xi$ for $0<s\le1/2$. It meets no lattice point since $\gcd(r,d)=1$. On the left of \eqref{eq:fusetorus} we have $z/\xi=s$. Use the boundary branch from the ordered strip, so the entry with trace label zero ends at $F|_{2k}\gamma$. On the right the endpoint $\xi/2$ differs from $z_\gamma$ by a period. Continuing back to the prescribed branches of the ordered list proves \eqref{eq:vacuumorbit}.

In particular $\dim\mathcal L\le m(i)$. When $\mathcal D_i$ is unitarizable the coefficients in \eqref{eq:vacuumorbit} are bounded independently of $\gamma$ by \cref{lem:tracecompact} and finiteness of the image of $\rho$ \cite[Theorem II(i)]{DLN}. Hence the slash matrices on $\mathcal L$ are bounded. Choose a basis from the orbit, whose translates are still in that bounded set up to phases.

\emph{The smaller cutoff.}
Now use $B=C(l)$ in \eqref{eq:torusvan} and again suppose $F\ne0$. If $\mathcal D_i$ is unitarizable, the three minimum orders have sum strictly greater than $k/2$, contradicting \eqref{eq:unitorder} by boundedness of the slash matrices.

In the remaining case use the gaps between distinct powers. The horizontal powers lie in $-c/24+N_\theta^{-1}\Z$. At either vertical half-period the corresponding spacing is at least $1/(2e(i))$, since $s+t\in h_j+h_p+\Z$ for $N_{ij}^p>0$. In each space take a basis with distinct leading powers. With $i=l^\vee$ we have $m(i)=m(l)$, $e(i)=e(l)$ by duality. Using \eqref{eq:vertical}, the sum of the orders is strictly greater than
\[
 m\left(h_{\min}+\frac k2+C(l)-\frac c8\right)
            +\binom m2\left(\frac1{N_\theta}+\frac1{e(l)}\right).
\]
With the second choice in \eqref{eq:m12} the displayed expression is at least $\kappa/4$ since $m\le m(i)$, giving the required contradiction.

We have proved the order test for $C(l)$, so the same annihilator argument gives the asserted spanning bound.

\emph{The inverse tensor for all realizations.}
Now take $k>2(C(l)-h_{\min})$. On the space of linear combinations of lists, the map taking the horizontal vacuum coefficient vanishes on the kernel of the map recording the entries in \eqref{eq:torusvan}. It therefore factors through these finitely many entries by one linear form, independent of the realization. The weights used belong to the residue classes specified by the twists with common lower bound $h_{\min}$. Each lower pairing above is a contraction against a tensor of type \textup{(1)}, by transposition of Virasoro modes.

\emph{Moving the two high weights to the outside.}
Insert the inverse tensors at weights $s,t$ to contract the matrices in a trace summand. For instance a factor involving $v$ has the form $(b,\mathcal Z(v,1)u)$, with $u,b$ of weights $s,t$. By \eqref{eq:rotatetest} this pairs $v$ with a product on $e^{L(1)}u$ and $e^{-L(1)}b$, up to the fixed phase. Do the same for $w$, using \cref{lem:fixedtranspose} to reverse pairings when necessary. The positive Virasoro modes in $\mathcal U(1)$ acting on $v,w$ transpose to negative modes on the two outputs. Each relevant exponential truncates after projection to weight $k$.

\emph{Removing the lowerings on the inputs.}
It remains to check the stated form of construction \textup{(2)}, since both legs of a lower inverse tensor may now carry powers of $E=L(1)$. Suppress its label, write $T=L(-1)$ and set $\Omega_r=0$ in missing weights. For $p,q\ge0$ we have
\begin{equation}\label{eq:lowerlegs}
 \begin{aligned}
  (E^p\otimes E^q)\Omega_s
     &=(1\otimes E^q T^p)\Omega_{s-p}\\
     &\in\sum_{j=0}^{\min(p,q)}
           \C\,(T^{q-j}\otimes T^{p-j})\Omega_{s-p-q+j}.
 \end{aligned}
\end{equation}
The equality moves $E^p$ across the pairing. Commute the $E$'s to the right using $[E,T]=2L(0)$. Each commutator removes one operator of each kind and contributes a scalar on the indicated weight. Moving the remaining $E^{q-j}$ back to the first leg gives the second line.

Finally translation in either input is removed by the derivative and commutator formulas. For inputs of weights $A,B$ these read
\[
 \begin{aligned}
 \mathcal Y_r(Ta,b)&=(r-A-B)\mathcal Y_r(a,b),\\
 \mathcal Y_r(a,Tb)&=T\mathcal Y_{r-1}(a,b)-(r-A-B)\mathcal Y_r(a,b).
 \end{aligned}
\]
Each application removes one input translation and never increases the weight needed from the product. Thus the inverse tensors used still satisfy \eqref{eq:torusvan}, and only raising operators on the outputs remain. Solving for $(w,v)_l$ now gives precisely the asserted formula for $\Omega_{l,k}$ by nondegeneracy.
\end{proof}

\subsection{The three-point coefficients in a new weight}\label{sec:newtriples}

Fix the labeled ribbon category as in \cref{sec:fusion}. We calculate one weight at a time. Use $C_*$ and $\eta_4$ of \eqref{eq:m12} and \eqref{eq:channelcost}. Take
\[
                        N\ge\max\{2,\,2(C_*+\eta_4)\}.
\]
For $k>N$ we have
\begin{equation}\label{eq:generalthresh}
  k/2+C_*-h_{\min}<k,\qquad
                     2k+k/2+C_*+\eta_4<3k ,
\end{equation}
where the first inequality uses \eqref{eq:minweight}. Choose bases in each weight $\le N$ of each simple module, identifying the vacuum with $1\in\C$. Keep these graded spaces, the conformal vector, and all the tensors
\[
                 \mathcal Y_t(a,b),\qquad
        \wt a,\wt b,t\le N ,
\]
using the transported bases of intertwining operators of \cref{sec:fusion}. The central charge is read off from $\omega_3\omega$ and the minimum weight occurs in these spaces. Thus for the fixed category the right side of the cutoff condition is determined by the retained data. One can always use the larger bound in \cref{cor:numericalrecover} without testing unitarizability.

For $k\le N$ take the given bases. The initial pairings are given by \eqref{eq:pairinverse}, since all the necessary actions of $L(1)$ occur in the table. The twists specify the residue classes of the higher weights. Work in steps of $1/N_\theta$, allowing zero spaces.

For $k>N$ take lists in each label formed by the spanning rule of \cref{prop:modulespan}, using the lower lists as inputs. They are finite by \eqref{eq:generalthresh}. Assume we know all inverse pairings in weights below $k$ and all products with inputs and output in those weights, expressed on the lower lists.

\emph{Recovering three-point coefficients.}
We compute all triples
\[
                    (v,\mathcal Y(a,1)b)
\]
on the lists. Once the inverse tensors through a weight are known, contraction with them gives the products through that weight. It also gives the pairings by taking the vacuum as first input to the module action.

Count the entries of weight $k$ in a triple and proceed in the order $1,2,3$. The first step already gives $L(p)$, $p>0$, on the new lists in terms of lower ones. Indeed testing $L(p)b$ against a lower list uses the triple with $\omega,b$ as inputs and just $b$ of weight $k$, since $k>2$. Contract with the lower inverse tensor. Thus whenever two or three entries have weight $k$ we may lower any one of them.

\emph{Choose which entry to expand.}
Use the first applicable rule.
\begin{enumerate}
\item If $b$ has weight $k$, keep it in place.
\item If $a$ has weight $k$, exchange $a,b$ by \eqref{eq:skewio}. The translation transfers to $v$ as an exponential of $L(1)$. If $v$ also has weight $k$, its lowerings are already known from the first step.
\item If only $v$ has weight $k$, transpose by \eqref{eq:fixedtranspose} and reverse the pairing by \cref{lem:fixedtranspose}. This puts $v$ in the last slot and acts by $e^{L(1)}e^{\pi iL(0)}$ only on the lower vector $a$.
\end{enumerate}
Thus at most one exchange or transposition suffices. In particular the case of one new entry never requires lowering that entry beforehand.

\emph{Remove the last entry of weight $k$.}
Write the reordered triple again as $(v,\mathcal Y(a,1)b)$. If $b=L(-p)b_0$ with $p>0$, move $L(-p)$ onto $v$ as $L(p)$ and use
\begin{equation}\label{eq:Lpio}
 [L(j),\mathcal Y(a,z)]
       =\sum_{i\ge0}\binom{j+1}i z^{j+1-i}\mathcal Y(L(i-1)a,z)
\end{equation}
with $j=-p$. The $i=0$ field is a derivative evaluated by \eqref{eq:weightout}. All other first inputs have weight at most $\wt a$. Every triple now has fewer entries of weight $k$.

Otherwise $b=\mathcal Z_k(a_1,a_2)$ with $\wt a_1+\wt a_2\le k/2+C_*$. Use \eqref{eq:modulefour} on $a,a_1,a_2,v$ in that order. In all three expansions the terms with intermediate weight $t<k$ are known. Indeed each is a contraction against a lower inverse tensor of two triples, each having fewer weight-$k$ inputs. By \eqref{eq:generalthresh} and \cref{lem:wr4} these three sets of coefficients determine the entire vector linearly. Use the term of intermediate weight $k$ at zero in the indicated channel. For clarity, let $P$ collect the three lists of lower coefficients and let $Q$ extract the desired coefficient at zero. On the span of these columns over all realizations, $\ker P\subseteq\ker Q$. Thus $Q$ factors through $\im P$, and its factor extends to a linear form on the whole finite coordinate space. This proves polynomial recovery of all triples by induction. The argument provides existence of the linear forms. It does not require an algorithm to compute them from the category.

The calculation uses inverse tensors only in weights below $k$. It gives the matrix of pairings in weight $k$ itself. In the next two subsections we use this matrix in different ways to continue the induction.

\subsection{Two points with the same characters}\label{sec:localfamily}

\begin{proof}[Proof of \cref{thm:rankintro}]
Fix one of the finitely many choices of labeled category and character vector. Use $C_0$ of \cref{sec:torusmodules} in place of $C_*$ throughout this argument, taking $N\ge\max\{2,2C_0+m_4-1\}$. Then \eqref{eq:generalthresh} holds with this replacement even with $\eta_4=(m_4-1)/2$. Take the reduced closure of the set of realized tables through $N$ in the affine space of their entries. Include the initial inverse pairing matrices. On each irreducible component $D$ the realized tables are dense, as one sees by removing the other components.

Work at one realized point $z$ of $D$ with local ring $R_z=\bigo_{D,z}$. In weight $k>N$ the calculation in \cref{sec:newtriples} gives the pairings of each list with the list for its dual label over $R_z$. At $z$ these lists span the two spaces, of dimension $d$ given by the character. Select a basis from each list at $z$. For a self-dual label select just one basis and use it in both slots.

Let the two bases be $a_1,\ldots,a_d$ and $b_1,\ldots,b_d$, and put $G_{ij}=(a_j,b_i)$. For any product $u$ with output in the first space we have
\[
           u=\sum_j x_j a_j,\qquad
           Gx=\big((u,b_i)\big)_{i=1}^d .
\]
Both $G$ and the column on the right have just been computed. Since $\det G$ is nonzero at $z$, $G^{-1}$ exists over $R_z$ and also supplies the inverse pairing for the next step. Empty spaces require no choice.

Through any fixed weight we invert only finitely many determinants. On the open neighborhood of $z$ where these formulas are regular and the determinants nonzero, the same lists give bases at every realized table, since the dimensions are fixed. Thus the formulas give the actual products there. Each mode identity on fixed homogeneous inputs involves only finitely many weights by truncation, so it holds over $R_z$ by density. This constructs a VOA over $R_z$ on the vacuum label.

\emph{\hypertarget{proof-rankintro}{Comparing the two local families.}}
For two realizations on $D$, possibly at the same point, apply the local version of \cref{lem:commonfiber}. For \textup{(1)} use all the quotients $R_z/\mathfrak m_z^j$ at each of the two points. The proof of the lemma gives triviality over these quotients, and their kernels have zero intersection. For \textup{(2)} fix a cutoff. Where both calculations are defined and their chosen minors are nonzero, each gives the products of the same realized table in its own bases. This holds on a dense set because the two open neighborhoods intersect in a nonempty open subset of $D$. No single intersection over all weights is needed.

There is therefore at most one isomorphism class per component. The number of components is finite, and a bulk genus fixes the central charge and the rank.
\end{proof}

\subsection{Polynomial reconstruction on the closure}\label{sec:polyfamily}

We now allow the higher weight multiplicities to vary. We use the full inverse tensor formula of \cref{prop:modulespan} to avoid the choice of bases. To turn such lists into vector bundles we use the following elementary observation.

\begin{lemma}\label[lemma]{lem:listbundle}
Let $X$ be dense in a reduced affine variety $Z$. For each $x\in X$ suppose we have a space $U_x$ with lists $a_1,\ldots,a_m$ in $U_x$ and $b_1,\ldots,b_n$ in $U_x^*$ such that
\begin{equation}\label{eq:reproduce}
               u=\sum_{i,j} c_{ij}\, b_j(u)\,a_i
                         \qquad(u\in U_x).
\end{equation}
Suppose the $c_{ij}$ and $b_j(a_i)$ are regular functions on $Z$. Then these spaces with their lists extend to a vector bundle on $Z$, the image of a regular idempotent on the trivial bundle of rank $m$. For spaces presented in this way, a multilinear product on $X$ extends whenever its values on the input lists paired against the output dual list are regular on $Z$.
\end{lemma}

\begin{proof}
On $X$ let $p$ send the standard basis to the $a_i$ and let $s(u)$ have coordinates $\sum_j c_{ij} b_j(u)$. Then $ps=\id$, so $sp$ is a projection with image isomorphic to $U_x$. Its entries are regular on $Z$. Idempotence extends by density, so the image is a direct summand of the trivial bundle, of locally constant rank given by the trace. The lists extend by projecting the standard basis and restricting the rows $(b_j(a_i))_i$. For a product apply $s$ to its output on the input lists and restrict to the images of the input projections. This gives a map into the output image by density.
\end{proof}

We return to the cutoff of \cref{sec:newtriples}.

\begin{lemma}\label[lemma]{lem:recoverall}
For strongly rational VOAs fix the labeled ribbon category and the transported bases of intertwining operators. For $N\ge\max\{2,2(C_*+\eta_4)\}$ the data of \cref{sec:newtriples} through $N$ determine the VOA, all its simple modules and the chosen intertwining operators up to isomorphism, including the dimensions in every higher weight.

Fix also the graded spaces through $N$ and $c$. Include the inverse pairing matrices in those weights as redundant coordinates. Let $X'$ be the set of realized tables with arbitrary choices of graded bases fixing the vacuum, and let $Z'$ be its reduced Zariski closure. Over all of $Z'$ the reconstruction gives a family of VOAs, modules with perfect contragredient pairings and intertwining operators. Each weight space is the image of a polynomial idempotent on a fixed finite-dimensional space. All coefficients of the products on these images are given by polynomial maps. Thus the character vector is constant on each connected component. We make no assertion of rationality or simplicity of the labeled modules on the boundary.
\end{lemma}

\begin{proof}
Use the lists and three-point coefficients of \cref{sec:newtriples}. Suppose we have already expressed the inverse tensors and products in lower weights as polynomial combinations on the lists. Then both legs in the formula for $\Omega_{l,k}$ are list expressions. Indeed a product of weight $<k$ followed by negative Virasoro modes is first evaluated on the lower lists and then raised one mode at a time. A product of weight $k$ itself occurs on the new list. Thus $\Omega_{l,k}$ is a polynomial tensor on the formal lists before computing any pairing in weight $k$. No basis selection in high weights is necessary.

Taking the vacuum as input gives the pairing matrix on the list by the same three-point calculation. We can therefore contract with $\Omega_{l,k}$ to recover all products in weight $k$ on the lists. This completes the polynomial induction.

\emph{Passing to the closure.}
Apply \cref{lem:listbundle} to each list, using the list of the dual label as covectors and $\Omega_{l,k}$ in \eqref{eq:reproduce}. The original spaces and operations are identified with these images by evaluation. Thus two realizations of the same initial data are isomorphic. The pairings remain perfect by the inverse identities and ranks are locally constant. The vacuum, translation, grading, Virasoro and Jacobi identities extend by density. In each Jacobi identity, after the indices and homogeneous inputs are fixed, the sums truncate by the common lower weight bound. The same argument gives the identities for the modules and intertwining operators, including the derivative rule.
\end{proof}

\begin{corollary}\label[corollary]{cor:numericalrecover}
Let $V$ be strongly rational with central charge at most $C$ and rank at most $r$. Given the labeled ribbon category, a sufficient cutoff for all the products in \cref{lem:recoverall} is
\begin{equation}\label{eq:numericalrecover}
                N=\max\{2,C/4+5(D(r)-1)/2\}.
\end{equation}
For an individual category one can replace $D(r)$ by its Frobenius--Perron dimension. For rational $C$ the sizes of the tables have computable upper bounds depending only on $C,r$.
\end{corollary}

\begin{proof}
By \eqref{eq:fpchannels} both $m_4$ and every $m(i)$ are at most $F$. Hence $-h_{\min}\le\eta_4\le(F-1)/2$ by \eqref{eq:minweight}, and $C_*\le c/8+3(F-1)/4$ by \eqref{eq:m12}. Thus \eqref{eq:numericalrecover} gives $N\ge2(C_*+\eta_4)$. For the sizes round up using an integer majorant for $D(r)$ and apply \cref{prop:effchars}.
\end{proof}

\begin{corollary}\label[corollary]{cor:pointedrecover}
Let $V$ be strongly rational. If $\operatorname{Rep}(V)$ is unitarizable as a fusion category, in particular if it is weakly group-theoretical, or if $N_\theta\le3$, weights through $\max(2,c/4)$ suffice in \cref{lem:recoverall}. Thus the labeled ribbon category and the products in these weights recover all the modules and intertwining operators without prescribing their characters. The simple modules of lowest weight at most $c/4$ generate the module category under fusion and taking summands.
\end{corollary}

\begin{proof}
In the first case the associators and braidings are unitary by \cite[Theorem 3.2]{GalUni}, and every fusion subcategory inherits unitarizability. In both cases $\eta_4=0$, so $h_{\min}=0$ by \eqref{eq:minweight} and $C_*=c/8$ by \eqref{eq:m12}, using $e(i)\mid N_\theta$ in the second case. This proves the first assertion. For the second take a label outside the generated subcategory of least possible weight $k$. No vector of the form $L(-p)u$ with $p>0$ can contribute to this lowest space, since $u$ would have weight below $k$ in the same module. By \cref{prop:modulespan} this space is therefore spanned by products from strictly lower weights. Both input labels already belong to the subcategory, a contradiction. The generating threshold is attained for $L_1(\mathfrak{sl}_2)$ with $c=1$ and nonvacuum weight $1/4$.
\end{proof}

\section{Uniform bounds on module quotients}\label{sec:quotients}

We first prove a bound for all twists of one $C_2$-cofinite VOA of CFT type. It depends only on the dimension and top weight of $R_V$. The finiteness theorem then gives uniformity immediately. We will also give a proof independent of rigidity, since it explains how to test $C_2$-cofiniteness from finitely many products.

\begin{theorem}\label{thm:rankc2}
Fix a real number $C$ and integers $r\ge1$, $n\ge2$. There exists an integer $b=b(C,r,n)$ such that for every strongly rational VOA $V$ of central charge at most $C$ and rank at most $r$ and every simple $V$-module $M$ of lowest conformal weight $h$,
\[
 (M/C_n(M))_{h+j}=0\qquad(j>b),\qquad
 C_n(M)=\operatorname{span}\{a_{-n}u\mid a\in V,\ u\in M\}.
\]
The Hilbert series of these quotients range over a finite set. In particular their dimensions are uniformly bounded.

For all automorphisms $g$ of all such $V$, one can take the same $b$ for the real levels of the generalized weights in $M/C_n^g(M)$ for every simple weak $g$-twisted module. Moreover
\[
     \sum_{M\in\mathcal S_g}m_M\dim\big(M/C_n^g(M)\big)
\]
is uniformly bounded. Here $\mathcal S_g$ represents the simple weak $g$-twisted modules, the real level is measured from the minimum real part of a weight of $M$, and $m_M$ is the total dimension at real level zero. In $C_n^g(M)$ we take the span of all $a_p v$ with $\Re p<1-n$, using the logarithm-free modes defined in \cref{sec:gaps}. The assertion on Hilbert series concerns untwisted modules.
\end{theorem}

\subsection{Spanning sets for arbitrary twists}\label{sec:gaps}

We use the same finite set of states for all simple modules of a given twist. The indices may be complex and their real parts may be dense modulo $\Z$. We will arrange a gap of at least one between consecutive real parts in each spanning word.

We use weak $g$-twisted modules in the sense of \cite[Definition 4.1]{BakTw}, with no grading assumed. For any VOA automorphism $g$, write
\[
 g=\sigma e^{-2\pi i\mathcal N},\qquad
 V^\alpha=\ker(\sigma-e^{-2\pi i\alpha}),\qquad 0\le\Re\alpha<1 .
\]
Here $\sigma$ is semisimple and $\mathcal N$ is a commuting locally nilpotent derivation. The decomposition can be taken in each weight, since products multiply the generalized eigenvalues. We write $a_p$ for the mode $a_{(p+\mathcal N)}$ of \cite[Definition 5.1 and (5.2)]{BakTw}. Thus, for $a\in V^\alpha$,
\[
 Y^g(a,z)=\sum_{p\in\alpha+\Z}(e^{-(\log z)\mathcal N}a)_p z^{-p-1},\qquad
 [L(0),a_p]=d(a,p)a_p-(\mathcal Na)_p ,
\]
where $d(a,p)=\wt a-p-1$ for homogeneous $a$. In particular all mode indices on a module are understood to be allowed for the indicated state. On $V$ itself we retain the untwisted notation. For $n\in\Z$ we use \cite[Theorem 5.2]{BakTw},
\begin{equation}\label{eq:logborch}
\begin{aligned}
 &\sum_{i\ge0}(-1)^i\binom ni
 \big(a_{p+n-i}b_{q+i}-(-1)^n b_{q+n-i}a_{p+i}\big)\\
 &\hspace{35mm}=\sum_{j\ge0}
 \left(\left(\binom{p+\mathcal N}{j}a\right)_{n+j}b\right)_{p+q-j}.
\end{aligned}
\end{equation}
The sums are finite on each vector. The commutator above follows by taking $a=\omega$, $p=1$ and $n=0$, using $(Tb)_q=-((q+\mathcal N)b)_{q-1}$.

\emph{Reducing two modes to one.}
We record the finite sum that will be used below for untwisted weak modules and for finite-order twists. In the untwisted case it works for any vertex algebra. Take $e$ in the index coset of $a$ so large that $a_{e+i}v=0$ for $i\ge0$. Then
\begin{equation}\label{eq:singlemode}
 a_p b_q v
 =\sum_{j\ge0}\binom{p-e}j
       \sum_{i\ge0}\binom ei (a_{p-e-j+i}b)_{e+q+j-i}v .
\end{equation}
Here the inner sum is taken first. To verify the formula put $P_j=a_{p-j}b_{q+j}v$. By \eqref{eq:logborch} with $\mathcal N=0$ and indices $e,q+j,p-e-j$ in place of $p,q,n$, the inner sum is
\[
           \sum_{l\ge0}(-1)^l\binom{p-e-j}l P_{j+l}.
\]
It is zero for $j$ above the truncation bound for $b_qv$. The coefficient of $P_k$ after summation is $\binom{p-e}k\sum_{j=0}^k(-1)^{k-j}\binom kj$, giving \eqref{eq:singlemode}. In particular the single modes on $v$ span the submodule generated by $v$, since this span is stable and contains $v$. For a general twist the argument is identical if in the inner sum one replaces $\binom ei a$ by $\binom{e+\mathcal N}i a$.

We will use the following consequence several times. In a complete one-point function the state inserted in the trace is allowed to vary.

\begin{lemma}\label[lemma]{lem:traceweight}
Let $M^i$ be finitely many pairwise inequivalent simple ordinary modules for a VOA $V$. Fix $d\in\Z$. For any finite set of pairs $(i,h)$ one may prescribe linear maps $M^i_h\to M^i_{h+d}$ independently and realize them simultaneously by a single state $v\in V$, acting by
\[
           \sum_m (v^{(m)})_{m-1-d},\qquad v=\sum_m v^{(m)},\quad v^{(m)}\in V_m .
\]
For $d=0$ this gives arbitrary endomorphisms of the selected weight spaces by the zero mode $o(v)$. In particular the complete one-point functions are linearly independent as formal traces.

More generally we may prescribe \emph{all} the matrix blocks between the selected weights in each $M^i$ by $Y_{M^i}(v,1)$ for a single $v$. Here evaluation at $1$ means taking each source and target weight separately.
\end{lemma}

\begin{proof}
For each $i$ take bases of the selected weight spaces. Put all the vectors in a single tuple, one copy of $M^i$ per vector. This tuple generates the direct sum. Otherwise there would be a nonzero map to a simple summand killing the tuple, since the sum is semisimple. An endomorphism of $M^i$ has an eigenvector on any nonzero finite-dimensional weight space and is therefore scalar by simplicity. The map would thus give a nontrivial linear dependence among the chosen vectors of one module.

Thus single modes applied to the tuple span the direct sum by \eqref{eq:singlemode}. Project the entry of each vector of weight $h$ to weight $h+d$. A mode of a homogeneous state of weight $m$ survives only at index $m-1-d$. Adding these states proves the first assertion. Take $d=0$ for the second. To test a relation of traces, choose any weight present in one of the modules. Its coefficient separates the labels present there by taking the trace of a rank-one projection in just one of them.

It remains to combine the different shifts. For $D=T+L(0)$ the grading and derivative identities give
\[
             Y_{M^i}(Dv,1)=[L(0),Y_{M^i}(v,1)]
\]
on each block. Explicitly, on a block of shift $d$ the term from $Tv^{(m)}$ is
\[
 (Tv^{(m)})_{m-d}=-(m-d)(v^{(m)})_{m-1-d}.
\]
Adding the term from $L(0)v^{(m)}$ multiplies the original block by $d$. This works also for negative shifts and uses no convergence at $z=1$. For the finitely many differences within the selected weights of individual modules choose interpolation polynomials $p_d$ taking value one at $d$ and zero at the other differences. Each difference within a simple module is integral. If $v_d$ realizes the required blocks of shift $d$, then $\sum_d p_d(D)v_d$ realizes all the prescribed blocks.
\end{proof}

For $n\ge1$ let $C_n^g(M)$ be the span of the $a_p v$ with $\Re p<1-n$, where $a$ has positive weight for $n=1$. Equivalently use just $p=\alpha-n$ for each $\alpha$, by translation and invertibility of $p+\mathcal N$ for $\Re p<0$. Compare \cite[Definition 2.1]{Tan} with $g$ replaced by $g^{-1}$. Tan \cite[Proposition 2.12, Remark 2.13 and Theorem 2.14]{Tan} proves cofiniteness for finitely generated weak modules of $C_2$-cofinite VOAs of CFT type for arbitrary automorphisms.

\emph{Sorting modes.}
Assume $V$ is of CFT type. The same calculation will apply to arbitrary twists here and to negative strings in \cref{sec:firstgap}. Suppose homogeneous $\sigma$-eigenvectors of positive weight generate the commutative algebra $R_V$ through weight $m$. Call these vectors letters. On a fixed module vector, any string of modes of total state weight at most $m$ is a sum of strings of letter modes with no increase in that total, in any prescribed order on the modes.

To see this, remove vacuum factors and induct on total state weight. Replace each state modulo $C_2(V)$ by products of letters with index $-1$, matching weights and $\sigma$-eigenvalues. For the $C_2$ terms too we can take homogeneous $\sigma$-eigenvectors by projecting to the indicated eigenspace. To expand a mode of $a_{-s}b$ use \eqref{eq:logborch} with $n=-s$ and $p+q$ equal to the desired index. On the right the terms with $j>0$ have smaller weight. The two-mode terms on the left have total state weight
\begin{equation}\label{eq:modeweightdrop}
             \wt a+\wt b=\wt(a_{-s}b)-(s-1).
\end{equation}
For $s=2$ induction therefore applies to every term. With $s=1$ repeat on the factors of the chosen products until only letters remain. All expansions terminate on each vector by truncation. Finally exchange adjacent modes using $n=0$. The commutator terms have smaller weight sum, and the exchange reduces the number of inversions. Every operation preserves total complex mode degree.

We refine the spanning arguments of Miyamoto \cite[Lemma 2.4]{Miy} and Yamauchi \cite[Lemma 3.3]{Yam}. For finite-order twists see \cite[Lemma 6.3 and Remark 7.2]{Shen} and \cite[Proposition 5.1 and Corollary 5.2]{HS} for strict orderings of indices or mode degrees. Here we obtain the same gap for either ordering and every twist.

\begin{lemma}\label[lemma]{lem:gaps}
Let $V$ be a $C_2$-cofinite VOA of CFT type and $g$ any automorphism. Take homogeneous $\sigma$-eigenvectors $X$ lifting a basis of the positive part of $R_V$. In a weak $g$-twisted module, the submodule generated by any $u$ is spanned by
\[
           a^1_{p_1}\cdots a^k_{p_k}u,\qquad a^i\in X,\qquad
                   \Re(p_{i+1}-p_i)\ge1 ,
\]
including $u$. Alternatively, writing $d_i=d(a^i,p_i)$, one can impose $\Re(d_i-d_{i+1})\ge1$ instead. Both reductions preserve the total complex degree $\sum_i d_i$.
\end{lemma}

\begin{proof}
Apply the sorting argument above with $m$ the weight sum of the given word. We impose the gaps by induction first on that sum and then on length.

Order $s_i=\Re p_i$ in the first case and $s_i=-\Re d_i$ in the second in nondecreasing order. In a surviving word $s_k$ is bounded above by truncation on $u$ for the finite set $X$. For two consecutive modes $a_p b_q$ with numbers $s,t$ and $0\le t-s<1$, take $n=-1$ in \eqref{eq:logborch} to get
\begin{equation}\label{eq:smallgap}
 a_p b_q=\sum_{j\ge0}
 \left(\left(\binom{p+1+\mathcal N}j a\right)_{j-1}b\right)_{p+q+1-j}
 -\sum_{j\ge1}\big(a_{p-j}b_{q+j}+b_{q-j}a_{p+j}\big).
\end{equation}
For $j=0$ write $a_{-1}b$ as a linear combination of letters modulo $C_2(V)$, in its own weight and $\sigma$-eigenspace. Each letter shortens the word. The $C_2$-terms decrease the weight sum by \eqref{eq:modeweightdrop}, as do all terms with $j>0$ in the first sum. In the second the pair becomes $(s-j,t+j)$ or $(t-j,s+j)$. The sum of the two numbers is unchanged, while their distance increases strictly from $t-s<1$ to $2j\pm(t-s)>1$. Thus $\sum_i s_i^2$ increases even after sorting again.

At fixed length and weight sum, $\sum_i s_i$ is fixed by the total degree. The upper bound on $s_k$ therefore bounds every entry from both sides. Since $X$ is finite the entries lie in finitely many translates of $\Z$, so only finitely many lists can occur. The strict increase proves termination.
\end{proof}

For a generalized $L(0)$-eigenspace we write $M_{[\lambda]}$. If the minimum $h_M$ of the real parts of the weights exists, call $\Re\lambda-h_M$ the \emph{real level} and put
\[
       D_M=\bigoplus_{\Re\lambda=h_M}M_{[\lambda]},\qquad m_M=\dim D_M .
\]
Write $\mathcal S_g$ for representatives of the simple weak $g$-twisted modules and $R_V^\alpha$ for the $\sigma$-eigenspace in $R_V$ with the same convention as for $V$.

\begin{theorem}\label{thm:twbottom}
Let $V$ be a $C_2$-cofinite VOA of CFT type and $g$ any automorphism. Then $L(0)$ acts locally finitely on every weak $g$-twisted module. Every finitely generated weak $g$-twisted module $M$ has finite length and satisfies
\[
             \sum_{\Re\lambda\le x}\dim M_{[\lambda]}<\infty
                      \qquad (x\in\mathbb R).
\]
Moreover
\begin{equation}\label{eq:twbottom}
         \sum_{M\in\mathcal S_g}m_M^2
              \le\sum_{\Re\alpha=0}\dim R_V^\alpha\le\dim R_V .
\end{equation}
\end{theorem}

\begin{proof}
On any generator $u$ the words of real degree at most $x$ span a finite-dimensional space. Indeed in the second ordering of \cref{lem:gaps}, $\Re d_i\ge k-i-A$ for a constant $A$ depending on $u,X$. Thus $\binom k2-kA\le x$, bounding the length, then all the degrees, with finitely many possibilities for each. In particular all $L(0)^j u$ lie in a finite-dimensional space. We may now take generalized eigenvectors as generators. The commutator with $L(0)$ shows that a mode shifts generalized weights by its degree. This proves the stated finiteness in half-planes.

Take any finite list of inequivalent simple modules and form the tuple $u$ of bases of their $D_M$ in the sum of $m_M$ copies of each $M$. It generates this direct sum. Indeed every endomorphism of $M$ is scalar by taking an eigenvalue on $D_M$, and any proper submodule of the sum is killed by a nonzero map to one simple summand. On $u$ such a map would give a nontrivial dependence in a basis.

Project the words on this tuple to the sum of the bottom spaces. In the degree ordering the last real degree must be nonnegative, so only the empty word and single modes of real degree zero contribute. The latter use exactly one possible index per letter with $\Re\alpha=0$. The dimension to be spanned is the sum of $m_M^2$ over the chosen list. The empty word accounts for the vacuum class in $R_V^0$. Counting the single modes gives \eqref{eq:twbottom}, first for every finite list and hence for all simple modules since each $m_M\ge1$.

Finally every nonzero subquotient contains a nonzero cyclic submodule, which has a simple quotient by maximality since proper submodules omit its generator. Thus some weight with real part among the finitely many $h_M$ occurs in the subquotient. The sum of the dimensions at those real parts is finite on the original finitely generated module and additive in exact sequences by local finiteness. This bounds the length.
\end{proof}

\begin{corollary}\label[corollary]{lem:cn}
Let $V$ be a $C_2$-cofinite VOA of CFT type, $g$ any automorphism, $D=\dim R_V$ and $(R_V)_j=0$ for $j>B$, where $B$ is a nonnegative integer. With $X$ as in \cref{lem:gaps} put
\[
       C_n^g(X,M)=\sum_{a\in X}\ \sum_{\Re p<1-n}a_p M
                   \qquad(n\ge1).
\]
For every integer $n\ge1$ we have
\begin{align}
 M_{[\lambda]}&\subseteq C_n^g(X,M)
       \quad\left(M\in\mathcal S_g,\ \Re\lambda-h_M>\binom{B+n-1}{2}\right),\notag\\
 \sum_{M\in\mathcal S_g}m_M\dim\big(M/C_n^g(X,M)\big)
 &\le D^{n-1}\prod_{s=1}^B\left(1+\sum_{j=s}^B\dim(R_V)_j\right)
 \le D^{B+n-1}.\label{eq:cn}
\end{align}
These bounds hold in particular for $C_n^g(M)$, which is stable under $L(0)$. For $V$ itself with $g=1$ the level and dimension bounds on its own quotient can be replaced by $(n-1)B+\binom{n-1}{2}$ and $D^{n-1}$, respectively. For $t>0$ put $F_M(t)=\sum_\lambda e^{-t(\Re\lambda-h_M)}\dim M_{[\lambda]}$. Then
\begin{equation}\label{eq:twprod}
             \sum_{M\in\mathcal S_g}m_M F_M(t)
                \le\prod_{k\ge0}\big(1+(D-1)e^{-kt}\big).
\end{equation}
The same upper bound holds for $F_V(t)$.
\end{corollary}

\begin{proof}
Use the generating tuple in the proof of \cref{thm:twbottom} with all the simple modules. Each surviving word in the degree ordering has nonnegative real degrees at distance at least one, and all its components have the same real level. For \eqref{eq:twprod} use the integer parts of these degrees as positions. Each position $k$ may be omitted or occupied by any of $D-1$ letters, and the occupied position together with its letter determines the mode index. Indeed the allowed degrees for a given letter lie in one coset of $\Z$. A mode in position $k$ contributes a factor of at most $e^{-kt}$. This proves the convergent product bound.

Modulo the indicated spaces we may further require $\Re p_i\ge1-n$ for \emph{every} mode. Indeed move an offending mode to the left. It then gives zero in the quotient and the commutators have smaller weight sum, to which the same induction applies. Thus $0\le\Re d_i\le B+n-2$. Separation bounds their sum by $\binom{B+n-1}{2}$. At position $k$ only states of weight at least $k+2-n$ can occur. The positions $0,\ldots,n-2$ each allow all $D-1$ letters, while the threshold increases from $1$ to $B$ at the remaining positions. This gives \eqref{eq:cn}, counting omissions as before. For the full space $C_n^g(M)$ stability follows from the commutator with $L(0)$.

For $V$ start at $\vac$. This proves the same product estimate, while for its quotient the index ordering only uses positions $1-n,\ldots,-1$ by creation, as in \cite[Proposition 8]{GN}. A mode at position $p$ contributes at most $B-1-p$ to the weight.
\end{proof}

\begin{proof}[Proof of \cref{thm:rankc2}]
By \cref{thm:rankintro} the list of $V$ up to isomorphism is finite. We may assume it is nonempty. Take the largest dimension and the largest top weight of their $C_2$-algebras. Substitution in \cref{lem:cn} gives both bounds for all $g$, including the identity. There are only finitely many untwisted simple modules up to isomorphism over this finite list of VOAs, giving the assertion on Hilbert series.
\end{proof}

\subsection{Bounds on the lowest weights without rationality}\label{sec:logbounds}

Can one deduce a bound on all weights in $R_V$ by looking at only a finite interval? We will pass to a subalgebra generated in that interval. To control the first possible discrepancy between this subalgebra and $V$, we need an upper bound for lowest weights without any rationality assumption.

We recall the scalar consequences of modular invariance that we need, with the hypotheses made explicit. Let $V$ be a $C_2$-cofinite VOA of CFT type, possibly nonsimple. Write $M^1,\ldots,M^r$ for the simple modules, $h_i$ for their lowest weights, and $\chi_i$ for their ordinary characters. We continue to write $c_{\rm eff}(V)=c-24\min_i h_i$ in this generality. Indices in this subsection start at $1$, since $V$ itself need not be simple. Recall the two products of \cite{Zhu} for homogeneous $a$,
\[
 a*b=\sum_{i\ge0}\binom{\wt a}i a_{i-1}b,\qquad
 a\circ b=\sum_{i\ge0}\binom{\wt a}i a_{i-2}b .
\]
Zhu's algebra $A(V)$ is the quotient by the span of the circle products, with multiplication induced by $*$. The leading terms for the weight filtration give a surjection $R_V\to\operatorname{gr} A(V)$. Hence $A(V)$ is finite dimensional and Zhu's correspondence gives a finite list of simples.

\begin{lemma}\label[lemma]{lem:poltr}
Let $V$ be a $C_2$-cofinite VOA of CFT type, with simple modules of lowest weights $h_i$ and characters $\chi_i$. The span of all $\chi_i(\gamma\tau)$ with $\gamma\in\SL$ has dimension at most $\dim R_V$. The numbers $c,h_i$ are rational. Moreover
\begin{equation}\label{eq:poltr}
            \chi_i(\gamma\tau)=\sum_{j=1}^r P_{ij,\gamma}(\tau)\chi_j(\tau)
                    \qquad(P_{ij,\gamma}\in\C[\tau]).
\end{equation}
\end{lemma}

\begin{proof}
The last two conclusions are the scalar trace results stated in \cite[Theorem 5.8, Proposition 5.9 and Corollary 5.10]{Miy}. To include finite-dimensional simple modules, we prove rationality directly and use Huang's modular invariance theorem for \eqref{eq:poltr}. The introduction to \cite{HLog} discusses the extra condition in the earlier pseudo-trace argument.

\emph{Dimension.}
Write $Y[a,x]=Y(e^{xL(0)}a,e^x-1)=\sum_{n\in\Z}a[n]x^{-n-1}$ for Zhu's square-bracket fields. Their conformal vector is $\omega-(c/24)\vac$.
Use the space of one-point functions of \cite[Definition 5.1]{Miy}, equivalently that of \cite[Section 5]{DLM} for the two identity automorphisms. In (C3) and (C4) we use the Eisenstein series in those references, with constant term $-B_{2j}/(2j)!$ in weight $2j$. The space is stable under the modular action and contains the ordinary traces \cite[Theorems 5.4 and 8.1]{DLM}.

For $S$ in this space the functions $S(v,\tau)$ on homogeneous lifts of a basis of $R_V$ determine all the others by linear combinations over $\C[E_4,E_6]$. Indeed the relation in condition (C3) with first term $a[-2]b$ has highest ordinary weight term $a_{-2}b$ for homogeneous $a,b$. All other terms have smaller weight, so induction applies.

Condition (C4) now gives a first-order linear differential system for the functions on the lifts, with coefficients holomorphic on $\HH$ and at $q=0$ when the derivative is $q\,d/dq$. By uniqueness for this system, evaluation on the lifts at any one point of $\HH$ embeds the space of one-point functions into $\C^{\dim R_V}$. The linear map $S\mapsto S(\vac,\cdot)$ on this space has all modular translates of the characters in its image, giving the dimension bound. Every translate has an expansion in finitely many powers $q^\lambda$ times convergent power series with polynomial dependence on $\log q$ by regular singularity, cf.\ \cite[Theorem 6.5]{DLM}.

\emph{Rationality.}
We use the conjugation argument of \cite[proof of Theorem 11.3]{DLM}. Fix $\lambda=h_i-c/24$ and $\sigma\in\Aut(\C)$. Conjugate the structure coefficients of $V$ and $M^i$ in homogeneous bases. This preserves the algebraic identities, the dimensions by level and $C_2$-cofiniteness. Let $f$ and $g$ denote the original and conjugate characters, respectively, evaluated at $-1/\tau$. Since their series have the same coefficients by level,
\[
              g(\tau)=e^{a/\tau} f(\tau),\qquad
              a=-2\pi i(\sigma\lambda-\lambda).
\]
By the dimension bound applied to the two VOAs, the integral translates of $f$ and $g$ span a finite-dimensional space. A basis generates a field of meromorphic functions of finite transcendence degree over $\C$. This field contains all the ratios
\[
            \frac{g(\tau+n)}{f(\tau+n)}=e^{a/(\tau+n)}
                                  \qquad(n\in\Z).
\]
For $a\ne0$ these functions are algebraically independent. Indeed choose a polynomial relation involving as few of them as possible. For one index $n$ write it as a polynomial in $e^{a/(\tau+n)}$. Its leading coefficient is not identically zero by minimality. All coefficients are holomorphic near $-n$ since the other exponentials have their singularities elsewhere. Continue the identity off the finitely many exceptional points and set $\tau=-n+a/t$ for real $t\to+\infty$. Dividing by the highest power of $e^t$ makes the leading coefficient $O(e^{-t})$, impossible for a nonzero holomorphic germ.

Thus $\sigma\lambda=\lambda$ for every $\sigma$, so $\lambda\in\Q$. Applying this first to the simple quotient of $V$, of lowest weight zero, gives $c\in\Q$ and hence $h_i\in\Q$ for every $i$.

\emph{Polynomial coefficients.}
To see \eqref{eq:poltr}, apply \cite[Theorem 5.5]{HLog} with a single insertion from $V$. Its hypotheses here are $C_2$-cofiniteness and the absence of negative weights in $V$. Specialize the insertion to $\vac$, which has weight zero and is fixed by the geometric change of coordinates. The translates are sums of shifted pseudo-traces over grading-restricted generalized modules $W$. Each $W$ carries a commuting right action of a finite-dimensional algebra $P$ and is projective as a right $P$-module. An intertwining operator with first input in $V$, evaluated on $\vac$, gives a constant $V$-endomorphism $A$ by the derivative and commutator identities. It is $P$-linear by compatibility. Writing $N$ for the nilpotent part of $L(0)$ on $W$, the operators traced on $W_{[\mu]}$ after removing $q^{\mu-c/24}$ are
\[
                       A\exp(2\pi i\tau N).
\]
Here $N$ commutes with the $V$-action by the grading rule and is nilpotent by finite length. We explain why each such pseudo-trace has the polynomial form claimed.

The category of grading-restricted generalized modules is finite abelian \cite[Theorem 3.24 and Proposition 4.1]{HProj}. Let $P_j$ be the projective cover of $M^j$. As a functor to finite-dimensional vector spaces the generalized weight space admits a natural isomorphism, depending on the lifts below,
\begin{equation}\label{eq:weightfun}
              W_{[\mu]}\simeq\bigoplus_j
           \operatorname{Hom}_V(P_j,W)^{\oplus\dim M^j_\mu}.
\end{equation}
Here is a direct construction. For each $j$ lift a basis of $M^j_\mu$ to vectors $u_{j,l}\in(P_j)_{[\mu]}$, using exactness of the generalized weight space functor. Map the right side of \eqref{eq:weightfun} to the left by
\[
                 (f_{j,l})_{j,l}\longmapsto\sum_{j,l} f_{j,l}(u_{j,l}).
\]
On a simple $M^k$ this is the chosen basis isomorphism, since the only maps from the covers are multiples of $P_k\to M^k$. Both functors are exact by the weight decomposition and projectivity of the $P_j$. Induction on length gives the isomorphism for all $W$.

By naturality, \eqref{eq:weightfun} respects $P,A,N$, acting by postcomposition on the right. Each $\operatorname{Hom}_V(P_j,W)$ is projective over $P$, since for $\mu=h_j$ it is a direct summand of $W_{[\mu]}$, itself a direct summand of $W$ as a right $P$-module. The pseudo-trace for a symmetric form on $P$ is invariant under isomorphism and additive on block sums by its projective coordinate formula \cite[Section 2.1]{HLog}. Thus the coefficient is a sum of $\dim M^j_\mu$ times polynomials independent of $\mu$. Summing gives \eqref{eq:poltr}.
\end{proof}

\begin{proposition}\label[proposition]{prop:hd}
Let $V$ be a $C_2$-cofinite VOA of CFT type, possibly nonsimple, with $\dim R_V\le D$ for a positive integer $D$. Let $h_{\min},h_{\max}$ be the extreme lowest weights of its simple modules. Then
\begin{equation}\label{eq:hd}
 h_{\min}\le0\le h_{\max},\qquad
 h_{\max}-h_{\min}\le
 \frac{D(D-1)}{12}+\frac{D(c-24h_{\min})}{24}
 \le\frac{5D(D-1)}{48}.
\end{equation}
\end{proposition}

\begin{proof}
We first prove $0\le c-24h_{\min}\le(D-1)/2$, using \cref{lem:poltr} and the argument of \cite[Corollary 5.11]{Miy} for the upper bound. Nonnegativity follows since otherwise \eqref{eq:poltr} for inversion would make every $\chi_i(iy)$ tend to zero as $y\downarrow0$. The lowest term of $\chi_i(iy)$ alone tends to the positive integer $\dim M^i_{h_i}$. In at least one $\chi_i(-1/\tau)$ the coefficient polynomial of $q^{h_{\min}-c/24}$ is nonzero. Otherwise a second inversion using \eqref{eq:poltr} would make this term disappear from every $\chi_j$, since powers of $\tau$ cannot offset exponential decay along the imaginary axis. Consequently for this $i$,
\begin{equation}\label{eq:minasym}
 \lim_{t\downarrow0}t\log F_{M^i}(t)=\frac{\pi^2}{6}(c-24h_{\min}),\qquad
 F_{M^i}(t)=\tr_{M^i}e^{-t(L(0)-h_i)} .
\end{equation}
By \eqref{eq:twprod} and $1+(D-1)x\le(1+x)^{D-1}$ for $x\ge0$, the limit is at most $(D-1)\int_0^\infty\log(1+e^{-x})\,dx=(D-1)\pi^2/12$. The spanning proof of \eqref{eq:twprod} uses only $C_2$-cofiniteness.

Take a basis of the span in \cref{lem:poltr} containing the ordinary character of a module of lowest weight $h_{\max}$. Its size $m$ is at most $D$. Use \eqref{eq:cusporders} in weight zero, allowing the polynomial coefficients in \eqref{eq:poltr}. The other $m-1$ basis functions have orders at least $h_{\min}-c/24$, so
\[
   h_{\max}-h_{\min}+m(h_{\min}-c/24)\le m(m-1)/12 .
\]
Substitution gives \eqref{eq:hd}.
\end{proof}

\begin{corollary}\label[corollary]{cor:logD}
For a nontrivial $C_2$-cofinite VOA $V$ of CFT type and central charge $c$, with $D=\dim R_V$ and minimum conformal weight $h_{\min}$ among simple modules,
\[
 c-24h_{\min}
 \le \frac6{\pi^2}\int_0^\infty\log(1+(D-1)e^{-x})\,dx
 <1+\frac{3}{\pi^2}\log^2(D-1).
\]
\end{corollary}

\begin{proof}
We use the argument of \cite[Proposition 15]{GN}, where the product \cite[(41)]{GN} gives the bound $(D-1)/2$. Here $D\ge2$, since the first positive weight of $V$ survives in $R_V$. Use the module in \eqref{eq:minasym}. On the right of \eqref{eq:twprod} the corresponding limit is the displayed integral by Riemann summation. For $a=\log(D-1)$ the integral equals
\[
 \frac{a^2}2+\int_0^a\log(1+e^{-x})\,dx+\int_0^\infty\log(1+e^{-x})\,dx
 <\frac{a^2}2+\frac{\pi^2}6,
\]
since the last integral is $\sum_{m\ge1}(-1)^{m-1}/m^2=\pi^2/12$.
\end{proof}

\subsection{Equivalent boundedness conditions}

We can now express the two numerical bounds by one dimension bound.

\begin{corollary}\label[corollary]{cor:bounded}
For a family of strongly rational VOAs, the following conditions are equivalent.
\begin{enumerate}
\item The family contains only finitely many isomorphism classes.
\item The central charges are bounded above and the ranks are bounded.
\item The dimensions of the $C_2$-algebras are bounded.
\end{enumerate}
\end{corollary}

\begin{proof}
The first condition implies the third by $C_2$-cofiniteness. The third implies the second since
\[
 \rank\operatorname{Rep}(V)\le\dim A(V)\le\dim R_V,
 \qquad c\le c-24h_{\min}.
\]
Indeed the first inequality follows from Zhu's correspondence, the second from the weight filtration used above, and \cref{cor:logD} bounds the last expression for nontrivial $V$.

The second condition implies the first by \cref{thm:rankintro}.
\end{proof}

\subsection{The first possible weight after a gap}\label{sec:firstgap}

We use the following observation twice. If $W$ is a $C_2$-cofinite conformal subalgebra that agrees with $V$ for many initial weights, then the first new weight in $V/W$ is a lowest weight for $W$. Thus \cref{prop:hd} bounds how long we must wait for a new state. The key is to choose $W$ so that the observed gap alone proves its $C_2$-cofiniteness.

We record a mode ordering argument for use both here and in finite presentations. A negative string uses strictly negative mode indices, and may be empty. The letters strongly generate a vertex algebra if their negative strings on the vacuum span it.

\begin{lemma}\label[lemma]{lem:negativewords}
\leavevmode
\begin{enumerate}
\item In a VOA $V$ of CFT type, suppose the classes of homogeneous letters of positive weight generate $R_V$ as an algebra through weight $m$. Their negative strings on the vacuum span $V$ through weight $m$.
\item In any vertex algebra, assign the letters positive integral or half-integral weights. Suppose each singular product $a_j b$, $j\ge0$, is a sum of negative strings on the vacuum of total letter weight strictly less than $\wt a+\wt b$. Then the subalgebra generated by the letters is spanned by their negative strings. On any weak module one may also order the modes in a word with all modes of negative degree on the right, using the assigned degrees.
\end{enumerate}
\end{lemma}

\begin{proof}
The iterate identity
\begin{equation}\label{eq:iterate}
 (d_p u)_l x
   =\sum_{j\ge0}(-1)^j\binom pj
       \big(d_{p-j}u_{l+j}x-(-1)^p u_{p+l-j}d_jx\big)
\end{equation}
expands modes of words into strings on each vector, with sums finite by truncation. In \textup{(1)} apply the sorting argument before \cref{lem:gaps} to $v=v_{-1}\vac$ with $\wt v\le m$. Move nonnegative modes to the right, where they kill the vacuum.

In \textup{(2)} sort the letter modes directly. Each exchange reduces the number of inversions. For the commutator terms expand the singular products by hypothesis and use \eqref{eq:iterate}. Their total letter weight drops by at least $1/2$, so induction on it permits either ordering.
\end{proof}

For each integer $D\ge1$ put
\begin{equation}\label{eq:BD}
\begin{aligned}
 H_D&=\left\lceil 5D(D-1)/48\right\rceil,\qquad
 b_D=\max(2,\lceil H_D/2\rceil),\\
 B_D&=\min\left\{2^{D-1},\ \lfloor 4(1.565)^D\rfloor\right\}.
\end{aligned}
\end{equation}
Here $2D\le B_{D+1}\le 2B_D$ and $H_D\le2B_D$. Indeed for the upper comparison use $(2-1.565)\,4(1.565)^D>2$ to allow for rounding. For the lower comparisons check $D\le6$ directly and then use consecutive ratios.

\emph{What a gap gives before any numerical estimate.}
Let $V$ be of CFT type and $2\le b\le L$. Suppose the weights at most $b$ generate $R_V$ through weight $L$ and that $(R_V)_n=0$ for $L<n\le M=L+b$. Let $W$ be the subalgebra generated by $V_{\le b}$. Use homogeneous bases of the positive weights through $b$ as letters. Their images generate $R_V$ through weight $L$ by hypothesis and through weight $M$ by the gap assumption. Hence their negative strings span $V$ through $M$ by \cref{lem:negativewords}\textup{(1)}. Since $M\ge2b$, this includes all singular products of letters. Part~\textup{(2)} of that lemma now gives strong generation of $W$. It agrees with $V$ through $M$, hence so do $C_2$ and its quotient. In a monomial in $R_W$ the first partial product of weight greater than $L$ has weight at most $L+b$ and therefore vanishes. Thus $R_W=(R_V)_{\le L}$.

If $W\ne V$, the first weight $s$ in $V/W$ is also the first weight above $L$ in $R_V$. Indeed $s>M$ and $C_2(V)_s=C_2(W)_s=W_s$, since both inputs to a product of index $-2$ have lower weight. The algebra $W$ contains $\omega$ and is $C_2$-cofinite by the preceding paragraph. Thus $s$ is the lowest weight of a simple $W$-module, by taking a simple quotient of the nonzero $A(W)$-module at weight $s$ and applying \cite[Theorem 2]{DZ}. In particular $s\le H_{\dim R_W}$ by \cref{prop:hd}.

\emph{The elementary doubling estimate.}
For a nontrivial $V$, let $r_1=0,r_2,r_3,\ldots$ be the weights of a homogeneous basis of $R_V$ in nondecreasing order with multiplicities. We use only entries that exist. We have $r_2\le2$, since either $V_1\ne0$ or $\omega$ survives in weight two. We claim
\begin{equation}\label{eq:jumpdouble}
                   r_{j+1}\le\max(2r_j,4,H_j)\quad(j\ge2).
\end{equation}
Take $b=L=\max(2,r_j)$. If $r_{j+1}>2L$, the gap above holds, $\dim R_W=j$, and $r_{j+1}$ is the first weight in $V/W$. Thus $r_{j+1}\le H_j$. This proves \eqref{eq:jumpdouble} and gives $r_j\le2^{j-1}$ by induction since $H_j\le2^j$. This estimate is the starting point for the independent refinement in \cref{app:sharpsteps}.

\begin{theorem}\label{lem:spread}
A VOA $V$ of CFT type is $C_2$-cofinite if and only if for some integer $L\ge2$,
\begin{equation}\label{eq:finitegap}
                        (R_V)_n=0\qquad(L<n\le2L).
\end{equation}
More generally, let $b,L$ be integers with $2\le b\le L$ and put $M=L+b$. Suppose that through weight $L$ the algebra $R_V$ is generated by its subspace of weights at most $b$, and that $(R_V)_n=0$ for $L<n\le M$. Put $d=\dim(R_V)_{\le L}$.
\begin{enumerate}
\item The subalgebra $W$ generated by $V_{\le b}$ is strongly generated by $V_{\le b}$, and $W=V$ through weight $M$. We have $R_W=(R_V)_{\le L}$ via the inclusion, with no higher weights.
\item From the products through $M$ one can form a $d$ by $d$ matrix $Z$ as below. Write
\begin{equation}\label{eq:resonantset}
 S=\{j\in\Z\mid M<j\le H_d,\ \det(jI-Z)=0\}.
\end{equation}
The length of $V/W$ as a $W$-module is at most $\sum_{j\in S}\dim(V_j/W_j)$. In particular $V=W$ if and only if $(R_V)_j=0$ for all $j\in S$. Moreover
\begin{align*}
 \dim R_V&\le d+d^{L+1}\sum_{j\in S}\dim(V_j/W_j),\\
 \{n>L\mid(R_V)_n\ne0\}
       &\subseteq\bigcup_{j\in S}\left[j,j+\tbinom{L+1}2\right].
\end{align*}
\end{enumerate}
In particular, under \eqref{eq:finitegap} with $\dim(R_V)_{\le L}\le D$ and $L\ge b_D$ we have $V=W$ for $b=L$, so $(R_V)_n=0$ for $n>L$. Independently of any gap assumption, for every VOA $V$ of CFT type and integer $D\ge1$,
\begin{equation}\label{eq:dimensiontest}
          \dim R_V\le D\quad\Longleftrightarrow\quad
                   \dim(R_V)_{\le B_{D+1}}\le D .
\end{equation}
If these equivalent bounds hold, $(R_V)_n=0$ for $n>B_D$.
\end{theorem}

\begin{proof}
\emph{The gap and the possible first weights.}
Part~\textup{(1)} and the assertion concerning the first weight of $V/W$ were proved before \eqref{eq:jumpdouble}. We now locate all possible first weights of its subquotients.

Choose homogeneous lifts $x_1,\ldots,x_d$ of a basis of $R_W$. Reduce $\omega*x_i$ in Zhu's product modulo circle products to a linear combination $\sum_j Z_{ji}x_j$. This uses only weights through $L+2\le M$. Indeed at each weight one reduces modulo $C_2$ and replaces $a_{-2}u$ by $a\circ u$ up to lower weights. The map $\C^d\to A(W)$ taking the standard basis to the classes of the $x_i$ is onto and intertwines $Z$ with multiplication by $[\omega]$. The reduction need not be unique. For every choice of $Z$ its spectrum contains that of multiplication by $[\omega]$ on $A(W)$, which is all that is needed.

Since $\omega\in W$, every nonzero $W$-subquotient of $V/W$ has a first weight $j>M$. Its space of weight $j$ is an $A(W)$-module with $[\omega]$ acting by $j$, as in \cite[Theorem 2]{DZ}. A simple factor gives a simple $W$-module of lowest weight $j$. Thus $j\le H_d$ by \cref{prop:hd} and $j$ is an eigenvalue of $Z$, since the characteristic polynomial annihilates $[\omega]$. The integer $\sum_{j\in S}\dim X_j$ is therefore positive for every nonzero subquotient $X$ and additive on short exact sequences. It bounds the length, without any semisimplicity assumption on $W$. If $V/W\ne0$, its first weight $j$ is in $S$ and $(R_V)_j\ne0$ by the gap argument. The converse follows from \textup{(1)}.

Taking the quotient of a $W$-module by the span of the $a_{-2}u$ for $a\in W$ is right exact in each weight. On a simple factor of $V/W$ with first weight $j$, the quotient has dimension at most $d^{L+1}$ and is supported in $[j,j+\binom{L+1}2]$ by \cref{lem:cn} with $n=2$. On $W$ it is $R_W$ and on $V$ it surjects onto $R_V$. This proves \textup{(2)} and sufficiency of the gap. Necessity follows from finite dimensionality. When $b=L\ge b_D$ and $d\le D$, we have $M\ge H_d$, so $S$ is empty.

\emph{The sharper dimension test.}
For nontrivial $V$ the estimate $r_j\le2^{j-1}$ above already gives the test through weight $2^D$. For the smaller cutoff, \cref{prop:sharpsteps} starts from \eqref{eq:jumpdouble} and proves $r_j\le4(1.565)^j$. Hence $r_j\le B_j$. If $\dim R_V>D$, the $(D+1)$st vector occurs by weight $B_{D+1}$. Otherwise all weights are at most $B_D$. The vacuum algebra satisfies both assertions directly.
\end{proof}

For the test through weight $2^D$ one can replace the pseudo-trace argument by one using only ordinary one-point functions, as explained in \cref{rem:alternative}.

\begin{proof}[Proof of \cref{thm:rankc2} independent of rigidity]
Fix a category and character vector as in \cref{lem:recoverall}. On the set $X'$ of realized tables consider
\[
        X'_D=\{x\in X'\mid \dim R_{V(x)}\le D\},\qquad D=1,2,\ldots .
\]
These are open in $X'$. Indeed, by \eqref{eq:jumpdouble} it suffices to count the quotient through weight $2^D$. In that finite range its dimension is the corank of the direct sum of the $(-2)$-product maps, which are regular by \cref{lem:recoverall}. This argument does not require the smaller cutoff of Appendix~\ref{app:sharpsteps}.

Every realized VOA is $C_2$-cofinite. Thus the increasing open sets $X'_D$ cover $X'$ and must stabilize since $X'$ is Noetherian. We obtain a bound on the dimension, hence also on the top weight by \eqref{eq:jumpdouble}. Take maxima over the finitely many choices of category and character vector. Apply \cref{lem:cn} with these bounds for all twists. In the untwisted case \cref{thm:characters} bounds the dimensions through the resulting level, so only finitely many Hilbert series occur.
\end{proof}

\section{Finiteness for regular VOAs of CFT type}\label{sec:regular}

We now drop self-contragredience. Recall that a VOA is regular if every weak module is a direct sum of irreducible ordinary modules. For a VOA of CFT type this is equivalent to rationality and $C_2$-cofiniteness \cite[Theorem 4.5]{ABD}, \cite[Proposition 2.14]{SY}. Simplicity follows by decomposing the adjoint module, as in \cref{rem:tw}. In this section $r(V)$ denotes the number of simple modules and
\[
                   c_{\rm eff}(V)=c(V)-24\min_M h_M
\]
uses their lowest conformal weights. These numbers are rational by \cref{lem:poltr}.

\begin{theorem}\label{thm:regular}
For a family of regular VOAs of CFT type the following conditions are equivalent.
\begin{enumerate}
\item There are only finitely many isomorphism classes in the family.
\item Both $c_{\rm eff}(V)$ and $r(V)$ are bounded above.
\item The dimensions of $V/C_2(V)$ are bounded.
\end{enumerate}
\end{theorem}

We first explain how to recover the original conformal vector when the effective central charge and the rank are bounded.

\subsection{A change of conformal vector}

Let $V$ be regular of CFT type, with conformal vector $\omega$ and translation $T$. Choose $a\in V_1$ such that
\[
                   2a_1 x=L(1)x\qquad(x\in V_1).
\]
The existence of such an $a$ follows from Wang and Yang \cite[Proposition 6.6]{WY} as in Sun and Yang \cite[Proposition 3.2]{SY}. Put
\begin{equation}\label{eq:correction}
 \Omega=\omega+Ta,\qquad H=\Omega_1=L(0)-a_0,\qquad
 \sigma=e^{2\pi i a_0},\qquad U=V^\sigma .
\end{equation}
We use \cite[Theorem 3.9 and Corollary 3.10]{SY}. The operator $a_0$ is semisimple on $V$ with spectrum in $\tfrac12\Z$, and $\sigma$ is a VOA automorphism of order at most two. The pair $(U,\Omega)$ is strongly rational. The $H$-weights on $V$ are nonnegative half-integers with finite multiplicities. Only the vacuum line has weight zero, and $n-2q\ge1$ on a simultaneous eigenspace of $(L(0),a_0)$ with $n>0$ and eigenvalues $(n,q)$. Thus $n-q\ge(n+1)/2\ge1$, and
\begin{equation}\label{eq:newone}
                 U_1^\Omega=\ker(H-1)=V_1\cap\ker a_0 .
\end{equation}
In particular $a\in U_1^\Omega$, and $\Omega_0=T$. Throughout this section the conformal vector of $U$ is $\Omega$ unless indicated otherwise.

\begin{proposition}\label[proposition]{prop:regreduction}
With the hypotheses and notation of \eqref{eq:correction}, one has
\[
             c_{\rm eff}(U)=c_{\rm eff}(V),\qquad
             r(U)=(\ord\sigma)^2 r(V).
\]
If $\sigma\ne1$, then $V=U\oplus J$ where $J$ is an order-two simple current of $U$ with weights in $\tfrac12+\Z$. In either case $\omega+2Ta$ is also a conformal vector of CFT type on $V$. Its grading has the same multiplicities as the original one.
\end{proposition}

\begin{proof}
\emph{The product of two vectors in the other eigenspace.}
Suppose $\sigma\ne1$. By \cite[Theorem 4.4]{DMG} its $(-1)$-eigenspace $J$ is irreducible for the fixed-point algebra. Irreducibility concerns the modes and is unchanged on replacing $\omega$ by $\Omega$. It is ordinary by the properties of $H$, with half-odd-integral weights. We regard $V$ with $\Omega$ as a half-integrally graded vertex algebra with the usual, unsigned locality. Its products give an associative commutative algebra in $\operatorname{Rep}(U)$ by \cite[Theorem 3.13]{CKL}, taking all parities even. Indeed $\Omega_0=T$ gives the derivative identity, all powers in the products are integral, and the twist on the extension squares to the identity.

The product gives a nonzero morphism $m:J\boxtimes J\to U$, since otherwise $J$ would be an ideal of $V$. Thus $J$ is self-dual and $m$ can be used as evaluation. Suppress the associator and unit maps. Associativity on three copies of $J$ gives
\[
                      m\boxtimes\id_J=\id_J\boxtimes m .
\]
Tensor this equality on the right by $\id_J$ and precompose with $\id_{J\boxtimes J}\boxtimes b$, where $b:U\to J\boxtimes J$ is the corresponding coevaluation. The two sides give $bm$ and $\id_{J\boxtimes J}$ by the duality identity. Hence $J\boxtimes J\simeq U$.

\emph{Counting the simple modules.}
Continue to assume $\sigma\ne1$. For every simple $U$-module $X$, the spectrum of $a_0$ is in one coset of $\Z$. In fact an eigenvector on the lowest space generates $X$, and modes of $U$ change its eigenvalue by integers. In particular $a_0$ acts semisimply. The commutator with an intertwining operator is
\[
           [a_0,\mathcal Y(j,z)]=\mathcal Y(a_0 j,z).
\]
Consequently the coset for $J\boxtimes X$ differs from that for $X$ by $1/2$. Tensoring by $J$ permutes the simples without fixed points.

Let $\mu_X$ be the scalar of double braiding on $J\boxtimes X$. By the hexagon identities $\mu_X^2=1$, and $\mu_{J\boxtimes X}=\mu_X$ since the double braiding of $J$ with itself is trivial. The eigenvalues of the fusion matrix $N_J$ are $S_{JX}/S_{0X}=\dim_{\mathcal C}(J)\mu_X$, by the Verlinde and ribbon trace formulas, with $\mathcal C=\operatorname{Rep}(U)$. Here $\dim_{\mathcal C}(J)=\pm1$. As $\tr N_J=0$, exactly half the labels have $\mu_X=1$.

To count modules, use the local module correspondence \cite[Theorems 3.14--3.15]{CKL} for $A=U\oplus J$. A simple $V$-module $M$ belongs to the required category on restriction. Indeed it is a sum of simple $U$-modules by regularity for $\Omega$. Each multiplicity is finite because $\omega\in U$. For a constituent $X$ choose a nonzero eigenvector $x$ of $\omega_1$ in $X$. Such a vector exists since $\omega_1$ is diagonalizable on $M$ and preserves $X$. Evaluation at $x$ embeds $\operatorname{Hom}_U(X,M)$ into a single finite-dimensional weight space of $M$, since $x$ generates $X$. Conversely a local module has integral powers and is a weak module for the original $V$, hence ordinary if simple.

For clarity, the free $A$-module on $X$ has underlying object
\[
                          X\oplus(J\boxtimes X).
\]
It is simple since the summands are inequivalent and the $J$-action interchanges them by isomorphisms. It is local exactly for $\mu_X=1$. Every simple local module is obtained this way, since any constituent $X$ gives a nonzero map from the free module by adjunction. The image is all of the local module by simplicity, and the source was just shown to be simple. Thus each two-element orbit in the local half gives precisely one simple module, as in \cite[Proposition 4.5]{CKM}. This proves $r(U)=4r(V)$. For $\sigma=1$ the weak modules are unchanged and both VOAs are regular, so $r(U)=r(V)$.

\emph{Comparing the growth of the characters.}
We will use the leading coefficient as well as the exponential rate. For a regular VOA $A$ of CFT type write $S_A$ for inversion on its complete one-point functions and $p_M=\dim M_{h_{\min}(A)}$ for each simple module $M$. Then
\begin{equation}\label{eq:effgrowth}
  \lim_{t\downarrow0}e^{-\pi^2 c_{\rm eff}(A)/(6t)}
           \chi_M(it/(2\pi))=(S_Ap)_M>0 .
\end{equation}
Indeed, inversion gives the equality as in \eqref{eq:sasym}, using \cite[Corollary 1.3]{WY} for modular invariance. At least one limit is nonzero since $S_A$ is invertible and $p\ne0$. By \cite[Corollary 7.4]{Shen} the ratio of any two simple characters on this axis has a finite strictly positive limit. Thus all the limits in \eqref{eq:effgrowth} are positive.

Write $a_1a=\kappa\vac$. Relative to $\Omega$ the state $a$ is primary of weight one. Since $\omega=\Omega-Ta$, one has $c(V)=c(U)-12\kappa$, so $\kappa$ is rational. Li's operator \cite[(2.4) and Proposition 2.1]{LiPseudo} on $U$ is
\[
          \Delta(a,z)=z^{a_0}
             \exp\!\left(\sum_{m\ge1}\frac{(-1)^{m-1}}m a_m z^{-m}\right).
\]
The integral spectrum on $U$ gives untwisted modules. On each of the summands $X=U,J$ that occurs in $V$, replacing $Y_X(u,z)$ by $Y_X(\Delta(a,z)u,z)$ gives a simple $U$-module, since the inverse replacement uses $-a$. It is ordinary by regularity. As
\[
         \Delta(a,z)\Omega=\Omega+z^{-1}a+\tfrac12\kappa z^{-2}\vac ,
\]
the character of the resulting module is
\[
    \tr_X q^{H+a_0+\kappa/2-c(U)/24}
       =\tr_X q^{L(0)-c(V)/24}.
\]
Summing over the summands present gives the vacuum character $\chi_V$. By \eqref{eq:effgrowth} the exponential rate on the left is $\pi^2 c_{\rm eff}(U)/6$, with no cancellation, and that on the right is $\pi^2 c_{\rm eff}(V)/6$.

Finally the conformal shift $\Omega+Ta$ has grading $H-a_0$. Both $U$ and, when present, $J$ are self-contragredient as $U$-modules. In the contragredient pairing $H$ is self-adjoint and $a_0$ is skew-adjoint. Thus $H-a_0$ and $H+a_0=L(0)$ have the same multiplicities, already on each $H$-eigenspace. This proves the CFT assertion. The Virasoro relations for both shifts follow from $[\Omega_{i+1},a_j]=-j a_{i+j}$ and $[a_i,a_j]=i\kappa\delta_{i+j,0}$.
\end{proof}

\begin{proof}[\hypertarget{proof-regular}{Proof} of \cref{thm:regular}]
Condition \textup{(1)} implies \textup{(3)}. Conversely, under \textup{(3)}, Zhu's correspondence and $\dim A(V)\le\dim R_V$ bound $r(V)$, and \cref{cor:logD} bounds $c_{\rm eff}(V)$, treating the vacuum algebra separately. This gives \textup{(2)}.

Under \textup{(2)}, \cref{prop:regreduction} bounds $r(U)$ and $c(U)\le c_{\rm eff}(V)$. By \cref{thm:rankintro} only finitely many $(U,\Omega)$ occur. Fix one of them. If $J$ is present, there are finitely many choices for it. The $U$-module structure and skew symmetry fix both mixed products. The remaining product belongs to the one-dimensional intertwining space of type $\binom{U}{J\,J}$, and rescaling $J$ absorbs any nonzero scalar. This determines the vertex algebra with its specified $\Omega$ up to finitely many choices.

It remains to recover $\omega=\Omega-Ta$. The shifted simple $U$-module $U^{(a)}$ in the proof of \cref{prop:regreduction} has grading $L(0)+\kappa/2$ on $U$. Its lowest space is therefore the vacuum line. For $x\in U_1^\Omega$, we have $a_0x=0$ by \eqref{eq:newone}. Thus $\Delta(a,z)x=x+z^{-1}a_1x$ and the action of $x_0$ on this line gives $a_1x$ in vacuum coordinates. The bilinear form $(u,x)\mapsto u_1x$ on $U_1^\Omega$, with $\C\vac$ identified with $\C$, is nondegenerate by invariance of the form of $U$. The functional just obtained therefore determines $a$ uniquely. There are only finitely many choices for this functional, one for each possible isomorphism class of $U^{(a)}$. This proves \textup{(1)}.
\end{proof}

\section{Finite presentations and extensions of modules}\label{sec:algebraic}

\subsection{Tensor factors}

\begin{lemma}\label[lemma]{lem:tensorregular}
Let $U$ be regular of CFT type and $E$ a VOA of CFT type. Then $U\otimes E$ is regular if and only if $E$ is regular. If $U\otimes E$ is strongly rational, so are both factors.
\end{lemma}

\begin{proof}
Indeed any weak module for the tensor product decomposes over $U$ as $\bigoplus_i U^i\otimes N_i$, with $U^i$ simple. The commuting $E$-action makes each $N_i$ a weak $E$-module, with lower truncation checked by evaluation on one nonzero vector of $U^i$. If $E$ is regular, decomposing the $N_i$ proves regularity of the product, as in \cite[Theorem 2.7]{McMirror}. Conversely decompose $U\otimes N$ for a weak $E$-module $N$ into simple ordinary modules of the product. On restriction to $U$, every summand is isotypic of type $U$, since $U\otimes N$ is. Hence the summand is $U\otimes N'$ with $N'$ its multiplicity space. A proper nonzero $E$-submodule of $N'$ would give a proper nonzero submodule of the summand. The space $N'$ is ordinary by restriction to $\vac\otimes N'$. Taking the $U$-multiplicity spaces gives the required decomposition of $N$.

In the last assertion both factors are simple by regularity. The invariant form on the tensor product normalized at the vacuum restricts to a nonzero invariant form on each factor, since the Virasoro operators of the other factor of indices $0,1$ kill its vacuum. The radicals are ideals, so these forms are nondegenerate.
\end{proof}

\subsection{A finite presentation without a weight bound}
\begin{proposition}\label[proposition]{prop:finitepresentation}
Every strongly finitely generated VOA $V$ of CFT type for which $[\omega]$ is algebraic in Zhu's algebra $A(V)$ has a finite presentation as a vertex algebra. In particular this holds when $V$ is $C_2$-cofinite.

If $V\ne\C\vac$, choose a finite set $X$ of homogeneous strong generators of positive weights containing $\omega$ with $L(1)X\subseteq\operatorname{span}(X\cup\{\vac\})$. One may use the products $a_j b$ for $a,b\in X$, $0\le j<\wt a+\wt b$, a circle-product expression for one polynomial relation on $[\omega]$, and linear relations among negative words at the positive integer roots of that polynomial.
\end{proposition}

\begin{proof}
By a presentation we mean that assignments of the generators to states of any vertex algebra satisfying the relations extend uniquely to homomorphisms of vertex algebras. The vacuum algebra needs no generators. For any other $V$, take strong generators of positive weight. Adjoin $\omega$ and close the span under $L(1)$, including the vacuum, which requires only finitely many states. Write each singular product as a linear combination of strings of negative modes on the vacuum, using $\omega_0 a=Ta$, $\omega_1 a=h_a a$, and expressing $\omega_2 a$ linearly in the letters and vacuum. Here $h_a$ denotes the weight of a generator $a$.

\emph{Only products with nonnegative output weight are needed.}
For every ordered pair $a,b$ impose the singular products with
\[
                        0\le j<h_a+h_b .
\]
We show that the higher products vanish in any target, even if it has no grading. Induct on $s=h_a+h_b$. By skew symmetry it suffices to prove the vanishing for $h_a\le h_b$, since the reversed product of index $j$ uses only indices at least $j$.

The relations with $\omega$ give
\[
 (2h_a-j-2)a_{j+1}b
   =\omega_2(a_j b)-a_j(\omega_2 b)-(\omega_2 a)_j b .
\]
For $j\ge s-1$ the last two terms vanish by induction, using creation and the vacuum identity for terms of weight zero. The coefficient on the left is at most $h_a-h_b-1<0$. Start at $j=s-1$, where $a_jb$ is prescribed to be a scalar multiple of the vacuum. Thus $a_s b=0$, and the same formula gives all higher vanishings.

\emph{Excluding a kernel by its lowest weight.}
Take a nonzero polynomial $f$ with $f([\omega])=0$ in $A(V)$. Express $f(\omega)$, formed with the Zhu product, as a finite sum of circle products of words. Impose this equality as a relation among words, expanding all Zhu and circle products by their definitions. For each positive integer root $r$ of $f$ impose a basis of the linear relations in $V_r$ among the negative words of weight $r$. These are finite lists since the letter weights are positive.

Given a solution in a vertex algebra $B$, pair each generator of $V$ with its prescribed image in $B$. Let $U$ be the subalgebra of $V\times B$ generated by these pairs. We need only show that the projection $U\to V$ is injective. Its inverse followed by the other projection will give the required homomorphism.

The relations hold in $U$. By \cref{lem:negativewords}\textup{(2)} the negative strings span it. The commutator formula shows that the modes $\omega_0,\omega_1$ of the paired conformal vector give translation and the prescribed weights on these strings. The singular products of $\omega$ give the Virasoro relations. Thus $U$ is a VOA of CFT type with finite-dimensional weight spaces.

Now use the lowest-weight argument of \cite[Theorem 2]{DZ}. A nonzero kernel would have a positive integral lowest weight $r$. Its lowest space is an $A(U)$-module on which $[\omega]$ acts by $r$. The circle relation gives $f([\omega])=0$ in $A(U)$, so $f(r)=0$. But at precisely these weights the imposed linear relations already give $\dim U_r\le\dim V_r$, a contradiction.

In the $C_2$-cofinite case, homogeneous lifts of a basis of $R_V$ give finite strong generation by \cite[Theorem 4.11]{LiFil}. The surjection $R_V\twoheadrightarrow\operatorname{gr} A(V)$ for the weight filtration makes $A(V)$ finite dimensional, so $[\omega]$ is algebraic.
\end{proof}

\subsection{Extensions of the adjoint module}\label{sec:vacext}

We calculate extensions of the adjoint module before treating algebra extensions. Let $M$ be a weak $V$-module, put $T_M=L_M(-1)$, and use the opposite field
\[
 Y^{\rm op}(u,z)a=e^{zT_M}Y_M(a,-z)u
          =\sum_{j\in\Z}(u^{\rm op}_j a)z^{-j-1}
     \qquad(u\in M,\ a\in V).
\]
Write $K(M)=\{u\in M\mid u^{\rm op}_0 V=0\}$. For a module $E$ we have
\begin{equation}\label{eq:vactrans}
                \ker T_E=\{f(\vac)\mid f\in\operatorname{Hom}_V(V,E)\}.
\end{equation}
Indeed if $T_E b=0$, descending from high modes by $[a_{j+1},T_E]=(j+1)a_j$ gives $a_j b=0$ for $j\ge0$. The iterate formula then gives $(a_i v)_{-1}b=a_i v_{-1}b$, so $v\mapsto v_{-1}b$ is a homomorphism. In particular $L_E(0)$ kills $\ker T_E$.

\begin{proposition}\label[proposition]{prop:vacext}
For every VOA $V$ and every weak module $M$ there is a natural isomorphism
\begin{equation}\label{eq:vacext}
 \operatorname{Ext}^1_{\rm weak}(V,M)
       \ \simeq\ K(M)/(T_M M+\ker T_M).
\end{equation}
If $M$ is ordinary, the right side is $(K(M)\cap M_1)/T_M M_0$, where the indices denote conformal weights.
\end{proposition}

\begin{proof}
The denominator is contained in $K(M)$ by translation and \eqref{eq:vactrans}. Given an extension $0\to M\to E\to V\to0$, lift $\vac$ to $b\in E$. Send the extension to the class of $u=T_E b\in M$. It lies in $K(M)$ because
\[
              Y^{\rm op}(T_E b,z)a=\partial_z(e^{zT_E}Y_E(a,-z)b).
\]
The class is independent of the lift and is natural in $M$. Taking the pair of lifts in a pullback and adding their images in the kernel shows additivity for the Baer sum. Also
\[
              (L_M(0)-1)u=T_M L_E(0)b\in T_M M .
\]
Thus if $u\in T_M M+\ker T_M$, its class modulo $T_M M$ is killed by both $L_M(0)$ and $L_M(0)-1$, so $u\in T_M M$. After changing the lift we have $T_E b=0$, giving a splitting by \eqref{eq:vactrans}. This proves injectivity.

For surjectivity fix $u\in K(M)$. Form the split square-zero vertex algebra $B=V\oplus M$ with the products on $V\times M$ and $M\times V$ given by $Y_M$ and $Y^{\rm op}$. This is the formula of \cite[(3.2)]{HuangCoh} with $\Psi=0$. It works for weak modules as well. Indeed creation and translation hold directly, and the Jacobi identity with one module input is the module Jacobi identity, also in the other orders by skew symmetry. Equivalently, for locality of $Y_B(a,x)$ with $Y_B(u,z)$ on $V$, conjugate by $e^{-zT_M}$ and apply weak associativity at $x-z,-z$ with clearing power $(x-z)^l$ for $a_j u=0$ when $j\ge l$. Two module inputs give zero.

We have $u_0=0$ on $B$. Use Li's pseudo-endomorphism construction \cite[Propositions 3.11 and 3.15]{LiPseudo} with
\[
 D(z)=\sum_{j\ge1}\frac{(-1)^{j-1}}{j}z^{-j}u_j,\qquad
 \Delta(z)=1+D(z).
\]
The commutator formula gives $[D(z),Y_B(a,x)]=Y_B(D(z+x)a,x)$, by expanding the derivatives of $\log z$ and using $u_0=0$. Each $D(z)a$ is a polynomial in $z^{-1}$ with coefficients in $M$. Since $M$ is square-zero,
\[
 \Delta(z)Y_B(a,x)b
     =Y_B(\Delta(z+x)a,x)\Delta(z)b,\qquad \Delta(z)\vac=\vac .
\]
Consequently $Y'(a,z)=Y_B(\Delta(z)a,z)$ for $a\in V$ gives a weak $V$-module on $B$, inducing the usual actions on $M$ and $B/M$. To compute the translation of the lift $\vac$, let
\[
        v=\Res_z Y'(\omega,z)\vac
                 =\Res_z e^{zT_M}D(z)\omega .
\]
The choice of $D$ amounts to integrating the polar part of $-Y_B(u,-z)$, which has zero residue. Thus integration by parts and skew symmetry give
\begin{equation}\label{eq:vacparts}
 T_M v=-\Res_z e^{zT_M}D'(z)\omega
       =\Res_z e^{zT_M}Y_B(u,-z)\omega
       =\Res_z Y_M(\omega,z)u=T_M u .
\end{equation}
So $v-u\in\ker T_M$, proving surjectivity. The calculation with $L_M(0)-1$ in the injectivity argument now shows that $L_M(0)$ acts as one on the entire quotient. For ordinary $M$ take its weight-one part, using $\ker T_M\subseteq M_0$.
\end{proof}

\emph{\hypertarget{proof-shiftker}{Changing the translation.}}
We will use the following identity in Appendices~\ref{sec:coeff} and~\ref{sec:nodevanishing}. Let $V$ be regular of CFT type and $M$ any weak module. If $T_*=T_M+N$ with $N$ a $V$-module endomorphism, then
\[
 \left\{u\in M\ \middle|\ \Res_z e^{zT_*}Y_M(a,-z)u=0
                 \text{ for all }a\in V\right\}=T_*M+\ker T_M .
\]
The inclusion from right to left follows by differentiation and \eqref{eq:vactrans}. Conversely, take the highest conformal weight component $u_k$ of a nonzero vector on the left. In $e^{zT_*}=e^{zT_M}e^{zN}$ each use of $N$ in place of $T_M$ lowers the weight shift by one. Thus the term of shift $k-1$ in the residue is exactly $(u_k)^{\rm op}_0 a$ with the original translation. It vanishes for all homogeneous $a$. Regularity makes \eqref{eq:vacext} zero, so $u_k=T_M v+u'$ with $v$ of weight $k-1$ and $u'\in\ker T_M$. Subtract $T_*v+u'$ and repeat. This terminates since the weights are bounded below and lie in finitely many translates of $\Z$.

\begin{lemma}\label[lemma]{lem:injectzero}
Let $V$ be a $C_2$-cofinite VOA of CFT type with a nondegenerate invariant form. The map $V_1\to\End V$, $u\mapsto u_0$, is injective.
\end{lemma}

\begin{proof}
For strongly rational $V$ this is the injectivity assertion in \cite[Theorem 1.1]{Han}. Normalize the form by $(\vac,\vac)=1$, possible since distinct weights are orthogonal. Suppose $u_0=0$. Then $[u_1,Y(a,z)]=Y(u_1a,z)$, so $u_1$ preserves $C_2(V)$. For $b\in V_1$ the operator $b_{-1}$ induces multiplication by the class of $b$ on $R_V$. Since $L(1)V_1=0$, \eqref{eq:contract} gives
\[
                 [u_1,b_{-1}]=(u_1b)_{-1}=-(u,b)\id .
\]
Take the trace on the nonzero finite-dimensional space $R_V$. A commutator has trace zero, so $(u,b)=0$ for all $b\in V_1$. Hence $u=0$.
\end{proof}

\section{First-order deformations and elliptic residues}\label{sec:residues}

We now prove the first-order rigidity theorem used in \cref{lem:commonfiber}. The argument is independent of the finiteness theorems. The proof applies to every strongly rational VOA $V$. Write $T=L(-1)$, $H=L(0)$ and $S=T+H$. In the deformation argument these letters refer to operators on states.

\subsection{The splitting problem}

Put $D=\duals$. By a graded first-order deformation of $V$ we mean a graded vertex algebra over $D$ on $V\otimes D$, with the original vacuum and grading, reducing to $V$. We allow the translation to vary and require no conformal vector on the deformation. Write $B$ for this vertex algebra viewed over $\C$, and $\pi:B\to V$ for reduction. Thus $B_0=D\vac$. We write $H$ also for its grading operator and $T_B$ for its translation, usually written $T$ when the space is clear. There is a canonical linear inclusion $\iota:V\to B$, $a\mapsto\e a$. We let $B$ act on $V$ through $\pi$, writing $Y_V(a,z)$ for $Y_V(\pi a,z)$ when $a\in B$. Then
\begin{equation}\label{eq:squarezero}
 Y_B(a,z)\iota u=\iota Y_V(\pi a,z)u,\qquad
 Y_B(\iota u,z)a=\iota Y_V(u,z)\pi a.
\end{equation}
We also use $B=V$, $\pi=\id$ when no extension is involved. For the splitting problem $V$ is also the module at the fixed insertion.

\begin{theorem}\label{thm:split}
Let $V$ be a strongly rational VOA and $B$ a graded first-order deformation of $V$ over $\duals$. Then the reduction $\pi:B\to V$ has a graded vertex algebra section. Equivalently, the deformation is trivial by a graded change of basis equal to the identity modulo $\e$. If the deformation has a conformal vector lifting $\omega$ and inducing the given grading, the section preserves this vector.
\end{theorem}

In the trivial case $V=\C\vac$ the theorem follows from the vacuum axiom. In the proof we assume $V\ne\C\vac$.

A useful form of the problem is to find a degree-preserving linear map $\delta:B\to V$ such that
\begin{align}
 \delta\iota&=\id,\notag\\
 \delta(a_j b)&=(\delta a)_j\pi b+(\pi a)_j\delta b
                     \qquad(a,b\in B,\ j\ge0).\label{eq:singder}
\end{align}
The section would then be $s(\pi a)=a-\iota\delta a$. The two identities make it well defined and ensure that its image is closed under the singular products. We first show why this suffices. This reduction uses only modes.

Only one value of $\delta$ has to be prescribed. In the presence of the product rule in \eqref{eq:singder}, the first identity there is equivalent to
\begin{equation}\label{eq:vaconly}
               \delta\mathbf e=\vac,\qquad \mathbf e=\iota\vac .
\end{equation}
To see this, recall a consequence of \eqref{eq:contract}. For each nonzero $v\in V_k$, $k>0$, there is a homogeneous $x$ with
\[
                 x_p v=\vac,\qquad p=\wt x+k-1\ge0 .
\]
Indeed choose a vector in $V_k$ pairing nontrivially with $v$ and use any nonzero summand in \eqref{eq:contract}, rescaled. Such a mode kills every weight below $k$.

Now $D_0=\delta\iota-\id$ commutes with all nonnegative modes on $V$ by \eqref{eq:squarezero}, hence with $H$. If $D_0v\ne0$ in positive weight, apply the preceding observation to get $\vac=x_p D_0v=D_0(x_pv)$, contradicting $D_0 V_0=0$.

We will follow $\mathbf e$ through the trace construction in three steps.
\begin{enumerate}
\item \emph{Control the relations.} At the cuspidal cubic, restrictions to higher orders force a certain weak module to vanish. This proves finite generation over the ring of modular forms (\cref{prop:cuspfinite,prop:finiteA}). This gives a common denominator for extending a linear map from the ideal chains (\cref{lem:denominator}).
\item \emph{Specialize the trace.} By \eqref{eq:unitkernel} the chains with moving state $\mathbf e$ generate all ideal chains. Since the field of $\mathbf e$ is scalar, \eqref{eq:Tscalar} gives the coefficient of $E_2/12$ on these generators. If $n$ is the order of the common denominator, extend $q^n$ times the resulting series and take the coefficient of $q^n$ on the lifted nodal kernels (\cref{prop:specialize}).
\item \emph{Recover the map.} Projecting to the two vacuum lines makes translation exact (\cref{lem:vacproj}). Extending this relation to kernels regular at zero gives $\delta$ by \cref{prop:transgress}. At $\mathbf e$ a single residue of $F(w)/w$ gives \eqref{eq:vaconly}.

\end{enumerate}
We prove the module identities at the cusp and the node together in \cref{sec:branches}. For \cref{thm:split} take $M=W=V$ and $\mathcal I=Y$ whenever they occur. In \cref{sec:traces} we need only the vacuum case of \eqref{eq:ptrans} and the extraction map \eqref{eq:extract}. In \cref{sec:connection,sec:nodal-der} it suffices to keep the prescription on $\mathbf e$ through both projections. After \eqref{eq:modecancel} and skew symmetry one can go straight to \cref{sec:finish}. The other insertions will be used in Appendices~\ref{sec:coeff} and~\ref{sec:nodevanishing}.

\subsection{Recovering the vertex algebra from the singular products}\label{sec:split-end}

The kernel of a map satisfying \eqref{eq:singder} gives a section preserving the singular products. For the extension by $V$ we will test the defect of the $(-1)$-product by sending its value to the vacuum line. We include the general target needed for comparison and lifting.

\begin{theorem}\label{lem:section}
Let $V$ be a VOA of CFT type, $B$ a vertex algebra and $s:V\to B$ a linear map satisfying
\begin{equation}\label{eq:singlift}
             (sa)_j sb=s(a_j b)\qquad(a,b\in V,\ j\ge0).
\end{equation}
Assume that $s\vac=\vac_B$ or that $\vac$ is in the span of the products $a_jb$ for $j\ge0$. The latter condition holds for every nontrivial simple $V$. Then $s$ is a vertex algebra homomorphism in each of the following cases.
\begin{enumerate}
\item The map $s$ is surjective.
\item There is a descending sequence of ideals $I^1\supseteq I^2\supseteq\cdots$ of $B$ such that $s$ induces a vertex algebra homomorphism to $B/I^1$ and
\[
 \bigcap_{k\ge1}I^k=0,\qquad
               (I^k)_j I^k\subseteq I^{k+1}
                         \quad(k\ge1,\ j\in\Z).
\]
\end{enumerate}
No compatibility with a grading or with translation is required. In particular, on a nontrivial simple VOA of CFT type the singular products alone determine the underlying vertex algebra.
\end{theorem}

\begin{proof}
\emph{The defect on positive weights.}
Put $R(a,b)=(sa)_{-1}sb-s(a_{-1}b)$. The key identity is
\begin{equation}\label{eq:defect}
       (sx)_p R(a,b)=R(x_p a,b)+R(a,x_p b)\qquad(p\ge0).
\end{equation}
Indeed in the commutator of $(sx)_p$ with $(sa)_{-1}$ all terms with $0\le j<p$ have second index $p-1-j\ge0$ and cancel by \eqref{eq:singlift}. Only $j=p$ can contribute a defect. In particular, for $a\in V_i$, $b\in V_j$ with $i,j>0$,
\[
     (sx)_p R(a,b)=0
     \qquad\text{if}\qquad \wt x-p-1<-\max(i,j),
\]
since then $p\ge0$ and $x_p$ kills both inputs.

This already proves $R(a,b)=0$ on positive weights when $s$ is a linear section of a square-zero extension of a strongly rational $V$ by its adjoint module $\iota V$. Its defect lies in $\iota V$ and has weight $i+j$ by \eqref{eq:defect} with $x_p=\omega_1$. If it were nonzero, \eqref{eq:contract} would give a mode of degree $-i-j$ sending it to $\iota\vac$, contrary to the vanishing just proved.

\emph{Why positive weights suffice.}
First, $s$ commutes with translation. Put $D=T_Bs-sT$. For $p\ge0$ the translation rule gives $(Da)_p sb=0$ by \eqref{eq:singlift}, and skew symmetry gives $(sa)_p Db=0$. Hence
\[
              D(a_p b)=(Da)_p sb+(sa)_p Db=0 .
\]
These products span each positive weight since $\omega_1$ acts by the weight. Our vacuum hypothesis gives $D\vac=0$ as well.

Suppose $R$ vanishes on pairs of positive weights. If $s\vac=\vac_B$ is not assumed, project the spanning condition to weight zero and choose homogeneous $x,v$ with $x_pv=\vac$, $p\ge0$, after rescaling. Both have positive weight. For a nontrivial simple $V$ such a pair always exists, since any nonzero homogeneous $v$ of positive weight generates $V$ under single modes by \eqref{eq:singlemode}. Applying \eqref{eq:defect} twice gives
\[
                  0=(sx)_p^2 R(v,v)=2R(\vac,\vac).
\]
Thus $s\vac$ is idempotent for the $(-1)$-product. In \textup{(1)}, $(s\omega)_1s=sL(0)$ and surjectivity show that $\C s\vac$ is the zero eigenspace and contains $\vac_B$. In \textup{(2)}, $w=s\vac-\vac_B\in I^1$ satisfies $w=-w_{-1}w$, so $w\in I^k$ for every $k$. In either case $s\vac=\vac_B$. This settles all $(-1)$-products, and translation gives the other negative products. Thus for an adjoint square-zero extension it will suffice to construct a map satisfying \eqref{eq:singder}.

\emph{Vanishing on positive weights in general.}
We raise both inputs so that two applications of a lowering mode recover the original defect. Choose $n>\max(i,j)$ so large that
\[
             \lambda_l=2nl+c(n^3-n)/12\ne0\qquad(l=i,j).
\]
Put $a^+=L(-n)a$, $b^+=L(-n)b$. Since $L(n)a^+=\lambda_i a$ and $L(n)^2a^+=0$, and likewise for $b^+$, \eqref{eq:defect} gives
\[
             2\lambda_i\lambda_j R(a,b)
                    =((s\omega)_{n+1})^2 R(a^+,b^+).
\]
Apply \eqref{eq:singlemode} to the two modes of $s\omega$ on the fixed vector $R(a^+,b^+)$. In every term the index of the product of the two states and the outer mode index sum to $2n+2$, so the right side is a finite linear combination of
\[
          \big((s\omega)_k s\omega\big)_{2n+2-k}R(a^+,b^+).
\]
In each term a state of the form $sx$ with $x\in V_{3-k}$ contributes zero. Indeed the corresponding mode on the inputs has degree $-2n<-\max(i+n,j+n)$. Terms with $k>3$ vanish by \eqref{eq:singlift}.

In \textup{(1)} the state $(s\omega)_k s\omega$ itself belongs to $s(V_{3-k})$. Indeed surjectivity identifies the eigenspaces of $(s\omega)_1$ with the images of the weight spaces, and the commutator formula with $T_Bs=sT$ gives
\[
           [(s\omega)_1,(s\omega)_k]=(1-k)(s\omega)_k .
\]
Thus $R(a,b)=0$.

In \textup{(2)} subtract $s(\omega_k\omega)$ from the state in each term. The difference vanishes for $k\ge0$, and for $k=-1-r$, $r\ge0$, it is $R(T^r\omega,\omega)/r!$ by translation. Every defect on positive weights is therefore a sum of mode products of two such defects. They all lie in $I^1$ initially, hence in $I^{j+1}$ whenever they lie in $I^j$. Since $\bigcap_j I^j=0$, they vanish.
\end{proof}

For the specialization argument we also need a lift of $\omega$ whose zeroth mode is translation.

\begin{lemma}\label[lemma]{lem:zeromode}
Let $V$ be a nontrivial strongly rational VOA.
\begin{enumerate}
\item If $v\in V$ and $v_0=0$ on $V$, then $v\in\C\vac+TV$. In particular, a vector of weight two whose modes $0,1$ are both zero is zero. This part holds for any regular VOA of CFT type.
\item If a linear map $\delta:V\to V$ of degree $d\ne0$ commutes with $T$ and satisfies
\begin{equation}\label{eq:sderV}
 \delta(a_j b)=(\delta a)_j b+a_j\delta b\qquad(j\ge0),
\end{equation}
then $\delta=v_0$ for some $v\in V_{d+1}$, with $V_{d+1}=0$ if $d+1<0$.
\item For each graded first-order deformation $B$ of $V$ as in \cref{sec:residues}, there exists $\widehat\omega\in B_2$ with
\[
 \pi\widehat\omega=\omega,\qquad
 \widehat\omega_0=T_B.
\]
Among these lifts at most one satisfies $\widehat\omega_1=H$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(1)} use \cref{prop:vacext} with $M=V$. Regularity splits every weak module extension and skew symmetry identifies $v^{\rm op}_0$ with $v_0$. Thus $K(V)=TV+\ker T=TV+\C\vac$ by \eqref{eq:vactrans}. In weight two write $v=Tu$ with $u\in V_1$. If also $v_1=-u_0=0$, the same equality in weight one gives $u=0$.

For \textup{(2)} apply \eqref{eq:sderV} with $a=\omega$ and $j=0,1$. We get
\[
 (\delta\omega)_0=0,\qquad
 (\delta\omega)_1=[\delta,H]=-d\,\delta .
\]
By \textup{(1)} write $\delta\omega=Tu+\beta\vac$ with $u\in V_{d+1}$. Then $(\delta\omega)_1=-u_0$, so $\delta=u_0/d$.

For \textup{(3)} take any lift $e\in B_2$ of $\omega$. The operator $T_B-e_0$ is a derivation of $B$, has image in $\iota V$ and kills $\iota V$. It therefore factors as $\iota D_1\pi$, where $D_1$ is a vertex algebra derivation of $V$ of degree one. Such a derivation commutes with translation by the vacuum formula for $T$. By \textup{(2)}, $D_1=u_0$ for some $u\in V_2$. Put $\widehat\omega=e+\iota u$. This gives the required zeroth mode by \eqref{eq:squarezero}. For uniqueness under the additional condition, apply \textup{(1)} to the difference of two lifts in $\iota V$.
\end{proof}

\begin{remark}\label[remark]{rem:noinner}
In \cref{lem:zeromode}\textup{(3)} we need innerness only for the degree-one derivation $D_1$. The proof of \cref{thm:split} does not use innerness of degree-zero derivations $D$ satisfying $D\omega=0$. For a separate proof of the degree-zero case using the vacuum trace see \cref{sec:inner}.
\end{remark}

\subsection{The residue relations}

We now turn to the construction of $\delta$. We need only the first two differentials of the elliptic chiral chain complex. The formulas are those of van Ekeren and Heluani \cite[Sections 7 and 10]{VEH1}, \cite[Sections 5 and 9]{VEH2}, in logarithmic coordinates without a factor of $2\pi i$. We specify the presentation in full. All finiteness and vanishing assertions below refer to this presentation.

We allow any weak $V$-module $M$ at the fixed insertion. The residue relations and the actions in \cref{sec:branches} make sense for a VOA $V$ of CFT type, a $\Z$-graded vertex algebra $B$ with graded quotient $\pi:B\to V$ and this fixed $M$. We write $B=V$ for the identity quotient, and omit $M$ in the notation when $M=V$.

Write $A=\C[E_4,E_6]$ for the ring of holomorphic modular forms of level one. Normalize each Eisenstein series to have constant coefficient one. With $w=e^x$, set
\begin{align}
 k(x)&=\frac12+\frac{w}{1-w}+
       \sum_{d\ge1}\left(\frac{q^d w}{1-q^d w}
                     -\frac{q^d/w}{1-q^d/w}\right),\label{eq:k}\\
 K(x)&=k(x)+E_2 x/12,\qquad P(x)=K'(x).\label{eq:KP}
\end{align}
Thus $k(x)=-x^{-1}-\sum_{j\ge1} B_{2j} E_{2j} x^{2j-1}/(2j)!$, with $B_{2j}$ the Bernoulli numbers. The Laurent coefficients of $K,P$ lie in $A$. The function $P$ is elliptic for the periods $2\pi i,2\pi i\tau$, as is
\[
 Z(x,y)=-K(x-y)+K(x)-K(y)
\]
in each variable. For $l\ge2$ let $P_l=(-1)^{l-2}\partial_x^{l-2}P/(l-1)!$, with principal part $x^{-l}$. Use
\begin{align*}
 \cF_1&=A\cdot 1\oplus\bigoplus_{l\ge2} A P_l(x),\\
 \cF_2&=A\big[P_l(x),P_l(y),P_l(x-y), Z(x,y)\mid l\ge2\big].
\end{align*}
\emph{Partial fractions.}
We will recognize allowed kernels by their poles. The following test works over $A$ and over rings of functions of $q$ containing $A$. In one variable an elliptic function with poles only at the origin modulo periods belongs to the indicated space if its Laurent coefficients are in the coefficient ring. Indeed its residue is zero, so subtracting multiples of the $P_l$ leaves a constant. In particular $\cF_1$ is closed under products and differentiation.

In two variables suppose an elliptic function $F$ has poles only on $x=0$, $y=0$ and $x=y$ modulo periods, with bounded pole orders. Suppose that after clearing these poles its Taylor coefficients at the origin belong to the ring. Then it has the unique finite expansion
\begin{equation}\label{eq:kernelparts}
 F=C(y)+D(y)Z(x,y)+\sum_{l\ge2}
       \big(A_l(y)P_l(x)+B_l(y)P_l(x-y)\big)
\end{equation}
with coefficients in the one-variable space. Indeed each Laurent coefficient along any of the three divisors is elliptic in the remaining variable with poles only at the origin. Its Laurent series there is over the ring by expanding the cleared factors, so the one-variable test applies. For generic $y$ the principal parts in $x$ now determine $A_l,B_l$ and $D$, since the residues at $0,y$ are opposite and $Z$ has residues $-1,1$. The remainder is constant in $x$, and its constant Laurent coefficient at $x=0$ gives $C$ by the same test. The hypotheses hold for all the displayed generators and their products.

On $B$ we use $Y[a,x]=Y_B(e^{xH}a,e^x-1)$ and $S=T_B+H$. This change of variables uses only the grading. Indeed $\partial_xY[a,x]=Y[Sa,x]$, and the iterate identity follows by substituting $z_1=e^x-1,z_2=e^y-1$ in associativity and using
\[
 Y_B(e^{xH}a,e^x-e^y)e^{yH}u=e^{yH}Y[a,x-y]u.
\]
Locality is preserved since $(e^x-e^y)/(x-y)$ is a unit. The same formulas apply to fields on $M$ via $\pi$. Write
\[
 a\{f\}b=\Res_x f(x)Y[a,x]b
\]
on $B$ or on $M$, as indicated by the second argument. Let
$\cC_1(B;M)=\cF_1\otimes_{\C} B\otimes_{\C} M$, with generator denoted by $(a,f,b)$ in the order convenient for the residue. Define
\[
 d_1(a,f,b)=(\pi a)\{f\}b\in A\otimes_{\C} M .
\]
The relations in $\cC_1(B;M)$ are

\begin{equation}\label{eq:partial}
 (Sa,f,b)+(a,f',b)
\end{equation}
and the following elements $d_2(F;a,u,b)$, for $a,u\in B$, $b\in M$, $F\in\cF_2$,
\begin{align}
 &\Res_y (a,F(x,y),Y[u,y]b)
       -\Res_x(u,F(x,y),Y[a,x]b)\notag\\
 &\hspace{25mm} -\Res_z (Y[a,z]u,F(y+z,y),b).\label{eq:d2}
\end{align}
A residue acts on the whole indicated expression. In the last term $z=x-y$, with $y$ held fixed. In the first two terms take the Laurent expansion at zero in the variable of the residue with the other point fixed. These are finite sums by lower truncation and the finite pole orders. The translation identity and the residue form of the Jacobi identity give $d_1=0$ on the relations. More explicitly, the first two terms after $d_1$ take the iterated residues in the two orders about zero. Their difference is the residue on $x=y$ with $Y[a,x-y]u$ inserted, as in the last term. This follows by expanding a finite polar denominator in the two orders and applying the component Jacobi identity. A holomorphic numerator can be Taylor expanded, with only finitely many terms contributing by lower truncation in the indicated order.

Denote the quotient by the relations by $\cC(B;M)$ and put
\[
 \cH(B;M)=\ker\big(d_1:\cC(B;M)\longrightarrow A\otimes M\big).
\]
We use the same notation with subscripts for the corresponding presentations at special values of $E_4,E_6$. A \emph{functional} on this presentation means a linear functional on chains annihilating the relations. An exact functional has the form $p\,d_1$ for a linear functional $p$ on the target. Over a field, a functional is exact precisely when it vanishes on cycles, by extension of linear functionals from a subspace.

\subsection{Two specializations}\label{sec:special}
For $\cC_1$ use the free basis $1,P_l$ of the kernel space. In a specialization we impose the relations obtained by evaluating the formulas defining them. We take the kernel of the specialized differential after imposing those relations. We do not assume that formation of this kernel commutes with specialization.

At $(E_4,E_6)=(0,0)$ we obtain the \emph{cuspidal} presentation with kernels
\[
 1,\quad x^{-l}\ (l\ge2),\qquad
 Z(x,y)=\frac1{x-y}-\frac1x+\frac1y .
\]
We use the cuspidal specialization only for $B=V$. Its products and residues use the square-bracket VOA. This VOA is isomorphic to the original VOA, by the change of coordinates for $e^x-1$ \cite{Zhu,DLM}. For example, one may use \cite[(4.2)]{McR} and rescale the variable by $2\pi i$. The fixed input becomes a weak module for this VOA. The change to bracket modes preserves finite generation, since on each vector the mode change for a homogeneous state is triangular with nonzero diagonal and truncates at large indices. In studying this presentation alone we use ordinary VOA notation for the transported products and module action. The induced map at $(0,0)$ will be written $d_{1,\mathrm{cusp}}$.

At $(E_4,E_6)=(1,1)$, equivalently $q=0$, we obtain the \emph{nodal} presentation. In multiplicative coordinates $w=e^x$, $v=e^y$ put
\[
 \phi(w)=\frac{w}{w-1},\qquad
 \gamma(w)=\frac{w}{(w-1)^2},\qquad
 J_r=\phi^{r+1}(\phi-1)\C[\phi]\quad(r\ge0),\qquad J=J_0 .
\]
Here $J_r$ consists of rational functions regular off $1$ on the sphere, vanishing to order at least $r+1$ at $0$ and at least one at $\infty$. The one-variable kernel space is $\C+J$, since $P$ specializes to $\gamma+1/12$ and successive logarithmic derivatives of $\gamma$ span $J$. The kernel $Z$ becomes
\[
 \phi(w/v)-\phi(w)+\phi(v)-\tfrac12 .
\]
For a multiplicative kernel we use the same brace notation, with $f(e^x)$ understood. At the fixed insertion $w=1$ it gives
\begin{equation}\label{eq:ordinaryres}
 a\{f\}b=\Res_{w=1} w^{m-1} f(w)Y(a,w-1)b\,dw
                  \qquad(a\in B_m).
\end{equation}
At a moving insertion $v$, the residue uses $z=\log(w/v)$ and $Y[a,z]u$. In particular the derivative on kernels is $w\partial_w$.

\begin{lemma}\label[lemma]{lem:liftkernels}
Let $F$ be a rational function of two variables. Under either of the following conditions it occurs in the indicated specialization of $\cF_2$.
\begin{enumerate}
 \item In the cuspidal case $F(x,y)$ has poles in the affine plane only at $x=0$, $y=0$ and $x=y$. Suppose $F$ vanishes to order at least two at infinity in each variable separately and also as $y\to\infty$ with $x=y+s$ for generic fixed $s$.
 \item In the nodal case $F(w,v)$ has poles on $(\C^\times)^2$ only at $w=1$, $v=1$ and $w=v$. Suppose $F$ vanishes at both zero and infinity in each variable separately, and also as $v$ tends to either end with $w=uv$ for generic fixed $u$.
\end{enumerate}
In both cases the residues of $F$ are obtained by specializing the elliptic relations. In case \textup{(2)}, if all six orders are at least $N\ge1$, then
\begin{equation}\label{eq:doubleperiod}
   \cP F(w,v)=\sum_{i,j\in\Z} F(q^i w,q^j v)
                       \equiv F(w,v)\pmod{q^N}
\end{equation}
is a lift in $\cF_2$ over the ring $\C\{q\}$ of convergent power series at zero.
\end{lemma}

\begin{proof}
\emph{The cusp.}
Use \eqref{eq:kernelparts} with $P_l(x)=x^{-l}$. The principal parts in $x$ at $0,y$ again determine $A_l,B_l,D$, since $F=O(x^{-2})$ at infinity. These coefficients are polynomials in $y^{-1}$ divisible by $y^{-2}$, by the separate order in $y$ at $x=0$ and the joint order at $x=y$. Indeed in the latter case expand at $x=y+s$. The denominator uses only $s,y,y+s$, so expansion at $y=\infty$ commutes with extracting any polar coefficient in $s$. At $x=0$ the same argument uses $x,y,x-y$. The remainder is constant in $x$ and evaluation at infinity gives $C=-D/y$ since $Z$ tends to $1/y$. This is an allowed coefficient as well.

\emph{The six orders in the nodal case.}
Include the fixed point by writing
\[
              \widetilde F(z_1,z_2,z_3)=F(z_1/z_3,z_2/z_3).
\]
The hypothesis says that $\widetilde F$ vanishes to order at least $N$ as \emph{any one} of its three arguments goes to zero or infinity with the other two fixed and generic. Varying $z_3$ gives precisely the two joint orders.

Order $q^i w,q^j v,1$ by decreasing exponents $i_+\ge i_0\ge i_-$ of $q$. Divide all three arguments by the middle one. In this order they are $s,1,1/t$, with $\ord_q s=i_+-i_0$ and $\ord_q t=i_0-i_-$. The only possible poles in the finite $(s,t)$-plane are on $s=1$, $t=1$ and $st=1$, where two arguments coincide. After clearing these poles the polynomial numerator is divisible by both $s^N$ and $t^N$. Thus, for a polynomial $H$ depending on the order,
\begin{equation}\label{eq:sixorders}
 \begin{aligned}
 F(q^i w,q^j v)&=\frac{(st)^N H(s,t)}{(1-s)^a(1-t)^b(1-st)^c},\\
 \ord_q F(q^i w,q^j v)&\ge N(i_+-i_-)
                     =N\max(|i|,|j|,|i-j|).
 \end{aligned}
\end{equation}
For instance $F=wv/((w-1)(v-1)(w-v))$ has $N=a=b=c=1$ and $H=\pm1$.

This proves the congruence. It also gives normal convergence for small $|q|$ on compact sets off the three diagonals in $(\C^\times)^2$. Indeed a ratio of order zero stays away from $1$ there and one of positive order tends uniformly to zero. Near the diagonals the same estimate holds after clearing the original poles at $w=1$, $v=1$ and $w=v$.

\emph{Why the sum is an allowed kernel.}
For fixed $0<|q|<1$ the same estimate applies off all translates of the poles. Reindexing gives ellipticity in both variables. At the origin the sum becomes holomorphic in $x,y,q$ up to $q=0$ after multiplying by powers of $x,y,x-y$ as above. Thus \eqref{eq:kernelparts} applies over $\C\{q\}$. In both cases the bounded poles permit taking Laurent coefficients before specializing.
\end{proof}

\section{Mode actions at the branches}\label{sec:branches}

In this section we construct weak modules by taking limits of restrictions. We will need a module at infinity for the cuspidal cubic and commuting actions at the two branches of the node. A mode may decrease a required order of vanishing by a fixed amount. This is why we allow the orders in a representative to increase. The functionals are algebraic linear functionals, with no condition on their support in the state spaces.

\subsection{Restrictions of functionals}

At the cusp use $B=V$ in the transported ordinary coordinates of \cref{sec:special}. At the node keep the general quotient $B\to V$ and fixed module $M$ of \cref{sec:residues}. Put
\[
 J_{r,s}=\phi^{r+1}(\phi-1)^{s+1}\C[\phi]\qquad(r,s\in\Z_{\ge0}).
\]
These are the rational functions regular off $1$ with orders at least $r+1$ at zero and $s+1$ at infinity. In particular $J_{r,0}=J_r$. Restrict the one-variable kernels to
\begin{equation}\label{eq:high}
 \begin{cases}
 x^{-r-1}\C[x^{-1}] &\text{at the cusp},\quad r\ge1,\\
 J_{r,s} &\text{at the node}.
 \end{cases}
\end{equation}
Use the translation relation and \eqref{eq:d2} with the following restricted kernels.
\begin{itemize}
 \item At the cusp require the three orders at infinity in \cref{lem:liftkernels}(1) to be at least $r+1$.
 \item At the node require the three orders at zero in \cref{lem:liftkernels}(2) to be at least $r+1$, and the three orders at infinity to be at least $s+1$.
\end{itemize}
These conditions put the three terms of \eqref{eq:d2} in the restricted space. For instance, the expansion at the diagonal respects the joint order by the denominator calculations in \cref{lem:liftkernels}. At the fixed point, expansion in one variable there preserves the separate orders in the other variable. In the cusp formulas $T$ replaces $S$ in \eqref{eq:partial}.

Write $\mathcal E_r$ and $\mathcal E_{r,s}$ for the spaces of functionals on these restricted chains killing the restricted relations, modulo exact functionals. Use the limits
\[
 \mathcal E^{\rm cusp}=\varinjlim_r\mathcal E_r,\qquad
 \mathcal E^{\rm node}=\varinjlim_{r,s}\mathcal E_{r,s}
\]
with restriction as the transition maps. We write $\mathcal E$ for the limit in use. A functional represents zero precisely when, after restriction to some higher orders in the indicated limit, it is $p\,d_1$ for a single $p\in M^*$. We do not assume injectivity of the transition maps.

We will also need the same two actions at the node with only the fixed input present. In that case the space at orders $(r,s)$ is the annihilator of the image of the restricted $d_1$,
\[
 \cR_{r,s}(M)=\{p\in M^*\mid p\,a\{f\}=0\ \text{for } a\in V,\ f\in J_{r,s}\},
 \qquad \mathcal P=\bigcup_{r,s}\cR_{r,s}(M).
\]
Here we take a union of subspaces of $M^*$, with no quotient by exact functionals. We check Jacobi for both situations together. In particular we will distinguish vanishing on cycles from vanishing on all of $M$.

For $a\in B$ and a kernel $g$ let $\mathsf L_g(a)$ act on chains by residues at the moving and fixed inputs. At the cusp $g$ is any Laurent polynomial. The formula is
\begin{equation}\label{eq:action1}
 \mathsf L_g(a)(u,f,b)
  =\sum_{i\ge0}\big(a_i u,f\,\partial^{(i)}g,b\big)
                 +(u,f,a\{g\}b),
 \qquad \partial^{(i)}=\partial_x^i/i! .
\end{equation}
At the node take rational $g$ with possible poles at $0,1,\infty$. Use the same formula with $a[i]$ and $(w\partial_w)^i/i!$ in place of $a_i$ and $\partial^{(i)}$. The term at the fixed input is given by \eqref{eq:ordinaryres}. For a prescribed output order we apply this operation to unreduced chains of sufficiently high order. Its loss of order in \eqref{eq:high} depends only on $g$. It acts on the target of $d_1$ by $a\{g\}$. On expressions in two moving inputs use the sum of the corresponding three actions, differentiating $g$ at the input on which it acts.

\begin{lemma}\label[lemma]{lem:chainact}
The residue actions $\mathsf L_g(a)$ of \eqref{eq:action1} and its nodal version commute with $d_1,d_2$ and preserve the span of the translation relations. Their transposes act on $\mathcal E^{\rm cusp}$ and $\mathcal E^{\rm node}$, respectively. If $\ell$ represents a class and $g$ belongs to the one-variable kernel space at the orders of this representative, then $\ell\,\mathsf L_g(a)$ is exact after restriction. The last assertion holds also for $g=1$ at the node when $\ell$ comes from the full nodal presentation.
\end{lemma}

\begin{proof}
We give the verification in an additive coordinate $t$, equal to the ordinary coordinate at the cusp and to the logarithmic coordinate at the node. Write $Y_*$ for the corresponding field and
$A_g(t)=\Res_z g(t+z)Y_*(a,z)$, acting on the appropriate space. The commutator formula gives
\[
 [A_g(t),Y_*(u,z)]=Y_*(A_g(t+z)u,z).
\]
For a moving point $t$ the right side is expanded at $z=0$. For the fixed point a pole of $g$ there is allowed and the identity is the mode commutator formula, using the binomial expansion at $z$. This proves commutation with $d_1$. For $d_2$ apply the same identity at the center of each of the three products in \eqref{eq:d2}. It gives the action at the first input of that product, while the term with $A_g(t)$ on the right of the field gives the action at the second input. The spectator action passes through the residue. This proves commutation with $d_2$ term by term. For translation, if $T_*$ denotes the translation operator in this coordinate, then $[T_*,A_g(t)]=-\partial_t A_g(t)$, which gives the assertion by the product rule.

Precomposition by $a\{g\}$ preserves $\mathcal P$. The kernels in its commutator with a restricted action are $f(w)(w\partial_w)^i g(w)/i!$. The loss of order at each end is at most the pole order of $g$ there, so if $g$ is regular at infinity we may keep $s$ fixed.

At the cusp differentiation does not increase growth at infinity, including at $x=y+z$ with $z$ fixed. At the node logarithmic differentiation does not decrease the order at either end. Thus for each $g$ the losses in the three orders at each branch are bounded independently of the states. Exact functionals are preserved by commutation with $d_1$. Finally take the product kernel $g(x)f(y)$ in \eqref{eq:d2}, with the notation interpreted multiplicatively at the node. If $g$ is in the indicated space, taking $f$ sufficiently restricted gives an allowed kernel. This yields
\begin{equation}\label{eq:actexact}
 \ell\big(\mathsf L_g(a)(u,f,b)\big)=\ell(a,g,u\{f\}b).
\end{equation}
The right side factors through $d_1$. For $g=1$ at the node the same calculation uses the relation in the full presentation.
\end{proof}

\subsection{Two successive residues}

To verify Jacobi we need a kernel in two more variables $u,v$. We first compute on chains. To pass to classes of functionals we will move the outer residue across the boundary map $d_1$. We use $w$ for the variable of the moving input of a chain $\xi$ in both cases. The fixed point is $0$ at the cusp and $1$ at the node. Let $G(u,v)$ be rational, with poles only at the fixed point in either variable, at the ends and on $u=v$. We first take the action of $a$ with kernel $G(\cdot,v)$, leaving $v$ free. This gives
\[
 \eta(v)=\mathsf L^a_u(G)\xi ,
\]
a chain with rational dependence on $v,w$. Apply the action of $b$ in $v$ to this result by taking the residues at the moving and fixed inputs. The rational coefficients of $\eta(v)$ are part of the kernel for $b$. In particular they can have a pole at $v=w$. For a summand with moving state $d$, fixed state $e$ and coefficient $R(v,w)$, the moving-point contribution to this second action is
\[
 \Res_{t_v=t_w}\big(Y_*(b,t_v-t_w)d,R(v,w),e\big)\,dt_v .
\]
Here $Y_*$ is as in \cref{lem:chainact} and $t_v,t_w$ are the additive coordinates. If $R$ has a pole of order $j$ on the diagonal, the modes in this residue start at index $-j$. The fixed-point term is the analogous residue acting on $e$. Denote the result by $\mathsf L^b_v\mathsf L^a_u(G)\xi$. The first residue at a given input is the inner one. Reversing the order gives the identity
\begin{equation}\label{eq:ordered}
 \mathsf L^a_u\mathsf L^b_v(G)\xi-
 \mathsf L^b_v\mathsf L^a_u(G)\xi
 =\mathsf L_v\left(\Res_{u=v}G(u,v)Y_*(a,t_u-t_v)b\,dt_u\right)\xi .
\end{equation}
On the right we apply the action linearly to the resulting states and kernels. The local coordinates $t_u,t_v$ are $u,v$ at the cusp and their logarithms at the node. At two distinct inputs the two local expansions commute, since the diagonal misses that pair. At a common input the only possible polar factors in local coordinates $x,y$ are $x,y,x-y$, up to units. Thus \eqref{eq:ordered} is the component Jacobi identity with the two expansions of the diagonal pole. In particular it holds also for negative powers of $u-v$. With only the fixed input, use just its residues throughout. In this case \eqref{eq:ordered} is Jacobi on $M$.

For a functional $\ell$ and the outer state $b$ abbreviate
\[
          \ell_b\Big(\sum_j h_j(v)e_j\Big)
                     =\sum_j\ell(b,h_j,e_j)
\]
when the $h_j$ are allowed one-variable kernels and $e_j\in M$. Thus \eqref{eq:actexact} says that the outer action on a product kernel can be evaluated on the boundary. We need the same rule in the presence of a diagonal pole.

\begin{lemma}\label[lemma]{lem:orderedzero}
Let $\ell$ represent a class in $\mathcal E^{\rm cusp}$ or $\mathcal E^{\rm node}$. Write $b_E$ for the required order in \eqref{eq:high} at an end $E$, so $b_\infty=r+1$ at the cusp and $b_0=r+1,\ b_\infty=s+1$ at the node.

Let $H(u,v)$ be rational with poles only at the fixed point in either variable, at the ends and on the diagonal. Suppose its order in $v$ with $u$ fixed is at least $b_E$ at every end. For chains $\xi$ at sufficiently high orders, depending on $H$ and the $b_E$ but independent of all input states,
\[
 \ell\big(\mathsf L_v^b\mathsf L_u^a(H)\xi\big)
       =\ell_b\big(a\{H(\cdot,v)\}\,d_1\xi\big).
\]
Thus the functional on chains on the left factors through $d_1$ and is exact. With only the fixed input, $p\in\cR_{r,s}(M)$ kills the ordered action on every vector of $M$, without further restriction.
\end{lemma}

\begin{proof}
For $d\in M$ the coefficients of $a\{H(\cdot,v)\}d$ belong to the required one-variable space. Indeed we extract Laurent coefficients at the fixed point in $u$. The diagonal misses the product of this point with any end in $v$, so the two expansions commute after clearing the fixed pole and factoring out the prescribed power at the end. The only remaining possible pole in $v$ is at the fixed point. This also proves the assertion for $p$ by its annihilator condition.

Now set $\eta(v)=\mathsf L_u^a(H)\xi$. For generic $v$ the commutator calculation of \cref{lem:chainact} gives
\[
                 d_1\eta(v)=a\{H(\cdot,v)\}\,d_1\xi .
\]
Here $d_1$ takes a residue in $w$ at the fixed point, away from $w=v$. Apply \eqref{eq:d2} to $b$ at $v$ and each term of $\eta(v)$ at $w$. The first residue gives $\ell_b(d_1\eta(v))$. The other two give the negative of $\ell(\mathsf L_v^b\eta(v))$, proving the formula as soon as the kernels are allowed.

To see this, write $\nu_u,\nu_v,\nu_\Delta$ for the separate and joint orders of $H$ at $E$. The joint order uses $u=v+z$ at the cusp and $u=zv$ at the node, with $z$ fixed and generic. For a term of $\xi$ with kernel $f(w)$ it suffices that
\[
                 \ord_E f\ge b_E+\max(0,-\nu_u,-\nu_\Delta).
\]
Indeed, for the residue at the fixed point, $f(w)$ multiplies a kernel in $v$ of order at least $b_E$ by the first paragraph. For the residue at $w$ it multiplies an additive-coordinate derivative of $H$ evaluated at $u=w$. Differentiation preserves all three lower bounds, acting in the joint coordinates by $\partial_z$ or $z\partial_z$. The separate order in $v$ is already sufficient, and the factor $f(w)$ supplies the two other orders. This works for every derivative at once.
\end{proof}

Consequently two kernels with the same Laurent terms of order below $b_E$ in the outer variable at each end give ordered actions differing by an exact functional after restriction. We will apply this to the two expansions of $(u-v)^n$.

\subsection{The Jacobi identity on the direct limit}

\begin{proposition}\label[proposition]{prop:weak}
The operations below define the indicated weak modules.
\begin{enumerate}
 \item At the cusp $R_p(a)\ell=\ell\,\mathsf L_{x^p}(a)$, $p\in\Z$, are the modes of a right weak $V$-module on $\mathcal E^{\rm cusp}$ in the sense of \cite[(2.12)--(2.14)]{LiReg}.
 \item At the node let $a\in B_h$, $p\in\Z$ and take a representative at orders $(r,s)$. The following left and right modes act on $\mathcal E^{\rm node}$.
 \begin{equation}\label{eq:branchnode}
 \begin{array}{c|cc}
  & g(w)\text{ at }0 & g(w)\text{ at }\infty\\ \hline
  a^{\rm left}_p\ell=-\ell\,\mathsf L_g(a)
    & w^{p+1-h}+O(w^{r+1}) & O(w^{-s-1})\\
  R_p(a)\ell=\ell\,\mathsf L_g(a)
    & O(w^{r+1}) & w^{p+1-h}+O(w^{-s-1})
 \end{array}
 \end{equation}
 They define weak $B$-modules, and the two actions on $\mathcal E^{\rm node}$ commute. For a graded first-order deformation of a strongly rational $V$ over $\duals$, these actions factor through $V$.
 \item On $\mathcal P$ use \eqref{eq:branchnode} with the fixed action $a\{g\}$ alone and the indicated signs. The two actions are commuting weak $V$-module actions, left at zero and right at infinity.
\end{enumerate}
At the cusp, and on any stable subspace at the node where the right action factors through $V$, this action gives a left weak $V$-module at infinity with modes
\begin{equation}\label{eq:rightleft}
 a_n^{\infty}=(-1)^h
         \sum_{i=0}^h\frac1{i!}R_{2h-n-2-i}(L(1)^ia)
                     \qquad(a\in V_h).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Choice of kernels and truncation.}
The prescribed finite Laurent expansions are attained by multiplying monomials by rational functions which equal $1$ to arbitrarily high order at one end and vanish to arbitrarily high order at the other. Such functions are polynomials in $\phi$ by interpolation at $\phi=0,1$. A difference of two choices for $g$ in \eqref{eq:branchnode} belongs to $J_{r,s}$. Thus independence of choices and compatibility with restriction follow from \cref{lem:chainact}. On $\mathcal P$ this follows directly from the annihilator condition. For the cusp $R_p(a)\ell=0$ for $p\le-r-1$. For the node $a_p^{\rm left}\ell=0$ for $p\ge h+r$ and $R_p(a)\ell=0$ for $p\le h-s-2$. For the vacuum the moving-point action is zero. The fixed residue is $\delta_{p,-1}$ at the cusp. At the node use the residue theorem for $g(w)\,dw/w$ at $0,1,\infty$, with the respective signs in \eqref{eq:branchnode}, to get the same vacuum identity.

\emph{One diagonal residue for all branches.}
For a homogeneous state $a$ write
\[
 \mu_a(u)=\begin{cases}
       1 &\text{at the cusp},\\
       u^{1-\wt a}&\text{at the node}.
 \end{cases}
\]
Thus the mode with index $p$ uses the monomial $\mu_a(u)u^p$ at its own end $E$. At the cusp put $e=1$. At the node take a polynomial $e$ in $\phi$ equal to $1$ at $E$ and $0$ at the other end, to a precision we choose below.

For integers $p,q,n$ put
\begin{equation}\label{eq:auxG}
 G(u,v)=\mu_a(u)\mu_b(v) f(u)g(v)(u-v)^n,\qquad
       f(u)=u^p e(u),\quad g(v)=v^q e(v).
\end{equation}
The diagonal residue on the right of \eqref{eq:ordered} is
\begin{equation}\label{eq:branchdiagonal}
  \sum_{i\ge0} \mu_{a_{n+i}b}(v)\, f^{(i)}(v)g(v)\,a_{n+i}b,
              \qquad f^{(i)}=\partial_v^i f/i! ,
\end{equation}
omitting zero terms. This residue formula holds for arbitrary rational $f,g$ by expansion at a generic point of the diagonal. At the cusp this is Taylor expansion. At the node the ordinary modes reappear because for $h=\wt a$,
\[
 \mu_a(u)Y[a,\log(u/v)]\,du/u
                        =v^{-h}Y(a,(u-v)/v)\,du .
\]
The factor $v^{n+i+1-h}\mu_b(v)$ is exactly $\mu_{a_{n+i}b}(v)$. Only finitely many derivatives occur. Once the two expansions of $e$ are prescribed far enough, this gives $\binom pi$ times mode $p+q-i$ of $a_{n+i}b$ at $E$ and no contribution from the other end.

\emph{Two expansions of one kernel.}
Write $c_{ij},d_{ij}$ for the coefficients of $u^iv^j$ in the two expansions of $u^pv^q(u-v)^n$,
\[
 \begin{array}{rl}
 |v|<|u|\colon &u^{p+n}v^q(1-v/u)^n=\sum_{i,j}c_{ij}u^iv^j ,\\
 |u|<|v|\colon &(-1)^nu^pv^{q+n}(1-u/v)^n=\sum_{i,j}d_{ij}u^iv^j .
 \end{array}
\]
For $\ell\,\mathsf L_v^b\mathsf L_u^a(G)$ expand in the outer variable $v$ at $E$ with $u$ fixed. This uses $c_{ij}$ at zero and $d_{ij}$ at infinity. Leave $\mu_a(u)\mu_b(v)e(u)e(v)$ in place. Keep just the terms with
\begin{equation}\label{eq:keep}
                      \ord_E(\mu_b(v)v^j)<b_E .
\end{equation}
Indeed $j$ tends to $+\infty$ in the first expansion and to $-\infty$ in the second if the series are infinite. For the other order expand in $u$ at $E$ and use the same test with $a,u,i$ in place of $b,v,j$.

Both lists are finite before we choose $e$. Choose it to realize all these mode products and the diagonal terms. This requires only finite precision by the pole order bound of \cref{lem:chainact}. At the opposite end, if present, make both $G$ and every retained term vanish to the required order in the outer variable.

The remainder now has sufficient outer order at every end. By \cref{lem:orderedzero} its contribution is exact after restriction, or zero on the entire fixed module for $\mathcal P$. We may write the full sums of modes since each omitted term kills $\ell$ at the first step.

\emph{Read the products on the functional.}
The outer action on chains acts first on $\ell$. Write $a_i,b_j$ for the left modes at zero. Their two minus signs cancel. Thus the two rows below act on $\ell$ as indicated, with sums over $i,j$.
\begin{equation}\label{eq:expansionorder}
\begin{array}{c|cc}
      & E=0&E=\infty\\ \hline
 \mathsf L_v^b\mathsf L_u^a(G)&
       \sum c_{ij} a_i b_j &\sum d_{ij} R_i(a)R_j(b)\\[2pt]
 \mathsf L_u^a\mathsf L_v^b(G)&
       \sum d_{ij} b_j a_i &\sum c_{ij} R_j(b)R_i(a)
\end{array}
\end{equation}
Equation \eqref{eq:ordered} takes the second row minus the first. At zero the diagonal action has one minus sign by \eqref{eq:branchnode}, so \eqref{eq:branchdiagonal} gives
\[
 \sum_{l\ge0}\binom pl(a_{n+l}b)_{p+q-l}
      =\sum_{i,j}\big(c_{ij}a_i b_j-d_{ij}b_j a_i\big).
\]
This is the component Jacobi identity by the two binomial expansions. At infinity the diagonal action has positive sign. We get the same identity with every product reversed and each mode replaced by $R$, precisely the opposite Jacobi identity.

\emph{Factorization and commutation.}
For a first-order deformation the state $\iota\vac$ acts by zero at both branches. Its nonnegative bracket modes on $B$ vanish, and it acts trivially on the fixed input. By the respective iterate identities all states $(\iota\vac)_{-1}u=\iota\pi u$ act by zero. Thus both actions in this case factor through $V$. The conversion \eqref{eq:rightleft} is \cite[Proposition 2.7]{LiReg}.

For commutation at the node take $n=0$ in \eqref{eq:auxG}, using the interpolants for opposite ends in $f$ and $g$. The kernel already separates and gives the two mode products in \eqref{eq:ordered}. Each of the finitely many coefficients in \eqref{eq:branchdiagonal} now vanishes to arbitrarily high order at both ends, since at each end one factor does. Choosing the precision as above makes the diagonal action zero. Thus the two products agree.
\end{proof}

\begin{remark}\label[remark]{rem:branchaction}
For the action at zero one may keep the order at infinity fixed and take just $\mathcal E^{(s)}=\varinjlim_r\mathcal E_{r,s}$. Indeed the chosen kernels in \eqref{eq:branchnode} for this action are regular at infinity. In \cref{lem:orderedzero} the bound on $\ord_\infty f$ allows $b_\infty$ itself when the separate order in $u$ and the joint order at infinity are nonnegative. In the proof of Jacobi at zero the zeros of $e$ at infinity ensure both conditions. Thus the same proof gives a weak module at zero and the map to $\mathcal E^{\rm node}$ respects the action.
\end{remark}

\section{Finite generation from the cuspidal cubic}\label{sec:cuspidal}

In this section $V$ is any $C_2$-cofinite VOA of CFT type and $M$ any finitely generated weak $V$-module. We allow nonsemisimple $L(0)$ on $M$. In \cite[Proposition 10.6]{VEH2} a finite generation criterion for first chiral homology is given in terms of the associated graded algebra and Poisson homology. Related results for smooth curves of arbitrary genus are formulated in \cite[Theorems 10.1 and 11.3]{Zuevsky} under hypotheses on Koszul homology. For the residue presentation of \cref{sec:residues}, we use only $C_2$-cofiniteness and the weak module at infinity.

\begin{proposition}\label[proposition]{prop:cuspfinite}
Let $V$ be a $C_2$-cofinite VOA of CFT type and $M$ a finitely generated weak $V$-module. Then $\mathcal E^{\rm cusp}=0$. The kernel and cokernel of $d_{1,\mathrm{cusp}}$ on $\cC_{\rm cusp}(V;M)$ are finite-dimensional. The same holds with the restricted relations and kernels at any fixed order $r\ge1$. For each fixed starting presentation there is a higher order at which every functional from that presentation becomes exact. The order is independent of the functional.
\end{proposition}

\begin{proof}
In the transported coordinates, grade a chain by generalized weight for the operator
\[
 D_0(a,x^{-k},b)
   =(\wt a+k-1)(a,x^{-k},b)+(a,x^{-k},L(0)b).
\]
The weight on the target is that of $L(0)$, so $d_1 D_0=L(0)d_1$. The relations are homogeneous, by scaling the variables simultaneously. For the restricted relations each homogeneous component is allowed separately. Indeed the order conditions are invariant under this scaling and the denominators are products of homogeneous linear factors.

We use \cref{thm:twbottom} with $g=1$ twice, for $M$ and for the weak module $\mathcal E^{\rm cusp}$ at infinity. On a weak module $L(0)$ acts locally finitely, and on a finitely generated one the sum of the generalized weight spaces of real part at most any given number is finite-dimensional. In particular the chain grading has finite pieces and is bounded below in real part. For $\mathcal E^{\rm cusp}$ we use only local finiteness, since finite generation of this direct limit is not assumed.

\emph{A common order for all cycles.}
Fix the full presentation or one restricted order $r$. Let $P$ be its space of chains modulo relations, $Z=\ker d_{1,\mathrm{cusp}}$ in $P$, and $P_{\ge l}$ the span of classes with pole order $k\ge l$. We claim that for some sufficiently large integer $l\ge2$ the quotient map induces an injection
\begin{equation}\label{eq:cyclequotient}
                        Z\ \lhook\joinrel\longrightarrow\ P/P_{\ge l}.
\end{equation}

Suppose $Z\cap P_{\ge l}\ne0$ for every large $l$. This intersection is stable under $D_0$, so it contains an eigenvector $z_l$ by local finiteness. Its eigenvalue $\lambda_l$ has real part at least $l-1$ plus a fixed lower bound for the real parts of weights of $M$. Pass to a subsequence with distinct eigenvalues. The $z_l$ are independent, so there is a single linear functional $\ell$ on $P$ with $\ell(z_l)=1$ for all of them.

Now restrict $\ell$ to obtain $[\ell]\in\mathcal E^{\rm cusp}$. On this weak module $L(0)=R_1(\omega)$ acts by precomposition with $D_0$. Indeed in \eqref{eq:action1} the term $(Ta,x^{1-k},b)$ is $(k-1)(a,x^{-k},b)$ by translation after increasing the order by one. By local finiteness again, there is a nonzero polynomial $p$ with $p(L(0))[\ell]=0$. Thus $\ell\,p(D_0)$ vanishes on all cycles at some sufficiently high order. Each $z_l$ for large $l$ has such a representative, since restricting the kernels leaves the map to $M$ unchanged. Hence
\[
                 0=\ell\big(p(D_0)z_l\big)=p(\lambda_l)
\]
for infinitely many distinct $\lambda_l$, a contradiction.

Every cycle in the presentation with kernels $x^{-l}\C[x^{-1}]$ maps into $Z\cap P_{\ge l}=0$. Thus every functional on $P$ becomes exact at that same order. Taking all initial orders $r$ also gives $\mathcal E^{\rm cusp}=0$.

\emph{The finite quotient.}
For each remaining allowed $k<l$ use \eqref{eq:d2} with the two kernels
\[
                  x^{-k}y^{-l},\qquad (x-y)^{-l}y^{-k}.
\]
In the full presentation $k=0$ is allowed. In the restricted one $k,l\ge r+1$ give the three required orders. For the first kernel the last two terms leave pole orders $l$ and $k+l+j$, $j\ge0$. For the second the first two leave orders $l+j$ and $k+l+j$. Modulo $P_{\ge l}$ this gives
\[
                   (a,x^{-k},u_{-l}b)=0,\qquad (a_{-l}u,y^{-k},b)=0 .
\]
Thus each of the finitely many remaining kernel powers contributes a quotient of
\[
  V/C_l(V)\otimes M/C_l(M),\qquad
 C_l(N)=\operatorname{span}\{a_{-l}u\mid a\in V,\ u\in N\}.
\]
Both factors are finite-dimensional. In the increasing index ordering of \cref{lem:gaps}, translation lets us keep only first indices greater than $-l$ modulo $C_l$, and the last index is bounded above by truncation. This proves finiteness of the kernel. The image of $d_{1,\mathrm{cusp}}$ contains $C_l(M)$, proving finiteness of the cokernel as well.
\end{proof}

\begin{proposition}\label[proposition]{prop:finiteA}
For any $C_2$-cofinite VOA $V$ of CFT type and finitely generated weak $V$-module $M$, the kernel $\cH(V;M)$ and the cokernel of $d_1$ are finitely generated over $A=\C[E_4,E_6]$. Moreover, $\cC(V;M)$ is a direct sum of a graded free $A$-module and a finitely generated graded $A$-module.
\end{proposition}

\begin{proof}
Use generalized bracket weights for the inputs and weight $l$ for $P_l$, weight one for $Z$ and the usual weights for modular forms. The degree on $\cC_1$ is the sum of the two state weights and the kernel weight minus one. The degree on a two-variable expression \eqref{eq:d2} is the analogous sum minus two. Laurent coefficients of the kernels are homogeneous with these conventions, so all relations are graded, as is $d_1$. Real parts of degrees are bounded below, with only finitely many degrees below any bound. Reduction of $\cC(V;M)$ modulo $A_+=(E_4,E_6)$ gives the cuspidal presentation by construction.

At the cusp choose homogeneous chains $\bar x_i$ whose images under the differential $\bar d$ form a basis of its image. Complete these images to a homogeneous basis of $M$ by $u_1,\ldots,u_a$. Only finitely many $u_j$ are needed by \cref{prop:cuspfinite}. Lift the $\bar x_i$ homogeneously to $x_i\in\cC(V;M)$. Then
\[
                 d_1x_i,\quad 1\otimes u_j
\]
form an $A$-basis of $A\otimes M$. Relative to the constant basis lifted from $M$ the change is triangular with diagonal one. Each correction has positive modular weight and hence lowers the state weight by at least four. The inverse therefore takes only finitely many steps on each vector.

Split off the first part of this basis. With $F=\bigoplus_j A(1\otimes u_j)$ we have
\[
        \cC(V;M)=\left(\bigoplus_i A x_i\right)\oplus d_1^{-1}(F).
\]
Indeed subtracting a unique linear combination of the $x_i$ puts the image of any chain in $F$. Modulo $A_+$ the first summand maps isomorphically onto $\operatorname{im}\bar d$, while the second maps into its chosen complement. The reduced image of the second summand lies both in $\operatorname{im}\bar d$ and in its complement, so it is zero. The second summand therefore reduces precisely to $\ker\bar d$, which is finite-dimensional by \cref{prop:cuspfinite}.

Homogeneous lifts in this summand of a basis of $\ker\bar d$ generate it by descent in degree, since $A_+$ has positive weights. It contains $\ker d_1$, which is therefore finite over the Noetherian ring $A$. The cokernel is a quotient of $F$.
\end{proof}

\begin{remark}\label[remark]{rem:splitreduction}
A cycle at the cusp lifts to a chain with image in $F$. It need not lift to a cycle. For instance multiplication by $E_4$ on $A$ has zero kernel but reduces to the zero map modulo $A_+$.
\end{remark}

For the cokernel there is a weaker hypothesis. Put $R_M=M/C_2(M)$, where $C_2(M)$ is spanned by $a_{-2}b$ for $a\in V$, $b\in M$. We use the Poisson module over $R_V$ with multiplication and bracket induced by $a_{-1}$ and $a_0$. Write
\[
       \operatorname{HP}_0(R_V,R_M)=R_M/\{R_V,R_M\}.
\]
Here and below a span is understood. In the vacuum case Shan, Yan and Zhu \cite[Propositions 3.4 and 5.2]{SYZell} identify the cuspidal and nodal coinvariants and prove finite generation over $A$ for quasi-lisse VOAs. We give the condition at the cusp with a module insertion.

\begin{proposition}\label[proposition]{prop:poissoncusp}
Let $V$ be a VOA of CFT type and $M$ a grading-restricted generalized module with real parts of weights bounded below. The cokernel of $d_1$ is finite over $A$ if and only if $\operatorname{HP}_0(R_V,R_M)$ is finite-dimensional. Its minimum number of generators in that case is the dimension of this space. Homogeneous lifts of a basis of the cuspidal fiber give homogeneous generators, using the bracket grading.

A sufficient condition is that $V$ be strongly finitely generated, that $R_M$ be finite over $R_V$, and that the reduced support of $R_M$ have finitely many symplectic leaves. In particular it suffices that $V$ be quasi-lisse and $M$ be $C_1$-cofinite in the sense that $M/\operatorname{span}\{a_{-1}b\mid a\in V_{>0},\, b\in M\}$ is finite-dimensional.
\end{proposition}

\begin{proof}
In the coordinates of \cref{sec:special} the cokernel modulo $A_+$ is exactly
\[
                  M\big/\big(C_2(M)+\operatorname{span}\{a_0 b\}\big).
\]
Indeed the kernel $1$ gives $a_0$ and all the other kernels give $a_{-l}$ for $l\ge2$. For the coordinate change take $D=\mathcal U(1)(2\pi i)^{-L(0)}$ on $V$ and $M$ in the notation of \cref{sec:torusmodules}. Then
\[
           D Y_M(a,x)D^{-1}=Y_M(e^{xL(0)}Da,e^x-1)
\]
by \cite[(1.5)]{HTor}. The same conjugation calculation works on generalized weight spaces. Indeed $D$ is the exponential of positive modes after rescaling, finite on each vector. Their commutators with the field use only the ordinary Virasoro actions on $a\in V$. Thus we may use ordinary modes here. The products on $R_M$ satisfy the Poisson module rules by applying the commutator and iterate formulas modulo modes of index $\le-2$. In particular $(a_{-1}u)_0$ acts there by $a_{-1}u_0+u_{-1}a_0$. This proves the fiber assertion. Homogeneous lifts of a basis generate the cokernel by descent in weight, since terms in $A_+$ lower the necessary state weights by at least four. Every generating set must span the fiber.

For the sufficient condition, the annihilator $I$ of $R_M$ is a Poisson ideal by the module Leibniz rule. The bracket of $I^2$ with $R_M$ vanishes by the rule in the other argument. Thus $R_M$ is a coherent Poisson module over the finite type algebra $R_V/I^2$. Its zeroth Poisson homology is unchanged, and is finite-dimensional by \cite[Theorem 1.1 and Section 3.4]{ESpoisson}. In the last case $R_M/(R_V)_{>0}R_M$ is finite-dimensional by hypothesis, so descent in weight gives the required finite generation. The support is a closed Poisson subset and hence a union of leaves.
\end{proof}

\section{Traces and restricted products at the node}\label{sec:traces}

We return to a strongly rational $V$. We first describe the functionals annihilating sufficiently restricted products. The vacuum summand in this description will turn certain functionals into states of $V$. We then extract a functional at the node from a two-point trace. This step follows the method of Han \cite[Section 3]{Han}. We give the details of the extraction, including the case of several simple modules. The conformal weights of nonvacuum modules may be negative.

\subsection{Restricted products and the regular representation}

Let $M^i$, $0\le i<d$, represent the simple modules of the strongly rational VOA $V$, with $M^0=V$. Write $h_i$ for the lowest weight, $M^i(l)$ for the space of weight $h_i+l$ and $D_i=M^i(0)$. The fixed input in the proof of \cref{thm:split} is $V$. We allow any simple module $M$ here so that the same argument will apply to module coefficients in Appendix~\ref{sec:coeff}. For the spaces $\cR_{r,s}(M)$ of \cref{sec:branches} write
\[
 \cR^{(s)}(M)=\bigcup_{r\ge0}\cR_{r,s}(M),\qquad
 \cR_r=\cR_{r,0}(V),\qquad \cR=\cR^{(0)}(V).
\]

Omit $(M)$ when $M=V$. For an intertwining operator $\mathcal Y$ of type $\binom{M^j}{M\,M^i}$ put
\begin{equation}\label{eq:Qdef}
 Q_{\mathcal Y}(u,\lambda)(b)=\langle\lambda,\mathcal Y(b,1)u\rangle
   \qquad(u\in M^i,\ \lambda\in(M^j)',\ b\in M).
\end{equation}
The evaluation at $1$ uses a single mode for homogeneous entries, with $\log 1=0$. For $M=V$ we have just the module fields, and we write $Q^i$ for $Q_{Y_{M^i}}$.

For $a\in V_m$ and $F$ rational with possible poles at $0,1,\infty$ write
\begin{align}
 a(F)&=\Res_{w=1}F(w)Y_M(a,w-1)\,dw,\label{eq:ordinarykernel}\\
 a\langle F\rangle&=\sum_p [w^p]_0 F(w)\,a_p,\qquad
 a\langle F\rangle_\infty=\sum_p [w^p]_\infty F(w)\,a_p,\notag
\end{align}
using the first sum on a module vector and the second by precomposition on a restricted dual vector. Both act finitely.

Take $W=M'$ and a nonzero intertwining operator $\mathcal I$ of type $\binom{V}{M\,W}$, unique up to scale by duality. For $M=V$ take $W=V$ and $\mathcal I=Y$. Let $\vac^*$ denote the vacuum coefficient on $V$ and put $Q_u=Q_{\mathcal I}(u,\vac^*)$, so $Q_{\vac}=\vac^*$ in the vacuum case. We will use a linear map $\mathfrak p:\cR^{(s)}(M)\to W$ with $\mathfrak p Q_u=u$ and the following two properties. For $p\in\cR^{(s)}(M)$, $a\in V_m$ and $F$ regular off $1$ in the affine line with $F(w)=O(w^{m-2-s})$ at infinity,
\begin{equation}\label{eq:ptrans}
 \mathfrak p(-p\,a(F))=a\langle F\rangle\mathfrak p(p),\qquad
 \mathfrak p(-pT_M)=T_W\mathfrak p(p),
\end{equation}
where $T_M,T_W$ are the Virasoro translations.

\emph{The vacuum input.}
For \cref{thm:split} take $M=W=V$. We need \eqref{eq:ptrans} and only the normalization $\mathfrak p(\vac^*)=\vac$. These follow directly from the branch actions. Indeed $\vac^*\in\cR_{0,0}(V)$, since for $b\in V_l$ the expression
\[
        F(w)\vac^*Y(a,w-1)b,\qquad F=w^{m-1}f,\quad f\in J_{0,0},
\]
is a multiple of $F(w)(w-1)^{-m-l}$. This is regular at zero and $O(w^{-2})$ at infinity. Its residue at $1$ vanishes. At these orders the two translations are obtained from $\omega$ with multiplicative kernels $w^{-1},w$ by \cref{eq:branchnode,eq:rightleft}. The ordinary kernels are $1,w^2$, respectively, giving
\[
 L(-1)^{\rm left}\vac^*=-\vac^*T=0,\qquad
 L(-1)^\infty\vac^*=\vac^*(T+2H+L(1))=0
\]
by $L(1)V_1=0$. Thus $\vac^*$ is a vacuum vector for both actions by \eqref{eq:vactrans}.

At zero it gives an embedding of $V$ in $\bigcup_{r,s}\cR_{r,s}(V)$, which has a module retraction $p_0$ by regularity. Put $\mathfrak p=p_0\Pi^\infty$, where $\Pi^\infty$ projects onto weight zero in the vacuum isotypic summand at infinity, killing the other summands. The projection commutes with the action at zero and fixes $\vac^*$. For the first identity in \eqref{eq:ptrans}, $w^{1-m}F$ vanishes to order at least $s+1$ at infinity, so only the action at zero contributes. For the second,
\[
              -pT=L(-1)^{\rm left}p-L(1)^\infty p .
\]
The last term projects to zero since $L(1)V_1=0$ on each vacuum copy. Both precompositions preserve $\cR^{(s)}(V)$ by \cref{lem:chainact}.

\emph{The full space of matrix coefficients.}
We give the full calculation for later use with module coefficients in Appendix~\ref{sec:coeff} and at the node in Appendix~\ref{sec:nodevanishing}. For \cref{thm:split} one can pass directly to \cref{lem:separateE}.

\begin{lemma}\label[lemma]{lem:regular}
For a regular VOA $V$ of CFT type and a simple module $M$, let $M^i$ run over the simple modules and let $\mathcal I_{Mi}^j$ be the space of intertwining operators of type $\binom{M^j}{M\,M^i}$. For integers $r,s\ge0$ the maps \eqref{eq:Qdef} give an isomorphism
\begin{equation}\label{eq:regular}
 \bigoplus_{i,j}\mathcal I_{Mi}^j\otimes
     \bigg(\bigoplus_{k=0}^r M^i(k)\bigg)\otimes
     \bigg(\bigoplus_{l=0}^s(M^j)'(l)\bigg)
           \xrightarrow{\ \sim\ }\cR_{r,s}(M).
\end{equation}
With $S_M=L_M(-1)+L_M(0)$ we have
\begin{align}
 -Q_{\mathcal Y}(u,\lambda)\,a(F)
    &=Q_{\mathcal Y}(a\langle F\rangle u,\lambda)
          -Q_{\mathcal Y}(u,\lambda a\langle F\rangle_\infty),\label{eq:Qtranspose}\\
 -Q_{\mathcal Y}(u,\lambda)\,S_M&=(h_i+k-h_j-l)Q_{\mathcal Y}(u,\lambda)
                               \label{eq:QS}
\end{align}
for $u,\lambda$ of levels $k,l$, respectively.
\end{lemma}

\begin{proof}
This is the level truncation of Li's regular representation. Compare \cite[Theorem 4.14]{LiReg} and \cite[Proposition 3.5]{LiBim}. We give a direct proof to identify both actions in our coordinates. The main observation is that evaluation at $1$ loses no information. The weights recover the power of the variable, and the three residues in \eqref{eq:Qtranspose} recover Jacobi.

\emph{Which maps intertwine both actions?}
By \cref{prop:weak} we have commuting actions at zero and infinity on $\mathcal P=\bigcup_{r,s}\cR_{r,s}(M)$. By regularity this space is a direct sum, with multiplicities, of $M^i\otimes(M^j)'$. Indeed decompose first at zero. The commuting action at infinity on each multiplicity space is weak, since truncation on a map from $M^i$ can be checked on a single cyclic generator. Decompose again at infinity, using \eqref{eq:rightleft}.

A linear map $P:M^i\otimes(M^j)'\to\mathcal P$ intertwines both actions precisely when it satisfies \eqref{eq:Qtranspose} in place of $Q_{\mathcal Y}$. Indeed the ordinary kernel $F$ corresponds to $g=w^{1-m}F$, and the two finite Laurent expansions needed on a vector can be prescribed independently by interpolation as in \cref{prop:weak}. On the restricted dual the right modes are $\lambda\mapsto\lambda a_p$.

\emph{Recovering the variable.}
Given $P$, define on homogeneous inputs
\[
 \langle\lambda,\mathcal Y(b,z)u\rangle
       =z^e P(u,\lambda)(b),\qquad e=\wt\lambda-\wt b-\wt u .
\]
This defines a lower truncated field by the grading of $M^j$ and finite dimensionality of its weight spaces. The formula is forced for any intertwining operator by the $L(0)$ identity.

It suffices to test \eqref{eq:Qtranspose} on $F=w^p(w-1)^n$, $p,n\in\Z$, since these span the allowed rational functions. Multiply by $z^{e+p+n+1-m}$ and use the displayed definition. The result is
\begin{align*}
 &\Res_x (z+x)^p x^n
        \langle\lambda,\mathcal Y(Y_M(a,x)b,z)u\rangle\\
 &\quad=\Res_w w^p(w-z)^n
      \langle\lambda,Y_{M^j}(a,w)\mathcal Y(b,z)u\rangle\\
 &\qquad-\Res_w w^p(-z+w)^n
      \langle\lambda,\mathcal Y(b,z)Y_{M^i}(a,w)u\rangle .
\end{align*}
Expand each binomial in its second summand. For instance, the iterate term of index $i$ has powers $z^{p-i}$ from the binomial and $z^{e+n+i+1-m}$ from the field. These identities for all $p,n$ are precisely the coefficients of Jacobi. Taking $a=\omega$, $F=w$ also gives \eqref{eq:QS} and hence $P(u,\lambda)(T_M b)=eP(u,\lambda)(b)$, the derivative identity.

This calculation works in both directions. Starting from an intertwining operator, the common power cancels, giving \eqref{eq:Qtranspose}. For $F=w^{m-1}f$ with $f\in J_{r,s}$ its two end terms vanish when $k\le r$, $l\le s$. Thus $Q_{\mathcal Y}$ takes values in $\mathcal P$ and intertwines both actions. Starting from a map intertwining the actions, we have constructed its unique inverse image $\mathcal Y$.

\emph{The level bounds.}
Every element of $\cR_{r,s}(M)$ is killed by the modes at zero of degree below $-r$ and by those at infinity of degree below $-s$, by \cref{eq:branchnode,eq:rightleft}. On a simple module the common kernel of the modes of degree below $-r$ is exactly the sum of levels through $r$. Indeed a nonzero vector at level $k>r$ can be sent nontrivially to the top by a single mode of degree $-k$ by simplicity and \eqref{eq:singlemode}. This test applies to each homogeneous component separately, since a homogeneous mode shifts all weights by the same amount. Applying it in each factor gives exactly \eqref{eq:regular}.
\end{proof}

For later use, read \eqref{eq:regular} with $M=V$ as a statement about matrices. As $a$ varies over $V$, the entries of $Y_{M^i}(a,1)$ from levels $0,\ldots,r$ to levels $0,\ldots,s$ can be prescribed arbitrarily, for all $i$ at once. This recovers the interpolation in \cref{lem:traceweight} and identifies the resulting functionals with the restricted dual spaces at the node.

\emph{The projection for a general input.}
Return to strongly rational $V$ and put $W=M^\prime$ as above. In \eqref{eq:regular} project to the summand with factors $W,V'$ and evaluate $V'$ on $\vac$, using $\mathcal I$ as basis in the multiplicity space. This gives $\mathfrak p Q_u=u$. The first identity in \eqref{eq:ptrans} follows because the infinity term in \eqref{eq:Qtranspose} vanishes by the growth bound. In the second, taking $a=\omega$, $F=1$ gives the extra term $-Q_{\mathcal Y}(u,\lambda L(-1))$. This term stays in $\cR^{(s)}(M)$ and projects to zero since $T\vac=0$.

\subsection{The coefficient of \texorpdfstring{$E_2$}{E2}}

Let $A_*=A_{(E_4-1,E_6-1)}$ and use a subscript $*$ for evaluation at $(1,1)$. Fourier expansion embeds $A_*$ into $R=\C[[q]]$ by the algebraic independence of $E_4,E_6$ \cite[Proposition 4]{Zag}. Write $A_j(a)=a_{\wt a-1+j}$ on homogeneous inputs and extend linearly. For a degree-zero operator $C$ on $V$ set
\[
 \tau_q(C)=\frac{\tr_V C q^H}{\tr_V q^H},
       \qquad \varphi_q(a)=\tau_q(o(a)).
\]
The constant coefficient of $\varphi_q(a)$ is $\vac^*(a)$. Our immediate aim is to extract this number from a term $(E_2/12)\varphi_q(a)$ in a sum of traces.

\begin{lemma}\label[lemma]{lem:separateE}
Let $f_j,g_j$ be meromorphic functions on $\HH$ for finitely many nonnegative integers $j$. We use just two transformation laws of weight $j$. For some common integer $N>0$ assume that each of $h=f_j$ and $h=g_j$ satisfies
\[
       h(\tau+N)=h(\tau),\qquad
       h\left(\frac{\tau}{1+N\tau}\right)=(1+N\tau)^j h(\tau).
\]
This holds in particular for modular forms on $\Gamma(N)$. If
\[
                     \sum_j f_j+(E_2/12)\sum_j g_j=0 ,
\]
then every $f_j,g_j$ vanishes.
\end{lemma}

\begin{proof}
Fix a generic $\tau$. Evaluate at $(\tau+u)/X$ with $X=1+m(\tau+u)$, where $u\in N\Z$ and $m=\pm N$. The two signs use the second transformation and its inverse. Logarithmic differentiation of the transformation of $\Delta$ gives the extra term $mX/(2\pi i)$ below. Thus
\[
       \sum_j X^j f_j(\tau)+
          \left(X^2\frac{E_2(\tau)}{12}+\frac{mX}{2\pi i}\right)
                                      \sum_j X^j g_j(\tau)=0 .
\]
For each sign this is a polynomial identity in $X$, since $u$ varies. Subtract the two polynomials to get $\sum_j X^j g_j(\tau)=0$, then $\sum_j X^j f_j(\tau)=0$.
\end{proof}

Take $N$ clearing the denominators of all $h_i-c/24$. On the column of one-point traces of a state of bracket weight $j$, translation by $N$ acts trivially. So does its conjugate by inversion, with the weight-$j$ slash action, by \cite[Theorems 5.4 and 10.1]{DLM} for the two identity automorphisms. Concretely the second matrix in the lemma is the conjugate of translation by $-N$,
\[
       \begin{pmatrix}1&0\\N&1\end{pmatrix}=\sh\,\tht^{-N}\sh^{-1}.
\]
Equivalently, the normalized trace
\[
 \varphi_q(a)=
 \frac{\tr_V o(a)q^{H-c/24}}{\chi_V(\tau)}
\]
satisfies both laws for $a$ of bracket weight $j$, since the denominator has weight zero.

Let $\mathcal M\subset R$ be the $A_*$-span of the $\varphi_q(a)$, $a\in V$. Clearing the denominators from $A_*$ and separating the bracket weights, \cref{lem:separateE} gives a well-defined $A_*$-linear map

\begin{equation}\label{eq:extract}
 \mathfrak e_q:\mathcal M+(E_2/12)\mathcal M\longrightarrow R,\qquad
                r+(E_2/12)s\longmapsto s .
\end{equation}
Write $\mathfrak e=[q^0]\mathfrak e_q$. We will need the whole series $\mathfrak e_q$ to extend the constant term across the extra relations that can arise at $q=0$.

\emph{General traces.}
For \cref{thm:split} one can now pass to \cref{sec:connection}. We will apply \eqref{eq:extract} only to the scalar insertion in \eqref{eq:Tscalar}. The following computation gives the values at arbitrary insertions and will also be used for derivations.

For an elliptic kernel $f\in\cF_1$ let $f_j^{\rm out}$ and $f_j^{\rm in}$ denote its coefficients of $w^j$ in $1<|w|<|q|^{-1}$ and $|q|<|w|<1$, respectively. Use the same notation for $fk$. We use the trace calculation of \cite[Lemma 3.2]{Han}.

\begin{lemma}\label[lemma]{lem:extract}
Let $V$ be strongly rational. For $a,b\in V$ and $f\in\cF_1$,
\begin{align}
 \varphi_q(a\{f\}b)&=0,\label{eq:qward}\\
 U_q(a,f,b):=\sum_{j\in\Z}f_j^{\rm out}
        \tau_q(A_j(a)A_{-j}(b))
    &=-\varphi_q(a\{fK\}b)+(E_2/12)\varphi_q(a\{xf\}b).\label{eq:Uq}
\end{align}
In particular
\begin{equation}\label{eq:Ustar}
 \mathfrak e(U_q(a,f,b))=
 U(a,f_*,b):=\vac^*\Res_x x f_*(e^x)Y[a,x]b .
\end{equation}
The notation $f_*(e^x)$ uses the rational kernel in the multiplicative coordinate after specialization.
\end{lemma}

\begin{proof}
For any rational $h(w)$ with possible poles only at $0,1,\infty$, the component Jacobi identity gives
\begin{equation}\label{eq:han}
 o(a\{h\}b)=
 \sum_{j\in\Z}\big(h_j^{\rm out}A_j(a)A_{-j}(b)
                 -h_j^{\rm in}A_{-j}(b)A_j(a)\big).
\end{equation}
By partial fractions it suffices to use $h=w^l(w-1)^s$ with $l,s\in\Z$. For such a monomial $w^l(w-1)^s$, \eqref{eq:han} is the component identity with indices $\wt a+l-1,s,\wt b-l-s-1$ in the order of \cite[(2.1)]{Shen}. Equivalently take the difference of the outside and inside expansions at $w=1$ and use associativity. The identity applies coefficientwise to $h=f$ and $h=fk$, by \eqref{eq:k} and the definitions. At fixed $q$-order and fixed level all sums are finite by truncation.

Cyclicity gives $\tau_q(A_{-j}(b)A_j(a))=q^j\tau_q(A_j(a)A_{-j}(b))$.
By ellipticity $f^{\rm in}(qw)=f^{\rm out}(w)$, and \eqref{eq:k} gives
$k^{\rm in}(qw)=k^{\rm out}(w)+1$. For positive $j$ the outside coefficients of $f$ and $fk$ are divisible by $q^j$, and for negative $j$ the rightmost $A_{-j}(b)$ kills the levels below $-j$. Thus taking the trace in \eqref{eq:han} is legitimate coefficientwise. The two choices of $h$ give \eqref{eq:qward} and
$U_q=-\varphi_q(a\{fk\}b)$, respectively. Substitution of \eqref{eq:KP} proves \eqref{eq:Uq}. The two residues on its right have coefficients in $A$, so \eqref{eq:Ustar} follows.
\end{proof}
\section{Specialization of the extension trace}\label{sec:connection}

For the splitting problem we need a functional on the chains of $B$ with prescribed values only on $(\mathbf e,f,b)$. The field of $\mathbf e$ on $B$ is multiplication by $\e$. Its off-diagonal entry is the identity. Thus in the trace of \eqref{eq:Tq} below we will only have to take a constant term of $f$ to obtain
\[
       \big(c_0(f)+(E_2/12)c_2(f)\big)\varphi_q(b)
        \ \ \xrightarrow{\ \mathfrak e_q\ }\ \ c_2(f)\varphi_q(b)
        \ \ \xrightarrow{\ [q^0]\ }\ \ c_2(f_*)\vac^*(b).
\]
Here $c_0,c_2$ are the coefficients of $1,P_2$ in the basis of $\cF_1$. The difficulty is that $\mathfrak e_q$ need not be defined on the trace of a general chain. On the kernel of reduction, generated by the ideal chains, we can apply $\mathfrak e_q$ to the trace. We extend the resulting map to all chains after multiplication by a common factor $q^n$. The coefficient of $q^n$ then recovers the desired constant term on the kernel. We also record the full prescription \eqref{eq:Ustar} on the ideal.

Write $\cC(B)_R=\cC(B)\otimes_A R$, with $R=\C[[q]]$, and similarly for other modules.

\subsection{The trace on an extension}

Following \cite[Section 9]{VEH2} we take the trace of the off-diagonal entry of the fields on an extension. We give the calculation with module coefficients so that it also applies in Appendix~\ref{sec:coeff}. For \cref{thm:split} take $M=W=V$ and $\mathcal I=Y$ throughout.

Let $V$ be strongly rational, $M$ a simple module of integral lowest weight $h$, $W=M'$ and $\mathcal I$ as in \eqref{eq:ptrans}. Let $B$ be a graded square-zero extension of $V$ by $W$ with the conformal grading and translation on the ideal. Thus with $\iota:W\to B$ the inclusion we have
\begin{equation}\label{eq:coeffop}
 Y_B(a,z)\iota u=\iota Y_W(\pi a,z)u,\qquad
 Y_B(\iota u,z)a=\iota Y^{\rm op}(u,z)\pi a,\qquad
 Y^{\rm op}(u,z)d=e^{zT_W}Y_W(d,-z)u .
\end{equation}
Write $M_a^L(w)=Y_L(w^H a,w)$ on a $V$-module $L$ and $I_b(t)=\mathcal I(t^{H_M}b,t)$. Split $B$ as a graded vector space into $\iota W$ and a lift of $V$, and put
\[
 Y_B(w^{H_B}a,w)=
 \begin{pmatrix}
  M_{\pi a}^{W}(w)&\Sigma_a(w)\\
  0&M_{\pi a}^{V}(w)
 \end{pmatrix}.
\]
For the expansion $|q|<|w|<1$ use the constant Laurent coefficient
\begin{equation}\label{eq:Tq}
 \mathcal T_q(a,f,b)=\operatorname{CT}_w
       f(\log w)\,\tau_q\big(I_b(1)\Sigma_a(w)\big).
\end{equation}
Here we first select the modes of total degree zero and then take the normalized trace on $V$. The constant term and the trace are taken coefficientwise in $q$, as justified below. In particular $\Sigma_{\iota u}(w)=Y^{\rm op}(w^{H_W}u,w)$.

\begin{lemma}\label[lemma]{lem:mixtrace}
For $B,M,W,\mathcal I$ as above and any graded vector space splitting, the functional \eqref{eq:Tq} is $A$-linear on $\cC(B;M)$ with values in $R$. For $M=W=V$ it gives $\mathcal T_q(\iota a,f,b)=U_q(a,f,b)$. If $D:V\to W$ is a degree-preserving derivation, then
\begin{equation}\label{eq:traceder}
 \tau_q\big(I_{a\{f\}b}(1)D\big)
   =\operatorname{CT}_w f(\log w)\,
       \tau_q\big(I_b(1)Y^{\rm op}(w^{H_W}Da,w)\big).
\end{equation}
Identity \eqref{eq:traceder} uses only $V,M,W,\mathcal I,D$.
\end{lemma}

\begin{proof}
Translation follows from $w\partial_w\Sigma_a(w)=\Sigma_{(T_B+H_B)a}(w)$. For \eqref{eq:d2} use variables $u,v,t$ for $a,d\in B$ and $b\in M$, putting $x=\log(u/t)$, $y=\log(v/t)$. Each ordered product below denotes the constant term in $u,v,t$ of its normalized trace times $F(x,y)$, expanded with absolute values decreasing in the displayed order and the last greater than $|q|$ times the first. The common scaling degree is zero.

Indeed at $q$-degree $s$ in $F$, a monomial with exponents $j_1,j_2,j_3$ in the displayed order satisfies
\[
 j_1+j_2+j_3=0,\qquad j_1\le s,\qquad j_1+j_2\le s.
\]
In \eqref{eq:k} the degree-zero expansions use nonnegative powers of the ratio of a smaller variable to a larger one. Each reversed power $l>0$ costs at least $l$ in $q$-degree. The bounds persist under logarithmic differentiation and products, and the logarithms cancel in $Z$. In the trace on $V_L$ the intermediate weights $L+j_1$ and $L+j_1+j_2$ are at least $\min(0,h)$, leaving only finitely many triples. The two-field calculation uses just the first partial sum, and the normalization divides by a unit series.

Suppress $\pi$ and write $I=I_b(t)$. The three terms of \eqref{eq:d2}, with signs, give
\begin{align*}
 &M_d^V I\Sigma_a-I M_d^W\Sigma_a,\\
 &-M_a^V I\Sigma_d+I M_a^W\Sigma_d,\\
 &-I M_a^W\Sigma_d-I\Sigma_a M_d^V+I M_d^W\Sigma_a+I\Sigma_d M_a^V .
\end{align*}
The first two lines use the intertwining operator Jacobi identity. The third uses the off-diagonal entry of the Jacobi identity on $B$. For instance in the diagonal residue set $u=ve^z$, so that
\[
 Y_B(u^{H_B}a,u-v)v^{H_B}d=v^{H_B}Y[a,z]d,\qquad du/u=dz .
\]
At fixed $q$-degree the kernel is rational with denominators products of powers of the variables and their differences. Expand the factors involving the spectator, either outermost or innermost, in the corresponding ratios. For each spectator power only finitely many terms occur since these expansions run in one direction. The remaining terms are Laurent monomials in the adjacent variables times integral powers of their difference. Thus the differences of ordered expansions are precisely the component Jacobi identities, as in \eqref{eq:han}.

Cycling a leftmost $M_a^V(u)$ to the right replaces $u$ by $qu$ in the field, or equivalently $u$ by $q^{-1}u$ in the kernel. To see the reindexing, let $u^{j_1}$ be the kernel power of this first variable. The corresponding field mode lowers weight by $j_1$, so the new trace starts at $L+j_1$ in place of $L$. At the same time the kernel degree in $q$ changes from $s$ to $s-j_1\ge0$. The total degree is unchanged. Ellipticity gives the expansion for the new order. After cancelling the terms containing $M_d^W$ or $M_a^W$, the remaining pairs cancel by this cyclic permutation. The same cycling for two factors gives $U_q$ on the ideal in the vacuum case by \eqref{eq:Uq}.

For any degree-preserving $D:V\to W$, apply \eqref{eq:han} with $\mathcal I$ at the fixed point and $D$ on the right. Cycling the outside product $M_a^V I D$ to the inside gives
\[
 \tau_q\big(I_{a\{f\}b}(1)D\big)
   =\operatorname{CT}_w f(\log w)\,
       \tau_q\big(I_b(1)(D M_a^V(w)-M_a^W(w)D)\big)
       \qquad(a\in V).
\]
For a derivation the difference in parentheses is $Y^{\rm op}(w^{H_W}Da,w)$, proving \eqref{eq:traceder}.

This calculation also describes the dependence on the splitting. Replacing a graded lift of $V$ by its sum with $\iota D$ adds $M_{\pi a}^W D-D M_{\pi a}^V$ to $\Sigma_a$ for $a\in B$. Thus the trace changes by $-\tau_q(I_{(\pi a)\{f\}b}(1)D)$, which factors through $d_1$. In particular its values on ideal chains are independent of the lift.
\end{proof}

\subsection{One denominator for all chains}

Take $B$ as in \cref{thm:split}, with $M=W=V$. Over $A$ put
\[
        P=\cC(B),\qquad
        K=\ker\big(\Pi:P\longrightarrow\cC(V)\big).
\]
The map is surjective. The ideal chains $(\iota a,f,b)$ generate $K$, since each relation on the target lifts by lifting the moving inputs in \eqref{eq:partial} and \eqref{eq:d2}.

\emph{One moving state suffices.}
Take a lift $\hat a\in B$ of $a$ and apply \eqref{eq:d2} to $\hat a,\mathbf e,b$ with kernel $Z(x,y)f(y)$. The first term vanishes since $\pi\mathbf e=0$. At $x=y$ the residue of $Z$ is one and $Y[\hat a,z]\mathbf e$ is regular with constant term $\iota a$. Thus
\begin{equation}\label{eq:unitkernel}
     (\iota a,f,b)=-\Res_x(\mathbf e,Z(x,y)f(y),Y[a,x]b).
\end{equation}
All generators on the right have the same moving state $\mathbf e=\e\vac$. Since $\Sigma_{\mathbf e}=\id$, their traces are
\begin{equation}\label{eq:Tscalar}
  \mathcal T_q(\mathbf e,f,b)
     =\left(c_0(f)+(E_2/12)c_2(f)\right)\varphi_q(b),\qquad
                   c_2(f)=\Res_x x f(x),
\end{equation}
where $c_0(f)$ is the coefficient of $1$ in the basis $1,P_2,P_3,\ldots$. Indeed the constant Laurent coefficient in $w$ of $P_2=k'+E_2/12$ is $E_2/12$, since $\partial_x=w\partial_w$. The same argument gives zero for $P_l$ with $l>2$, and only $P_2$ has an $x^{-2}$ term.

Hence $\mathcal T_q(K)$ lies in the domain of \eqref{eq:extract}, giving the $A$-linear map
\[
  \psi=\mathfrak e_q\mathcal T_q:K\longrightarrow R,\qquad
               \psi(\mathbf e,f,b)=c_2(f)\varphi_q(b).
\]
In particular $[q^0]\psi(\mathbf e,f,b)=c_2(f_*)\vac^*(b)$. This uses only the first assertion of \cref{lem:mixtrace}. For the full prescription, its second assertion and \cref{lem:extract} give $[q^0]\psi(\iota a,f,b)=U(a,f_*,b)$.

To descend $[q^0]\psi$ directly we would need its vanishing on the kernel of $K\to P_R/qP_R$. Such vanishing need not hold for a general submodule, as the example after the next lemma shows. We retain the series, extend a multiple of it, and only then take a coefficient.

\begin{lemma}\label[lemma]{lem:denominator}
Let $K\subset P$ be $A$-modules with $P/K$ a direct sum of a free module and a finitely generated module. Put $R'=\C[[q]]$ or $\C\{q\}$, with $A$ acting by Fourier expansion. There is an integer $n\ge0$ such that for every $R'$-module $L$ and $A$-linear map $\psi:K\to L$ there is an $R'$-linear map
\begin{equation}\label{eq:deep}
       \widetilde\psi:P\otimes_A R'\longrightarrow L,\qquad
       \widetilde\psi(x\otimes1)=q^n\psi(x)\quad(x\in K).
\end{equation}
\end{lemma}

\begin{proof}
In $P/K$ take a basis of the free summand and a maximal linearly independent subset of a finite generating list for the other summand. Lift them to $P$ and let $F$ be their span. Then $K\cap F=0$ and $P/(K+F)$ is finitely generated and torsion. Thus a single nonzero $g\in A$ satisfies
\[
                        gP\subseteq K\oplus F .
\]
Write $g(q)=q^n u(q)$ with $u$ a unit, possible since the Fourier expansion is injective. Send $p\in P$ to $u^{-1}\psi(\proj_K(gp))$ and extend scalars by linearity. This gives \eqref{eq:deep}.
\end{proof}

For example, for $K=\Delta A\subset P=A$ and $\psi(\Delta)=1$, the coefficient at zero cannot extend on the special fiber. Multiplication by $q$ suffices since $\Delta=q+O(q^2)$. In general the coefficient of $q^n$ in \eqref{eq:deep} for $L=R'$ gives the original constant term and kills $q^{n+1}P_{R'}$.

\subsection{Lifting the residue relations modulo a power of \texorpdfstring{$q$}{q}}

The order $n$ in \eqref{eq:deep} tells us how far to restrict the chains. We use the same precision for the two moving points and for their collision.

\begin{lemma}\label[lemma]{lem:periodize}
Let $N\ge1$. Every one- or two-variable kernel in the restricted nodal presentation at orders $(N-1,N-1)$ has an elliptic lift in $\cF_1$ or $\cF_2$ over either $R'$ of \cref{lem:denominator}, congruent to it modulo $q^N$ as a series of rational functions. This includes all Laurent coefficients along the divisors in \eqref{eq:d2}. In one variable use
\begin{equation}\label{eq:periodize}
                   \cP f(w)=\sum_{i\in\Z}f(q^i w).
\end{equation}
For $B,M$ as in \cref{sec:residues}, sending $(a,f,b)$ to $(a,\cP f,b)$ induces a map from the restricted nodal presentation to $\cC(B;M)_{R'}/q^N\cC(B;M)_{R'}$ compatible with $d_1$ modulo $q^N$.
\end{lemma}

\begin{proof}
For $f$ vanishing to order $N$ at both ends, each summand with $i\ne0$ starts at order $N|i|$. The series converges normally on compact sets off the poles by geometric decay. By \eqref{eq:k},
\[
                  \cP\gamma=k'(x)=P(x)-E_2/12 .
\]
Logarithmic derivatives of $\gamma$ span $J$, so $\cP f$ belongs to $\cF_1$ over $\C\{q\}$ and hence also over $\C[[q]]$.

In two variables use \eqref{eq:doubleperiod}. By \eqref{eq:sixorders} a term can contribute below degree $N$ only if all three exponents $i,j,0$ are equal.

All congruences hold coefficientwise in rational functions, so we can take Laurent coefficients along each divisor. The pole orders along the original divisors are bounded independently of the power of $q$, as is seen on the finitely many elliptic generators used. Thus extracting each residue uses only finitely many terms by lower truncation. For \eqref{eq:d2}, the resulting one-variable kernels and the periodizations of the nodal ones agree modulo $q^N$ also in the free basis $1,P_l$, since its specialization is independent by pole orders. Translation commutes with periodization by logarithmic differentiation. The single residue gives compatibility with $d_1$.
\end{proof}

\begin{proposition}\label[proposition]{prop:specialize}
Let $B$ be a graded first-order deformation of a strongly rational VOA $V$. For some $N\ge1$ there exists a functional $\ell_0$ on the restricted nodal presentation at orders $(N-1,N-1)$ with
\begin{equation}\label{eq:fullpres}
 \ell_0(\iota a,f,b)=U(a,f,b)
      \qquad(a,b\in V,\ f\in J_{N-1,N-1}).
\end{equation}
\end{proposition}

\begin{proof}
For $K\subset P=\cC(B)$ above, the quotient $\cC(V)$ has the required decomposition by \cref{prop:finiteA}. Apply \cref{lem:denominator} to $\psi=\mathfrak e_q\mathcal T_q$ and take $N=n+1$. The functional $[q^n]\widetilde\psi$ kills $q^N P_R$ and hence pulls back to the restricted nodal presentation by \cref{lem:periodize}. Since the lift of an ideal chain uses only ideal chains and $\cP f$ reduces to $f$ at $q=0$, the resulting functional has values \eqref{eq:fullpres}.
\end{proof}

\section{From a nodal functional to a derivation}\label{sec:nodal-der}

The objective in this section is to turn the restricted functional of \cref{prop:specialize} into a derivation for the nonnegative products. We first arrange that translation at zero has exact action on the functional. Once this is done we can extend the allowed orders of the test functions at zero. The translation relation determines a unique extension once a primitive for the exact action is fixed. Its error on general kernels is a single coefficient to which we apply \eqref{eq:ptrans}. All maps and functionals in this section are over $\C$.

\subsection{Projection to the two vacuum lines}

Choose a lift $\widehat\omega$ with zeroth mode $T_B$ as in \cref{lem:zeromode}\textup{(3)}. The operation $\mathsf L_{w^{-1}}(\widehat\omega)$ acts on the fixed state by translation. We want its transpose to kill a class with the prescribed values on the ideal. Projection to weight zero alone would retain level $j$ of every nonvacuum module of lowest weight $-j$, $j\in\Z_{\ge0}$. At each end we therefore project first onto the sum of the copies of $V$ and only then onto weight zero.

On a weak $V$-module let $\Pi$ project onto the weight-zero space in the $V$-isotypic summand, killing all other isotypic summands. This is natural for module maps by regularity. In particular, if a linear condition on a pair of vectors defines a submodule of a direct sum, projecting both vectors preserves that condition. We apply this observation to the prescribed values.

\begin{lemma}\label[lemma]{lem:vacproj}
Let $B$ be a graded first-order deformation of a strongly rational VOA $V$. For some $r,s\ge0$ there is a functional $\ell$ on the restricted nodal presentation at orders $(r,s)$ with
\begin{equation}\label{eq:epres}
 \ell(\iota a,f,b)=U(a,f,b)\qquad(a,b\in V,\ f\in J_{r,s})
\end{equation}
and with $\ell\,\mathsf L_{w^{-1}}(\widehat\omega)$ exact on sufficiently restricted chains, increasing only $r$ if necessary.
\end{lemma}

\begin{proof}
Consider the following subspace of $\mathcal E^{\rm node}\oplus\mathcal P$, where $\mathcal P=\bigcup_{r,s}\cR_{r,s}(V)$. A pair $([\ell],p)$ belongs to the subspace if, on all sufficiently restricted chains,
\begin{equation}\label{eq:pairedproj}
               \ell(\iota a,f,b)=p\big(a\{xf\}b\big).
\end{equation}
Here $x=\log w$ is used only in the residue at $1$. This condition is independent of representatives since exact functionals vanish on ideal chains. By \cref{prop:specialize} the pair $([\ell_0],\vac^*)$ satisfies it.

One may impose \eqref{eq:pairedproj} just at $a=\vac$ for \eqref{eq:vaconly}, or at every $a$ for the full statement. In either case the subspace is stable under both actions of \cref{prop:weak}. In the first case the condition is
\[
                \ell(\mathbf e,f,b)=c_2(f)p(b).
\]
For $d\in B$, the moving term in \eqref{eq:action1} vanishes since $Y[d,z]\mathbf e$ is regular. The fixed term simply replaces $b$ by $(\pi d)\{g\}b$ on both sides.

For general $a$, the moving terms give the commutator of $(\pi d)\{g\}$ with $a\{xf\}$ and the fixed term gives the reverse product. Thus
\[
  (\ell\,\mathsf L_g(d))(\iota a,f,b)
                =p\big((\pi d)\{g\}\,(a\{xf\}b)\big).
\]
Here $g$ is a kernel from \eqref{eq:branchnode}. The factor $x$ stays with $f$. In both cases the pole orders of $g$ bound the loss of orders independently of the states. The same kernel and sign act on both components, also after \eqref{eq:rightleft}.

As shown before \cref{lem:regular}, $\vac^*$ is a vacuum vector for both actions. Apply $\Pi$ at zero and then at infinity to the pair. The projections commute with the other action by naturality. They leave $\vac^*$ fixed, so the new class is on both vacuum lines and still satisfies \eqref{eq:epres}.

On $\mathcal E^{\rm node}$ the negative transpose of $\mathsf L_{w^{-1}}(\widehat\omega)$ is
\[
             \omega^{\rm left}_0-R_0(\omega).
\]
In fact the sum of the two interpolating kernels for mode zero differs from $w^{-1}$ by an element of $J_{r,s}$ at the orders of the representative. Now $\omega^{\rm left}_0=L(-1)$ at zero and $R_0(\omega)=\omega^\infty_2=L(1)$ at infinity by \eqref{eq:rightleft}. Both kill the resulting class. Vanishing in the direct limit gives exactness after a finite increase of both orders. Restrict the representative to the resulting order $s$ at infinity. From now on this $s$ is fixed, and any further restriction needed at zero increases only $r$.
\end{proof}

\subsection{An action on restricted functionals}

We keep the order $s$ at infinity fixed, increasing only the order at zero. For the proof of \cref{thm:split}, take $B,\ell,r,s$ from \cref{lem:vacproj} and $M=W=V$. We state the argument also for the following data, to be used in Appendices~\ref{sec:coeff} and~\ref{sec:nodevanishing}.
\begin{itemize}
\item The VOA $V$ is strongly rational, $M$ is a simple module of integral lowest weight $h$, and $W=M'$. We use the notation of \cref{lem:regular} and \eqref{eq:ptrans}. For $u\in W$ write
\[
   Y^{\rm op}(u,z)b=e^{zT_W}Y_W(b,-z)u=\sum_{j\in\Z}u^{\rm op}_j b\,z^{-j-1}
                       \quad(b\in V).
\]
\item The map $\pi:B\to V$ is the identity or a graded square-zero extension by $W$ with its conformal grading and translation. We have a lift $\widehat\omega\in B_2$ of $\omega$ with $\widehat\omega_0=T_B$.
\item The functional $\ell$ is on the restricted nodal presentation at $(r,s)$, with fixed input $M$ acted on through $\pi$. Thus in \eqref{eq:d2} and $d_1$ the actions on this input use the module field. We assume $r,s\ge\max(0,-h)$ and that $\ell\,\mathsf L_{w^{-1}}(\widehat\omega)$ is exact after increasing $r$. All identities below involving $d_1$ or the action on chains use only the module Jacobi identity at the fixed point.
\end{itemize}

For $a\in B_m$ write
\[
 \alpha=a(F),\qquad F(w)=w^{m-1}f(w),
\]
where $F$ is rational with only possible finite pole at $1$ and $F(w)=O(w^{m-2-s})$ at infinity. Regard $a(F)$ as a symbol, linear in both entries for each fixed $m$. Its action on the fixed input is the residue in \eqref{eq:ordinarykernel} with state $\pi a$. We keep the symbol even if this action is zero, as happens for $a$ in the ideal. We abbreviate $(\pi a)\langle F\rangle$ to $a\langle F\rangle$ on $W$. Write $\alpha'=a(F')$ for the ordinary derivative of the kernel. Call $\alpha$ restricted to level $r$ if $f\in J_{r,s}$, equivalently $\ord_0 F\ge m+r$.

The following rules express all actions in ordinary coordinates. Write $\beta=u(G)$ and put
\begin{equation}\label{eq:currentbr}
 [\alpha,\beta]=\sum_{j\ge0}(a_j u)(F^{(j)}G),\qquad
 F^{(j)}=\frac1{j!}\partial_w^j F.
\end{equation}
The coefficient functions on the right are allowed since the state has weight $m+\wt u-j-1$ and the growth degree at infinity is at most $m+\wt u-j-4-2s$. The rule gives the commutator on the fixed input. On a chain with $\beta$ sufficiently restricted, the action in \eqref{eq:action1} becomes
\begin{equation}\label{eq:currentact}
 L_\alpha(\beta,b)=([\alpha,\beta],b)+(\beta,\alpha b).
\end{equation}
Here $(\beta,b)$ denotes the chain with the corresponding multiplicative kernel $G(w)w^{1-\wt u}$. Indeed the moving-point calculation is \eqref{eq:branchdiagonal} with $n=0$, $f=F$ and $g=G$. The ordinary form of the translation relation is
\begin{equation}\label{eq:transrel}
 ((T_Ba)(F),b)+(a(F'),b)=0
\end{equation}
when the symbols are sufficiently restricted. In fact, writing $F=w^m f$ for the first symbol, $F'=w^{m-1}(mf+w\partial_w f)$.

Take $X=\widehat\omega(1)$ separately, with $\widehat\omega=\omega$ for $B=V$. Its multiplicative kernel $w^{-1}$ preserves the order condition at infinity. On the fixed state $X$ acts by $T_M$. At the moving state $\widehat\omega_0=T_B$, so by \eqref{eq:transrel} on sufficiently restricted chains
\begin{equation}\label{eq:Xonly}
       \ell L_X(\alpha,b)=-\ell(\alpha',b)+\ell(\alpha,T_M b).
\end{equation}
Write $(dp)(\beta,b)=p(\beta b)$ for $p\in M^*$. We use equality of functionals on all chains of some common sufficiently high level. In this sense $\ker d=\cR^{(s)}(M)$ by definition. This kernel is stable under precomposition with $T_M$ and each $\alpha$, by \eqref{eq:Qtranspose}.

\subsection{Solving the translation equation}

Choose $\lambda\in M^*$ with $\ell L_X=d\lambda$. We keep this choice separate even when $X$ itself is an allowed symbol. At first we know the functional only on kernels vanishing to high order at zero. The translation equation extends it uniquely, one order at a time. The value left over at order zero will give the desired map.

\begin{lemma}\label[lemma]{lem:lambdaextension}
For a fixed choice of $\lambda$ with $\ell L_X=d\lambda$, there is a unique linear assignment $\alpha\mapsto\Lambda_\alpha\in M^*$ agreeing with $\ell(\alpha,\cdot)$ at some common sufficiently high level and satisfying
\begin{equation}\label{eq:normalizedlift}
       \lambda\alpha-\Lambda_\alpha T_M+\Lambda_{\alpha'}
                         = F(0)P_a\qquad(\alpha=a(F))
\end{equation}
for some $P_a\in M^*$. In fact $P_a\in\ker d$, and for each fixed symbol $\alpha$ we have
\begin{equation}\label{eq:lifta}
                        \ell L_\alpha=d\Lambda_\alpha .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Lowering the order at zero.}
Choose $R\ge r$ such that $\ell L_X=d\lambda$ at level $R$. Fix $a\in B_m$. Let $\mathcal F_i$ be the space of allowed kernels for weight $m$ with $\ord_0 F\ge i$. Put $N=m+R\ge0$. On $\mathcal F_N$ we must start with $\Lambda_{a(F)}=\ell(a(F),\cdot)$, taking $R$ larger if needed to compare two possible solutions. By \eqref{eq:Xonly} we have
\begin{equation}\label{eq:liftstep}
           \Lambda_{a(F')}=\Lambda_{a(F)}T_M-\lambda a(F)
                          \qquad(F\in\mathcal F_{N+1}).
\end{equation}
For every $i\ge1$ differentiation induces an isomorphism
\begin{equation}\label{eq:jetpolynomial}
     \mathcal F_i/\mathcal F_{i+1}
          \xrightarrow{\ \partial_w\ }\mathcal F_{i-1}/\mathcal F_i .
\end{equation}
Indeed both quotients record a single Taylor coefficient and differentiation multiplies it by $i$. An explicit inverse sends the class of $F\in\mathcal F_{i-1}$ to the class of
\[
                  G(w)=\frac{wF(w)}{i(1-w)} .
\]
The multiplier is bounded at infinity, so $G\in\mathcal F_i$ even when $F$ attains the growth bound there. At zero, $F-G'\in\mathcal F_i$.

Suppose $\Lambda$ is defined on $\mathcal F_i$ and \eqref{eq:liftstep} holds on $\mathcal F_{i+1}$. To make it hold on $\mathcal F_i$ we must set
\[
    \Lambda_{a(F)}=\Lambda_{a(F-G')}+\Lambda_{a(G)}T_M-\lambda a(G).
\]
Every term on the right is known. Any other choice of $G$ with the same properties differs by an element of $\mathcal F_{i+1}$, so \eqref{eq:liftstep} makes the value independent of the choice. For $F\in\mathcal F_i$ we can take $G=0$, and for $F=G'$ the formula gives \eqref{eq:liftstep}. Descending to $i=1$ gives a unique extension, linear in $a$ and $F$. For $N=0$ no step is needed. The difference between the two sides of \eqref{eq:liftstep} now vanishes on $\mathcal F_1$, so it has the form $F(0)P_a$ of \eqref{eq:normalizedlift}.

\emph{Transferring orders between two variables.}
For $\alpha=a(F)$ and $\beta=u(G)$, $u\in B_l$, form the error in the product relation
\[
 C(\alpha,\beta)=\Lambda_\alpha\beta-\Lambda_\beta\alpha-\Lambda_{[\alpha,\beta]},
\]
using exactly the representative \eqref{eq:currentbr} for the bracket. Substituting \eqref{eq:normalizedlift} gives
\begin{align}
  &C(\alpha',\beta)+C(\alpha,\beta')-C(\alpha,\beta)T_M\notag\\
  &\qquad=F(0)P_a\beta-G(0)P_u\alpha
           -G(0)\sum_{j\ge0}F^{(j)}(0)P_{a_j u} .\label{eq:transferorders}
\end{align}
For instance, $\Lambda_{\alpha'}\beta+\Lambda_\alpha\beta'-\Lambda_\alpha\beta T_M=F(0)P_a\beta-\lambda\alpha\beta$ since $[T_M,\beta]=-\beta'$. The derivative of the bracket is the sum of the two differentiated brackets. Thus the three $\lambda$ terms cancel by the commutator formula on $M$.

We claim that
\begin{equation}\label{eq:totalvanish}
  C(\alpha,\beta)=0\quad\text{if}\quad
             \ord_0 F+\ord_0 G\ge m+l+2R .
\end{equation}
For fixed $a,u$ denote by $(i,j)$ the assertion that $C(a(F),u(G))=0$ whenever $\ord_0 F\ge i$ and $\ord_0 G\ge j$. We have $(m+R,l+R)$ by \eqref{eq:d2} with a product kernel. Indeed both symbols and every bracket term are at level $R$, since $F^{(j)}G$ has order at least $m+l+2R-j$.

Given $(i,j)$ with $i>0$, apply \eqref{eq:transferorders} at orders $(i,j+1)$. Both constant terms vanish, and so do $C(\alpha,\beta')$ and $C(\alpha,\beta)$. Thus $C(\alpha',\beta)=0$. By \eqref{eq:jetpolynomial} every kernel of order at least $i-1$ is such a derivative modulo order $i$, where vanishing already holds. This proves $(i-1,j+1)$. Starting instead at orders $(i+1,j)$ for $j>0$ gives $(i+1,j-1)$. We can therefore move the initial bound to every pair of nonnegative orders with the same sum, proving \eqref{eq:totalvanish}.

Take $F=(1-w)^{-t}$ with $t$ sufficiently large, so $F(0)=1$, and $\ord_0 G\ge l+m+2R+1$. Now \eqref{eq:transferorders} reduces to $P_a\beta=0$. The required level $m+2R+1$ for $\beta$ is independent of $u$, so $P_a\in\ker d$. For fixed $\alpha$ and this same bound on $G$, both $\beta$ and every term of $[\alpha,\beta]$ are restricted to level $R$. We may therefore replace $\Lambda$ on these symbols by $\ell$. The identity $C(\alpha,\beta)=0$ gives \eqref{eq:lifta} by \eqref{eq:currentact}.
\end{proof}

\subsection{Recovering the singular products}

\begin{proposition}\label[proposition]{prop:transgress}
With the data and lifts of \cref{lem:lambdaextension}, the linear map $\delta:B\to W$ given by $\delta a=\mathfrak p P_a$ satisfies
\begin{equation}\label{eq:singular}
 \delta(a_j u)=(\delta a)^{\rm op}_j\pi u+(\pi a)_j\delta u
                 \qquad(j\ge0).
\end{equation}
Replacing $\lambda$ by $\lambda+p$ with $p\in\cR^{(s)}(M)$ adds $v^{\rm op}_0\pi$ to $\delta$, where $v=\mathfrak p p$.
\end{proposition}

\begin{proof}
\emph{A finite cancellation.}
Suppose $U_{-1}=0$, $U_i\in M^*$ vanish for large $i$, and $\Xi_i=U_{i-1}-U_iT_M$ lies in $\ker d$ for $i\ge0$. Then
\begin{equation}\label{eq:KXbr}
           \sum_{i\ge0}\Xi_i T_M^i=0,\qquad
           \sum_{i\ge0}(-T_W)^i\mathfrak p\Xi_i=0 .
\end{equation}
The first sum telescopes. Project it by \eqref{eq:ptrans} to get the second. Only the differences $\Xi_i$ need to be in the domain of the projection.

\emph{Selecting the $j$th product.}
Fix homogeneous $a,u$ and $j\ge0$. The variables $x,y$ below are independent local coordinates at zero in the two copies of the $w$-line. In \eqref{eq:transferorders} regard $C(a(F),u(G))$ as a linear function of $F(x)G(y)$. It uses only finitely many Taylor coefficients by \eqref{eq:totalvanish}. The left side uses at most one more order, and the right side also uses only finite data since each $P$ belongs to $\ker d$ and $a_l u=0$ for large $l$. We may prescribe any finite Taylor data in each variable. Take a sufficiently high power of $1-w$ as denominator and choose the numerator modulo the required power of $w$.

For $i\ge0$ use the Taylor data of
\[
   H_i(x,y)=(x-y)^j\,\frac{y^i}{i!},\qquad
          (\partial_x+\partial_y)H_i=H_{i-1},\qquad H_{-1}=0 .
\]
Put $U_i=C(H_i)$. These values vanish for large $i$, and the left side of \eqref{eq:transferorders} is $\Xi_i=U_{i-1}-U_iT_M$. Its right side belongs to $\ker d$ by stability under precomposition with the symbols. To project it we only need the restrictions to the axes,
\[
         H_i(x,0)=\delta_{i0}x^j,\qquad
         H_i(0,y)=(-1)^j y^{j+i}/i! .
\]
Thus \eqref{eq:ptrans} gives
\begin{equation}\label{eq:modecancel}
 \mathfrak p\Xi_i
   =\delta_{i0}\big((\pi a)_j\delta u-\delta(a_j u)\big)
         -\frac{(-1)^j}{i!}(\pi u)_{j+i}\delta a .
\end{equation}
Multiply by $(-T_W)^i$ and sum. The left side vanishes by \eqref{eq:KXbr}. The last terms on the right give
\[
  \sum_{i\ge0}\frac{(-1)^{j+i+1}}{i!}\,T_W^i(\pi u)_{j+i}\delta a
       =[z^{-j-1}]\,e^{zT_W}Y_W(\pi u,-z)\delta a
       =(\delta a)^{\rm op}_j\pi u .
\]
This proves \eqref{eq:singular}.

\emph{Changing the primitive.}
When we add $p$ to $\lambda$, the change $\Delta\Lambda_{a(F)}$ vanishes at high orders. Take $U_i$ to be its value on the Taylor data $F=w^i/i!$. Subtracting the two identities \eqref{eq:normalizedlift} gives
\[
 \Xi_i=U_{i-1}-U_iT_M=\delta_{i0}\Delta P_a-p\,a(F),\qquad
 \mathfrak p\Xi_i=\delta_{i0}\Delta\delta a+(\pi a)_i v/i! .
\]
Here $p\,a(F)$ depends only on finite Taylor data because $p\in\ker d$. Summing as above gives $\Delta\delta a=v^{\rm op}_0\pi a$.
\end{proof}

\subsection{The logarithmic residue}

For \cref{thm:split} only the scalar field of $\mathbf e$ occurs in this step. We evaluate its residue directly in \cref{sec:finish}. Here we give the calculation with module coefficients needed in \cref{sec:inner} and~Appendix~\ref{sec:coeff}.

With $\mathcal I$ chosen just before \eqref{eq:ptrans} put
\[
 \mathcal B(u,z)b=e^{zT}\mathcal I(b,-z)u,\qquad
 \mathcal L(u,F)(b)=
       \vac^*\Res_{w=1}(\log w)F(w)\mathcal B(u,w-1)b\,dw
\]
for $u\in W_m$, $b\in M$ and $F$ allowed for weight $m$. The exponents are integral and $\log w$ is expanded at $1$. For $W=M=V$ we have $\mathcal B=Y$ and this is $U(u,w^{1-m}F,b)$ of \eqref{eq:Ustar} on restricted kernels.

\begin{corollary}\label[corollary]{cor:loglift}
With the data above the following assertions hold.
\begin{enumerate}
\item For a square-zero extension with inclusion $\iota:W\to B$, if
$\ell((\iota u)(F),\cdot)=\mathcal L(u,F)$ on all symbols of some common level, then $\delta\iota=\id_W$.
\item For $B=V$, suppose a degree-preserving linear map $D:V\to W$ and a functional $p\in M^*$ satisfy $p\,a(F)=\mathcal L(Da,F)$ on all symbols of some common level. Then $Da=v^{\rm op}_0a$ for some $v\in W_1$.
\end{enumerate}
\end{corollary}

\begin{proof}
The identity common to both assertions is
\begin{equation}\label{eq:logtranslate}
 -\mathcal L(u,F)T_M+\mathcal L(u,F')
   =-\vac^*\Res_{w=1}\frac{F(w)}{w}\mathcal B(u,w-1)\,dw=F(0)Q_u .
\end{equation}
Indeed the translation identity for $\mathcal B$ and $\vac^*T=0$ give the first equality by integration by parts. On $b\in M_l$ the vacuum coefficient of $\mathcal B(u,w-1)b$ is a constant times $(w-1)^{-m-l}$. The integrand is $O(w^{-3-s-l})$ at infinity and $l\ge h\ge-s$. Thus only the residue at zero remains. It gives the second equality by the definition of $\mathcal B$.

In \textup{(1)} the symbol $(\iota u)(F)$ acts by zero on $M$. Hence \eqref{eq:logtranslate} is exactly \eqref{eq:normalizedlift} on the ideal with lift $\mathcal L(u,F)$. Uniqueness for each state gives $P_{\iota u}=Q_u$, proving the claim.

In \textup{(2)} take $\ell=dp$. There is the lift $\lambda=pT_M$, $\Lambda_\alpha=p\alpha$ with $P_a=0$. But $\ell L_X=0$ on sufficiently restricted symbols by the hypothesis and \eqref{eq:logtranslate}, applied with $F(0)=0$ and both $F,F'$ restricted. In particular $d(pT_M)=0$ at some common level, so $pT_M\in\cR^{(s)}(M)$ and we may also take $\lambda=0$. For this choice uniqueness and \eqref{eq:logtranslate} give $\Lambda_\alpha=\mathcal L(Da,F)$ and $P_a=Q_{Da}$. The change of lift in \cref{prop:transgress} now gives $D$ as the zeroth mode of $\mathfrak p(-pT_M)$. Take its weight-one component.
\end{proof}

\section{Splitting the deformation}\label{sec:finish}

\begin{proof}[\hypertarget{proof-split}{Proof} of \cref{thm:split}]
Take $M=W=V$. Choose the functional of \cref{lem:vacproj} and a primitive $\lambda$ for its exact translation action. By \cref{lem:lambdaextension,prop:transgress} we have a map $\delta a=\mathfrak pP_a$ satisfying the product rule in \eqref{eq:singder}. It remains to evaluate it on $\mathbf e=\e\vac$.

\emph{The normalization.}
The symbol $\alpha=\mathbf e(F)$ acts as zero on the fixed input. Since its multiplicative kernel is $f(w)=wF(w)$, \eqref{eq:epres} reads
\[
          \ell(\alpha,\cdot)=\left(\Res_{w=1}(\log w)F(w)\,dw\right)\vac^*
\]
on sufficiently restricted symbols. Use the right side to define $\Lambda_\alpha$ for every allowed $F$. As $\vac^*T=0$, integration by parts gives
\[
   \lambda\alpha-\Lambda_\alpha T+\Lambda_{\alpha'}
     =-\left(\Res_{w=1}\frac{F(w)}w\,dw\right)\vac^*=F(0)\vac^* .
\]
Here $F(w)=O(w^{-2-s})$ at infinity. Uniqueness in \cref{lem:lambdaextension} gives $P_{\mathbf e}=\vac^*$. Thus $\delta\mathbf e=\vac$, and \eqref{eq:vaconly} gives $\delta\iota=\id$.

\emph{The section.}
Replace $\delta$ by its degree-preserving component, projecting $\delta(B_m)$ to $V_m$ for each $m$. It still satisfies \eqref{eq:singder}, since $\iota$ preserves weights. Set $s(\pi a)=a-\iota\delta a$. This is a well-defined graded section. Its image $\ker\delta$ is closed under nonnegative products, so $s$ preserves them. The adjoint case of \cref{lem:section}\textup{(2)} makes it a vertex algebra homomorphism. Extending it $D$-linearly gives an isomorphism in each weight by reduction modulo $\e$. Thus $(s\omega)_0=T_B$ and $(s\omega)_1=H$ on $B$. Uniqueness in \cref{lem:zeromode}(3) proves the assertion on conformal vectors.
\end{proof}

\begin{corollary}\label[corollary]{cor:cohom}
Let $V$ be strongly rational. Let $W$ be a finite direct sum of copies of $V$ with its conformal grading. In the holomorphic case $W$ may be any ordinary $V$-module. Every square-zero extension of $V$ by $W$ as a grading-restricted vertex algebra splits. In particular $H^2_{1/2}(V,W)=0$ in the cohomology of Huang \cite[Theorem 1.4]{HuangCoh}.
\end{corollary}

\begin{proof}
In the holomorphic case regularity gives $W\simeq V^{\oplus r}$, with $r<\infty$ by the dimension of $W_0$. In a square-zero extension $B$ with kernel $W$, the difference $T_B|_W-L_W(-1)$ commutes with the $V$-action by the two translation formulas. It commutes in particular with $L_W(0)$ and has degree one, hence is zero. By skew symmetry each submodule in the kernel is therefore an ideal of $B$.

First take $W=V$, write $\iota$ for its inclusion and $\pi$ for the projection. Define $\e b=\iota\pi b$. The module action on the ideal and skew symmetry give \eqref{eq:squarezero}, so all products are $D$-bilinear for this action. A graded linear splitting taking vacuum to vacuum identifies $B$ with $V\otimes D$ as a graded $D$-module. Apply \cref{thm:split}.

For general $r$, quotient by the sum of all but one of the copies of $V$ in turn. The sections just constructed give a section into the fiber product of these quotients over $V$. The natural map from $B$ to that fiber product is an isomorphism, as is seen on the kernel and quotient. This proves splitting.

We spell out the implication for cohomology, also for use in Appendix~\ref{sec:coeff}. Here we may use any grading-restricted $\Z$-graded coefficient module for which the corresponding graded extensions split. In \cite[Definition 2.2]{HuangTheory} take the degree operator of this grading and the prescribed translation $T_*$ of degree one, with $[T_*,Y_W(a,z)]=\partial_z Y_W(a,z)$. These operators need not be the modes of $\omega$ on $W$. By \cite[Section 3, proof of Theorem 1.4]{HuangCoh} and the normalization in \cite{HuangAdd}, take a cocycle representative $\Phi$ with $\Phi(a,\vac)=0$. Set $\Psi(a,z)b=\Phi(a,b)(z,0)$. The construction in \cite[(3.2)]{HuangCoh} gives an extension on $V\oplus W$ with translation $T\oplus T_*$, the latter equality following from the vacuum normalization. A graded section $a\mapsto(a,g(a))$ has $gT=T_*g$ and
\[
 \Psi(a,z)b=g(Y(a,z)b)-Y_W(a,z)g(b)-e^{zT_*}Y_W(b,-z)g(a).
\]
Consequently $\Phi$ is the coboundary of $a\mapsto-e^{xT_*}g(a)$. It suffices to check this at $(z,0)$ by simultaneous translation.

For clarity, the one-cochain here satisfies composability in \cite[Definition 3.5]{HuangTheory}. Inserting vacuum products into $g$ gives a finite sum over degrees after pairing with a restricted dual vector, and $gT=T_*g$ removes the auxiliary center of expansion. For insertions on the outside use
\[
 Y_W(a_1,z_1)Y_W(a_2,z_2)e^{xT_*}g(b)
 =e^{xT_*}Y_W(a_1,z_1-x)Y_W(a_2,z_2-x)g(b).
\]
After pairing, the exponential on the right is finite. The series over degrees on the left is the Taylor expansion in $x$ of the resulting rational function, convergent for $|x|<\min_i |z_i|$ at distinct $z_i$. The pairwise pole bounds follow from locality and truncation on $g(b)$. The normalization in \cite{HuangAdd} uses a cochain of the same form. Indeed the derivative identities make $\Phi_{\rm old}(\vac,\vac)$ a constant $w\in W_0$ with $T_*w=0$. The cochain is
\[
       \Phi_{\rm old}(a,\vac)(x,0)=Y_W(a,x)w=e^{xT_*}a_{-1}w .
\]
For the first equality use the cocycle equation on $(a,\vac,\vac)$ as in \cite{HuangAdd}. For the second, the derivative of the field on $w$ equals $T_*$ applied to that series. Lower truncation excludes negative powers, and the constant coefficient determines the rest. Only the passage from a normalized cocycle to an extension with the given translation is needed here.
\end{proof}

\technicalappendix

\section{The numerical cutoff for the \texorpdfstring{$C_2$}{C2}-algebra}\label{app:sharpsteps}

The doubling argument \eqref{eq:jumpdouble} suffices for a finite test. Here we prove the smaller cutoff of \eqref{eq:BD}. The argument concerns the weights of basis vectors even if the $C_2$-algebra is infinite dimensional.

\begin{proposition}\label[proposition]{prop:sharpsteps}
Let $V$ be a VOA of CFT type. List the weights of a homogeneous basis of $R_V$ in nondecreasing order with multiplicities, starting at $r_1=0$. Then $r_j\le4(1.565)^j$ for each index in the list.
\end{proposition}

We first count the weights at which products with one input of bounded weight can miss a vector. Elsewhere we use the orders of a rational function to constrain the last three weights. Two identities for modes then rule out long runs of nearly maximal growth. We keep the numerical induction until the end.

\subsection{Weights missed by products with a small input}

Fix a positive integer $k$ and a nonzero $\lambda\in (R_V)_k^*$. Regard $\lambda$ as a functional on $V$ by pullback to $V_k$ and extension by zero in every other weight. For a product of output weight $k$ with input weights $s,t<k$, define its excess by
\[
                         n=s+t-k .
\]
The mode index is $n-1$. Say that $\lambda$ detects the pair $s,t$ if it is nonzero on some such product. Necessarily $n\ge0$, and the inputs can be exchanged up to sign since $\lambda$ kills translates.

For an integer $b\ge2$, call a positive weight $k$ exceptional if $(R_V)_k$ has a nonzero dual vector $\lambda$ satisfying
\begin{equation}\label{eq:weightjump}
        \lambda(a_p v)=0\qquad
          (\wt a\le b,\quad\wt v<k,\quad\wt a_pv=k).
\end{equation}
We first bound their number and then study consecutive nonexceptional weights.

\begin{lemma}\label[lemma]{lem:jumpcount}
Let $D\ge2$ be an integer and let $d=\dim(R_V)_{\le2D}\le D$ for a VOA $V$ of CFT type. With $b=2D-2$, at most $d-1$ positive weights are exceptional in the sense of \eqref{eq:weightjump}.
\end{lemma}

\begin{proof}
Write $o(a)=a_{\wt a-1}$ on homogeneous states and extend by linearity. Let $E$ be $V_{\le 2D}$ modulo the span of the circle products $a\circ u$ with $\wt a+\wt u+1\le2D$. Then $\dim E\le d$, since their highest terms are $a_{-2}u$. For each exceptional weight $k$ take $\lambda$ as in \eqref{eq:weightjump} and $w\in V_k$ with $\lambda(w)=1$. Use also $k=0$ with the vacuum and its coefficient functional. The functionals
\[
                         a\longmapsto\lambda(o(a)w)
\]
descend to $E$. When $a$ or $u$ is the vacuum this follows from $\vac\circ u=0$ and $o(Ta+(\wt a)a)=0$. Otherwise both weights are at most $2D-2$. Take $p=\wt a$, $q=\wt u$ and $n=-2$ in the untwisted identity \eqref{eq:logborch}. Its right side is $o(a\circ u)$ and every term on the left has a leftmost mode of degree $1+i$ acting from weight $k-1-i$, where $i\ge0$ is the summation index. Thus \eqref{eq:weightjump} applies, or the lower weight is negative for $k=0$.

With $n=-1$ and $q=\wt u-1$ instead, the right side is $o(a*u)$ and the sole term which can survive on the left is $o(a)o(u)$. For $a=\omega$, $o(\omega)$ acts by $k$ on $V_k$. Iterating shows that the displayed functional has value $k^j$ on the $j$th left multiplication of $\vac$ by $\omega$ in Zhu's product, for $0\le j\le D$. These states have weights at most $2j$, so the inputs to each multiplication have weights at most $2D-2$. Any $d+1$ distinct values of $k$, including zero, would give a nonsingular Vandermonde matrix of size $d+1$ on $E$. This proves the assertion.
\end{proof}

\subsection{A bound on the total order at infinity}

We use a restriction on all the inputs to a product of modes at once. For the fixed $k,\lambda$ and each weight $0<s<k$ put
\[
 \rho(s)=\min\big(\{s\}\cup
     \{s+t-k\mid t<k,\ \lambda\text{ detects }s,t\}\big).
\]
Thus $\lambda(a_{i-1}v)=0$ for $\wt a=s$ and $i<\rho(s)$, since then $\wt v=k-s+i<k$ for a contribution in weight $k$.

\begin{lemma}\label[lemma]{lem:manyorders}
Let $V$ be a VOA of CFT type, $k>0$ and $0\ne\lambda\in(R_V)_k^*$. If $\lambda$ is nonzero on a word of modes on the vacuum with letter weights $0<s_i<k$, then
\begin{equation}\label{eq:manyorders}
                     2\Big(\sum_i s_i-k\Big)\ge\sum_i\rho(s_i).
\end{equation}
If $\lambda$ detects a pair, one may apply this estimate after expanding each input into negative strings in homogeneous representatives of $R_V$. The total letter weight does not increase, and drops by at least one if either input belongs to $C_2(V)$.
\end{lemma}

\begin{proof}
Use the nonzero rational function
\[
         f=\lambda\big(Y(a^1,z_1)\cdots Y(a^l,z_l)\vac\big).
\]
It is homogeneous of degree $k-\sum_i s_i$ and translation invariant since $\lambda T=0$. Its only possible poles are on the diagonals, by locality and creation. Put each input first in turn. By the definition of $\rho(s_i)$ the order at $z_i=\infty$ is at least $\rho(s_i)$. This bound persists when the other coordinates vary near any distinct finite values. Indeed, after clearing the diagonal poles the bound is a degree bound on the numerator in $z_i$.

To count all these orders in one variable, choose distinct $u_i$ with $f(u_1,\ldots,u_l)\ne0$ and put
\[
                  F(t)=f\big((t-u_1)^{-1},\ldots,(t-u_l)^{-1}\big).
\]
The arguments never collide at a finite $t$. At $u_i$ only the $i$th argument goes to infinity, so $F$ has order at least $\rho(s_i)\ge0$ there. Thus $F$ is a polynomial. Subtract $1/t$ from every argument and use homogeneity to get
\[
 F(t)=t^{2(\sum_i s_i-k)}
       f\left(\frac{u_1}{1-u_1/t},\ldots,\frac{u_l}{1-u_l/t}\right).
\]
Its degree is exactly $2(\sum_i s_i-k)$. Counting the zeros at the $u_i$ proves \eqref{eq:manyorders}.

To expand the inputs, subtract representatives in each weight and write the remainder as a sum of $d_{-2}e$. The two weights sum to one less than the original weight. Expand $d,e$ in negative strings by \cref{lem:negativewords}\textup{(1)}. The iterate identity and the ordering in the proof of that lemma express $d_{-2}e$ in negative strings of total letter weight at most $\wt d+\wt e$. Now expand the modes of both original inputs by \eqref{eq:iterate} on the given vectors, omitting vacuum letters. At least one word survives. We can retain the two groups of letters coming from the original inputs, even if the modes are interleaved.
\end{proof}

\subsection{Constraints on neighboring weights}

Use the list $r_i$ of \cref{prop:sharpsteps}. Fix $b\ge2$. Take $j\ge4$ and put
\[
                k=r_j,\quad m=r_{j-1},\quad\ell=r_{j-2},\quad q=r_{j-3}.
\]
We consider the inequalities
\begin{equation}\label{eq:largerstep}
           \max(m+b,2\ell+b,m+q)<k\le2m .
\end{equation}

\begin{lemma}\label[lemma]{lem:weightjump}
Suppose \eqref{eq:largerstep} holds and $k$ is nonexceptional. Then
\[
               0\le D_j=m+\ell-k<b,\qquad m>\ell+b .
\]
Every detected pair has excess at least $D_j$, and the mode of index $D_j-1$ induces a surjection
\[
                   (R_V)_m\otimes(R_V)_\ell\longrightarrow(R_V)_k.
\]
If $m\le2\ell$, we also have
\begin{equation}\label{eq:reversejump}
                    D_{j-1}=\ell+q-m>D_j.
\end{equation}
\end{lemma}

\begin{proof}
Fix $\lambda\ne0$ as above. We will use the same count with $L=m$ and $L=\ell$. For $b<L\le m$ let $p$ be the least excess of a detected pair with one input of weight below $L$. Nonexceptionality gives a detected pair with one input of weight at most $b$ and the other of weight at most $k-1$. Thus $p$ exists and $0\le p<b$. Expand such a pair of excess $p$ as in \cref{lem:manyorders}, obtaining letters of weights $s_i$ in $R_V$. Put $t=\sum_i s_i-k\le p$. Call the letters of weight at least $L$ high. They all come from the other input, so their total weight $H$ is less than $k$.

\emph{If the expansion lowers the excess.}
Suppose $t<p$ and $k>H+b$. By \eqref{eq:manyorders},
\[
        \sum_i\rho(s_i)\le2t<2p,\qquad
        k\le t+\sum_i\big(s_i-\rho(s_i)\big).
\]
For $s<L$ we have $\rho(s)\ge\min(s,p)$. Thus there is at most one letter of weight $r$ in $[p,L)$, and all smaller letters contribute zero to the last sum. There must be such a letter, since otherwise $k\le t+H<H+b$. Its contribution is at most $r-p$, so
\begin{equation}\label{eq:singlelowletter}
             k< r+\sum_{s_i\ge L}\big(s_i-\rho(s_i)\big).
\end{equation}

\emph{First take $L=m$.}
There is at most one high letter since $H<k\le2m$. Thus $k>H+b$. If $t<p$, then \eqref{eq:singlelowletter} and $k>m+q$ force a high letter of weight $m$ and $r=\ell$. Hence $k<m+\ell$ and $m>\ell+b$ by \eqref{eq:largerstep}. Now $\rho(m)\ge p$ too. Indeed a partner below $m$ gives excess at least $p$, and one of weight at least $m$ gives at least $2m-k>m-\ell>b$. The two letters would contribute at least $2p$, a contradiction.

Thus no detected pair attaining $p$ can have an input in $C_2(V)$, since that would give $t<p$. Both input weights therefore occur in $R_V$. Only $m,\ell$ are possible by \eqref{eq:largerstep}, so $p=D_j$ for every $\lambda$. In particular $k\le m+\ell$ and $m>\ell+b$. A pair with both weights at least $m$ has larger excess. The mode at excess $D_j$ on weights $m,\ell$ consequently descends on both inputs, and every nonzero functional on the target detects its image. This gives the surjection.

\emph{Now take $L=\ell$ when $m\le2\ell$.}
Here $\ell>b$ since $m+b<k\le m+\ell$. One input of a pair attaining the new $p$ belongs to $C_2(V)$, since otherwise their weights would sum to at most $m+q<k$. Thus $t<p$. High letters have weights $m$ or $\ell$, with $H<k\le m+\ell$, so $H\le2\ell$. Indeed a letter of weight $m$ must occur alone among the high letters, and $3\ell\ge m+\ell$ rules out three letters of weight $\ell$. Again $k>H+b$. In \eqref{eq:singlelowletter} we have $r\le q$, forcing $H>m$. Hence the high letters are two copies of weight $\ell$. Each contributes at least $D_j$ to the sum of the $\rho(s_i)$. It follows that
\[
        k<q+2\ell-2D_j,\qquad
        D_{j-1}+D_j=q+2\ell-k>2D_j,
\]
as required.
\end{proof}

\subsection{Excluding three consecutive steps}

\begin{lemma}\label[lemma]{lem:reversejump}
Three consecutive indices cannot all satisfy \eqref{eq:largerstep} with nonexceptional weights.
\end{lemma}

\begin{proof}
Suppose they do, at $a,a+1,a+2$. We use the first two steps to compare the actions of $V_1$ on the corresponding lines. The third step gives the strict inequality $D_{a+1}>0$, even if $D_{a+2}=0$. Applying \eqref{eq:reversejump} twice gives
\[
                         D_a>D_{a+1}>D_{a+2}\ge0 .
\]
For $j=a,a+1$ the weight $k=r_j$ has multiplicity one and $(R_V)_{k+1}=(R_V)_{k+2}=0$. The weight $r_{a-1}$ also has multiplicity one, since $r_a$ is nonexceptional and \cref{lem:weightjump} gives $r_{a-1}>r_{a-2}+b$. For $j=a-1,a,a+1$ choose $0\ne\lambda_j\in(R_V)_{r_j}^*$. As $u_0$ preserves $C_2(V)$, we can write $\lambda_j u_0=\alpha_j(u)\lambda_j$ for $u\in V_1$. Write $\lambda=\lambda_j$ when working at weight $r_j$.

For $j=a,a+1$ use $k,m,\ell,q$ as in \cref{lem:weightjump}. Then $\lambda$ kills $x_{-1}y$ on positive-weight inputs. Indeed the product descends to $R_V$, and two positive weights below $k$ cannot sum to $k$ since $2\ell<k<\ell+m<2m$ and every weight of $R_V$ strictly below $\ell$ is at most $q$, with $m+q<k$. If $D_j\ge2$, it also kills $x_0y$ on inputs of weights below $k$, since that product has excess one.

\emph{Comparing the actions of $V_1$.} On $V_{k+1}$ we have
\begin{equation}\label{eq:jumpcharge}
                \lambda u_1=\frac{\alpha_j(u)}{2k}\lambda L(1).
\end{equation}
Both sides agree on translates by the commutators with $T$. Both kill $x_{-2}y$ on positive inputs, since the only terms outside $C_2(V)$ in commuting to the right are $(u_0x)_{-1}y$ and $2(\wt x)x_{-1}y$, respectively. This proves \eqref{eq:jumpcharge} since $(R_V)_{k+1}=0$.

Take a detected product $x_{D_j-1}y$ with $x$ of weight $m$ and $y$ of weight $\ell$. Apply \eqref{eq:jumpcharge} to $x_{D_j-2}y$. Terms lowering either input by one have smaller excess and vanish by \cref{lem:weightjump}. The terms left use $u_0x$ and $(2m-D_j)x$, respectively. Since $(R_V)_m$ is a line, $u_0$ acts on it by $\alpha_{j-1}(u)$. The product factors through the two quotient spaces, so dividing by $\lambda(x_{D_j-1}y)\ne0$ gives
\[
                      \alpha_{j-1}=\frac{2m-D_j}{2k}\alpha_j .
\]
For $j=a+1$ exchanging the inputs also gives $\alpha_{j-2}=(2\ell-D_j)\alpha_j/(2k)$. We can now read off $\alpha_a=0$. Indeed set $m=r_a$ and $\ell=r_{a-1}$. The two expressions for $\alpha_{a-1}$ are
\[
   \alpha_{a-1}=\frac{2\ell-D_a}{2m}\,\alpha_a
               =\frac{2\ell-D_{a+1}}{2m-D_{a+1}}\,\alpha_a .
\]
Since $0<D_{a+1}<D_a<b<\ell$, the second fraction has larger numerator and smaller denominator, all positive. Subtraction therefore gives $\alpha_a=0$.

\emph{The Virasoro relation.}
Return to $j=a$, so $k=r_a$, $m=r_{a-1}$ and $\ell=r_{a-2}$. We now have $\alpha_a=0$ and $D_a\ge2$. By \eqref{eq:jumpcharge}, $\lambda u_1=0$. Take $v\in V_1$ and $w\in V_k$ with $\lambda(w)=1$. Writing $u_1v=\eta\vac$ gives
\[
       0=\lambda u_1(v_{-1}w)=\alpha_a(u_0v)+\eta=\eta ,
\]
since $\lambda(v_{-1}u_1w)=0$.

We next show that $\lambda u_2=0$ on $V_{k+2}$. It suffices to check translates and $x_{-2}y$ with both weights positive. Use $[u_2,T]=2u_1$ and
\[
         [u_2,x_{-2}]=(u_0x)_0+2(u_1x)_{-1}+(u_2x)_{-2}.
\]
The first term has excess one if both inputs have weights below $k$. If one has weight one, use $\alpha_a=0$ and skew symmetry. The middle term is a product of positive weights or zero, since $u_1V_1=0$. This proves $\lambda u_2=0$.

Now $[u_2,L(-2)]=2u_0-(L(1)u)_{-1}$. The left side on $w$ pairs to zero with $\lambda$. Indeed $\lambda u_2=0$ on $V_{k+2}$ and $\lambda(\omega_{-1}u_2w)=0$ by the vanishing on products of positive weights. On the right $\lambda u_0w=\alpha_a(u)=0$ and $\lambda(w)=1$. Hence $L(1)u=0$.

It remains to compare $\lambda L(2)$ and $\lambda L(1)^2$ on $V_{k+2}$. On $V_{k+1}$ the Virasoro relations give
\[
         \lambda L(2)T=3\lambda L(1),\qquad
         \lambda L(1)^2T=(4k+2)\lambda L(1).
\]
On $x_{-2}y$ with both weights positive, the two functionals vanish. In fact, writing $s=\wt x$, we have modulo $C_2(V)$
\begin{align*}
 L(2)(x_{-2}y)&\equiv(3s-1)x_0y+3(L(1)x)_{-1}y,\\
 L(1)^2(x_{-2}y)&\equiv 2s(2s-1)x_0y+(4s-2)(L(1)x)_{-1}y
                          +4s x_{-1}L(1)y .
\end{align*}
The zeroth products pair to zero by $D_a\ge2$ or, for a weight-one input, by $\alpha_a=0$ and skew symmetry. The other products either have two positive weights or vanish by $L(1)V_1=0$. Since $(R_V)_{k+2}=0$, this proves $\lambda L(2)=3\lambda L(1)^2/(4k+2)$. Apply this identity to $x_{D_a-3}y$ with the detected inputs used for \eqref{eq:jumpcharge}. Again terms lowering either input have smaller excess and vanish. Putting $p=2m-D_a$ we obtain
\[
            0=3m-D_a-\frac{3(p+1)p}{4k+2}
              =\frac{D_a}2+\frac{3p(2k-p)}{4k+2}>0 ,
\]
a contradiction.
\end{proof}

\subsection{Counting the possible steps}

\begin{proof}[Proof of \cref{prop:sharpsteps}]
If $\dim(R_V)_{\le 2d}>d$ for every $d\ge1$, then $r_{d+1}\le2d$ and we are done. Otherwise take the least $d$ with $\dim(R_V)_{\le2d}\le d$. We may assume $V$ nontrivial, so $d\ge2$ by $r_2\le2$. There are exactly $d$ basis vectors through $2d-2$ and still only $d$ through $2d$. Put $b=2d-2$. We already have $r_j\le 2(j-1)$ for $j\le d$. In the rest of the proof we consider only indices for which the basis vector exists.

We count exceptional weights separately and bound the length of runs of large steps at nonexceptional weights. For $j\ge d+2$, call the step at $j$ large if
\begin{equation}\label{eq:fastjump}
       r_j>\max(8,\,2H_{j-1},\,r_{j-1}+b,\,2r_{j-2}+b,\,r_{j-1}+r_{j-3}).
\end{equation}
Then \eqref{eq:jumpdouble} gives $r_j\le2r_{j-1}$ and $r_{j-1}>\max(4,H_{j-1})$, so $r_{j-1}\le2r_{j-2}$. Thus \eqref{eq:largerstep} holds. There are two possibilities.
\begin{enumerate}
\item The weight $r_j$ is exceptional. We charge a factor of two for this step. By \cref{lem:jumpcount} there are at most $d-1$ such steps, since their weights are strictly increasing.
\item The weight is nonexceptional. By \cref{lem:weightjump} we have $r_i\le r_{i-1}+r_{i-2}$ for both $i=j-1,j$. Also
\[
         r_{j-2}+b<r_{j-1}\le r_{j-2}+r_{j-3}.
\]
Thus $r_{j-3}>b$ and $j\ge d+4$. By \cref{lem:reversejump} a run of such steps has length at most two.
\end{enumerate}

Use a comparison sequence that doubles at the exceptional large steps and otherwise grows by $\beta=1.565$. Put
\[
        P_d=4\beta^d(\beta/2)^{d-1},\qquad
        P_j/P_{j-1}=\begin{cases}
           2 &\text{in case \textup{(1)}},\\
           \beta &\text{otherwise}
        \end{cases}\quad(j>d).
\]
Since the first ratio occurs at most $d-1$ times, $P_j\le4\beta^j$. Set $P_{d-1}=P_d/\beta$. For $j\ge d$ we have
\[
       b\le\tfrac7{12} P_d,\qquad
       P_j\ge Q_j=\frac8\beta\,(\beta^2/2)^j\ge(j+2)^2/4.
\]
Indeed $P_d=Q_d$ and $\beta>\beta^2/2$. By consecutive ratios $Q_i/(2i-2)$ for $i\ge2$ is least at $i=6$ and $Q_i/(i+2)^2$ is least at $i=8$. Substitution at those two indices suffices.

\emph{A shift to absorb the additive term.}
We prove $s_j:=r_j+2b/3\le P_j$ for $j\ge d$. The shift leaves just $b/3$ in the implication
\[
       r_j\le2r_{j-2}+b\quad\Longrightarrow\quad
       s_j\le2s_{j-2}+b/3\le 2.2P_{j-2}
\]
under the induction hypothesis, since $b/3\le(7/36)P_d$.

We have $s_d\le5b/3<P_d$. By \eqref{eq:BD} we have $H_i\le(i+1)^2/8$ (check $i=1,2$ separately). Thus $H_d\le P_d/2$. Since $b\ge2$, \eqref{eq:jumpdouble} gives
\[
       s_{d+1}\le\max\{2b,H_d\}+2b/3\le(14/9)P_d<P_{d+1}.
\]
For $j\ge d+2$ we have $\max(8,2H_{j-1})\le P_{j-1}$ since $Q_3>8$. Also $r_{d-1}\le b\le P_{d-1}$. Hence if the step is not large, the five bounds in \eqref{eq:fastjump} and induction give
\[
 \frac{s_j}{P_j}\le
 \frac{\max(P_{j-1}+P_{j-3},\,2.2P_{j-2})}{P_j}
 \le\max\big(\beta^{-1}+\beta^{-3},\,2.2\beta^{-2}\big)<0.9 .
\]
Here $b\le P_{d-1}$ absorbs the additive term in $r_j\le r_{j-1}+b$. The margin below one allows two consecutive steps of the form $r_i\le r_{i-1}+r_{i-2}$.

\emph{Large steps.}
In case \textup{(1)}, $s_j\le2s_{j-1}\le P_j$. Suppose a run in case \textup{(2)} starts just after $j$, so $j\ge d+3$. Then $s_j\le0.9P_j$ even when $j$ was in case \textup{(1)}, since the first step at $j+1$ in case \textup{(2)} also bounds the preceding step. Thus $s_j\le s_{j-1}+s_{j-2}\le(1+1/\beta)P_j/2$ when $P_j=2P_{j-1}$. For the first step of the run and, if present, the second, the same Fibonacci inequality gives
\[
   s_{j+1}/P_j\le0.9+1/\beta<\beta,\qquad
   s_{j+2}/P_j\le1.8+1/\beta<\beta^2 .
\]
This completes the induction.
\end{proof}

\subsection{An alternative input to the doubling argument}

\begin{remark}\label[remark]{rem:alternative}
For the finite test of \cref{lem:spread} with cutoff $2^D$, one can avoid pseudo-traces and \eqref{eq:poltr}. The dimension bound, regular singularity and rationality argument in \cref{lem:poltr} use only the one-point functions of \cite{DLM}.

Let $D=\dim R_V$ for the $C_2$-cofinite VOA of \cref{lem:poltr} and let $m\le D$ be the dimension of the space of these one-point functions. To bound the exponents, consider any one of them. By \cite[Theorem 6.5]{DLM}, or by the system in \cref{lem:poltr}, the expansions are finite sums of $q^\lambda$ times power series in $q$ with polynomial dependence on $\log q$. Group exponents modulo $\Z$ on all the lifts together. In any nonzero group take the least exponent $\lambda$ and at this exponent the highest power of $\log q$ occurring on any lift. Its coefficient is a nonzero linear functional $\alpha$ on $V$. It vanishes on $O(V)$, the span of the circle products in Zhu's algebra. Indeed, with the normalizations of \cite[(5.1)--(5.2)]{DLM}, the two constant kernels in (C3) are $1$ and
\[
 x^{-2}-\sum_{j\ge2}\frac{(2j-1)B_{2j}}{(2j)!}x^{2j-2}
       =\frac{e^x}{(e^x-1)^2}+\frac1{12}.
\]
The second residue is $a\circ b+a[0]b/12$ by \eqref{eq:ordinaryres}. The first relation kills the extra term. This is the form of \cite[Lemma 9.2(c)]{DLM} needed here. Condition (C4) gives
\[
        \lambda\,\alpha(v)=
             \alpha\big((\omega-(c/24)\vac)*v\big).
\]
Indeed the constant kernel for the derivative in (C4) is $1/(e^x-1)+1/2$ acting on $Y[\omega-(c/24)\vac,x]v$. Changing variables $z=e^x-1$ gives the indicated Zhu product minus $\omega[0]v/2$, which $\alpha$ kills by (C3). Differentiating the logarithm lowers its degree. Thus $\lambda+c/24$ is an eigenvalue of multiplication by $[\omega]$ on $A(V)$. This algebra is finite-dimensional, since the highest term of $a\circ b$ is $a_{-2}b$. On the factors of a composition series of the regular module the central element acts by lowest weights, by Zhu's correspondence \cite[Section 2.2]{Zhu}. In particular $\lambda\ge h_{\min}-c/24$.

This proves the same Wronskian inequality and nonnegativity of $c-24h_{\min}$ using just these one-point functions. In the above $m$-dimensional representation, the identity is a linear combination of $\tht^j$ for $1\le j\le m$ by Cayley--Hamilton. Since $\sh^2$ acts identically in weight zero, each ordinary character $\chi$ is a linear combination of $\chi|_0\sh\tht^j\sh$. Take $\chi$ of weight $h_{\min}$. The imaginary part of $\sh\tht^j\sh(iY)$ is $y=Y/(1+j^2Y^2)$. By the triangle inequality and \eqref{eq:twprod},
\[
 \log|\chi(\sh\tht^j\sh(iY))|
 \le \log\chi(iy)
 \le O(1)+(D-1)\sum_{k\ge1}\log(1+e^{-2\pi y k})
 \le O(1)+\frac{(D-1)\pi}{24y}
\]
as $Y\to\infty$. We used $1+(D-1)x\le(1+x)^{D-1}$ and integration of the decreasing summand. Comparing the leading exponential of $\chi(iY)$ gives $c-24h_{\min}\le m^2(D-1)/2$. For the finite tests one may thus replace $5D(D-1)/48$ by $D(D-1)(4+D^2)/48$. Even this last bound is at most $2^D$, by inspection through $D=7$ and successive ratios thereafter. Thus the doubling argument \eqref{eq:jumpdouble} still gives a test through $2^D$. For the improved bound \eqref{eq:BD} we use \cref{prop:hd} as stated.
\end{remark}

\section{Derivations and square-zero extensions with module coefficients}\label{sec:coeff}

In \cref{sec:finish} we split a graded extension by the adjoint module. We now allow arbitrary module coefficients, and translation need no longer agree with the Virasoro translation. This also gives lifting for homomorphisms and an innerness theorem for derivations.

The change to the proof of \cref{thm:split} is concentrated in the trace calculation. We will integrate over one period and transform this integral by modular inversion. This replaces extraction of the Eisenstein coefficient. We prove convergence on the submodule $K$ in \eqref{eq:KPcoef}, transform the trace there and only then extend the resulting formal series, after clearing a common denominator. This order avoids any convergence assumption on a trace involving an unknown derivation or extension.

\subsection{Statements and reduction to the conformal grading}

For a weak module $W$ over a VOA $V$ let $H_W=L_W(0)$ and $T_W=L_W(-1)$. First use the opposite intertwining operator $Y^{\rm op}$ of \cref{sec:vacext}. By a derivation into $W$ we mean a linear map satisfying
\begin{equation}\label{eq:moduleder}
 D(Y(a,z)b)=Y_W(a,z)Db+Y^{\rm op}(Da,z)b .
\end{equation}
In particular $D\vac=0$, and applying the identity to $b=\vac$ gives $DT=T_WD$. More generally, for any endomorphism $T_*$ of the vector space $W$ with $[T_*,Y_W(a,z)]=\partial_zY_W(a,z)$, use $e^{zT_*}Y_W(b,-z)Da$ as the second term of \eqref{eq:moduleder}. These are the operations induced on the kernel of any square-zero extension, by skew symmetry. A compatible $\Z$-grading means that $a_j$ has degree $\wt a-j-1$ and $T_*$ has degree one.

\begin{theorem}\label{thm:coeff}
Let $V$ be a strongly rational VOA.
\begin{enumerate}
\item For every weak $V$-module $W$, every derivation \eqref{eq:moduleder}, with the Virasoro translation and without a grading condition, is
\[
                    Da=u^{\rm op}_0 a\qquad(a\in V)
\]
for some $u\in W$. The kernel of $u\mapsto u^{\rm op}_0$ is $T_W W$ plus the span of the images of $\vac$ under module maps $V\to W$.
\item For every weak $V$-module $W$ and any translation $T_*$ as above, every derivation is of the form
\[
                Da=\Res_z e^{zT_*}Y_W(a,-z)u,\qquad u\in W .
\]
For a degree-preserving derivation with a compatible $\Z$-grading, one can take $u$ of degree one.
\item Every square-zero extension of $V$ as a vertex algebra splits. A graded extension admits a graded section, even for a $\Z$-grading unbounded below. In particular $H^2_{1/2}(V,W)=0$ in Huang's cohomology for every grading-restricted $\Z$-graded module with the prescribed compatible translation $T_*$.
\end{enumerate}
\end{theorem}

For grading-restricted coefficients with Virasoro translation, part (1) gives $H^1(V,W)=Z^1(V,W)$ in the notation of Qi \cite[Definitions 2.1 and 2.7]{Qi}, by \cite[Theorem 1.1]{HuangCoh}. For a degree-preserving derivation one takes the component of $u$ of assigned degree one. Qi proves this for $\mathbb N$-graded modules for positive integral simple affine VOAs, Virasoro minimal models and positive definite lattice VOAs, and for conformally graded modules of lowest weight at least $-3$ over Virasoro minimal models \cite[Theorems 6.1 and 6.2]{Qi}. The question for derivations of arbitrary degree is raised in \cite[Section 1]{Qi}. Our right action in (1) is the opposite of the given module action. The conjecture of Huang and Qi \cite[Conjecture 5.7]{HQ} concerns arbitrary bimodules for meromorphic open-string vertex algebras.

We prove the theorem in three stages. First we reduce to an integral-weight simple coefficient module. We then use the two trace calculations below to treat derivations and graded extensions with these coefficients. The last step, in \cref{sec:changeT}, removes the restrictions on the translation, the coefficients and the grading.

We first treat a single irreducible $W$. The case $V=\C\vac$ is immediate. The kernel assertion in (1) follows from \cref{eq:vacext,eq:vactrans} and regularity. The zeroth mode of every state in $W$ gives a derivation by the Jacobi identity in the split extension $V\oplus W$.

If $D$ shifts conformal weights by $d$, \eqref{eq:moduleder} gives
\[
       (D\omega)^{\rm op}_0=0,\qquad
       (D\omega)^{\rm op}_1=DH-H_W D=-dD .
\]
For $d\ne0$ write $D\omega=T_Wu+v$ with $v$ an image of the vacuum. Then $D=u^{\rm op}_0/d$. This works also for nonintegral $d$. It remains to consider the conformal grading and $d=0$, which requires $W$ to have integral weights if $D\ne0$. Every derivation is a sum of its homogeneous components, each satisfying the derivation identity. For each nonzero shift the second displayed identity recovers the component of $D$ from the corresponding component of $D\omega$. Thus only finitely many shifts occur. For arbitrary weak modules, regularity and finite generation of $V$ reduce (1) to simple coefficients. Indeed the images of a finite set of generators belong to a finite sum of simple summands, and then so does the image of every word by \eqref{eq:moduleder}.

For the extension problem we first treat a graded square-zero extension
\[
           0\longrightarrow W\xrightarrow{\iota}B
                     \xrightarrow{\pi} V\longrightarrow 0
\]
with $W$ simple of integral conformal weights and with its conformal grading. The translation on the ideal is $T_W$ since the difference commutes with $H_W$ and has degree one. Assume for this reduction that \textup{(1)} has been proved. For any lift $e$ of $\omega$ in degree two, $T_B-e_0$ induces a derivation into $W$ as in \cref{lem:zeromode}\textup{(3)}. By \textup{(1)}, adding to $e$ the degree-two component of an implementing vector gives $e_0=T_B$. Now $e_1-H_B$ is a derivation by the commutator formula and induces a derivation $V\to W$, since it kills $W$. By \textup{(1)} the latter is $u^{\rm op}_0$ with $u\in W_1$. Replacing $e$ by $e+T_B\iota u$ gives
\begin{equation}\label{eq:coeflift}
                e_0=T_B,\qquad e_1=H_B .
\end{equation}

We will prove (1) in the remaining degree and then prove splitting with \eqref{eq:coeflift}, using the same trace argument. We return to the passage to general $T_*$ and general ideals at the end. In the rest of the argument with a simple module put $M=W'$ and let $h\in\Z$ be the common lowest weight of $M,W$. Neither module is required to have nonnegative weights.

\subsection{The residue spaces with a fixed module insertion}

For a derivation take $B=V$, $\pi=\id$ and $e=\omega$. For the splitting problem take $B,e$ as in \eqref{eq:coeflift}. In the second problem the products with the ideal are given by \eqref{eq:coeffop}.

The grading of the elliptic presentation by bracket weights is still available. In fact $e[0]=T_B+H_B$ and $e[1]$ is $H_B$ plus terms of strictly negative degree, as follows by changing variables in the residues. It is diagonalizable, by lifting each ordinary homogeneous vector to an eigenvector through successively lower degrees. The process stops at the lower bound $\min(0,h)$, and no denominator vanishes since the weights strictly decrease. The commutator formula with $e[1]$ gives the grading identity, since $e[0]$ gives bracket translation. This grading restricts to the usual bracket grading on $W$ and induces it on $V$. On $M$ use the bracket grading of the module. All the one- and two-variable relations are homogeneous with the conventions of \cref{prop:finiteA}.

By \cref{prop:finiteA}, $\cC(V;M)$ is the sum of a graded free and a finite graded $A$-module, and the cokernel of its $d_1$ is finite. The nodal actions for $\cC(B;M)$ are those of \cref{prop:weak}(2).

Use $\mathcal I$ and $\mathfrak p$ from \eqref{eq:ptrans} for these $M,W$ and $\mathcal B(u,z)b=e^{zT}\mathcal I(b,-z)u$ as in \cref{cor:loglift}. All powers are integral.

\subsection{A trace on a graded submodule}

The two arguments use the pairs $K\subset P$ of graded $A$-modules given by
\begin{equation}\label{eq:KPcoef}
\begin{array}{c|c|c}
 &P&K\\ \hline
 \text{derivation}& A\otimes M&\im d_1\\
 \text{extension}&\cC(B;M)&\ker\big(\cC(B;M)\to\cC(V;M)\big).
\end{array}
\end{equation}
In the second row $K$ is generated by the chains with moving input $\iota u$, since the relations lift. In the first row $D$ preserves ordinary conformal weights. For $u\in W$, $b\in M$ define
\begin{align}
 \Phi(u,b;w,\tau)&=
 \tr_V\!\left(\mathcal I(b,1)Y^{\rm op}(w^{H_W}u,w)
                           q^{H-c/24}\right),\label{eq:phicoef}\\
 \mathcal T(u,f,b;\tau)&=
       \operatorname{CT}_{w} f(\log w,\tau)\Phi(u,b;w,\tau),
                  \qquad |q|<|w|<1 .\label{eq:tcoef}
\end{align}
We use $\operatorname{CT}$ for the constant Laurent coefficient. The same kernel $f$ is written as a function of $w$ when no confusion is possible.

\begin{lemma}\label[lemma]{lem:tracecoef}
There are $A$-linear maps from $K$ to the holomorphic functions on $\HH$ given by
\begin{align*}
   a\{f\}b&\longmapsto \mathcal T(Da,f,b;\tau)
                   &&\text{in the derivation problem},\\
   (\iota u,f,b)&\longmapsto \mathcal T(u,f,b;\tau)
                   &&\text{in the extension problem}.
\end{align*}
\end{lemma}

\begin{proof}
As formal series both maps are restrictions of linear maps on $P$, by \cref{lem:mixtrace}. Multiply the normalized traces there by $\tr_V q^{H-c/24}$. For the first row use $b\mapsto\tr_V(I_b(1)Dq^{H-c/24})$ and \eqref{eq:traceder}. For the second use \eqref{eq:Tq} and the identity for $\Sigma_{\iota u}$ following it.

The trace in \eqref{eq:phicoef} converges absolutely and locally normally in the ordered domain by \cite[Theorems 4.1 and 7.2]{HTor}, as in \cref{lem:toruschannels}. To use that theorem one applies $\mathcal U(1)^{-1}$ to both input states in the geometrically modified trace. The constant term is the integral with measure $dw/(2\pi i w)$ on any circle in the annulus. Its Fourier expansion agrees with the formal calculation, by absolute convergence on the circle, including that of the kernel expansion. Thus all relations on $K$ hold analytically. No convergence of the original traces on $P$ has been used.
\end{proof}

\subsection{Transforming the integral}

In this subsection take $\tau=i t$ with $t\to+\infty$, $q=e^{2\pi i\tau}>0$, and write $\tau'=-1/\tau$, $q'=e^{2\pi i\tau'}$. For a homogeneous element of $K$ of degree $k$ let its transformed value be
\begin{equation}\label{eq:transformed}
               q^{c/24}\tau^{-k}
      \ \text{ times its value in \cref{lem:tracecoef} at }\tau' .
\end{equation}
Extend by addition over degrees. Since the coefficients from $A$ transform with their weights, this is $A$-linear for the Fourier expansion at $\tau$ on the target. We will compute the coefficients of the transformed values in powers of $q$ and $\tau$ by integrating over one period.

We give the transformation in terms of spherical matrix coefficients. Let $z=\log w$, and put
\[
       \mathcal B[u,z]b=\mathcal B(e^{zH_W}u,e^z-1)b .
\]
At a collision consider the functions
\begin{equation}\label{eq:Gi}
 G_i(u,b;w,q)=
       \tr_{M^i}\!\left(Y_{M^i}(\mathcal B[u,z]b,1)\,q^{H_{M^i}}\right).
\end{equation}
The right side is taken first as the expansion at $z=0$, then continued from $w=1$ through the lower half-plane to the negative axis. We use the same path convention for the spherical coefficient with endpoints $v\in M^i$ and $\lambda\in(M^i)'$,
\begin{equation}\label{eq:Gend}
 G_i(u,b;w;v,\lambda)=
    \langle\lambda,Y_{M^i}(\mathcal B[u,z]b,1)v\rangle .
\end{equation}
At weight $\sigma$ of $M^i$ write $G_{i,\sigma}$ for the sum of \eqref{eq:Gend} over dual bases at this weight, with the inputs and variable understood.

\begin{lemma}\label[lemma]{lem:verticalcoef}
For a generator as in \cref{lem:tracecoef}, its value under \eqref{eq:transformed} is
\begin{equation}\label{eq:verticalcoef}
 \sum_i S_{0i}
  \int_{-q^{-1/2}}^{-q^{1/2}}
        f(w,q)G_i(u,b;w,q)\,\frac{dw}{2\pi i w},
\end{equation}
where $S_{0i}$ denotes the vacuum row of the modular matrix. In the extension problem the moving input is $\iota u$. In the derivation problem take
\begin{equation}\label{eq:Dtau}
 u=D_\tau a=\tau^{L_W[0]}D\tau^{-L[0]}a
       =\sum_{p\ge0}\tau^{-p}u_p,\qquad \sum_p u_p=Da .
\end{equation}
The sum is finite for each $a$. Write $h_*=h_{\min}(V)$ and choose an integer $d_0>0$ such that $d_0 h_i\in\Z$ for every simple module $M^i$. The transformed values have convergent expansions for small $q>0$ belonging to
\[
                  q^{h_*}\C[\tau,\tau^{-1}][[q^{1/d_0}]] .
\]
For each element of $K$ the powers of $\tau$ range over one finite set, independent of the exponent of $q$. In particular \eqref{eq:transformed} gives an $A$-linear map on $K$ to this formal series module over $R=\C[[q]]$.

For $f_0\in J_{N-1,N-1}$ take $f=\cP f_0$. Here we first transform the map on $K$ and then extend scalars to $\C\{q\}$. Thus the coefficients of $\cP f_0$ in $1,P_2,P_3,\ldots$ multiply the transformed integrals at $\tau$. We need no modular transformation law for these coefficients. For $\sigma\in d_0^{-1}\Z$ with $\sigma<h_*+N$, the coefficient of $q^\sigma$ in \eqref{eq:verticalcoef} is
\begin{equation}\label{eq:Gtail}
        \sum_i S_{0i}\int_{-\infty}^0
                  f_0(w)G_{i,\sigma}(u,b;w)\,\frac{dw}{2\pi i w}.
\end{equation}
Here $G_{i,\sigma}(u,b;w)$ denotes the sum over dual bases above. In the derivation case the coefficient still uses $u=D_\tau a$.
\end{lemma}

\begin{proof}
We first justify the collision expansions and their continuations. By the fusing isomorphism for intertwining operators used in \cref{sec:fusion}, the iterate in \eqref{eq:Gend} can be written on $|w|<1$ along the chosen continuation as a finite linear combination of matrix coefficients
\begin{equation}\label{eq:channelcoef}
         \langle\lambda,\mathcal Y(b,1)\mathcal Z(w^{H_W}u,w)v\rangle ,
\end{equation}
with intermediate simple modules and outer module $M^i$. The intertwiners and coefficients are independent of the states. There is a corresponding expression in reversed order on $|w|>1$. The same identities inside the traces hold by genus-one associativity and commutativity \cite[Theorems 4.1--4.3 and 7.2]{HTor}. More explicitly, on the $|w|>1$ side use the inverse fusing map on the iterate with moving input first and take inputs $\mathcal U(1)^{-1}u,\mathcal U(1)^{-1}b$ in the geometrically modified trace. Under the change of variables in \cite[(1.5) and Proposition 1.4]{HTor} the state at the fixed point is
\[
 \mathcal U(1)\mathcal B\big(\mathcal U(1)^{-1}u,z/(2\pi i)\big)
              \mathcal U(1)^{-1}b=\mathcal B[u,z]b .
\]
This identity applies coefficient by coefficient. In particular one can use genus-one associativity first on each product in the finite inverse fusing formula and then sum, recovering this specific iterate. This gives convergence of the collision expansion near $w=1$ and equality with the trace of the product there. Crossing to $|w|<1$ uses commutativity. One may take the collision neighborhood small for each $\tau$ and then continue within the two ordered annuli, keeping $q$ fixed. This fixes the branches for the integral.

For the vacuum outer module the product in \eqref{eq:phicoef} has exactly the iterate in \eqref{eq:Gi}. Indeed on a state $a\in V$, write $u'=w^{H_W}u$. By translation, the intertwiner Jacobi identity and skew symmetry the successive expansions are
\begin{align*}
 \mathcal I(b,1)e^{wT_W}Y_W(a,-w)u'
 &= e^{wT}\mathcal I(b,1-w)Y_W(a,-w)u'\\
 &= e^{wT}Y_V(a,-w)\mathcal I(b,1-w)u'\\
 &= Y_V(\mathcal I(b,1-w)u',w)a
  = Y_V(\mathcal B[u,z]b,1)a .
\end{align*}
These are identities after continuation of matrix coefficients. There is no branch factor here, since the intertwiners with vacuum outer module in this calculation have integral powers.

Take $u,b$ of bracket weights $j,l$. The coefficient of $z^n$ in $\mathcal B[u,z]b$ has bracket weight $j+l+n$, by the bracket $L[0]$ commutator formula for the intertwiner. That formula follows from the ordinary intertwiner Jacobi identity by the same substitution as for the bracket module, with $L[-1]=T+H$ on each space. Apply Zhu's transformation law to the coefficients at the collision with $z'=z/\tau$. Each power $(z')^n$ cancels the corresponding $\tau^n$ in the transformation. This gives
\begin{equation}\label{eq:Sres}
 q^{c/24}\tau^{-j-l}
  \Phi(u,b;e^{z/\tau},\tau')=\sum_i S_{0i}G_i(u,b;e^z,q).
\end{equation}
It holds first near the collision, hence upon continuation. For $D$ one decomposes $Da$ in bracket weights. Because $D$ preserves the ordinary grading, it preserves its increasing filtration, which equals the bracket weight filtration. This proves \eqref{eq:Dtau}, accounting for a possible failure of $D$ to preserve bracket weights.

For a kernel of weight $k_f$,
$\tau^{-k_f} f(z/\tau,\tau')=f(z,\tau)$ by the elliptic transformation of $P_l$ and the modularity of the coefficients. In \eqref{eq:tcoef} at $\tau'$ take the circle
\[
 z'=-\pi/t+2\pi i x,\qquad -1/2\le x\le1/2 .
\]
Then $z=\tau z'=-\pi i-2\pi t x$ and $w=e^z$ traverses the segment in \eqref{eq:verticalcoef}. Continue \eqref{eq:Sres} first down the imaginary $z$-axis from the collision to $-\pi i$ and then along this line in both directions. On the primed side the radial path and the circle stay in the ordered annulus. In the chain degree the term $-1$ accounts for $dz=\tau\,dz'$. This proves \eqref{eq:verticalcoef}.

\emph{Separating a fixed interval from the ends.}
Keep $u,b$ fixed, write $x=-w>0$ and put
\[
          H(x,q)=f(-x,q)\sum_i S_{0i}G_i(u,b;-x,q).
\]
We have $H(qx,q)=H(x,q)$ along this ray. Indeed $z\mapsto z+2\pi i\tau$ adds $2\pi i$ to $z/\tau$ in \eqref{eq:Sres}. The ordered vacuum trace at $\tau'$ has integral powers, and $f$ is periodic. We use periodicity only for the sum over $i$.

For $0<\epsilon<1/2$ and $0<q<\epsilon^2$, write the period as
\[
    \frac1{2\pi i}\left(\int_{1/\epsilon}^{\epsilon}
                  +\int_\epsilon^{q/\epsilon}\right)H(x,q)\,\frac{dx}{x}.
\]
The direction is decreasing since $x=-w$. The sum is independent of $\epsilon$. We will first take a coefficient in $q$ and only then let $\epsilon$ tend to zero.

On the fixed interval the Laurent coefficients of $G_i$ on the root cover in $q$ are the continued coefficients $G_{i,\sigma}$, with lower bound $h_*$. Indeed the ordered expansion gives trivial monodromy on the cover near $x=\epsilon$, hence along the interval for all small $|q|$. Apply Cauchy's formula as in \cref{prop:modulespan}. The kernel has only nonnegative powers of $q$.

On the other interval $x,q/x\le\epsilon$. By \eqref{eq:channelcoef} and \eqref{eq:qst} we have a convergent sum of monomials $x^\alpha(q/x)^\beta$ with $\alpha,\beta\in d_0^{-1}\Z$ and $\alpha,\beta\ge h_*$. The kernel contributes only nonnegative powers of each variable by \eqref{eq:k}--\eqref{eq:KP}. Substitution of $q/x$ for $x$ interchanges $\alpha,\beta$ without changing the integral. With $\mu=\min(\alpha,\beta)$ and $d=|\alpha-\beta|$ this gives
\begin{equation}\label{eq:annularint}
 \int_\epsilon^{q/\epsilon} x^\alpha(q/x)^\beta\,\frac{dx}{x}
    =q^\mu\begin{cases}
          ((q/\epsilon)^d-\epsilon^d)/d & d>0,\\
          2\pi i\tau-2\log\epsilon & d=0 .
         \end{cases}
\end{equation}
For $q\le\epsilon^2$ the two off-diagonal endpoint terms are each bounded in absolute value by $d_0 q^\mu\epsilon^d$ because $d\ge 1/d_0$. Since $\mu\ge h_*$, this is at most $d_0(q/\epsilon^2)^{h_*}\epsilon^{\alpha+\beta}$. Thus absolute convergence at $(\epsilon,\epsilon)$ controls both sums, and the diagonal contributes only the displayed common logarithmic factor. This proves the asserted expansion, also for the finite Laurent combinations in \eqref{eq:Dtau}. It is unique since a nonzero leading Laurent polynomial in $\tau$ cannot decay exponentially. Hence $A$-linearity passes to the formal series and each coefficient is independent of $\epsilon$.

\emph{Why the second interval disappears at low orders.}
Take $f=\cP f_0$ and fix $\sigma<h_*+N$. Write $y=q/x$. In the two-variable expansion of $\cP f_0(-x)$ each monomial has degree at least $N$ in at least one of $x,y$. Indeed in \eqref{eq:periodize} the arguments, up to sign, are
\[
   q^i x=x^{i+1}y^i\quad(i\ge0),\qquad
   (q^{-l}x)^{-1}=x^{l-1}y^l\quad(l\ge1)
\]
when we expand at zero and at infinity, respectively. Both expansions of $f_0$ start in order at least $N$. Thus every term of $H$ on the second interval satisfies
\[
            \max(\alpha,\beta)=\mu+d\ge h_*+N>\sigma .
\]
In \eqref{eq:annularint} only $\mu=\sigma$ and $d>0$ can contribute at $q^\sigma$. In particular no logarithm occurs there. Each contribution has the factor $-\epsilon^d/d$ with $d\ge h_*+N-\sigma$. Absolute convergence at a fixed sufficiently small $\epsilon_0$ therefore bounds the sum by $O(\epsilon^{h_*+N-\sigma})$. This is where the strict inequality on $\sigma$ is needed.

On the fixed interval only $f_0$ contributes to $[q^\sigma]$ by \cref{lem:periodize}. The ordered expansions in \eqref{eq:Gend} with endpoint weights $\sigma_0,\sigma_\infty$ give the bounds
\begin{equation}\label{eq:sphorders}
 O(|w|^{h_*-\sigma_0})\quad(w\to0),\qquad
 O(|w|^{\sigma_\infty-h_*})\quad(w\to-\infty),
\end{equation}
since $h_*$ bounds the intermediate weights below. With both weights equal to $\sigma$, multiplication by $f_0$ gives order at least $h_*+N-\sigma>0$ at both ends. The fixed-interval coefficient therefore tends to the absolutely convergent integral \eqref{eq:Gtail}. This proves the formula, also for $u=D_\tau a$ by linearity.
\end{proof}

\subsection{Specialization and projection of the endpoints}

For endpoints as in \eqref{eq:Gend}, define, on kernels $f$ vanishing to sufficiently high orders at zero and infinity,
\begin{equation}\label{eq:Ecoef}
 E_i(u,f,b;v,\lambda)=\int_{-\infty}^0
                 f(w)G_i(u,b;w;v,\lambda)\,\frac{dw}{2\pi i w}.
\end{equation}
By \eqref{eq:sphorders} the orders needed for convergence depend only on the endpoint weights. For $\sigma\in d_0^{-1}\Z$ write $E^{[\sigma]}$ for the sum in \eqref{eq:Gtail}, with fixed $u,b$ and kernel $f_0=f$.

\begin{lemma}\label[lemma]{lem:integspec}
For each $\sigma\in d_0^{-1}\Z$ there are orders $r,s$ independent of the input states with the following properties in the respective problems.
\begin{enumerate}
 \item For a derivation there is a linear functional $p$ on $M$ with
       $p(a\{f\}b)=E^{[\sigma]}(Da,f,b)$ for $f\in J_{r,s}$.
 \item For an extension there is a functional $\ell$ on the restricted nodal presentation for $B;M$ at $(r,s)$ with
       $\ell(\iota u,f,b)=E^{[\sigma]}(u,f,b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
First evaluate the Laurent polynomials in $\tau$ in \cref{lem:verticalcoef} at $1$, keeping $q$ formal. This is $A$-linear because elements of $A$ already act by their Fourier expansions. By \eqref{eq:Dtau} this replaces $D_\tau a$ by $Da$ in \eqref{eq:Gtail}. No analytic trace is evaluated at $\tau=1$.

For both pairs in \eqref{eq:KPcoef}, \cref{prop:finiteA} gives the decomposition of $P/K$ required by \cref{lem:denominator}. Apply \eqref{eq:deep} with $L=q^{h_*}\C[[q^{1/d_0}]]$. This extends $q^n$ times the series with a single $n$ for all coefficients.

Choose $N\ge1$ with $h_*+N>\sigma+n$ and set $r=s=N-1$. The coefficient of $q^{\sigma+n}$ in the extended map vanishes on $q^N P_R$ because all exponents there are at least $h_*+N$. On $K$ it is the coefficient of $q^\sigma$ before multiplication by $q^n$. For a derivation restrict it to the constant copy $1\otimes M$ in $P_R$. For an extension pull it back by \cref{lem:periodize}.

For a derivation, $a\{f\}b$ agrees modulo $q^N P_R$ with $d_1(a,\cP f,b)$. For an extension the lifted ideal chain is $(\iota u,\cP f,b)$. The two lifted expressions $d_1(a,\cP f,b)$ and $(\iota u,\cP f,b)$ thus lie in the image of $K\otimes_A R$. The discarded terms do not affect the coefficient. Now \eqref{eq:Gtail} gives exactly $E^{[\sigma]}$.
\end{proof}

We use $\sigma=0$ in what follows.

For the final projection we use Ward identities for the spherical coefficients. They have a term at each of the two endpoints. In the following formulas $g$ is rational with possible poles only at $0,1,\infty$, $\partial=w\partial_w$, and all orders required of $f$ may depend on $g$ and on the finitely many endpoints under discussion, uniformly in the moving and fixed inputs. Suppress $i,v,\lambda$ on $E_i$ when they are unchanged.

\begin{lemma}\label[lemma]{lem:wardcoef}
For $d\in V_m$, $u\in W$, $b\in M$, put $F=w^{m-1}g$. On sufficiently restricted kernels one has
\begin{align}
 &\sum_{j\ge0} E_i(d[j]u,f\partial^{(j)}g,b)+E_i(u,f,d\{g\}b)\notag\\
 &\hspace{5mm}=
 E_i(u,f,b;v,\lambda d\langle F\rangle_\infty)
       -E_i(u,f,b;d\langle F\rangle v,\lambda).
                                                        \label{eq:wardcoef}
\end{align}
For fixed $u,g$ and sufficiently restricted chains $(a,f,b)$ with $a\in V$, the expression
\begin{equation}\label{eq:exactcoef}
       \sum_{j\ge0}E_i(u^{\rm op}[j]a,f\partial^{(j)}g,b)
\end{equation}
factors through $a\{f\}b$. Here $u^{\rm op}[j]$ are the bracket modes of the opposite field.
\end{lemma}

\begin{proof}
Before integration insert a $V$-field of $d$ at a variable point $\zeta$ with kernel $\zeta^{m-1}g(\zeta)\,d\zeta$. Its residues at $w,1$ act by the two terms on the left of \eqref{eq:wardcoef}, before multiplication by $f$. The residues at the endpoints give the right side with the indicated signs. Indeed in \eqref{eq:channelcoef} the field crosses the two intertwiners by their Jacobi identities, with integer powers in $\zeta$. Equivalently apply the residue commutator formula to the two successive products, expanding the kernel on an intermediate circle. The two intermediate terms cancel. This identity continues in $w$ along the chosen path. Multiplying by $f$ and integrating proves \eqref{eq:wardcoef}.

For \eqref{eq:exactcoef} write $G(u,b)=G_i(u,b;w;v,\lambda)$ and $S_W=T_W+H_W$. We move one formal translation from the field to the kernel. Bracket skew symmetry gives
\[
         Y^{\rm op}[u,z]a=e^{zS_W}Y_W[a,-z]u .
\]
Also $G(S_Wu,b)=\partial G(u,b)$ by \eqref{eq:channelcoef}. Thus before integrating against $dw/(2\pi i w)$, the sum in \eqref{eq:exactcoef} is
\[
   \Res_z f(w)g(e^z w)\,e^{z\partial}G(Y_W[a,-z]u,b).
\]
Under the integral the transpose of $e^{z\partial}$ is $e^{-z\partial}$. This is integration by parts coefficientwise. The residue uses only finitely many derivatives, and by \eqref{eq:sphorders} all boundary terms vanish once the orders of $f$ are sufficiently high. These orders are independent of the states $a,b$, since logarithmic derivatives preserve the kernel orders and the exponents in \eqref{eq:sphorders} depend only on the endpoints.

The new kernel is $f(e^{-z}w)g(w)$. Changing $z$ to $-z$ in the residue contributes a minus sign, giving
\begin{equation}\label{eq:bypartscoef}
    -\int_{-\infty}^0 g(w)\sum_{k\ge0}
                   (\partial^{(k)}f)(w)G(a[k]u,b)\,\frac{dw}{2\pi i w}.
\end{equation}

Apply the unintegrated residue identity just proved, with $d=a$ and kernel $f$ in place of $g$. The terms at zero and infinity are zero by the endpoint levels for sufficiently high orders of $f$. Thus \eqref{eq:bypartscoef} equals
\[
      \int_{-\infty}^0 g(w)\,G(u,a\{f\}b)\,\frac{dw}{2\pi i w}.
\]
This last integral converges on the span of the given products by its pointwise equality with the integrand in \eqref{eq:bypartscoef}. It defines a single functional there, which we can extend to $M$. This proves the factorization.
\end{proof}

Put
\begin{equation}\label{eq:logB}
  U_W(u,f,b)=\vac^*\Res_{w=1}(\log w) f(w)
                   \mathcal B(w^{H_W}u,w-1)b\,\frac{dw}{w}.
\end{equation}

\begin{proposition}\label[proposition]{prop:coefpres}
At some common orders $(r,s)$ in the respective problems one can arrange
\begin{align}
 p(a\{f\}b)&=U_W(Da,f,b),\label{eq:coefpresD}\\
 \ell(\iota u,f,b)&=U_W(u,f,b).\label{eq:coefpresB}
\end{align}
In the second problem $\ell$ kills the restricted relations and $\ell\,\mathsf L_{w^{-1}}(e)$ is exact on sufficiently restricted chains, with $s$ then fixed.
\end{proposition}

\begin{proof}
We apply the projection argument of \cref{lem:vacproj} to the two endpoint vectors. Put $Z=\bigoplus_i M^i\otimes(M^i)'$ and extend \eqref{eq:Ecoef} linearly in $z=v\otimes\lambda\in Z$, denoting the integral by $E_z$. The two actions on $Z$ are on its first and second factors, respectively. At weight zero take
\[
             z_*=\sum_i S_{0i}\sum_j v_{ij}\otimes\lambda_{ij}
\]
using dual bases of the weight-zero spaces, including those in nonvacuum modules. Thus $E_{z_*}=E^{[0]}$ in the notation of \cref{lem:integspec}.

For a derivation consider the subspace of $z\in Z$ for which $E_z(Da,f,b)$ is exact on sufficiently restricted chains. It contains $z_*$. Precompose with $\mathsf L_g(d)$ for $d\in V$. The result is exact by \cref{lem:chainact}. Since $D$ preserves weights, we have
\[
       D(d[j]a)=d[j]Da+(Dd)^{\rm op}[j]a .
\]
The first term and the action at the fixed point give the endpoint terms of \eqref{eq:wardcoef}. The other term gives an exact functional by \eqref{eq:exactcoef}. Thus the endpoint terms alone are exact.

For an extension take the subspace of pairs $([\ell],z)$ such that $\ell(\iota u,f,b)=E_z(u,f,b)$ on sufficiently restricted chains. This condition is independent of the representative of $[\ell]$, since $d_1(\iota u,f,b)=0$. The subspace contains the pair from \cref{lem:integspec} at $z_*$. Precomposing with $\mathsf L_g(d)$ gives precisely the endpoint terms for $\pi d$ by \eqref{eq:coeffop} and \eqref{eq:wardcoef}. Moreover $\ell\,\mathsf L_g(\iota u)$ is exact. Indeed its fixed-point term vanishes and its moving term is \eqref{eq:exactcoef} with $a$ the reduction of the moving state. The primitive on $M$ therefore works on the chains of $B$ as well. Thus on the first components of such pairs the actions factor through $V$.

Both subspaces are therefore stable under the two actions. Indeed choose the kernels in \eqref{eq:branchnode} to match the finitely many endpoint levels as well as the orders for any representatives. With the indicated signs, \eqref{eq:wardcoef} gives a mode on the first factor or a right mode on the second, converted by \eqref{eq:rightleft} to the contragredient action.

At each endpoint first project to the $V$-isotypic summand and then to weight zero there, as in \cref{lem:vacproj}. In the extension problem take these projections on the subspace of pairs itself. Both actions there factor through $V$, and the two coordinate maps intertwine the actions on their images. By naturality both conditions persist, and $z_*$ becomes $S_{00}\vac\otimes\vac^*$. In the extension problem the negative transpose of $\mathsf L_{w^{-1}}(e)$ now kills the class, being the difference of $L(-1)$ at zero and $L(1)$ at infinity. Thus it is exact after increasing the orders.

The surviving integral in either problem has endpoints $\vac,\vac^*$ and multiplier $S_{00}\ne0$. Its integrand before multiplication by the kernel and measure is the rational function $\vac^*\mathcal B(w^{H_W}u,w-1)b$. For each homogeneous pair it is a constant times $w^{\wt u}(w-1)^{-\wt u-\wt b}$. For deep $f$ the integral along the negative axis is $U_W(u,f,b)/(2\pi i)$ by integrating with $\log w$ around the slit plane. Indeed the upper edge runs from $-\infty$ to $0$ and the jump of the logarithm is $2\pi i$. For $r,s\ge\max(0,-h)$ the rational factor $f(w)w^{\wt u}(w-1)^{-\wt u-\wt b}$ has orders at least $r+1+\wt u$ at zero and $s+1+\wt b$ at infinity. Both are positive, so even with the logarithm neither circular arc contributes in the limit. Rescale by $2\pi i/S_{00}$. This gives \eqref{eq:coefpresD} and \eqref{eq:coefpresB}.
\end{proof}

\subsection{Recovering the derivation and splitting a simple ideal}

In \cref{prop:coefpres} enlarge $r,s$ to at least $\max(0,-h)$. For $u\in W_m$, \eqref{eq:logB} is $\mathcal L(u,w^{m-1}f)(b)$. In the first problem \eqref{eq:coefpresD} therefore gives the hypothesis of \cref{cor:loglift}\textup{(2)}. We get $Da=v^{\rm op}_0a$ with $v\in W_1$, completing part~\textup{(1)} of \cref{thm:coeff}.

We may now use the reduction to \eqref{eq:coeflift} in the extension problem. By \eqref{eq:coefpresB} and \cref{cor:loglift}\textup{(1)}, the map $\delta:B\to W$ of \cref{prop:transgress} satisfies $\delta\iota=\id$. Both this identity and \eqref{eq:singular} are preserved by taking its degree-preserving component. For this component define $s(\pi a)=a-\iota\delta a$. Then $s$ is a graded section with image $\ker\delta$, closed under nonnegative products by \eqref{eq:singular}. Hence $s$ preserves these products. Apply \cref{lem:section}\textup{(2)} to the ideal $\iota W$ to obtain the splitting.

\subsection{Changing the translation and removing the grading}\label{sec:changeT}

\begin{proof}[Completion of the proof of \cref{thm:coeff}]
For both remaining assertions we compare the given translation $T_*$ on $W$ with $T_W$ by
\[
                  N=T_*-T_W .
\]
This is a $V$-module map. On both $W/NW$ and $\ker N$ the two translations agree. Using these two modules in succession avoids any nilpotence condition on $N$.

\emph{Derivations.}
For $u\in W$ put $d_u(a)=\Res_z e^{zT_*}Y_W(a,-z)u$. This is a derivation for $T_*$, by the zeroth-mode commutator in the split extension $V\oplus W$.
Indeed start with the split vertex algebra in the proof of \cref{prop:vacext}. Only its opposite field on $V$ changes,
\[
                 Y_*(u,z)b=e^{zN}Y^{\rm op}(u,z)b.
\]
The extra factor commutes with every module field, so it multiplies both sides of mixed locality by the same series. Products with two inputs in $W$ still vanish. Creation and translation hold with $T\oplus T_*$ by the product rule, giving the vertex algebra by the locality criterion.

Given a derivation $D:V\to W$, apply part~\textup{(1)} modulo $NW$. Lift an implementing vector and subtract its derivation. Now $D(V)\subseteq NW$. Applying the derivation identity to $\omega_0a$ and using $DT=T_*D$ gives
\[
                   ND=d_{D\omega}.
\]
Write $D\omega=Nu$. Since $N$ commutes with the fields and with $T_*$, we have $d_{Nu}=Nd_u$. Thus $D-d_u$ takes values in $\ker N$, where part~\textup{(1)} applies again. This proves the ungraded assertion of \textup{(2)}. For a derivation of degree zero take the component of the implementing vector of degree one.

\emph{A subextension with Virasoro translation.}
Let $E\to V$ be any square-zero extension with kernel $W$ and $T_*=T_E|_W$. Choose a lift $e$ of $\omega$. The derivation $D=T_E-e_0$ has image in $W$ and restricts to $N$ on $W$. Modulo $NW$ it induces a derivation $V\to W/NW$. By part~\textup{(1)}, adding to $e$ a lift in $W$ of an implementing vector makes $D(E)\subseteq NW$. Since $D(W)=NW$, we obtain a subextension
\begin{equation}\label{eq:kertranslation}
                0\longrightarrow\ker N\longrightarrow
                   \ker D\longrightarrow V\longrightarrow0 .
\end{equation}
Indeed $\ker D$ is a vertex subalgebra, and from any lift we can subtract an element of $W$ with the same image under $D$. On the new kernel the translation is the Virasoro translation.

Replace the extension by this one, retaining the notation $E,W$. For a fresh lift $e$ of $\omega$, $T_E-e_0$ now kills $W$. Part~\textup{(1)} therefore allows us to arrange $e_0=T_E$ on $E$. Set $H=e_1$. The commutator formula gives
\begin{equation}\label{eq:gradeE}
                [H,a_j]=(Ha)_j-(j+1)a_j.
\end{equation}
The operator $H$ is locally finite, being diagonalizable on the kernel and the quotient. Indeed a polynomial in $H$ sends any given vector into the kernel, where a further polynomial kills it. By \eqref{eq:gradeE} the product at index $j$ of generalized eigenvectors of eigenvalues $k,l$ lies in the generalized eigenspace of eigenvalue $k+l-j-1$, by the binomial formula. Thus the sum of the integral generalized eigenspaces is a graded vertex subalgebra, still surjecting onto $V$. Its kernel has the conformal grading, since $H|_W=H_W$.

\emph{Only finitely many summands need correction.}
By regularity write the new kernel as $W=\bigoplus_{i\in I}W^i$ with each $W^i$ simple. Every submodule of $W$ is a graded ideal of $E$, since the grading and translation on $W$ are $L_W(0)$ and $L_W(-1)$ and the right action is given by skew symmetry.

Choose homogeneous lifts of the generators in \cref{prop:finitepresentation}. The errors in its finitely many relations lie in $W_F=\bigoplus_{i\in F}W^i$ for a finite $F\subseteq I$. The lifts therefore give a graded section $V\to E/W_F$. Its image has inverse image $E'\subseteq E$, a graded extension of $V$ by $W_F$. If $F$ is empty we already have a section. Otherwise, as in \cref{cor:cohom}, $E'$ is the fiber product over $V$ of the extensions
\[
                   E'\Big/\bigoplus_{j\in F\setminus\{i\}}W^j
                     \qquad(i\in F).
\]
Indeed, the natural map from $E'$ to this fiber product is the identity on the quotient $V$ and identifies its kernel over $V$ with $\prod_{i\in F}W^i$, since $F$ is finite. Each factor has a graded section by the simple-ideal case. Together they give the desired section into $E'$, hence into $E$.

\emph{A prescribed grading.}
For a graded square-zero extension take the degree-preserving component of any section. It remains a section of vertex algebras. On homogeneous inputs every component of a different degree lies in the ideal, so two such components have zero product. For $a,b$ of degrees $k,l$ the degree $k+l-j-1$ part of $s(a)_j s(b)$ pairs components of opposite degree shifts. The only surviving pair has both shifts zero. This also preserves the vacuum. No lower bound on this grading is needed. The cohomology conclusion follows from the normalized cocycle argument in \cref{cor:cohom}.
\end{proof}

\subsection{Lifting through a nil ideal}\label{sec:nil}

We use the definition of a nilpotent element of a vertex algebra in \cite[Section 5.2 and Proposition 5.1]{DAnRoot}. An ideal $I$ of $B$ is \emph{nil} if for each $a\in I$ some $n$ satisfies
\begin{equation}\label{eq:nil}
        Y_B(a,z_1)\cdots Y_B(a,z_{n-1})a=0 .
\end{equation}
The identity means vanishing of every coefficient, with $n$ allowed to depend on $a$. For comparison, nilpotence of $I$ means $I^n=0$ for one $n$, using all modes in the products of ideals as in \cite[Section 3, before Theorem 3.8]{DMLocal}.

\begin{theorem}\label{thm:ungraded}
Let $V$ be a strongly rational VOA, $B$ a vertex algebra and $I$ a nil ideal of $B$. Every vertex algebra homomorphism $V\to B/I$ lifts to $B$. For any two lifts $s,t$ there is $u\in I$ with
\[
                          t=\exp(u_0)s,
\]
where $u_0$ is nilpotent on $B$. If $B$ is $\Z$-graded, $I$ is graded and the map preserves degrees, a graded lift exists. For graded lifts we may take $u\in I\cap B_1$.
\end{theorem}

\begin{proof}
\emph{Finitely many nilpotent elements.}
For translation-stable subspaces put $PQ=\operatorname{span}\{a_j b\mid a\in P,\ b\in Q,\ j\in\Z\}$. This product preserves translation stability and is commutative by skew symmetry. Formula \eqref{eq:singlemode} gives $P(QR)\subseteq(PQ)R$. Applying this inclusion cyclically and using commutativity gives equality. In particular $B(\C[T]a)$ is the ideal generated by $a$. Since $BB=B$, its $n$th power is $B\big((\C[T]a)^n\big)$, which vanishes under \eqref{eq:nil}. Indeed modes of translates are scalar multiples of modes of $a$, and any translations on the last input can be commuted to the left. A finite sum of nilpotent ideals is nilpotent by expanding a sufficiently high power. Thus each finite subset of $I$ lies in a nilpotent ideal of $B$ contained in $I$. For a finite homogeneous subset this ideal is graded.

\emph{Reduction to a nilpotent ideal.}
Use the same finite presentation as in \cref{sec:changeT}, now lifting its generators to $B$. The finitely many errors in the relations belong to some nilpotent ideal $J\subseteq I$. The lifts therefore give a homomorphism $V\to B/J$. This uses the vanishing of all higher singular products deduced from the finite relations in \cref{prop:finitepresentation}, even in an ungraded target. In the conjugacy problem choose such a $J$ containing the differences on the generators, so the two maps agree modulo $J$. In the graded case choose homogeneous lifts and use homogeneous components of the relations. These too hold in $V$, and we may take $J$ graded.

\emph{Successive square-zero quotients.}
At each step pull $B/J^{k+1}\to B/J^k$ back over the given map from $V$, starting with $k=1$. This gives a square-zero extension by $J^k/J^{k+1}$, so \cref{thm:coeff}\textup{(3)} gives the next lift.

For conjugacy, suppose $\exp(u_0)s$ agrees with $t$ modulo $J^k$, starting with $u=0$. Their difference $t-\exp(u_0)s$ modulo $J^{k+1}$ is a derivation into $J^k/J^{k+1}$. Indeed products of two differences vanish, and skew symmetry gives the right action with the translation of the quotient. By \cref{thm:coeff}\textup{(2)} this derivation is implemented by a state lifted to $v\in J^k$. Replacing $u$ by $u+v$ gives agreement modulo $J^{k+1}$. In fact every term containing $v_0$ and at least one more factor in the exponential has image in $J^{k+1}$. The exponentials are finite automorphisms since each zeroth mode from $J$ is a derivation sending $J^l$ into $J^{l+1}$, with $J^0=B$. In the graded case every correction can be taken in degree one. This proves the theorem.
\end{proof}

This proof uses only finite presentation, splitting of square-zero extensions and innerness for arbitrary compatible translations. We use the same implication below for regular VOAs of CFT type.

\subsection{Lifting across the order-two extension}\label{sec:relative}

The preceding argument used self-contragredience to prove lifting for a strongly rational VOA. We now transfer lifting to the original vertex algebra of \cref{prop:regreduction}. The main point is that a module section for the fixed-point algebra need not commute with the translation of a square-zero extension.

\begin{theorem}\label{thm:reglift}
Let $V$ be a regular VOA of CFT type, $B$ any vertex algebra and $I$ a nil ideal of $B$ in the sense of \eqref{eq:nil}. Every homomorphism of vertex algebras $V\to B/I$ lifts to $B$, and any two lifts are conjugate by a single $\exp(u_0)$ with $u\in I$. For graded data one can choose a graded lift and conjugate graded lifts with $u\in I\cap B_1$. Moreover, for every weak $V$-module $W$ and every translation $T_*$ on it with $[T_*,Y_W(v,z)]=\partial_zY_W(v,z)$, every derivation with this translation is of the form
\begin{equation}\label{eq:reginner}
                  v\longmapsto \Res_z e^{zT_*}Y_W(v,-z)w
                    \qquad(w\in W).
\end{equation}
For a degree-preserving derivation between compatibly $\Z$-graded spaces, with $T_*$ of degree one, one may take $w$ of degree one.
\end{theorem}

\begin{proof}
Use $U,\Omega$ from \eqref{eq:correction}. Only the underlying vertex algebras matter for ungraded lifting. When $U=V$ the ungraded statements follow from \cref{thm:coeff,thm:ungraded}. Suppose $V=U\oplus J$ as in \cref{prop:regreduction}. We use $T_W=L_W(-1)=\Omega_0|_W$ and $N=T_*-T_W$, a $V$-module endomorphism.

\emph{An intertwining operator with two inputs from $J$.}
Let $Z$ be any weak $U$-module. If a field $F(j,z)k$ on $J\times J$ with values in $Z((z))$ satisfies the intertwining operator Jacobi and derivative identities for $U$, there is a unique $U$-module map $g:U\to Z$ such that
\begin{equation}\label{eq:relfactor}
                F(j,z)k=g\big(Y_V(j,z)k\big).
\end{equation}
Indeed, project onto the simple summands of $Z$ using regularity of $U$. Since $J\boxtimes J=U$, only copies of $U$ can contribute and each projection is a scalar multiple of the given product. Fix one nonzero coefficient of this product on some pair. Its image in the direct sum has finite support, so only finitely many scalar multiples are nonzero. The coefficients of $Y_V(J,z)J$ span $U$, since their span is a nonzero $U$-submodule by the commutator formula.

\emph{Derivations vanishing on $U$.}
Let $\delta:V\to W$ be a derivation for $T_*$. On $U$ the result for strongly rational VOAs in \cref{thm:coeff}\textup{(2)} gives a vector $w$ as in \eqref{eq:reginner}. The same residue defines a derivation on all of $V$ by the split extension in \cref{sec:changeT}. Subtract it, so that $\delta|_U=0$. The restriction $f=\delta|_J$ is $U$-linear. It commutes with $T$ both for $T_W$, by $U$-linearity, and for $T_*$, by the derivation identity on the vacuum. Thus $Nf=0$.

Apply \eqref{eq:relfactor} to $F(j,z)k=Y_W(j,z)f(k)$. The identities follow from the module identities and $f$ being $U$-linear. All coefficients lie in $\ker N$. Since $\delta$ kills $U$, skew symmetry gives
\[
 \begin{aligned}
   0&=Y_W(j,z)f(k)+e^{zT_*}Y_W(k,-z)f(j)\\
    &=g\big(Y_V(j,z)k\big)+g\big(e^{zT}Y_V(k,-z)j\big)
      =2g\big(Y_V(j,z)k\big).
 \end{aligned}
\]
Here $g$ intertwines $T$ and $T_W$, and $T_*=T_W$ on $\ker N$. Hence $Y_W(J,z)f(J)=0$. Weak associativity now shows that all coefficients of $Y_V(J,z)J$ act by zero on $f(J)$, including their linear combination $\vac$. Thus $f=0$.

\emph{A section commuting with translation.}
Consider a square-zero extension $\pi:E\to V$ with kernel $W$. Use \cref{thm:ungraded} to lift the inclusion of $U$ and identify $U$ with that lift. The algebra $E$ is a weak $U$-module. The operator
\[
                        D=T_E-\Omega_0
\]
is a derivation into $W$ vanishing on $U$. Its restriction to $W$ is $N$ for $T_*=T_E|_W$. In particular $NW$ is a $V$-submodule and is stable under $T_*$. Modulo $NW$ the derivation descends to $V\to W/NW$, with the Virasoro translation on this quotient. It vanishes by the preceding paragraph. Therefore $D(E)\subseteq NW$.

Use \eqref{eq:kertranslation} for this $D$. We may work inside $\ker D$, which contains the chosen lift $i:U\hookrightarrow E$ and still surjects onto $V$. Here $T_E=\Omega_0$, so every $U$-module map to $\ker D$ commutes with translation. In particular regularity of $U$ gives such a lift $s:J\to\ker D$.

\emph{Correcting the product on $J\times J$.}
By \eqref{eq:relfactor} we have
\[
                Y_E(sj,z)sk=g\big(Y_V(j,z)k\big)
\]
for a $U$-module map $g:U\to\ker D$ with $\pi g$ the inclusion of $U$ in $V$. The derivative identity here uses $T_Es=sT$. Thus $c=g(\vac)-\vac_E$ lies in $W$ and $T_E c=0$.

In any vertex algebra $E$ a vector killed by translation has constant field $C=c_{-1}$. Locality and the iterate formula give
\begin{equation}\label{eq:constantfield}
             Y_E(Ca,z)=C\,Y_E(a,z)=Y_E(a,z)C .
\end{equation}
Here $C^2=0$ since $W$ is square-zero. Also $g(a)=i(a)_{-1}g(\vac)=(1+C)i(a)$. Replace $s$ by $(1-\tfrac12 C)s$. This preserves $U$-linearity and translation, and the product of two lifted vectors of $J$ is now correct because
\[
                       (1-\tfrac12 C)^2(1+C)=1 .
\]
The mixed products follow from $U$-linearity and skew symmetry. Together with $i$ this gives a vertex algebra section.

\emph{Gradings and successive lifts.}
Take degree-preserving components of sections and degree-one components of implementing vectors as in \cref{sec:changeT}. The argument uses only the given grading and the square-zero condition. Now use finite presentation by \cref{prop:finitepresentation} and the proof of \cref{thm:ungraded} to pass to nil ideals.
\end{proof}

\begin{corollary}\label[corollary]{cor:singder}
Let $V$ be a nontrivial simple VOA of CFT type, $W$ a weak $V$-module and $T_*$ any endomorphism of the vector space $W$ with $[T_*,Y_W(a,z)]=\partial_zY_W(a,z)$. If a linear map $D:V\to W$ satisfies
\[
 D(a_j b)=a_j Db+\Res_z z^j e^{zT_*}Y_W(b,-z)Da
                         \qquad(a,b\in V,\ j\ge0),
\]
it satisfies the same identity for every $j\in\Z$, and $DT=T_*D$. If $V$ is regular, $D$ is given by \eqref{eq:reginner}.
\end{corollary}

\begin{proof}
Use the split vertex algebra $V\oplus W$, with $W$ square-zero and $Y(u,z)b=e^{zT_*}Y_W(b,-z)u$ for $u\in W$, $b\in V$. The locality verification in \cref{sec:changeT} applies without regularity. The section $a\mapsto a+Da$ preserves the singular products, so \cref{lem:section} applies. The last assertion follows from \cref{thm:reglift}.
\end{proof}

For grading-restricted $\Z$-graded coefficients and a compatible translation of degree one, this gives $H^2_{1/2}(V,W)=0$ also for regular VOAs of CFT type. Indeed \cref{thm:reglift} splits the graded square-zero extension associated to a normalized cocycle. The comparison of the two sections in the proof of \cref{cor:cohom} applies unchanged.

\subsection{Sections and the kernel of translation}\label{sec:artin}

Let $(A,\mathfrak m)$ be a commutative local $\C$-algebra with residue field $\C$. A lift of $V$ is a vertex algebra $B$ over $A$ with a specified identification $B/\mathfrak m B\simeq V$. We impose no grading or flatness condition unless stated. A section means a $\C$-linear vertex algebra section of the resulting reduction map. A lift is \emph{trivial} if it admits an $A$-linear vertex algebra isomorphism to $V\otimes_\C A$ inducing the specified identification. Write $Z_T(B)=\ker T_B$ and $I=\operatorname{Ann}_A B$. The ideal $I$ is also the annihilator of $\vac_B$, since $(\vac_B)_{-1}$ is the identity.

\begin{proposition}\label[proposition]{prop:constantbase}
Let $V$ be a regular VOA of CFT type and let $B$ be a lift with a section $s$. No condition on $\mathfrak m$ is required.
\begin{enumerate}
\item If $B$ is projective over $A$, the scalar extension of $s$ is an isomorphism $V\otimes_\C A\to B$.
\item If $\bigcap_{n\ge1}\mathfrak m^nB=0$, the space $C=Z_T(B)$ is a commutative $A$-algebra under the $(-1)$-product, $C/\mathfrak m C=\C$, and
\begin{equation}\label{eq:constantbase}
 V\otimes_\C C\xrightarrow{\ \sim\ }B,\qquad
                    a\otimes c\longmapsto c_{-1}s(a)
\end{equation}
is an isomorphism of vertex algebras over $A$, using zero translation on $C$. In particular $s$ induces an isomorphism $V\otimes_\C(A/I)\simeq B$ exactly when $C=A\vac_B$. This equality holds if $A$ is complete and separated.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Image of a section.}
View $B$ as a weak $V$-module through $s$. Write $L$ for the $A$-span of $s(V)$. Regularity and Schur's lemma give the evaluation isomorphism
\[
 B=\bigoplus_i M^i\otimes_\C E_i,\qquad
 E_i=\operatorname{Hom}_V(M^i,B),\qquad M^0=V .
\]
This is $A$-linear because the scalars commute with all modes. Under evaluation $L$ is simply $V\otimes_\C As$. A scalar kills $s$ precisely when it kills $\vac_B$, so
\begin{equation}\label{eq:sectionspan}
       L\simeq V\otimes_\C(A/I),\qquad
       B=L+\mathfrak m B=L+\mathfrak m^nB\quad(n\ge1).
\end{equation}
The last equalities follow from reduction and iteration. Reduction of the direct sum also gives $E_i=\mathfrak m E_i$ for $i\ne0$ and $E_0/\mathfrak m E_0=\C\bar s$ with $\bar s\ne0$.

\emph{Projective case.}
The summand $E_0$ of $B$ is projective, so embed it as a summand of a free module. Some coordinate of $s$ is a unit. Projection onto that coordinate, followed by rescaling, splits off $As\simeq A$. Thus $L$ splits off in $B$, and $P=B/L$ is projective with $P=\mathfrak m P$.

Such a $P$ is zero even in infinite rank. The matrix of a projection from a free module onto $P$ has entries in $\mathfrak m$. A fixed vector has finite support, and on those indices the identity minus the corresponding finite submatrix is invertible. This proves \textup{(1)}.

\emph{Separated case.}
Each $E_i$ is separated, so $E_i=\mathfrak m E_i$ forces $E_i=0$ for $i\ne0$. The $A$-linear operator $T_B-s(\omega)_0$ kills $L$, hence maps $B$ into every $\mathfrak m^n B$ by \eqref{eq:sectionspan}. Thus it vanishes. Evaluation at the vacuum now identifies $E_0$ with $C$ by \eqref{eq:vactrans}.

For $c\in C$ its field is constant and satisfies \eqref{eq:constantfield}. Skew symmetry gives commutativity on $C$. These identities prove both the algebra assertion and multiplicativity of the evaluation map \eqref{eq:constantbase}. The criterion follows from $I=\operatorname{Ann}_A\vac_B$.

Finally, for $c\in C$ choose $a_1\in A$ with $c-a_1\vac_B\in\mathfrak m C$. Given $a_n$ with error in $\mathfrak m^n C$, use $C=A\vac_B+\mathfrak m C$ to correct it by an element of $\mathfrak m^n$ to order $n+1$. If $A$ is complete and separated the limit represents $c$ because $C$ is separated.
\end{proof}

If $\mathfrak m$ is nil, meaning that each of its elements is nilpotent, $\mathfrak m B$ is a nil ideal of the vertex algebra. Indeed every finite list of scalars from $\mathfrak m$ generates a nilpotent ideal. A section thus exists by \cref{thm:reglift}. In this case $B\mapsto Z_T(B)$ gives a bijection from isomorphism classes of separated lifts to isomorphism classes of separated commutative $A$-algebras $C$ with $C/\mathfrak m C=\C$. The inverse is $C\mapsto V\otimes_\C C$ by \eqref{eq:constantbase} and $\ker T_V=\C\vac$. These operations preserve and reflect flatness, since $V\otimes_\C C$ is a nonempty direct sum of copies of $C$ as an $A$-module.

\subsection{Local base rings and compatible trivializations}

Recall that $\mathfrak m$ is \emph{$T$-nilpotent} if for every sequence $a_1,a_2,\ldots$ in $\mathfrak m$ some initial product $a_1\cdots a_j$ vanishes. The letter $T$ in this ring-theoretic term is unrelated to translation. A nilpotent ideal is $T$-nilpotent, and a $T$-nilpotent ideal is nil by taking constant sequences.

\begin{corollary}\label[corollary]{cor:ungraded}
Let $V$ be a regular VOA of CFT type and $(A,\mathfrak m)$ a commutative local $\C$-algebra with residue field $\C$ and nil maximal ideal. Suppose that $B$ is a lift of $V$ and at least one of the following holds.
\begin{enumerate}
\item The ideal $\mathfrak m$ is $T$-nilpotent.
\item The algebra $B$ is finitely generated as a vertex algebra over $A$.
\item The module $B$ is projective over $A$.
\end{enumerate}
Then there is an $A$-linear vertex algebra isomorphism inducing the prescribed identification
\begin{equation}\label{eq:basequot}
                    B\simeq V\otimes_\C (A/I),\qquad I=\operatorname{Ann}_A B .
\end{equation}
In particular faithfulness, flatness and freeness over $A$ are equivalent and each implies triviality. For a sequence of such lifts with $A_{j+1}\twoheadrightarrow A_j$ and $B_{j+1}\otimes_{A_{j+1}}A_j\simeq B_j$ respecting the special fibers, the isomorphisms can be chosen to commute with these reductions. For graded data the isomorphisms can be taken graded. They then preserve any conformal vectors lifting $\omega$ and inducing the given gradings.
\end{corollary}

\begin{proof}
Choose a section $s$ by \cref{thm:reglift}. By \eqref{eq:sectionspan} it suffices to show that the quotient $Q=B/L$ is zero. We know $Q=\mathfrak m Q$. Case~\textup{(3)} was proved in \cref{prop:constantbase}.

In case~\textup{(1)}, a nonzero $q_0\in Q$ would give a sequence with $a_1\cdots a_jq_j\ne0$ for every $j$. Indeed expand $q_{j-1}$ as a finite sum of terms $a q$ with $a\in\mathfrak m$ and keep one term that survives multiplication by $a_1\cdots a_{j-1}$. This contradicts $T$-nilpotence.

In case~\textup{(2)}, choose a finite generating set for $B$ as a vertex algebra. Writing each generator in $L+\mathfrak m B$ uses only finitely many scalars in $\mathfrak m$. They generate a nilpotent ideal $J$. Now $L+JB$ is a vertex subalgebra containing the generators, hence equals $B$. Thus $Q=JQ=0$.

Formula \eqref{eq:basequot} gives freeness when $I=0$. Conversely a flat lift is faithful. For $0\ne b\in A$, flatness embeds $(b)\otimes_A B=B/\operatorname{Ann}_A(b)B$ into $B$ with image $bB$. The source surjects onto $V$ since $\operatorname{Ann}_A(b)\subseteq\mathfrak m$.

For $A_{j+1}\twoheadrightarrow A_j$ and $B_{j+1}\otimes_{A_{j+1}}A_j\simeq B_j$, the kernel of $B_{j+1}\to B_j$ is generated by a nil ideal of scalars. Lift the chosen section at stage $j$ by \cref{thm:reglift}. The maps \eqref{eq:sectionspan} at successive stages now commute with reduction by construction.

Use graded lifts throughout when a grading is given. In the trivialization over $A/I$, the difference of two lifting conformal vectors has weight two and modes $0,1$ zero, since both give translation and the grading. This forces every coefficient of the difference to be zero. Indeed apply any complex linear functional on $A/I$ to the difference and use the regular case of \cref{lem:zeromode}\textup{(1)}. This proves the last assertion.
\end{proof}

For example, over $A=\duals$ the algebra $V$ with $\e$ acting by zero has the required special fiber but is not free. Here $I=(\e)$, so the quotient in \eqref{eq:basequot} is necessary.

\subsection{Which local rings suffice for flat lifts?}\label{sec:perfect}

\begin{theorem}\label{thm:perfect}
Fix a regular VOA $V$ of CFT type and a commutative local $\C$-algebra $(A,\mathfrak m)$ with residue field $\C$. The following are equivalent.
\begin{enumerate}
\item Every flat lift of $V$ over $A$ is trivial by an isomorphism inducing the prescribed identification.
\item Every faithful lift of $V$ over $A$ is trivial in the same sense.
\item The ideal $\mathfrak m$ is $T$-nilpotent.
\end{enumerate}
\end{theorem}

\begin{proof}
Under \textup{(3)} use \cref{cor:ungraded}. If \textup{(3)} fails, take a sequence $(a_i)$ with all initial products nonzero and put
\[
                 D=\varinjlim(A\xrightarrow{a_1}A
                          \xrightarrow{a_2}A\xrightarrow{a_3}\cdots).
\]
This is flat as a filtered colimit of free modules. The initial unit survives, yet $D=\mathfrak m D$. Give $A\oplus D$ the commutative algebra structure with $D^2=0$. Then $B=V\otimes_\C(A\oplus D)$ is a faithfully flat lift of $V$. It cannot be trivial since $Z_T(B)$ strictly contains the $A$-span of the vacuum.
\end{proof}

The counterexample over $\C[[t]]$ uses $a_i=t$ throughout. It becomes trivial modulo every power of $t$ and is not separated. Here is a separated example over a ring with nil maximal ideal.

\begin{example}\label[example]{ex:separated}
Put
\[
 A=\C[x_1,x_2,\ldots]/(x_i^2\mid i\ge1),\quad
 \mathfrak m=(x_1,x_2,\ldots),\qquad
 C=\varinjlim_i A[t_i],\quad t_i\longmapsto x_i(1+t_{i+1}).
\]
The ideal $\mathfrak m$ is nil but $x_1\cdots x_j\ne0$ for every $j$. The algebra $C$ is flat as a filtered colimit of polynomial rings, and $C/\mathfrak m C=\C$, so it is faithfully flat. Map $C$ to the $\mathfrak m$-adic completion $\widehat A$ by
\[
                 t_i\longmapsto\sum_{j\ge i} x_i x_{i+1}\cdots x_j .
\]
This map is injective. Indeed take a representative and pass to stage $l+1$ with $l$ at least the original index and every variable index occurring in its coefficients. The result is $a+b t_{l+1}$ with $a,b$ involving only $x_1,\ldots,x_l$, since the first substitution kills the higher powers. The square-free monomials with no index beyond $l$ recover $a$ in the image. Those whose only further index is $l+1$ recover $b$. This proves injectivity, hence separation since $\mathfrak m^n C$ maps to zero modulo $\mathfrak m^n$. The image of $t_1$ is not in $A$.

For any regular $V$ of CFT type the lift $V\otimes_\C C$ is therefore separated and faithfully flat, but its kernel of translation strictly contains $A\vac$. All reductions modulo $\mathfrak m^n$ are trivial by \cref{cor:ungraded}.
\end{example}

\begin{proposition}\label[proposition]{prop:complete}
Let $(A,\mathfrak m)$ be a commutative local $\C$-algebra with residue field $\C$. Suppose $B$ is a vertex algebra over $A$ whose special fiber is a nontrivial simple VOA $V$ of CFT type. Use the ordinary lower truncation axiom, so $u_p v=0$ in $B$ for all sufficiently large $p$ for each $u,v\in B$. Then $B$ is complete and separated for its $\mathfrak m$-adic topology if and only if $\mathfrak m^n B=0$ for some $n$.

In particular when $V$ is also regular, every such complete separated $B$ has the form \eqref{eq:basequot}. A complete separated flat lift exists precisely when $\mathfrak m$ is nilpotent.
\end{proposition}

\begin{proof}
For necessity choose a nonzero homogeneous $b\in V$ of positive weight. By simplicity and \eqref{eq:singlemode}, some homogeneous $a$ has $a_p b=\vac$, necessarily with $p=\wt a+\wt b-1\ge0$. Lift $a,b$ to $u,v\in B$. By truncation the closed submodules
\[
       K_j=\{v\in B\mid u_p v=0\text{ for every }p\ge j\},
                  \qquad j=1,2,\ldots ,
\]
cover $B$. The modes are continuous by $A$-linearity. The $\mathfrak m$-adic topology is completely metrizable by the hypotheses. By the Baire category theorem some $K_j$ has nonempty interior, so $\mathfrak m^n B\subseteq K_j$ for some $n$. Put $J=\mathfrak m^n B$. Since $J$ is stable under translation, the identity $[u_k,T_B]=k u_{k-1}$ gives $u_k J=0$ for every $k\ge0$ by descent. In particular $x=u_p v$ is killed by $\mathfrak m^n$, so $x_{-1}J=0$. But $x$ lifts the vacuum, whence
\[
                 J=(\vac_B-x)_{-1}J\subseteq\mathfrak m J .
\]
Separation gives $J=0$. The converse is immediate. In the regular case apply \cref{cor:ungraded} over $A/\mathfrak m^n$. A flat lift is faithfully flat since its special fiber is nonzero, so $\mathfrak m^n=0$ in that case. Conversely $V\otimes A$ works when $\mathfrak m$ is nilpotent.
\end{proof}

Let $V$ be nontrivial and regular of CFT type. Consider lifts $B_n$ over $A_n=\C[t]/(t^n)$ with compatible identifications $B_{n+1}/t^nB_{n+1}\simeq B_n$ respecting the special fibers. By \cref{cor:ungraded} we have compatible isomorphisms
\[
 B_n\simeq V\otimes_\C\C[t]/(t^{d_n}),\qquad
 1\le d_n\le n,\qquad d_n=\min(n,d_{n+1}).
\]
Indeed the annihilator in $A_n$ is $(t^{d_n})$, and reducing the algebra at stage $n+1$ gives the last equality. If $d_n<n$ at some stage, all later $d_j$ equal $d_n$ and the system stabilizes.

If the lifts are flat, then $d_n=n$ for every $n$. The inverse limit is then $V[[t]]$ as a module with continuous mode products. These products satisfy lower truncation modulo each $t^n$. To see why no common cutoff need exist, take $a_p b=\vac$ as in the proof. Since $a_j b=0$ for $j>p$, commuting $a_{p+k}$ past powers of $T$ gives
\[
            a_{p+k}e^{tT}b\equiv\binom{p+k}{k}t^k\vac
                          \pmod{t^{k+1}V[[t]]}\qquad(k\ge0).
\]
Thus the single pair $a,e^{tT}b$ has nonzero products at arbitrarily large indices in the inverse limit.

\begin{proof}[\hypertarget{proof-rigidityintro}{Proof} of \cref{thm:rigidityintro}]
Parts~\textup{(1)} and~\textup{(2)} follow from \cref{cor:ungraded}, using the graded assertion with $I=0$ for the first part. Part~\textup{(3)} is \cref{thm:perfect}. For the strongly rational case of part~\textup{(1)} the independent proof in \cref{thm:split} already suffices for the finiteness argument.
\end{proof}

\subsection{Low-degree cohomology}

For clarity we record the consequences for two cohomology theories without grading conditions. The first uses all derivations in degree one. The second divides by inner derivations.

\begin{corollary}\label[corollary]{cor:chiralcoh}
Let $V$ be regular of CFT type, $W$ a weak $V$-module and $T_*$ any translation on $W$ satisfying $[T_*,Y_W(a,z)]=\partial_zY_W(a,z)$. Set
\[
 N=T_*-T_W,\qquad U=\{\varphi(\vac)\mid\varphi\in\operatorname{Hom}_V(V,W)\},
\]
where the module maps in this formula concern the weak module structure alone. For the cohomology of \cite[Section 3]{Liberati} one has
\[
 H^1(V,W)\simeq W/(T_*W+U),\qquad H^2(V,W)=0 .
\]
For the chiral cohomology of \cite[Section 4.3]{BDSK} one has
\[
 H^0_{\rm ch}(V,W)\simeq U/NU,\qquad
 H^1_{\rm ch}(V,W)=H^2_{\rm ch}(V,W)=0.
\]
In both formulas the module translation is $T_*$.
\end{corollary}

\begin{proof}
\Cref{thm:reglift} shows that every derivation is given by
\[
             a\longmapsto \Res_z e^{zT_*}Y_W(a,-z)u .
\]
Here $N$ commutes with the action of $V$ and $U=\ker T_W$ by \eqref{eq:vactrans}. Thus the kernel in $u$ is $T_*W+U$ by the \hyperlink{proof-shiftker}{translation formula} after \cref{prop:vacext}. Also $U\cap T_*W=NU$. Indeed the projection onto the weight-zero part of the $V$-isotypic summand has image $U$, commutes with $N$ and kills $T_W W$.

This gives the first cohomology in \cite{Liberati}. For the second use the square-zero extension constructed from a cocycle in \cite[Theorem 4.2, (4.1)]{Liberati}. A section from \cref{thm:reglift} preserves the vacuum and commutes with translation, so its difference from the vector space section is a one-cochain whose coboundary is the cocycle up to sign.

For chiral cohomology use \cite[Proposition 4.4]{BDSK}. The displayed derivations are precisely the inner ones of \cite[(4.17)]{BDSK}, by expanding the opposite field. Thus the Casimirs are $(T_*W+U)/T_*W$, and the first cohomology is zero. In degree two the extensions are allowed to be non-unital and are split as $\C[T]$-modules. Choose a translation-invariant lift $e$ of the vacuum in such an extension. Its field is a constant operator $P=e_{-1}$. This operator acts as the identity on the ideal and quotient, so $(P-1)^2=0$. The iterate formula gives $Y(e_{-1}e,z)=P^2$. Therefore $2e-e_{-1}e$ is killed by translation and has field $2P-P^2=1$. Skew symmetry gives creation, so this is a vacuum. Apply \cref{thm:reglift} to obtain a splitting as vertex algebras. This proves the last vanishing.
\end{proof}

\section{Vanishing for the elliptic residue presentation}\label{sec:nodevanishing}

In \cite[Theorem 14.2]{VEH1} the nodal specialization of the elliptic complex is related to the first Hochschild homology of Zhu's algebra under the hypothesis of classical freeness. For nontrivial regular VOAs of CFT type we use translation and scaling to exclude the vacuum module and its integral shifts from the simple summands at the zero branch. This rules out a residue eigenvalue only if all labels with that lowest weight have been excluded. In particular we obtain vanishing at the node and on every smooth fiber for holomorphic and lattice VOAs. A restriction on the residues of a graded connection gives further cases of vanishing on smooth curves. The base change result in \cref{prop:smoothfree} applies to every $C_2$-cofinite VOA of CFT type with a finitely generated weak module at the fixed point. For regular VOAs of CFT type we compute the cokernel in every smooth or nodal fiber by tracing intertwining operators. The main finiteness proof does not use this appendix.

\subsection{The image of the residue map and inner derivations}\label{sec:inner}

We use the notation of \cref{sec:traces}. To specialize a functional defined on the image of $d_1$ we first split this image. The argument works for arbitrary regular VOAs of CFT type.

\begin{lemma}\label[lemma]{lem:splitimage}
Let $V$ be any regular VOA of CFT type and $M$ a finitely generated weak module. Write $A_*=A_{(E_4-1,E_6-1)}$ and put $d_M=\sum_i\dim\mathcal I_{Mi}^i$. There are $b_1,\ldots,b_{d_M}\in M$ such that over $A_*$,
\begin{equation}\label{eq:d1image}
             A_*\otimes M=\bigoplus_{j=1}^{d_M}A_* b_j\oplus\im d_1 .
\end{equation}
Both $\im d_1$ and the cokernel are free. In particular the kernel of $d_1$ commutes with arbitrary base change from $A_*$. For $M=V$ one has $d_V=d$, the number of simple modules, and one can take $b_1=\vac$.
\end{lemma}

\begin{proof}
By complete reducibility $M$ is a finite direct sum of simples, so take it simple. Write $D_i=M^i(0)$ for the top level. As the nodal kernels are $\C+J$, the dual of the nodal cokernel is the subspace of $\cR_{0,0}(M)$ annihilating $a\{1\}M$ for all $a\in V$. On the summand with labels $i,j$ of \eqref{eq:regular}, use \eqref{eq:Qtranspose} with $F=w^{\wt a-1}$. The condition on $D_i\otimes D_j^*=\operatorname{Hom}(D_j,D_i)$ is precisely to intertwine the zero modes. These give the full action of $A(V)\simeq\bigoplus_i\End D_i$ by \cite[Section 2.2]{Zhu}. Hence only $i=j$ contributes, with the identity on $D_i$. The resulting functionals are the traces on the tops of the intertwining operators of types $\binom{M^i}{M\,M^i}$.

Each trace lifts to $R=\C[[q]]$. For such an operator $\mathcal Y$ let $o_{\mathcal Y}(b)$ preserve the level, that is, take the coefficient of $z^{-\wt b}$ in $\mathcal Y(b,z)$ for homogeneous $b$. Use
\[
         \sum_{k\ge0}q^k\,\tr_{M^i(k)}o_{\mathcal Y}(b).
\]
This kills $\im d_1$ by the proof of \eqref{eq:qward}. In \eqref{eq:han} use the intertwining Jacobi identity and replace $A_{-j}(b)$ by the coefficient of $z^{j-\wt b}$ in $\mathcal Y(b,z)$. The level differences are integral even for nonintegral $\wt b$, so the same cyclicity and truncation argument applies.

Choose the $b_j$ to give a basis of the nodal cokernel. For $M=V$ the vacuum survives every top trace. The cokernel is finite by \cref{prop:finiteA}, so these elements generate locally by Nakayama's lemma. Their matrix against the lifted traces of bases of the $\mathcal I_{Mi}^i$ is invertible over $R$ by its constant term. Since $A_*\hookrightarrow R$, this proves independence over $A_*$. Complete the $b_j$ to a vector space basis of $M$. Project the additional basis vectors onto $\im d_1$ along $\bigoplus_j A_* b_j$ in \eqref{eq:d1image}. Their projections form a free basis of $\im d_1$. The surjection onto the image therefore splits as well.
\end{proof}

The next proof of the inner derivation theorem in the self-contragredient case uses the extraction in \cref{lem:extract}, following \cite[Section 3]{Han}. To recover the implementing vector we project to the vacuum label by \eqref{eq:ptrans}.

\begin{proposition}[Han {\cite[Theorem 1.1]{Han}}, self-contragredient case]\label[proposition]{prop:han}
For a strongly rational VOA $V$, every derivation $D_0$ of $V$ satisfying $D_0\omega=0$ equals $v_0$ for some $v\in V_1$.
\end{proposition}

\begin{proof}
The derivation commutes with the Virasoro operators. By \eqref{eq:traceder} and cyclicity,
\[
       \tau_q\big(D_0\,o(a\{f\}b)\big)=U_q(D_0a,f,b).
\]

Thus on $\im d_1$ the functional $\tau_q(D_0\,o(\cdot))$ has values in the domain of $\mathfrak e$. Extract there and extend by zero on the first summand of \eqref{eq:d1image}. This factors through specialization to give $\lambda\in V^*$ with
\begin{equation}\label{eq:hanlambda}
 \lambda(a\{f\}b)=U(D_0 a,f,b)
                       \qquad(f\in\C+J).
\end{equation}

For $f\in J$ this is the hypothesis of \cref{cor:loglift}\textup{(2)} with $M=W=V$, $p=\lambda$ and $r=s=0$. It gives $D_0=v_0$ with $v\in V_1$.
\end{proof}

\begin{corollary}\label[corollary]{cor:allinner}
Let $V$ be a nontrivial strongly rational VOA. Every linear map $\delta:V\to V$ satisfying \eqref{eq:sderV} is $v_0$ for some $v\in V$, without any assumption on its degree.
\end{corollary}

\begin{proof}
The section $a\mapsto a+\e\delta a$ into the trivial extension preserves the singular products. By \cref{lem:section} it is a homomorphism. Thus $\delta$ and all its components $\delta_d$ shifting weights by $d$ are vertex algebra derivations. For $d\ne0$ use \cref{lem:zeromode}(2). Only finitely many such components contribute, since $-d\,\delta_d=(\delta_d\omega)_1$. For $d=0$ we get $(\delta_0\omega)_0=(\delta_0\omega)_1=0$, so $\delta_0\omega=0$ by \cref{lem:zeromode}(1) and \cref{prop:han} applies.
\end{proof}

\subsection{A logarithmic connection}

For the connection we use $B=V$ and allow any VOA $V$ of CFT type and weak $V$-module $M$ at the fixed point. We take $e=\omega$, so $e[0]=S$. We keep $e$ unshifted by a multiple of the vacuum. This fixes the scalar in the connection and thus the origin for its eigenvalues.

Let $\theta=q\,d/dq$ at fixed logarithmic coordinates. For chains with $p=0,1,2$ moving points at $x_1,\ldots,x_p$ and one fixed point at $0$ use the operation
\begin{equation}\label{eq:conn}
 \nabla=\theta-\omega\{k\}_{\rm fixed}
     +\sum_{i=1}^p\left(
       \partial_{x_i}\circ k(x_i)
       -\sum_{j\ge1}(\partial^{(j)}k)(x_i)e[j]^{(i)}
     \right).
\end{equation}
Here $k$ is as in \eqref{eq:k}, the derivative in the composition acts on the product with the kernel, and the superscript $(i)$ indicates the state at the $i$-th point. This is the logarithmic-coordinate version of the connection on elliptic residues, cf.\ \cite[(5.41)--(5.42)]{VEH2}. We verify its properties on the quotient before passing to cycles.

\begin{lemma}\label[lemma]{lem:conn}
Over the polynomial ring $A[E_2]$ of quasimodular forms, formula \eqref{eq:conn} defines connections for $\theta$ on $\cC(V;M)$ and $A\otimes M$ after scalar extension, commuting with $d_1$. They give connections over $R=\C[[q]]$ by Fourier expansion and induce linear operators $\nabla_*$ on the corresponding fibers at $q=0$.
\end{lemma}

\begin{proof}
First use the kernels in $\cF_p$ prior to base change. For each elliptic kernel $F$ the combination $\theta F+\sum_i k(x_i)\partial_{x_i}F$ is elliptic. Indeed differentiating the periodicity under $x_i\mapsto x_i+2\pi i\tau$ produces an extra $-\partial_{x_i}F$ in the transform of $\theta F$. This cancels the change in $k$ by $1$. All the positive derivatives of $k$ are elliptic. The resulting kernels have poles only at the original divisors of the presentation. Their iterated Laurent coefficients there and at the origin are in $A[E_2]$ by \eqref{eq:k}--\eqref{eq:KP} and the Ramanujan identities. The partial fraction test of \eqref{eq:kernelparts} therefore applies over $A[E_2]$ in both one and two variables. This proves that \eqref{eq:conn} is defined on one-variable chains by the free basis $1,P_l$ and the Leibniz rule, and that the images of two-variable kernels give permitted relations.

For the commutations, first use $\theta$ minus the sum of the actions of $e$ with kernel $k$ at all inputs, as in \cref{lem:chainact}, temporarily allowing nonelliptic coefficients. This operation commutes with the three fusion residues of \eqref{eq:d2} and with $d_1$, by the same local commutator formula. It commutes with $D_i=S^{(i)}+\partial_{x_i}$ by the translation formula. Here the letter $D_i$ denotes a differential operator only in this proof. To obtain \eqref{eq:conn}, add $\sum_i D_i\circ k(x_i)$, using $e[0]=S$.

In a collision of a moving point with the fixed point the correction at the moving point gives a total derivative inside the residue. The spectator corrections pass through unchanged. In the collision of $x$ with $y$ put $z=x-y$. The $x$-correction again gives a total $z$-derivative. For the $y$-correction the derivative at fixed $x$ is $\partial_y-\partial_z$ in the new variables. Integration by parts moves the second term onto $Y[a,z]$, giving $Y[Sa,z]$. Together with the term acting by $S$ on the second state this gives $S$ on the fused state. The remaining derivative is precisely the correction at the surviving point. Thus the full operation commutes with $d_1,d_2$. Finally $[\nabla,D_i]=-D_i\circ k'(x_i)$, and $k'$ is elliptic. This proves preservation of the translation relations. The Leibniz rule and $\theta(q)=q$ give the last assertion.
\end{proof}

For the vacuum insertion, compare \cite[Corollary 4.3 and Theorem 5.3]{SYZell} on projectivity away from the discriminant in the quasi-lisse case and support of torsion at the origin in the rational $C_2$-cofinite case. For conformal blocks with a charge parameter see \cite[Theorem 1.1]{AvELell}. For ordinary modules over admissible simple affine VOAs, \cite[Theorem A]{ALell} gives vector bundles of coinvariants on the compactified genus-one moduli spaces with any positive number of markings. Here we work over the Weierstrass base with one module and also consider the kernel on the quotient by the two-variable and translation relations.

\begin{proposition}\label[proposition]{prop:smoothfree}
Let $V$ be a $C_2$-cofinite VOA of CFT type and let $M$ be a finitely generated weak $V$-module. Over $A[\Delta^{-1}]$, $\Delta=(E_4^3-E_6^2)/1728$, the kernel and cokernel of
\[
                 d_1:\cC(V;M)\longrightarrow A\otimes M
\]
are finite graded free modules. Both commute with arbitrary base change on this open set. In particular the two dimensions in every smooth elliptic fiber are their respective generic ranks. If $V$ is regular, the dimension of the cokernel is $\sum_i\dim\mathcal I_{Mi}^i$ in every smooth or nodal fiber.

More generally, under the assumptions of \cref{prop:poissoncusp} with $\dim\operatorname{HP}_0(R_V,R_M)<\infty$, the cokernel is finite graded free over $A[\Delta^{-1}]$. Both kernel and cokernel commute with arbitrary base change there. We make no finiteness assertion for the kernel under this weaker hypothesis.
\end{proposition}

\begin{proof}
Take either finite graded module over $A$ in \cref{prop:finiteA}, or just the cokernel in \cref{prop:poissoncusp}. Scalar extension to $A[E_2]$ is flat. Apply the connection of \cref{lem:conn} to sections over $A$ by \eqref{eq:conn} and set $E_2=0$ in the result. By the Ramanujan identities we obtain a connection for
\[
             -\tfrac13 E_6\partial_{E_4}
                     -\tfrac12 E_4^2\partial_{E_6}.
\]
The grading gives one for $4E_4\partial_{E_4}+6E_6\partial_{E_6}$. Their determinant is $2(E_4^3-E_6^2)$, so after inverting $\Delta$ we have connections for both partial derivatives.

In a finite presentation with matrix $P$ over this localization, each partial derivative satisfies $\partial P=UP+PW$ for some matrices $U,W$. Indeed lift the connection to the free module on the generators. It preserves the relations, which gives the formula column by column. The ideal generated by minors of any fixed size is therefore stable under both derivatives. Every nonzero such ideal contains a nonzero polynomial and then, by repeated differentiation, a nonzero constant. Thus the matrix has locally constant rank and the module is locally free.

For graded freeness take the double dual over $A$ of the original finite graded module. This agrees with it after inverting $\Delta$ by local freeness. Call it $D$. Dualizing a finite free presentation of the dual writes $D$ as the kernel of a map between graded free modules. Hence $D/E_4D$ embeds in a free $\C[E_6]$-module, since the image of that map is $E_4$-torsion-free. Lift a homogeneous basis of $D/A_+D$. These lifts generate by induction in degree. They are independent modulo $E_4$ since one can cancel any common power of $E_6$ in a relation there and then reduce modulo $E_6$. The same argument with $E_4$ gives independence over $A$. Finally, over $A[\Delta^{-1}]$ the cokernel of $d_1$ being projective, the image is a direct summand of the free target. The surjection onto the image therefore splits as well, proving base change.

For regular $V$ the rank of the cokernel follows from \cref{lem:splitimage}. All nonzero points of $\Delta=0$ are obtained from $(1,1)$ by scaling with weights $4,6$, so the nodal assertion follows by the grading.
\end{proof}

For now $V$ is regular of CFT type and the fixed module $M$ is as in \cref{lem:splitimage}.

At the node put
\[
 g(w)=-k_*(\log w)=\phi(w)-\tfrac12=\tfrac12-(1-\phi(w)),
 \qquad \partial=w\partial_w.
\]
On a chain with one moving input we have
\begin{equation}\label{eq:resconn}
 \nabla_*(a,f,b)=
        (a,f,\omega\{g\}b)
       +\sum_{j\ge1}(e[j]a,f\,\partial^{(j)}g,b)
       -(a,\partial(gf),b).
\end{equation}
This is $\mathsf L_g(e)$ of \eqref{eq:action1} minus the translation expression \eqref{eq:partial} with kernel $gf$. That expression need not separately be a relation on the full presentation, since $gf$ need not be a kernel there. It is a relation on the restricted chains with $f\in J_r$.

\subsection{Restriction to the two branches}

We first show that restriction loses no class. This will allow us to use the weak modules of \cref{prop:weak} without keeping track of the orders at which a functional is defined.

\begin{lemma}\label[lemma]{lem:jetinject}
Let $V$ be regular of CFT type, with $B=V$ and $M$ a finitely generated weak module. Every transition map on the $\mathcal E_{r,s}$ is injective. So is restriction
\[
            \cH_{\rm node}(V;M)^*\longrightarrow\mathcal E_{0,0}.
\]
\end{lemma}

\begin{proof}
By additivity take $M$ simple. Write $D_i=M^i(0)$ and use the notation of \cref{lem:regular}. A functional $\ell$ vanishing on kernels in $J_{r,s}$ satisfies
\begin{equation}\label{eq:jetregular}
          \ell(a,f,\cdot)\in\cR_{r,s}(M)
\end{equation}
for each allowed $f$. Indeed in \eqref{eq:d2} use $f(w)p(v)$ with $p\in J_{r,s}$. The last two terms vanish under $\ell$ since the logarithmic derivatives of $f$ are regular at both ends.

\emph{Removing one Taylor coefficient.}
It suffices to consider a transition increasing one of the two orders by one. If the new class vanishes, subtract an exact functional so that $\ell$ vanishes on the new kernels $J_{r,s}$. For an increase at zero put $j=r$, and for one at infinity put $j=-s$. Let $[f]_j$ denote the coefficient of $w^j$ at the chosen end. Thus on the old kernels
\[
                       \ell(a,f,b)=[f]_j\,P(a,b).
\]
Fix a rational function $g$, regular off $1$, equal to $1$ through order $|j|$ at the chosen end and vanishing to order at least $r+s+1$ at the other. Interpolate in $\phi$ as in \cref{prop:weak}. For every old kernel $h$ use
\[
                         F(w,v)=v^j g(v)h(w/v)
\]
in \eqref{eq:d2}. In $w$ and jointly it has the old orders. In $v$ alone it vanishes to order at least $r+s+1$ at both ends, so the second residue drops out. In the first residue the coefficient of $w^j$ cancels $v^j$. In the diagonal term use the constant coefficient $1$ of $g$ at the chosen end. This gives
\begin{equation}\label{eq:jetstep}
              P(a\{h\}u,\cdot)=[h]_j\,P(a,\cdot)\,u\{g\}.
\end{equation}
For example, at zero the old orders are $r,s+1$. As $v\to0$ with $w$ fixed, $v^rh(w/v)$ has order at least $r+s+1$. As $v\to\infty$ the same factor is bounded and $g(v)$ supplies the vanishing. Interchanging the ends gives the other case.
Taking $h\in J_{r,s}$ gives $P(\cdot,b)\in\cR_{r,s}(V)$. By translation $P(Sa,b)=-jP(a,b)$. In \eqref{eq:regular} with $M=V$ the only pair of levels $k,l$ with $k-l=j$ is $(r,0)$ or $(0,s)$, respectively. Thus $P(a,\cdot)$ depends linearly on the tuple of matrices $A_j(a):M^i(k)\to M^i(l)$, one per label $i$. These matrices can be prescribed independently on all labels by the observation after \cref{lem:regular}.

Take $[h]_j=1$. By \eqref{eq:Qtranspose} and the chosen expansion of $g$, the two matrix tuples transform as follows.
\[
\begin{array}{c|cc}
  &0&\infty\\ \hline
 A_j(a\{h\}u)&-o(u)A_j(a)&A_j(a)o(u)\\
 P(a\{h\}u,\cdot)&-o(u)P(a,\cdot)&P(a,\cdot)o(u)
\end{array}
\]
For the first row use $h$ on levels $(r,0)$ or $(0,s)$. For the second use \eqref{eq:jetregular} and \eqref{eq:jetstep}.

By the same surjectivity we can choose $o(u)$ to be the identity on all tops and zero on the positive levels through $|j|$. The table then shows that the chosen factor of $P(a,\cdot)$ has level zero. Varying the top matrices freely shows that the map from $A_j(a)$ to $P(a,\cdot)$ is linear over $\bigoplus_i\End D_i$ on the indicated side. On one block a left-linear map from $\operatorname{Hom}(X,D_i)$ to $\operatorname{Hom}(Y,D_i)$ is composition on the right by a map $Y\to X$, and likewise with left and right exchanged. Taking the other levels and intertwining spaces in \eqref{eq:regular} as multiplicities, we obtain
\[
           P(a,\cdot)=-A_r(a)p\quad\text{or}\quad
           P(a,\cdot)=p A_{-s}(a)
                      \qquad\text{for some }p\in\cR_{r,s}(M).
\]
The sign in the first case is absorbed in $p$. Thus $\ell=p\,d_1$ by \eqref{eq:Qtranspose} on the old kernels.

\emph{The constant term.}
For a functional on the full presentation restricting to zero in $\mathcal E_{0,0}$, subtract an exact functional so that it vanishes on $J$. By \eqref{eq:jetregular},
\[
       \Psi(a)=\ell(a,1,\cdot)\in\cR_{0,0}(M)
              =\bigoplus_{i,k}\mathcal I_{Mi}^k\otimes\operatorname{Hom}(D_k,D_i).
\]
This is an $A(V)$-bimodule by matrix multiplication. We get the Leibniz rule directly from \eqref{eq:d2} with the nodal kernel
\[
         Z+\tfrac12=\phi(w/v)-\phi(w)+\phi(v).
\]
Taking the constant at zero in the remaining variable leaves, in order, $\phi(v)$, $1-\phi(w)$ and $\phi(w/v)$. Indeed these are the limits at $w=0$, $v=0$ and $v=0$ with $w/v$ fixed, respectively. By \eqref{eq:Qtranspose}, precomposition by $u\{\phi\}$ is right multiplication by $[u]$ and by $a\{1-\phi\}$ is minus left multiplication by $[a]$. The diagonal gives Zhu's product $a*u=a\{\phi\}u$. Hence
\[
                 \Psi(a*u)=\Psi(a)[u]+[a]\Psi(u).
\]
Also $\Psi(Sa)=0$ by translation and $[Sa]=0$. Thus $\Psi$ vanishes on $(Sa)*u=a\circ u$, where the equality follows from $-w\phi'(w)=\gamma(w)$. This proves that $\Psi$ descends to a derivation on $A(V)$. It is inner since $A(V)$ is a direct sum of matrix algebras. Explicitly for the separability element $\sum_l x_l\otimes y_l$, given on each block of size $n$ by $n^{-1}\sum_{a,b}E_{ab}\otimes E_{ba}$, take $p=-\sum_l x_l\Psi(y_l)$. Then $\Psi(a)=pa-ap$ by the two identities $\sum_l x_ly_l=1$ and $\sum_l ax_l\otimes y_l=\sum_l x_l\otimes y_la$. Thus $\ell=p\,d_1$ also in this case.
\end{proof}

\subsection{The eigenvalues at the node}

\begin{proposition}\label[proposition]{prop:resspec}
Let $V$ be regular of CFT type and $M$ a finitely generated weak module. Restriction embeds
\[
                \cH_{\rm node}(V;M)^*\ \lhook\joinrel\longrightarrow\
                           \mathcal E^{\rm node}.
\]
The image lies on the top levels of the simple summands at both branches, and the actions of $a^{\rm left}_{m-1}$ and $R_{m-1}(a)$ agree on the image for $a\in V_m$. The transpose of $\nabla_*$ corresponds to $L(0)$ at zero. Thus $\nabla_*$ is semisimple with eigenvalues among $h_0,\ldots,h_{d-1}$.
\end{proposition}

\begin{proof}
By \cref{lem:jetinject} all restrictions are injective, so we may pass directly from orders $(0,0)$ to the limit over both orders. The source is finite-dimensional by \cref{prop:finiteA,lem:splitimage}. In the first branch all modes of negative degree kill the image by \eqref{eq:branchnode} and \cref{lem:chainact}. By regularity the common kernel of these modes is the sum of the top levels, as proved in \cref{lem:regular} for $r=0$. At infinity use \eqref{eq:rightleft}. Each term of a mode of negative degree there uses a right mode of positive degree, again acting by zero. By \eqref{eq:actexact} with kernel $1$, the two actions with exponent zero in \eqref{eq:branchnode} agree.

On the restricted chains \eqref{eq:resconn} acts modulo translation by $\tfrac12\mathsf L_1(\omega)-\mathsf L_{1-\phi}(\omega)$. The transpose of the first term acts by zero on restrictions from the full presentation by \eqref{eq:actexact}. The second with its sign acts by $L(0)$, since $1-\phi=1+O(w)$ at zero and vanishes at infinity. This gives the assertions about the residue.
\end{proof}

\subsection{Excluding the vacuum and its shifts}

For a regular VOA $V$ of CFT type put
\[
  \mathcal J_{\rm sh}(V)=\{i\mid M^i\simeq V^{(u)}
     \text{ for some }u\in V_1\text{ with }u_0
        \text{ semisimple and integral on }V\}.
\]
Here $N^{(u)}$ has fields $Y_N(\Delta(u,z)a,z)$ as in the proof of \cref{prop:regreduction}. We include $u=0$. We shall allow $L(1)u\ne0$.

\begin{theorem}\label{lem:restrictedexact}
Let $V$ be a nontrivial regular VOA of CFT type and $M$ a finitely generated weak module at the fixed point. As a module at zero, $\mathcal E^{\rm node}$ has no simple summand with label in $\mathcal J_{\rm sh}(V)$. In particular the spectrum of $\nabla_*$ on $\cH_{\rm node}(V;M)$ is contained in
\[
                        \{h_i\mid i\notin\mathcal J_{\rm sh}(V)\}.
\]
\end{theorem}

\begin{proof}
By regularity and additivity we may take $M$ simple. If a shifted vacuum occurs at zero, we undo its shift and choose a class on the vacuum line. We then make this class covariant under translation and scaling. Subtracting the two identities isolates the grading operator $H^{\prime}_M$ at the fixed point, which will force exactness after increasing the order at infinity.

First we check that undoing the shift preserves the orders defining the restricted chains, even when $u_0$ has unbounded eigenvalues.

\emph{Changing the grading.}
Write $u_1u=\kappa\vac$ and $L(1)u=\eta\vac$. Then $u_0u=0$ by skew symmetry. The formula of Li \cite[(2.4)]{LiPseudo} gives
\[
 \Delta(u,w)Y(a,z)=Y(\Delta(u,w+z)a,z)\Delta(u,w),\qquad
 \Delta(u,w)\omega=\omega+w^{-1}u+
                         \tfrac12(\kappa+\eta)w^{-2}\vac.
\]
Here the identities are expanded in nonnegative powers of $z$ in the coefficients of the transformed state. For the first formula use the mode commutator with
$u_0\log w+\sum_{j\ge1}(-1)^{j-1}u_jw^{-j}/j$.
Its action on the state in the field is the same expression at $w+z$, by Taylor expansion of $\log w$. Exponentiation is valid since these nonnegative modes commute, the positive ones lower weight, and $u_0$ has integral spectrum. The second identity follows from $u_1\omega=u$, $u_2\omega=-\eta\vac$. Inserting the first formula in the Jacobi identity gives the weak module $N^{(u)}$, with inverse change given by $-u$. In particular simplicity is preserved. These calculations also apply to right modules by the opposite Jacobi identity.

Put
\[
     \omega'=\omega+Tu,\quad H'=H-u_0,\quad
     S'=T+H',\quad D=\Delta(u,1).
\]
On $V$ and $M$ the grading by $H'$ is bounded below and semisimple, since it is the ordinary grading of the simple module twisted by $-u$, up to a constant. It is integral on $V$ and real on $M$. Indeed the additive constant is real by applying the same observation to $\vac$ in $V^{(-u)}$. The zero and first modes of $\omega'$ are $T,H'$. For the bracket fields associated to $H'$,
\begin{equation}\label{eq:flowgrad}
 D Y'[a,x]b=Y[Da,x]Db,\qquad
 \Delta(u,w)w^{H'}=w^H D.
\end{equation}
Indeed the second equality follows by moving the positive modes past the grading operator, and the first follows by taking $z=e^x-1$, $w=1$ in the field identity. Here $D$ on $M$ is the exponential of the positive modes alone. Thus applying $D$ at every input identifies the presentations without changing any multiplicative kernel. It intertwines the actions \eqref{eq:action1}. By the second identity in \eqref{eq:flowgrad}, in ordinary modes the new actions at the branches are the old ones twisted by $u$.

\emph{Choice of a class.}
Suppose a copy of $V^{(-u)}$ occurs at zero. After the change it is a vacuum copy. In the new presentation we can choose a nonzero class $\ell$ with
\begin{equation}\label{eq:flowXE}
          \ell L_X=0,\qquad \ell L_E=h\ell
\end{equation}
for some $h$, where $X=\omega'(1)$ and $E=\omega'(w)$ in ordinary coordinates. Indeed the space of vacuum vectors at zero is stable under all the original modes at infinity. By regularity and \eqref{eq:rightleft} it contains a nonzero vector on a simple top there. On the left, $X,E$ act by zero on vacuum vectors. On the right, $D\omega'=\omega+Su-(\kappa-\eta)\vac/2$. Thus the multiplicative kernel $w^{-1}$ gives only right modes raising weight on the original module, which kill the dual top. The constant kernel acts there by a scalar, since the term $Su$ contributes zero. This proves \eqref{eq:flowXE} by \eqref{eq:branchnode}. Use the same letter $\ell$ for a representative. The two displayed equalities hold modulo exact functionals. Choose primitives on restricted chains so that
\begin{equation}\label{eq:flowprimitives}
      \ell L_X=d\lambda,\qquad
      \ell L_E=h\ell+d\Lambda_E .
\end{equation}
Choose common orders $r,s$ large enough for these identities on restricted chains and keep $s$ fixed.

\emph{The coefficient module.}
In the notation of \cref{lem:regular} keep $s$ fixed and let $r$ range over all sufficiently large orders. As in \cref{sec:nodal-der}, $\ker d$ consists of the $p\in M^*$ for which $p\,d_1$ vanishes at some such order. Identify it with
\[
 U=\bigoplus_{i,j}\mathcal I_{Mi}^j\otimes (M^i)^{(u)}
                     \otimes\bigoplus_{l=0}^s M^j(l)^* .
\]
The map $Q$ is \eqref{eq:Qdef} with $D$ applied to the fixed input. This follows from \eqref{eq:flowgrad} and \eqref{eq:regular} before the change of grading. For $a$ of $H'$-weight $m$ take $\alpha=a(F)$ with $F$ regular off $1$ in the affine line and $F(w)=O(w^{m-2-s})$ at infinity. \Cref{eq:Qtranspose,eq:flowgrad} give
\[
    -Q_v\alpha=Q_{a\langle F\rangle v},\qquad
    -Q_v T_M=Q_{T_*v},\qquad T_*=T_U+N .
\]
In the first equality the infinity term vanishes by the bound on the unchanged multiplicative kernel. In the second, $T_U$ is Virasoro translation on the twisted first factors and $N$ acts on the dual factors by minus the right contribution for $X$. This lowers their original level by one. In particular $N$ is nilpotent and commutes with the $V$-action.

\emph{Translation.}
Apply \cref{lem:lambdaextension,prop:transgress} with $B=V$ and $\mathfrak p=Q^{-1}$. To clarify the range of this application, the lifts there use just the first equation in \eqref{eq:flowprimitives}, the product relation \eqref{eq:d2}, the current identities and the bounds on the kernels. Increase $r$ so that $m+r\ge0$ for every $H'$-weight of $V$. This makes the starting order in \eqref{eq:liftstep} nonnegative. In \eqref{eq:KXbr}--\eqref{eq:modecancel} replace the output translation $T_W$ by $T_*$, with opposite field $e^{zT_*}Y_U(a,-z)v$. The two identities for $Q$ just proved are exactly the required transposition rules. Thus the resulting map $\delta:V\to U$ preserves the singular products as a derivation with this translation. Apply \cref{cor:singder} with the original conformal vector of $V$. It makes $\delta$ a derivation for all products and identifies it with the zeroth mode of a vector $v\in U$. The proof in Appendix~\ref{sec:coeff} is independent of this appendix. Changing $\lambda$ by the negative of the corresponding $Q_v$ therefore gives
\begin{equation}\label{eq:Xcov}
             \Lambda_\alpha T_M=\lambda\alpha+\Lambda_{\alpha'} .
\end{equation}
The lifts still agree with $\ell$ on symbols of a common sufficiently high order at zero.

\emph{Scaling.}
Write $S'_M=T_M+H'_M$. For $E=\omega'(w)$ use the representative
\begin{equation}\label{eq:XE}
              [E,\alpha]=a\big((m-1)F-wF'\big)
\end{equation}
given by \eqref{eq:currentbr} and \eqref{eq:transrel} on sufficiently restricted chains and by the commutator formula on $M$. With the separate primitive in \eqref{eq:flowprimitives} form
\begin{align}
 Z&=\Lambda_E T_M-\lambda S'_M+(h-1)\lambda,\label{eq:ZX}\\
 A(\alpha)&=\Lambda_E\alpha-\Lambda_\alpha S'_M
                -\Lambda_{[E,\alpha]}+h\Lambda_\alpha .\label{eq:KE}
\end{align}
By \eqref{eq:flowprimitives}, $A$ vanishes on symbols of sufficiently high level. Substituting \eqref{eq:Xcov} gives
\begin{equation}\label{eq:KET}
            Z\alpha-A(\alpha)T_M+A(\alpha')=0 .
\end{equation}
Indeed $\alpha T_M=T_M\alpha+\alpha'$, $S'_M T_M=T_M(S'_M+1)$ and $[E,\alpha]'=[E,\alpha']-\alpha'$. Taking $\alpha$ one level higher shows $Z\in\ker d$. Write $Z=Q_z$.

Now \eqref{eq:KET} is precisely the lifting equation \eqref{eq:normalizedlift} for the zero functional, with primitive $Z$, lift $A$ and every $P_a=0$. The zero primitive gives the same $P_a$. By the change of primitive in \cref{prop:transgress} we have
\[
                 \Res_x e^{xT_*}Y_U(a,-x)z=0\qquad(a\in V).
\]
By the \hyperlink{proof-shiftker}{translation formula} after \cref{prop:vacext}, write $z=T_*v+v_0$ with $T_Uv_0=0$.

Add $Q_v$ to $\Lambda_E$. Since $Q_vT_M=-Q_{T_*v}$, this replaces $Z$ in \eqref{eq:ZX} by $Q_{v_0}$. Now $Z\alpha=0$ for all allowed $\alpha$, since $a_i v_0=0$ for $i\ge0$ and $F$ is regular at zero. Uniqueness in \cref{lem:lambdaextension}, this time with zero primitive, gives $A=0$.

\emph{Exactness at the fixed point.}
Subtract \eqref{eq:Xcov} from the scaling identity \eqref{eq:KE}. For $F=(w-1)^l$, $l\le m-2-s$, and $b$ of $H'_M$-weight $j$, the result is
\[
       (j+m-1-l-h)\Lambda_{a(F)}(b)=(\Lambda_E-\lambda)(a_l b).
\]
Define $p$ on the weight-$d$ space by $(\Lambda_E-\lambda)/(d-h)$ for $d\ne h$ and by zero at $d=h$. Increase the order at infinity from $s$ to $s'$ so that $j+s'+1>\Re h$ for every $j$. Now every allowed $F$ is a sum of the indicated powers with $l\le m-2-s'$, so $j+m-1-l> \Re h$. Hence $\Lambda_\alpha=p\alpha$ on all these symbols. Restriction gives $\ell=p\,d_1$, a contradiction. This proves the assertion on summands. The spectral assertion follows from \cref{prop:resspec}.
\end{proof}

\subsection{The node and the smooth fibers}

\begin{proposition}\label[proposition]{prop:nodevanish}
Let $V$ be regular of CFT type and suppose that all simple modules are of the form $V^{(u)}$ for $u\in V_1$ with semisimple integral zero mode on $V$. For every finitely generated weak $V$-module $M$ at the fixed point, the first homology of the residue presentation vanishes at the node and on every smooth elliptic curve. The dimension of the cokernel is $\sum_i\dim\mathcal I_{Mi}^i$ throughout. These conclusions hold in particular for holomorphic VOAs and for positive definite even lattice VOAs, including their Heisenberg shifts of CFT type.

For strongly rational holomorphic $V$ and $M=V$ we have an isomorphism
\begin{equation}\label{eq:d1iso}
 d_1:\cC(V)\otimes_A A_* \ \xrightarrow{\ \sim\ }\
      \ker(\varphi_q:A_*\otimes V\longrightarrow A_*) .
\end{equation}
\end{proposition}

\begin{proof}
We first dispose of $V=\C\vac$ at the node, where it suffices to take $M=V$ by additivity. For $f\in\C+J$ use $Z(x,y)f(y)$ with all states the vacuum. At $x=0$ and $x=y$ the last two terms cancel, so the first term, the coefficient of $y^{-1}$ in $Z(x,y)f(y)$, vanishes in the quotient. Taking $f=1$ kills the constant chain, and taking $f=P_2(y)$ kills $P_2(x)$ modulo constants by the expansion of $K(x-y)$. Translation kills all $P_j$ for $j>2$. This calculation also works in the smooth fibers and over $A_*$.

For nontrivial $V$ the nodal assertion follows from \cref{lem:restrictedexact}. In either case the finite kernel over $A_*$ reduces to zero by \cref{prop:finiteA,lem:splitimage}, so vanishes by Nakayama's lemma. Thus its generic rank is zero. Now use \cref{prop:smoothfree} for smooth fibers and the cokernel. In the case of \eqref{eq:d1iso} the image follows from \cref{lem:splitimage}, since we may take $b_1=\vac$, $\varphi_q(\vac)=1$ and $\varphi_q$ takes values in $A_*$. Indeed, for $a$ of bracket weight $k$, multiply both traces in
\[
 \varphi_q(a)=
 \frac{\tr_V o(a)q^{L(0)-c/24}}{\tr_V q^{L(0)-c/24}}
\]
by $\eta^c$. Holomorphicity and Zhu's transformation law \cite{Zhu,DLM} give scalar modular forms of weights $k+c/2$ and $c/2$ on $\SL$. The multiplier is cancelled by that of $\eta^c$, since $8\mid c$ and the vacuum entry of $S$ is one. Both forms belong to $\C[E_4,E_6]$. The denominator has constant term one, so is a unit at $(E_4,E_6)=(1,1)$. Now sum over the bracket weights.

The lattice case is raised in \cite[Remark 12.7]{Zuevsky} in connection with a criterion involving Koszul homology. Here we treat the genus-one residue presentation directly. For a lattice $L$, take $u$ in the dual lattice $L^*$, viewed as a Heisenberg state. The operator $\Delta(u,w)$ adds $(x,u)$ to every Heisenberg zero mode $x_0$, so the twisted simple module has momenta $L+u$. These exhaust the simple modules, also after a shift by $T\xi$ with $\xi\in L^*$ preserving CFT type \cite[Theorems 3.1 and 4.1]{DMShift}.
\end{proof}
\subsection{A restriction on the smooth fibers}

For a regular VOA of CFT type and central charge $c$ put
\[
             \Xi=\{12h_i-c/2\mid i\notin\mathcal J_{\rm sh}(V)\}.
\]
Only the distinct values are counted. The shift by $c/2$ will come from the unshifted conformal vector in \eqref{eq:conn}.

\begin{theorem}\label{thm:smoothspec}
Let $V$ be a regular VOA of CFT type and $M$ a simple module of lowest weight $h_M$. Suppose $|\Xi|\le4$. If the first homology of the residue presentation with fixed input $M$ is nonzero on some smooth elliptic curve, there is a nonempty subset $S\subseteq\Xi$ such that
\[
                \frac{1}{|S|}\sum_{\alpha\in S}\alpha\in h_M+\Z .
\]
For $|\Xi|\le2$ this says that $\Xi-h_M$ contains an integer or two distinct numbers whose sum is an even integer.
\end{theorem}

\begin{proof}
For $\Xi=\varnothing$ use \cref{prop:nodevanish}. Put $L=\cH(V;M)$ over $A$, and take the finite graded free module $D=L^{**}$ as in \cref{prop:smoothfree}. It is nonzero under the hypothesis. At the maximal ideal of the node, $D$ agrees with $L$ modulo torsion. In fact a finite torsion-free module over $A$ agrees with its double dual in codimension one, by freeness over discrete valuation rings. For a graded module the remaining finite set of points must be fixed by scaling, hence is contained in the origin. By \cref{lem:splitimage} the fiber of $L$ at the node is $\cH_{\rm node}(V;M)$.

We describe the connection on $D$. Let $G$ multiply a homogeneous vector by its total degree. On $L$ the operator
\begin{equation}\label{eq:homconn}
         \mathcal D=\nabla-\tfrac{c}{24}-\tfrac{E_2}{12}G
\end{equation}
takes values over $A$ and increases degree by two. Here \eqref{eq:conn} is applied before scalar extension to $R$. Indeed, for a kernel $f$ of weight $l$, the coefficient of $x^j$ has weight $l+j$. The Ramanujan identities give the $E_2$-term of $\theta f$ as $E_2(l+x\partial_x)f/12$. In $\partial_x(k f)$ the corresponding term is $-E_2(1+x\partial_x)f/12$. The two state actions contribute $E_2/12$ times the sum of the bracket weights, since $e[1]=L[0]$. In the remaining terms replace $\omega$ by the bracket conformal vector $\omega-(c/24)\vac$. Only the fixed residue sees the difference, contributing $c/24$ since $K$ begins with $-x^{-1}$. All terms left have degree increased by two, by homogeneity of the coefficients of $K$. This proves the claim on chains and hence on $L$.

The operator $\mathcal D$ is a connection for $-(E_6/3)\partial_{E_4}-(E_4^2/2)\partial_{E_6}$. It passes to the double dual by the Leibniz rule on pairings, with the same degree increase. Since $12\mathcal D+G$ acts on scalars by a vector field vanishing at $(1,1)$, it induces an endomorphism $N$ of the nodal fiber of $D$. The natural map $L\to D$ respects both operators and is surjective at this point. Thus $N$ is a quotient of $12\nabla_*-c/2$. By \cref{prop:resspec,lem:restrictedexact} it is semisimple with spectrum in $\Xi$.

In a homogeneous basis of $D$, denote the generator degrees by $w$. They lie in $h_M+\Z$ by the grading in \cref{prop:finiteA} and graded duality. The matrix of $N$ has diagonal blocks $w\,\id$. Every other block from degree $w$ to degree $v$ is the value at $(1,1)$ of a matrix of forms of weight $w+2-v$. In particular the only possible increase is by two and the block from $w$ to itself receives no contribution from $\mathcal D$, since $A_2=0$. All decreases are by positive even integers.

\emph{The lowest degree.}
Let $w$ now be the least generator degree, $X_i$ the space spanned in the fiber by the basis elements of degree $w+2i$, and $X=X_0$. Work on the invariant sum of these spaces. Let $B$ be the degree-raising part of $N$, so $B X_i\subseteq X_{i+1}$. Let $s\le4$ be the number of distinct eigenvalues on this sum. Semisimplicity gives the annihilating polynomial $p(t)=\prod_{\alpha}(t-\alpha)$ with these $s$ distinct roots.

If $B^{s-1}X\ne0$, project $p(N)X=0$ to $X_{s-1}$. In $N^s$ only terms with $s-1$ increases and one diagonal step contribute. We obtain
\[
        \left(\sum_{i=0}^{s-1}(w+2i)-\sum_\alpha\alpha\right)
                                   B^{s-1}|_X=0 .
\]
Thus the mean of the roots is $w+s-1$. This includes $s=1$. Assume henceforth $B^{s-1}X=0$.

\emph{One or two eigenvalues suffice if $B^2$ has a kernel on $X$.}
A nonzero $v\in X$ with $Bv=0$ gives the eigenvalue $w$. Suppose $B$ is injective on $X$ and $H=\ker(B^2|_X)\ne0$. Write $R=N-(w+1)\id$. For $v\in H$ we have $R^2v\in X$, since the two contributions in $X_1$ cancel. In fact $R^2v\in H$. For $s\le3$ this follows from $H=X$. For $s=4$ project $p(R+(w+1)\id)v=0$ to $X_2$. Since $R^2v\in X$, the vector $R^3v$ lies in $X\oplus X_1$. Only $R^4v$ can contribute to the projection, giving $B^2 R^2v=0$.

Choose an eigenvector $v$ of $R^2|_H$. Then $v,Rv$ span a two-dimensional invariant subspace on which $R$ has trace zero. The two eigenvalues are distinct since $v$ is cyclic and $N$ is semisimple. Their mean for $N$ is $w+1$.

\emph{The remaining four-value case.}
Now $s=4$, $B^2$ is injective on $X$ and $B^3X=0$. Put $Q=N-(w+2)\id$ and write
\[
                p(t+w+2)=t^4+a t^3+b t^2+c_1t+c_0.
\]
If $a=0$, the four roots of $p$ have mean $w+2$. Otherwise, for $v\in X$ write $Q^3v=z_0+z_1$ with $z_i\in X_i$. Indeed the component in $X_3$ is zero, and in $X_2$ the diagonal coefficients $-2,0,2$ sum to zero.

Projecting the polynomial relation on $v$ to $X_1$ gives $a z_1\in BX$, since $Q^4v$ has component $Bz_0$ there and $Qv,Q^2v$ have components in $BX$. Projection to $X_2$ gives $Bz_1+bB^2v=0$. As $B$ is injective on $BX$, we have $z_1=-bBv$. Thus $Q^3+bQ$ preserves $X$. Choose an eigenvector $v$ of its restriction to $X$. The vectors $v,Qv,Q^2v$ are independent by their highest components. They span an invariant subspace on which $Q$ has trace zero, since $Q^3v$ is a combination of $v,Qv$. Again cyclicity and semisimplicity give three distinct eigenvalues, with mean $w+2$ for $N$. This proves the assertion.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version of the original preprint, OpenAI Codex assisted with new arguments, source checks, computations and editing. OpenAI Codex also assisted in dividing that preprint into articles, revising arguments and exposition, and preparing the present manuscript. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\raggedright
\bibitem{ABD}
T. Abe, G. Buhl, C. Dong, Rationality, regularity, and $C_2$-cofiniteness, Trans. Amer. Math. Soc. 356 (2004) 3391--3402, \arx{math/0204021v1}.

\bibitem{ALell}
V. Alekseev, J. Liu, Strong identities and vector bundles of genus-one coinvariants for admissible affine vertex algebras, \arx{2612.18123v1}.

\bibitem{AMM}
M. Ampagouni, G. Mason, M.H. Mertens, Balanced root systems and a Schellekens-type list for holomorphic vertex operator algebras of central charge $32$, \arx{2602.12312v3}.

\bibitem{AvELell}
T. Arakawa, J. van Ekeren, H. Li, Modular invariance of characters of quasi-lisse vertex algebras, \arx{2605.29921v1}.

\bibitem{BakTw}
B. Bakalov, Twisted logarithmic modules of vertex algebras, \arx{1504.06381v1}.

\bibitem{BDSK}
B. Bakalov, A. De Sole, V.G. Kac, Computation of cohomology of vertex algebras, Jpn. J. Math. 16 (2021) 81--154, \arx{2002.03612v2}.

\bibitem{BNRW}
P. Bruillard, S.-H. Ng, E.C. Rowell, Z. Wang, Rank-finiteness for modular categories, J. Amer. Math. Soc. 29 (2016) 857--881, \arx{1310.7050v3}.

\bibitem{BN}
D. Butson, S. Nair, On the deformation theory of chiral quantizations, \arx{2606.27341v1}.

\bibitem{CGGH}
S. Carpi, T. Gaudio, L. Giorgetti, R. Hillier, Haploid algebras in $C^*$-tensor categories and the Schellekens list, Comm. Math. Phys. 402 (2023) 169--212, \arx{2211.12790v3}.

\bibitem{CKL}
T. Creutzig, S. Kanade, A.R. Linshaw, Simple current extensions beyond semi-simplicity, Commun. Contemp. Math. 22 (2020) 1950001, \arx{1511.08754v1}.

\bibitem{DAnRoot}
A. D'Andrea, G. Marchei, A root space decomposition for finite vertex algebras, \arx{1112.2969v2}.

\bibitem{CKM}
T. Creutzig, S. Kanade, R. McRae, Tensor categories for vertex operator superalgebra extensions, Mem. Amer. Math. Soc. 295 (2024), no. 1472, \arx{1705.05017v2}.

\bibitem{Dong}
C. Dong, Introduction to vertex operator algebras I, \arx{q-alg/9504017v1}.

\bibitem{DLM}
C. Dong, H. Li, G. Mason, Modular-invariance of trace functions in orbifold theory and generalized Moonshine, Comm. Math. Phys. 214 (2000) 1--56, \arx{q-alg/9703016v2}.

\bibitem{DLN}
C. Dong, X. Lin, S.-H. Ng, Congruence property in conformal field theory, Algebra Number Theory 9 (2015) 2121--2166, \arx{1201.6644v7}.

\bibitem{DMG}
C. Dong, G. Mason, On quantum Galois theory, Duke Math. J. 86 (1997) 305--321, \arx{hep-th/9412037v1}.

\bibitem{DMC}
C. Dong, G. Mason, Quantum Galois theory for compact Lie groups, J. Algebra 214 (1999) 92--102, \arx{math/9804103v1}.

\bibitem{DMRank}
C. Dong, G. Mason, Rational vertex operator algebras and the effective central charge, Int. Math. Res. Not. 2004 (2004) 2989--3008, \arx{math/0201318v1}.

\bibitem{DMSmall}
C. Dong, G. Mason, Holomorphic vertex operator algebras of small central charge, Pacific J. Math. 213 (2004) 253--266, \arx{math/0203005v1}.

\bibitem{DMLocal}
C. Dong, G. Mason, Local and semilocal vertex operator algebras, \arx{math/0409410v1}.

\bibitem{DMShift}
C. Dong, G. Mason, Shifted vertex operator algebras, Math. Proc. Cambridge Philos. Soc. 141 (2006) 67--80, \arx{math/0411526v1}.

\bibitem{DZ}
C. Dong, W. Zhang, Rational vertex operator algebras are finitely generated, J. Algebra 320 (2008) 2610--2614, \arx{0806.2346v1}.

\bibitem{DGNO}
V. Drinfeld, S. Gelaki, D. Nikshych, V. Ostrik, On braided fusion categories I, \arx{0906.0620v2}.

\bibitem{VEH1}
J. van Ekeren, R. Heluani, Chiral homology of elliptic curves and the Zhu algebra, Comm. Math. Phys. 386 (2021) 495--550, \arx{1804.00017v4}.

\bibitem{VEH2}
J. van Ekeren, R. Heluani, The first chiral homology group, Comm. Math. Phys. 405 (2024) 194, \arx{2103.06322v1}.

\bibitem{EGNO}
P. Etingof, S. Gelaki, D. Nikshych, V. Ostrik, Tensor Categories, Mathematical Surveys and Monographs, vol. 205, American Mathematical Society, Providence, RI, 2015.

\bibitem{ESpoisson}
P. Etingof, T. Schedler, Poisson traces and $D$-modules on Poisson varieties, with an appendix by I. Losev, \arx{0908.3868v4}.

\bibitem{FM}
C. Franc, G. Mason, Character vectors of strongly regular vertex operator algebras, SIGMA 18 (2022) 085, \arx{2111.04616v3}.

\bibitem{GN}
M.R. Gaberdiel, A. Neitzke, Rationality, quasirationality and finite $W$-algebras, Comm. Math. Phys. 238 (2003) 305--331, \arx{hep-th/0009235v2}.

\bibitem{GalUni}
C. Galindo, On braided and ribbon unitary fusion categories, \arx{1209.2022v3}.

\bibitem{FLoc}
C. Galindo, E.C. Rowell, Y. Ruan, A proof of the localization conjecture for braided fusion categories, \arx{2611.27972v2}.

\bibitem{Gannon}
T. Gannon, Comments on nonunitary conformal field theories, Nuclear Phys. B 670 (2003) 335--358, \arx{hep-th/0305070v1}.

\bibitem{GJ}
Y. Gu, W. Jiang, Fusion traces, twisted Verlinde formula and holomorphic extensions for vertex operator algebras, \arx{2612.36349v1}.

\bibitem{Han}
J. Han, Inner derivations and automorphism groups of vertex operator algebras, \arx{2611.28814v1}.

\bibitem{HS}
J. Han, Y. Shen, Twisted regularity and cofiniteness for vertex operator algebras, \arx{2612.38418v1}.

\bibitem{HMT}
A. Hanaki, M. Miyamoto, D. Tambara, Quantum Galois theory for finite groups, Duke Math. J. 97 (1999) 541--544, \arx{q-alg/9709041v2}.

\bibitem{Hoh}
G. H\"ohn, Genera of vertex operator algebras and three-dimensional topological quantum field theories, in Vertex Operator Algebras in Mathematics and Physics, Fields Inst. Commun., vol. 39, American Mathematical Society, Providence, RI, 2003, pp. 89--107, \arx{math/0209333v2}.

\bibitem{HDiff}
Y.-Z. Huang, Differential equations and intertwining operators, Commun. Contemp. Math. 7 (2005) 375--400, \arx{math/0206206v3}.

\bibitem{HTor}
Y.-Z. Huang, Differential equations, duality and modular invariance, Commun. Contemp. Math. 7 (2005) 649--706, \arx{math/0303049v4}.

\bibitem{HProj}
Y.-Z. Huang, Cofiniteness conditions, projective covers and the logarithmic tensor product theory, J. Pure Appl. Algebra 213 (2009) 458--475, \arx{0712.4109v1}.

\bibitem{HLog}
Y.-Z. Huang, Modular invariance of (logarithmic) intertwining operators, Comm. Math. Phys. 405 (2024) 131, \arx{2305.15152v3}.

\bibitem{HVer}
Y.-Z. Huang, Vertex operator algebras and the Verlinde conjecture, Commun. Contemp. Math. 10 (2008) 103--154, \arx{math/0406291v3}.

\bibitem{HRig}
Y.-Z. Huang, Rigidity and modularity of vertex tensor categories, Commun. Contemp. Math. 10 (2008) 871--911, \arx{math/0502533v2}.

\bibitem{HuangTheory}
Y.-Z. Huang, A cohomology theory of grading-restricted vertex algebras, Comm. Math. Phys. 327 (2014) 279--307, \arx{1006.2516v3}.

\bibitem{HuangCoh}
Y.-Z. Huang, First and second cohomologies of grading-restricted vertex algebras, Comm. Math. Phys. 327 (2014) 261--278, \arx{1008.2351v2}.

\bibitem{HuangAdd}
Y.-Z. Huang, \href{https://sites.math.rutgers.edu/~yzhuang/rci/math/papers/2nd-coh-addentum.pdf}{Author's supplement} to the proof of Theorem 1.4 in \cite{HuangCoh}.

\bibitem{Huang}
Y.-Z. Huang, Some open problems in mathematical two-dimensional conformal field theory, Contemp. Math. 695 (2017) 123--138, \arx{1606.04493v2}.

\bibitem{HQ}
Y.-Z. Huang, F. Qi, The first cohomology, derivations and the reductivity of a (meromorphic open-string) vertex algebra, Trans. Amer. Math. Soc. 373 (2020) 7817--7868, \arx{1804.07423v3}.

\bibitem{KMZ}
C.A. Keller, G. Mathys, I.G. Zadeh, Bootstrapping chiral CFTs at genus two, Adv. Theor. Math. Phys. 22 (2018) 1447--1487, \arx{1705.05862v1}.

\bibitem{LiDim}
B. Li, Dimension bounds for modular fusion categories, \arx{2612.33047v1}.

\bibitem{LiReg}
H. Li, Regular representations of vertex operator algebras, Commun. Contemp. Math. 4 (2002) 639--683, \arx{math/9908108v1}.

\bibitem{LiND}
H. Li, Simple vertex operator algebras are nondegenerate, J. Algebra 267 (2003) 199--211, \arx{math/0204309v1}.

\bibitem{LiFil}
H. Li, Abelianizing vertex algebras, Comm. Math. Phys. 259 (2005) 391--411, \arx{math/0409140v1}.

\bibitem{LiPseudo}
H. Li, Twisted modules and pseudo-endomorphisms, Algebra Colloq. 19 (2012) 219--236, \arx{1004.0864v1}.

\bibitem{LiBim}
H. Li, Regular representations and $A_n(V)$-$A_m(V)$ bimodules, J. Pure Appl. Algebra 227 (2023) 107347, \arx{2205.05481v1}.

\bibitem{Liberati}
J.I. Liberati, Cohomology of vertex algebras, J. Algebra 472 (2017) 259--272, \arx{1603.07958v1}.

\bibitem{LQ}
A.R. Linshaw, F. Qi, Deformation rigidity of some simple affine VOAs, \arx{2601.12017v2}.

\bibitem{Liu}
J. Liu, Rational vertex operator algebras with $C_1$-cofinite modules, \arx{2612.33254v1}.

\bibitem{McMirror}
R. McRae, A general mirror equivalence theorem for coset vertex operator algebras, \arx{2107.06577v3}.

\bibitem{McR}
R. McRae, On rationality for $C_2$-cofinite vertex operator algebras, Camb. J. Math. 14 (2026) 1--115, \arx{2108.01898v3}.

\bibitem{Miy}
M. Miyamoto, Modular invariance of vertex operator algebras satisfying $C_2$-cofiniteness, Duke Math. J. 122 (2004) 51--91, \arx{math/0209101v2}.

\bibitem{MR}
S. M\"oller, B.C. Rayhaun, Equivalence relations on vertex operator algebras, I. Genus, \arx{2408.07117v1}.

\bibitem{MM}
S. Mukhi, G. Muralidhara, Universal RCFT correlators from the holomorphic bootstrap, J. High Energy Phys. 2018 (2018), no.~2, 028, \arx{1708.06772v2}.

\bibitem{Qi}
F. Qi, First cohomologies of affine, Virasoro and lattice vertex operator algebras, Lett. Math. Phys. 112 (2022) 56, \arx{2108.06566v2}.

\bibitem{SYZell}
P. Shan, W. Yan, Y. Zhu, Elliptic coinvariants of quasi-lisse vertex operator algebras, \arx{2611.36266v1}.

\bibitem{Shen}
Y. Shen, $C_2$-cofiniteness of vertex operator algebras and their twisted modules, \arx{2612.34624v2}.

\bibitem{Parent}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type, \href{https://hexagonmath.org/2612.07761v2}{Hexagon 2612.07761v2}.

\bibitem{Stacks}
The Stacks Project Authors, The Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IP}{Tag 00IP}, \href{https://stacks.math.columbia.edu/tag/02H6}{Tag 02H6}, \href{https://stacks.math.columbia.edu/tag/04GG}{Tag 04GG} and \href{https://stacks.math.columbia.edu/tag/055U}{Tag 055U}.

\bibitem{SY}
J. Sun, R. Yang, Regularity of vertex operator algebras and their fixed-point subalgebras, \arx{2612.16197v1}.

\bibitem{Tan}
D. Tan, $C_n$-cofinite twisted modules for $C_2$-cofinite vertex operator algebras, \arx{2510.26657v2}.

\bibitem{TW}
J.E. Tener, Z. Wang, On classification of extremal non-holomorphic conformal field theories, J. Phys. A 50 (2017) 115204, \arx{1611.04071v2}.

\bibitem{WY}
H. Wang, J. Yang, Equivalence between rationality and modular invariance under $C_2$-cofiniteness, \arx{2610.36565v1}.

\bibitem{Yam}
H. Yamauchi, Modularity on vertex operator algebras arising from semisimple primary vectors, Internat. J. Math. 15 (2004) 87--109, \arx{math/0209026v4}.

\bibitem{Zag}
D. Zagier, Elliptic modular forms and their applications, in J.H. Bruinier, G. van der Geer, G. Harder, D. Zagier, The 1-2-3 of Modular Forms, Universitext, Springer, Berlin, 2008, pp. 1--103.

\bibitem{Zhu}
Y. Zhu, Modular invariance of characters of vertex operator algebras, J. Amer. Math. Soc. 9 (1996) 237--302.

\bibitem{Zuevsky}
A. Zuevsky, The first chiral homology group in higher genus, \arx{2607.24719v2}.
\end{thebibliography}
\end{document}